\documentclass[aps,prx,10pt,onecolumn,superscriptaddress,longbibliography,floatfix,nofootinbib]{revtex4-2}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx,longtable,array,graphicx,xurl}
\usepackage{microtype}
\usepackage{placeins}
\usepackage[hidelinks]{hyperref}
\makeatletter
\appdef\@mkpream@relax{\let\@endpbox\relax}
\makeatother
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcommand{\woneTableSetup}{%
  \small
  \renewcommand{\arraystretch}{1.12}%
  \setlength{\tabcolsep}{6pt}%
  \setlength{\LTleft}{0pt}%
  \setlength{\LTright}{0pt}}
\DeclareRobustCommand{\fpath}[1]{\nolinkurl{#1}}
\newcommand{\cls}[1]{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{remark}[theorem]{Remark}

\newtheorem{definition}[theorem]{Definition}
\theoremstyle{definition}
\newtheorem{result}{Result}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Ai}{\operatorname{Ai}}
\newcommand{\Id}{\mathbf1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\cK}{\mathcal K}
\newcommand{\e}{\mathrm e}
\newcommand{\classP}{}

\newcommand{\classN}{}

\newcommand{\norm}[1]{\left\|#1\right\|}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\begin{document}
\title{Travel-time entanglement Hamiltonian and entanglement spectrum of one-dimensional inhomogeneous Fermi gases}
\author{\href{https://orcid.org/0000-0001-5927-6667}{Antony Lewis}}
\affiliation{Department of Physics \& Astronomy, University of Sussex, Brighton BN1 9QH, UK}
\begin{abstract}
Curved-space conformal field theory predicts that entanglement in a trapped Fermi gas is governed by classical travel time rather than distance. We make this connection microscopic.
We construct a tridiagonal approximation to the entanglement Hamiltonian of slowly varying one-dimensional lattice fermions
whose Fermi energy defines a single classical orbit, bounded by chain ends or simple turning points.
It is the symmetrized product of the physical single-particle Hamiltonian, measured from the Fermi energy, and a shifted cosine of the normalized travel time.
For a cut in the orbit interior, it reproduces individual entanglement energies and their eigenvectors in a growing central spectral window, with power-law accuracy and no fitted parameters.
Under weaker assumptions the leading logarithms of entanglement are local, but a remote tunnelling resonance can add an entanglement level without changing the chain near the cut.
On one orbit an effective length, combining local Fermi data and the total travel time, fixes the constant terms of the number variance, full counting statistics and R\'enyi entropies, including their resolution into particle-number sectors.
A Gamma-function quantization law gives the nonuniform level spacing and particle-number offset. It resolves the low-lying many-body spectrum into charge towers and predicts gap closings near half-integer mean particle number and parity oscillations.
Several intervals combine through chord lengths of the unfolded orbit. At a simple turning point the correlation operator for particles or holes beyond the cut converges in trace norm to the Airy kernel, with quantitative entropy convergence at every positive R\'enyi index.
The continuum harmonic trap gives an exact-commutant instance of the bulk spectral law.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
Quantum-gas microscopes resolve individual atoms of a Fermi gas in an optical lattice, and repeated images give the full distribution of the number of particles in a region~\cite{Cheuk,Haller,Parsons}. For noninteracting fermions this distribution determines the entanglement between the region and the rest of the gas. The region carries a set of independent single-particle modes, each occupied with some probability $\lambda_j$ (the eigenvalues of the restricted correlation matrix $C$), the entanglement Hamiltonian is quadratic in these modes~\cite{Peschel2003,PE2009,LiHaldane}, and the number distribution fixes the probabilities~\cite{KlichLevitov}. A mode occupied with probability near one half is shared almost equally across the boundary and is maximally entangled; a mode that is almost surely empty or full carries little entanglement. It is convenient to label each mode by its entanglement energy $e_j=\log[(1-\lambda_j)/\lambda_j]$, which is zero for an equally shared mode and large in magnitude for a nearly empty or full one. The simplest observable, the variance of the particle number, already tracks the entanglement entropy~\cite{KlichLevitov,Song}.

Real gases are trapped, so their density and the speed of particles at the Fermi energy vary across the cloud. This raises a question that does not arise in a uniform system: how much of the entanglement across a boundary is fixed by the gas near the boundary, and how much depends on the whole cloud? The answer differs between quantities, in three layers. The logarithmic growth of the entanglement with system size is set locally, by the gas at the boundary. The finite terms beyond that growth, and the individual entanglement energies, depend on the whole cloud, but only through a few numbers fixed by the classical motion of a particle at the Fermi energy. Finally, a single entanglement level can be controlled by a distant feature of the potential that leaves the gas near the boundary unchanged.

For a homogeneous critical chain the entanglement is understood in detail. The entropy grows as $(c/6)\log\ell_A$ per cut, where $c$ is the central charge and $\ell_A$ the block length~\cite{HLW,CC2004}. Fisher--Hartwig asymptotics give the free-fermion constants~\cite{FisherHartwig,JinKorepin,CalabreseEssler,DIK}, and the entanglement energies near zero are spaced on the scale $1/\log\ell_A$~\cite{Peschel,CalabreseLefevre}. The entanglement Hamiltonian is approximately local: in the continuum, the Bisognano--Wichmann theorem and its conformal extensions express it as the energy density weighted by a profile that vanishes at the cut~\cite{BW,CHM,CardyTonni,MintchevTonni}, and tridiagonal operators that commute with $C$ capture this weight on a homogeneous lattice~\cite{Slepian,Peschel,EP2013,EP2017,EP2018,ETP2019}. Lattice versions of the Bisognano--Wichmann ansatz describe these operators well~\cite{Giudici}, and a half-line cut of an infinite homogeneous chain has an exactly local entanglement Hamiltonian of this form, a consequence of Castrigiano's spectral representation of the sinc kernel~\cite{Castrigiano} discussed in Ref.~\cite{Eisler2025}; finite blocks generally have longer-range terms~\cite{ETP2019,RSC2022}.

For trapped gases, curved-space conformal field theory describes the fermions near the Fermi energy as a massless Dirac theory in a metric set by the local Fermi speed $v_F(x)$~\cite{DSVC}, as in the rainbow chain and other inhomogeneous chains~\cite{RRS2015,FGL}; discrete WKB gives the local density of such chains~\cite{ZFG}. It predicts entanglement Hamiltonians and contours~\cite{ChenVidal,TRS,TonniTrezzi}, and gives the entropy constants once it is matched to a local microscopic cut-off~\cite{CalabreseEssler,CMV2011,Vicari2012,DSVC}. Exact commutants are known only in special cases: bispectral chains~\cite{GVZ,CNV,BBEPV}, an infinite lattice chain in a linear potential, and the continuum harmonic trap~\cite{BonsignoriEisler}. What has been missing for a general trap is a microscopic statement: an explicit lattice operator whose levels and modes reproduce those of the entanglement Hamiltonian, with the nonuniversal constants under control. We construct such an operator for any slowly varying chain whose Fermi energy defines a single classical orbit, and derive the constants from its spectrum.

\subsection{Physical picture and main results}
The organizing variable is the travel time $\dd s=\dd x/v_F(x)$ of a particle at the Fermi energy, in which the Fermi velocity is uniform (Fig.~\ref{fig:picture}). Reflection at the two ends of the classical orbit, chain ends or turning points, joins the right and left movers into a single chiral fermion on a circle whose circumference is twice the orbit travel time. For a single cut, take $A$ to extend from the left end of the chain to the cut. Its part on the orbit unfolds to an arc of the circle, and conformal field theory assigns the arc a shifted-cosine entanglement weight~\cite{HislopLongo,CardyTonni}. Let $\tau$ be the fraction of the one-way orbit travel time elapsed from its left end, and $\tau_c$ its value at the cut. The weight is $g=\cos(\pi\tau)-\cos(\pi\tau_c)$. Like the Bisognano--Wichmann weight it vanishes at the cut, but unlike a linear weight matched only there it encodes the whole orbit.

Our approximation to the single-particle entanglement Hamiltonian is
\begin{equation}
 h_A\simeq2\pi\hat A,\qquad
 \hat A=\Omega_T^{-1}\,\{g,Y-\mu_F\}\big|_A.                                  \label{eq:introT}
\end{equation}
Here $Y$ is the physical single-particle Hamiltonian, $\mu_F$ the midpoint of the Fermi gap and $\{\cdot,\cdot\}$ the anticommutator. The discrete weight makes the hopping across the cut exactly zero, and the normalization $\Omega_T$ is fixed by the hopping just inside it (Sec.~\ref{sec:tt}).

The approximation is spectral, not a norm estimate on the full entanglement Hamiltonian. For a cut at least a fixed fraction of the orbit length from both ends, $2\pi\hat A$ reproduces the levels and eigenvectors of $h_A$ one by one, with power-law errors, throughout a growing central window $|e|\le c_0\log L$ for some $c_0>0$, where $L$ is the scale of the system size (Result~\ref{res:tt}). No parameters are fitted. The statement covers slowly varying open chains, traps and half traps satisfying the one-orbit conditions of Sec.~\ref{sec:tt}, including smooth simple turning ends. In the continuum harmonic trap the travel-time construction recovers the exact commutant of Ref.~\cite{BonsignoriEisler} up to normalization. Figure~\ref{fig:traveltime} compares the predicted modes and energies with those of a linear weight.

\begin{figure*}[tbp]
\centering\includegraphics[width=\textwidth]{figures/w1_physical_picture.pdf}
\caption{Travel time and entanglement in a lattice harmonic trap ($a_n=1$, $b_n=4(2n/N-1)^2$, levels filled to $\mu=0$).
(a) The midgap energy $\mu_F$ meets the local band at two turning points (dots). Equal steps of travel time (triangles) crowd near these points, where the Fermi particle slows down. The shaded subsystem $A$ ends at the cut after site 456 ($N=1200$ in (a)--(c)).
(b) The weight $g/\Omega_T$ in Eq.~\eqref{eq:introT} is approximately half the travel time to the cut near the cut and extends smoothly into the forbidden region. The dashed ramp has the same slope at the cut.
(c) Each exact energy in $|e|<12$ (dot) is paired with the nearest eigenvalue of $2\pi\hat A$ (circle), using the first nonnegative exact energy as index zero. The maximum error is $0.03$ without fitting.
(d) Number variance for cuts across the same trap (markers) and the orbit prediction $[\log(LF)+1+\gamma_E]/(2\pi^2)$ (solid lines), with the length $LF$ from Eq.~\eqref{eq:mainF} and Euler's constant $\gamma_E$. The dotted line locates the cut of (a)--(c). Figure~\ref{fig:trap} resolves the turning layer.}
\label{fig:picture}
\end{figure*}

The three layers of the answer are as follows.
\begin{itemize}
\item \emph{Local logarithms.} If the Fermi energy is inside the local band at the cut, the coefficients vary slowly near it and the levels near the Fermi energy do not cluster excessively, the number variance and R\'enyi entropies have universal logarithmic coefficients $1/(2\pi^2)$ and $(1+n^{-1})/12$ per cut, respectively (Result~\ref{res:local}, Fig.~\ref{fig:locality}a).
\item \emph{Global constants and levels.} For a bulk cut on one classical orbit, an effective length $LF$ combines the one-way orbit travel time, the local Fermi velocity and momentum at the cut, and the chord factor $\sin(\pi\tau_c)$ (Eq.~\eqref{eq:mainF}). It fixes the additive constants: for example, the number variance is $V=[\log(LF)+1+\gamma_E]/(2\pi^2)$ up to power-law errors, where $\gamma_E$ is Euler's constant. The central entanglement energies obey the indexed quantization law
\begin{equation}
 \mathcal N(e_j)=j-\tfrac12-\langle N_A\rangle+O(L^{-b}),\qquad
 \mathcal N(e)=\frac1\pi\Bigl[\frac e{2\pi}\log(LF)-\arg\Gamma\Bigl(\frac12+\frac{\mathrm ie}{2\pi}\Bigr)\Bigr].    \label{eq:introlattice}
\end{equation}
Here $j=1,2,\dots$ counts occupations from largest to smallest (energies from smallest to largest), $\langle N_A\rangle=\Tr C$, $b>0$, and the phase is continued from $e=0$. The Gamma-function phase comes from matching to the microscopic half-line problem at the cut; its derivative gives the digamma correction to the spacing $2\pi^2/\log(LF)$. The particle-number offset shifts the levels with the filling, giving near-degeneracies in the many-body entanglement spectrum at half-integer mean particle number and oscillations in particle-number parity (Sec.~\ref{sec:spectrum}). The homogeneous digamma phase and parity amplitude~\cite{Slepian,EP2013,DIK,AIQ} thus extend to the one-orbit class.
\item \emph{Remote resonances.} A distant tunnelling resonance can add an entanglement level near half occupation while leaving the Hamiltonian near the cut, and hence the leading logarithmic coefficients, unchanged (Result~\ref{res:nonlocal}, Fig.~\ref{fig:locality}b,c). In a smooth two-well trap, detuning the resonant levels shifts the extra occupation away from one half (Sec.~\ref{sec:hierarchy}). Locality of the leading terms therefore does not extend to the levels.
\end{itemize}
For several intervals, each cut contributes the one-cut constants evaluated at a length determined by chords of the unfolded orbit (Result~\ref{res:cuts}). For a cut within the scaling layer of a simple turning point, the Airy kernel replaces the bulk law and governs the occupations of particles or holes on the outward side of the cut (Result~\ref{res:edge}, Fig.~\ref{fig:trap}). This connects entanglement at the cloud edge to Airy and Tracy--Widom statistics~\cite{TW,Eisler2013,DLMS,Vicari2012,CMV2011,CLM2015}.

Section~\ref{sec:hierarchy} sets up the model and treats the local logarithms and remote resonances, Sec.~\ref{sec:tt} constructs the travel-time operator, Sec.~\ref{sec:spectrum} derives the entanglement lattice and the constants, and Sec.~\ref{sec:turning} treats the trap edge and the continuum harmonic trap. Table~\ref{tab:summary} groups the results by setting and Appendix~\ref{app:guide} locates their proofs. The companion~\cite{companion} gives sharper rates, additional geometries, cumulants and Schmidt truncation.

\begin{table*}[tbp]
\caption{Which results apply to each geometry. The cited results give the hypotheses and error bounds. $LF$ is the effective length at a cut and $LF_i$ its counterpart for several cuts.}\label{tab:summary}
\woneTableSetup
\begin{tabularx}{\textwidth}{@{}L{.26\textwidth}Y@{}}
\toprule
\textbf{Setting} & \textbf{What it determines}\\
\midrule
Nearest-neighbour chain & A bounded number of cuts and a Fermi gap at least a negative power of $L$ times the bandwidth give $\Tr[C(1-C)]^p=O_p(\log L)$ for every $p>0$ (Proposition~\ref{prop:FMjacobi}).\\
\addlinespace[.35em]
Locally critical cut & Universal logarithmic coefficients for variance and entropy. Remote resonance can add a level without changing the cut (Results~\ref{res:local}, \ref{res:nonlocal}).\\
\addlinespace[.35em]
One orbit, bulk cut & The travel-time operator predicts central energies and modes. The phase law fixes the level spacing, offset and charge towers (Results~\ref{res:tt}, \ref{res:lattice}). The length $LF$ fixes the variance, counting statistics, R\'enyi entropies and symmetry-resolved constants (Result~\ref{res:constants}, including the low-temperature regime).\\
\addlinespace[.35em]
Several cuts or wells & Constants add with the chord scales $LF_i$ on each orbit. Separate nonresonant wells contribute independently (Result~\ref{res:cuts}).\\
\addlinespace[.35em]
Simple turning point & The Airy kernel gives the occupations, counting statistics and entropies (Result~\ref{res:edge}). The companion~\cite{companion} gives the uniform Airy-to-orbit crossover.\\
\addlinespace[.35em]
Continuum harmonic trap & An exact commutant gives the bulk lattice and one-cut constants at $LF=8N(1-\xi^2)^{3/2}$ for cut fraction $\xi=x_0/\sqrt{2N}$ (Result~\ref{res:hermite}). The companion covers more cuts, general smooth wells and higher-dimensional harmonic traps.\\
\bottomrule
\end{tabularx}
\end{table*}

\section{Setting and the locality hierarchy}\label{sec:hierarchy}
This section fixes the lattice model and treats the two layers of the hierarchy that need no commuting operator: the local logarithms and the fragile levels.

\subsection{Inhomogeneous free fermions and their entanglement}
A spinless Fermi gas on a chain of $N$ sites ($n=1,\dots,N$, open ends: $u_0=u_{N+1}=0$) hops with amplitudes $a_n>0$ and feels on-site energies $b_n$:
\begin{equation}
 \widehat H=\sum_{n,m}Y_{nm}c_n^\dagger c_m,\qquad (Yu)_n=a_{n-1}u_{n-1}+b_nu_n+a_nu_{n+1}.          \label{eq:mainY}
\end{equation}
We take $N\asymp L$ and coefficients that vary on the scale $L$, as for a lattice gas in a smooth trap,
$a_n\approx a(n/L)$ and $b_n\approx b(n/L)$. The ground state with Fermi level $\mu$ is the Slater determinant of the
Fermi sea $P=\Id(Y\le\mu)$. Locally the chain looks homogeneous, with dispersion $E=b+2a\cos k$; the local band is
$[b-2a,b+2a]$, the local Fermi momentum $q_F\in(0,\pi)$ solves $2a\cos q_F=\mu-b$, and $v_F=2a\sin q_F$ is the local
Fermi speed. With our positive-hopping convention the occupied momenta are $[q_F,2\pi-q_F]$ (density $1-q_F/\pi$); a staggered gauge transformation gives the usual negative-hopping convention and leaves all entanglement measures unchanged. A \emph{turning point} at the Fermi energy is a point where $\mu$ reaches an edge of the local band,
$|\mu-b|=2a$: the edge of a trapped cloud.

The block $A$ consists of the first $n_0$ sites, with projection $W$; the cut is the bond between sites $n_0$ and $n_0+1$, at position
$x_0=(n_0+\frac12)/L$, and an interval has one cut at each end. $C=WPW|_A$ is the restricted correlation
matrix. Since the reduced state of a Slater determinant is Gaussian~\cite{Peschel2003,PE2009},
\begin{equation}
 \rho_A=\frac1Z\exp\Bigl(-\sum_je_jf_j^\dagger f_j\Bigr),\qquad \lambda_j=\frac1{1+\e^{e_j}},\qquad
 e_j=\log\frac{1-\lambda_j}{\lambda_j},                                                                \label{eq:mainrho}
\end{equation}
where $\lambda_j$ are the eigenvalues of $C$. We call $e_j$ the single-particle entanglement energies, or entanglement energies for short (the appendices call them logits), and
$h_A=\log[(1-C)/C]$ the single-particle entanglement Hamiltonian. The following observables are traces or determinants built from the
$\lambda_j$: the mean $\langle N_A\rangle=\Tr C$, the number variance $V_L=\Tr C(1-C)$, the full counting statistics
$\chi_L(\theta)=\langle\e^{\mathrm i\theta N_A}\rangle=\det[1+(\e^{\mathrm i\theta}-1)C]$, the R\'enyi entropies
$S_L^{(n)}=\Tr H_n(C)$ with $H_n(t)=\log[t^n+(1-t)^n]/(1-n)$ ($H_\infty(t)=-\log\max(t,1-t)$), and the charged moments
$Z_{n,L}(\theta)=\Tr(\rho_A^n\e^{\mathrm i\theta N_A})=\det[(1-C)^n+\e^{\mathrm i\theta}C^n]$ that give the
symmetry-resolved entropies~\cite{GoldsteinSela}; see Eqs.~\eqref{eq:observables}, \eqref{eq:replica}. A level at $e=0$ has occupation $\lambda=1/2$: the associated mode is maximally shared between the two sides.
Large $|e|$ means an almost empty or almost full mode, with little entanglement. Eigenvalues
$0$ and $1$ ($e=\pm\infty$) contribute neither entropy nor number variance; an eigenvalue $1$ contributes one deterministic particle to the mean and counting statistics.

\begin{figure*}[tbp]
\centering\includegraphics[width=\textwidth]{figures/w1_locality_hierarchy.pdf}
\caption{Local number fluctuations and a remote entanglement level.
(a) The open chain and harmonic trap share the leading slope $1/(2\pi^2)$ against $\log N$. Their intercepts depend on the orbit through $LF$. Markers give finite-chain variances and solid lines give the predictions of Result~\ref{res:constants}.
(b) In a mirror-symmetric three-well chain ($N=100$), the cut lies in the central orbit. The two outer wells share one fermion in the lower member of a tunnelling doublet. Orange shows its probability density $14|\psi_-|^2$, displaced up from the Fermi level $\mu$ for visibility. Blue segments mark the allowed regions $|\mu-b(x)|<2$ for unit hopping.
(c) Detuning the right well sweeps the extra level (circles) through zero near resonance. The curve is $e_*=2\,\mathrm{arsinh}(\Delta/(2|t|))$, with detuning $\Delta$ and tunnelling amplitude $t$ computed from the two chain halves (Proposition~\ref{prop:res-twolevel}). Grey lines show the control at symmetry with both doublet states empty. At each detuning, the remaining intermediate occupations agree with the control at that detuning to within $2\times10^{-3}$. Appendix~\ref{app:testchains} gives the chain parameters.}
\label{fig:locality}
\end{figure*}

\subsection{The leading logarithms are local}
Call a cut \emph{locally critical} (a ``smooth critical cut'', Definition~\ref{def:smoothcut}) if three conditions
hold. (S) In a window of size proportional to $L$ around the cut, the coefficients are bounded, the hopping is bounded
away from zero, and both vary by $O(L^{-1})$ per site. (F) The Fermi level lies strictly inside the local band at the
cut, $|\mu-b_{n_0}|\le2(1-\eta_0)a_{n_0}$ for some $\eta_0>0$, so the local Fermi velocity is nonzero. (N) For every
fixed $\varepsilon>0$, at most $o(\log L)$ single-particle levels lie within $L^{-1-\varepsilon}$ of $\mu$. Condition
(N) concerns the spectrum alone; it holds for a slowly varying chain (the bounds of (S) at every site) with no turning point at the Fermi level
(Lemma~\ref{lem:noturn}), for the one-orbit class of Sec.~\ref{sec:tt} with turning ends (Lemma~\ref{lem:ttwkb}(i)), and in general unless levels cluster at the Fermi energy. Unlike (S) and (F), it is a global condition, but a mild one: the logarithm is collected from energies between the level spacing $\asymp L^{-1}$ and the bandwidth, and a large cluster of levels much closer to $\mu$ than the spacing would add entanglement that no local datum controls. Nothing else is assumed away from the window: the chain may have
turning points, further Fermi points, ends, barriers and defects.

\begin{result}[Local logarithms]\label{res:local}
For every locally critical cut and every continuous symmetric $h(t)=h(1-t)$ vanishing like a power at $t=0,1$,
\begin{equation}
 \Tr h(C_L)=\frac{\log L}{2\pi^2}\int_0^1\frac{h(t)}{t(1-t)}\dd t+o(\log L);\qquad\text{in particular}\quad
 V_L=\frac{\log L}{2\pi^2}+o(\log L),\quad S_L^{(n)}=\frac{1+n^{-1}}{12}\log L+o(\log L)                     \label{eq:mainlocal}
\end{equation}
for every $0<n\le\infty$ (Theorem~\ref{thm:lwsmooth}(i),(ii)). 
\end{result}

Here $L$ is the length over which the coefficients vary, not the length of the block as in homogeneous formulas; in a trap it is the size
of the cloud. The coefficients are those of a single gapless Dirac mode (central charge $c=1$) crossing one cut: the entropy coefficient is
$\frac c{12}(1+n^{-1})$ for an interval with one endpoint, and each cut contributes once. With the Fermi level inside the local band the
dispersion has two Fermi points $\pm q_F$, one right- and one left-moving branch: together one Dirac mode. What is local is the slope, not the value. For an
experiment the slope of the number variance against $\log L$ is therefore a calibration-free test of criticality at the cut, insensitive to the
trap shape, barriers and defects elsewhere, while in the one-orbit class the finite intercept carries information about the whole cloud (Fig.~\ref{fig:locality}a and
Sec.~\ref{sec:spectrum}).

Result~\ref{res:local} is the one-dimensional lattice counterpart of Widom's semiclassical formula~\cite{Widom1982,GioevKlich}, proved for the R\'enyi entropies of the
free Fermi gas by Leschke, Sobolev and Spitzer~\cite{LSS}, and for the variance of continuum free fermions in the semiclassical limit by Deleporte and Lambert~\cite{DL}. The coefficients are those of a homogeneous critical chain with one interface; they depend neither on the local
Fermi momentum nor on the local Fermi velocity. The proof explains why. Because $Y$ is nearest-neighbour, its commutator with $W$ lives
on the single link that crosses the cut, and the occupied-to-empty block of the spatial projection $W$, whose nonzero singular values squared
are the nonzero eigenvalues of $C(1-C)$, is a Loewner matrix (Lemma~\ref{lem:loewner}):
\begin{equation}
 B_{lk}=\langle\varphi_l,W\varphi_k\rangle=\frac{a_{n_0}\,v_l^{\mathsf T}Jv_k}{E_k-E_l},\qquad
 v_k=\bigl(\varphi_k(n_0),\varphi_k(n_0+1)\bigr)^{\mathsf T},\quad
 J=\begin{pmatrix}0&1\\-1&0\end{pmatrix},                                                               \label{eq:mainloewner}
\end{equation}
for occupied levels $E_k\le\mu$ and empty levels $E_l>\mu$, where $Y\varphi_k=E_k\varphi_k$ are the normalized eigenvectors of $Y$. All the information about the rest of the chain enters
through the $2\times2$ spectral measure of the two sites at the cut. A Riccati recursion for the boundary Green's (Weyl) function of
each half-chain contracts by a factor $1-c\eta$ per site at spectral parameter $\mu+\mathrm i\eta$, while the slowly
varying coefficients move its fixed point by $O(L^{-1})$; the resolvent at the cut is therefore that of the frozen
homogeneous chain down to $\eta\sim L^{-1}\log L$ (Lemma~\ref{lem:locallaw}). The frozen spectral density $m(\mu)$
has $\det m=(2\pi a_{n_0})^{-2}$, a Wronskian identity in which the factor $a_{n_0}^2$ of the crossing link cancels
both the local density of states and the local Fermi velocity, Eq.~\eqref{eq:frozendensity}. This is why no local
datum survives in the coefficient. Hence
$V_L=\sum|B_{lk}|^2\approx(2\pi^2)^{-1}\iint\dd x\dd y\,(x+y)^{-2}$ over the occupied and empty energy distances
$x,y$ from $\mu$, a logarithm collected between the level scale $L^{-1}$ and the band scale.

At leading order, after resolving the two Fermi branches, the cross block has the singular-value density of two copies of the integral operator $(2\pi)^{-1}(x+y)^{-1}$ (Carleman's operator) on a logarithmic interval, whose Mellin
symbol $\frac12\operatorname{sech}\pi\omega$ is the singular value $\sqrt{\lambda(1-\lambda)}=[2\cosh(e/2)]^{-1}$ of a
logistic occupation at $e=2\pi\omega$, which gives the symmetric trace functionals in Result~\ref{res:local} (proof of Theorem~\ref{thm:lwsmooth}). The same single-link structure gives $\Tr[C(1-C)]^p=O_p(\log L)$ for every $p>0$ for any nearest-neighbour chain with a bounded number of cuts and a Fermi gap at least a negative power of $L$ times the bandwidth. More generally the bound is proportional to the rank of $(1-P)[Y,W]P$ times one plus the logarithm of the bandwidth-to-gap ratio (Proposition~\ref{prop:FMjacobi}). This controls R\'enyi indices below one without any conformal approximation.

\subsection{The entanglement spectrum is not local}
Result~\ref{res:local} fixes the leading density of the absolute entanglement energies: the number with $a\le|e_j|\le b$, for fixed $0\le a<b$, is $(b-a)\log L/\pi^2+o(\log L)$ under the trace-functional hypotheses. It does not distinguish their signs or place individual levels. In a homogeneous chain cut once the entanglement energies form a nearly regular ladder of spacing
$\simeq2\pi^2/\log L$~\cite{Peschel,CalabreseLefevre}; whether this holds for an inhomogeneous chain is a different
question, and its answer is not decided at the cut.

\begin{result}[Remote levels]\label{res:nonlocal}
There are two locally critical families of cuts, identical near the cut, such that the spectrum of $C_L$ for the
second is that of the first together with the eigenvalue $\lambda=\frac12$, up to $O(L^{-9})$; the second has two almost coincident central levels
(Proposition~\ref{prop:cbtrap}). Thus the local hypotheses do not guarantee individual level spacings. Moreover the singular values of the cross block are $[2\cosh(e_j/2)]^{-1}$, even in $e_j$ and flat at
$e_j=0$ (Proposition~\ref{prop:fold}), so singular-value estimates alone lose the sign of $e_j$ and become ill-conditioned for locating levels near $e=0$.

\end{result}

The mechanism is a tunnelling doublet. In Proposition~\ref{prop:cbtrap}, two satellite sites at the Fermi energy are joined by weak bonds of strength $\epsilon$ to the ends of a free chain. Coupling through the chain produces an even mode and an odd mode split by order $\epsilon^2$. With the Fermi level in this gap, the lower mode contributes an occupation close to $\frac12$ and a variance close to $\frac14$ across the cut. Only two extra energy levels approach the Fermi energy, so the family satisfies (N).

In a smooth chain, suppose each of two wells has a level within $\frac18\e^{-c_1L}$ of the Fermi level and all other well levels are at least $\e^{-c_1L}$ away. The bound on $c_1$ depends on barrier decay and the cut distances from the turns. If the doublet straddles the Fermi level, the Fermi projection is the decoupled one with both resonant levels emptied plus one shared mode, up to an exponentially small error. A region including one entire resonant orbit and excluding the other has an extra occupation near $\frac12(1-\Delta/\sqrt{\Delta^2+4t^2})$ (Theorem~\ref{thm:res-doublet}, Proposition~\ref{prop:res-twolevel}), where the detuning $\Delta$ and tunnelling element $t$ come from the two half-chain resolvents. The occupation is $\frac12+O(\e^{-cL})$ under mirror symmetry and varies across a detuning window of width of order $|t|$.
When the two levels are both filled or both empty, the decoupled model uses that filling on each well. Away from resonance, each orbit contributes its own constants (Theorem~\ref{thm:oc-decouple}).

\section{The travel-time entanglement Hamiltonian}\label{sec:tt}
Individual entanglement levels are global (Sec.~\ref{sec:hierarchy}), so controlling them needs a global operator. Here we construct it
for chains whose Fermi level defines one classical orbit, open chains and traps alike: the anticommutator of the Hamiltonian with the cosine of the
classical travel time, which reproduces the central entanglement spectrum level by level and is the lattice form of the curved-space conformal weight.

\subsection{Chains on one classical orbit}\label{sec:trap}
We first assume that the Fermi level meets no turning point: $|\mu-b_n|\le2(1-\eta_0)\bar a_n$ for every site and some $\eta_0>0$,
with $\bar a_n=\sqrt{a_na_{n-1}}$ ($a_0:=a_1$, $a_N:=a_{N-1}$ at the chain ends); turning points are added at the end of this subsection. The coefficients are bounded, the hopping is bounded away from zero, the first
differences are $O(L^{-1})$, and the cut is at a macroscopic distance from both ends. Smoothness beyond this is
needed only in an integrated form: the total variation of the first differences must be $O(L^{-\kappa_V})$ for some $\kappa_V\in(0,1]$
(Definition~\ref{def:globalclass}, here with two Dirichlet ends; chains on one classical orbit satisfying it form the \emph{one-orbit class}). This allows finitely many kinks and independent noise on every coefficient up to
size $L^{-1-\kappa_V}$. Then the levels near the Fermi energy are spaced by $\asymp L^{-1}$ and the eigenvectors there
are delocalized (Lemma~\ref{lem:noturn}); in particular the cut is locally critical and Result~\ref{res:local} applies.

The classical motion at the Fermi energy defines a clock. The local inverse Fermi velocity is
$w_n=(2\bar a_n\sin\theta_n)^{-1}$, where $\theta_n\in(0,\pi)$ is the local Fermi angle, $2\bar a_n\cos\theta_n=\mu_F-b_n$ (the local
Fermi momentum $q_F$ at site $n$), and $\mu_F$ is the midpoint of the Fermi gap of $Y$. We put the weights $\varpi_r=\frac12(w_{r-1}+w_r)$ on links, $1\le r\le N+1$, with $w_0=w_1$ and $w_{N+1}=w_N$, and let
\begin{equation}
 \tau_n=\frac{\sum_{r\le n}\varpi_r}{\sum_{r\le N+1}\varpi_r},\qquad
 g_n=\cos\pi\tau_n-\tfrac12\bigl(\cos\pi\tau_{n_0}+\cos\pi\tau_{n_0+1}\bigr),\qquad
 T=gH+Hg,\quad H=Y-\mu_F                                                                              \label{eq:mainT}
\end{equation}
(Definition~\ref{def:tt}). Thus $\tau_n$ is the fraction of the travel time of a Fermi particle from the left end to
the site $n$, with $\tau=0$ and $\tau=1$ at the two Dirichlet nodes, and $g$ vanishes at the cut. The link of $T$
across the cut is $(g_{n_0}+g_{n_0+1})a_{n_0}=0$, so $T$ commutes exactly with $W$ and its restriction to $A$ is a
Jacobi matrix with positive links. We normalize it as $\hat A=\Omega_T^{-1}WTW|_A$, with the scalar
$\Omega_T=2\sin\varphi\,(g_{n_0-1}+g_{n_0})\,a_{n_0-1}\asymp L^{-1}$, where $\varphi=\theta_{n_0}$ is the local Fermi angle at the cut; this makes the
link of $\hat A$ next to the cut equal to $1/(2\sin\varphi)$. In travel-time units $\Omega_T\mathcal T=2\pi\sin\pi\tau_c\,(1+O(L^{-1}))$ ($\mathcal T$ the travel time of the orbit in sites, Lemma~\ref{lem:ttdecouple}), so near the cut $\Omega_T^{-1}g_n\simeq\frac12(\mathcal S_{n_0}-\mathcal S_n)$ is half the travel time to the cut, with $\mathcal S_n$ the travel time from the left end to site $n$, in the same units, and $\Omega_T^{-1}T\simeq(\mathcal S_{n_0}-\mathcal S_n)H$ is the Bisognano--Wichmann form, distance in travel time times energy density. Explicitly, for $n\le n_0$,
\begin{equation}
 \hat A_{n-1,n}=\frac{(g_{n-1}+g_n)\,a_{n-1}}{\Omega_T},\qquad \hat A_{nn}=\frac{2g_n\,(b_n-\mu_F)}{\Omega_T}           \label{eq:mainAhat}
\end{equation}
(Definition~\ref{def:tt}, Lemma~\ref{lem:ttdecouple}). On a growing central spectral window, $2\pi\hat A$ reproduces the eigenvalues of $h_A$ and their spatial modes with power-law accuracy. The key step is that an eigenvector $u$ of $\hat A$ with eigenvalue $x$ has occupation $\langle u,Cu\rangle$ close to the Fermi function $(1+\e^{2\pi x})^{-1}$ and a small residual as an approximate eigenvector of $C$ (Result~\ref{res:tt}). No parameter is fitted.

\emph{Turning ends.} A gas in a trap has two turning points and no Dirichlet end. The construction extends with one change:
$\tau$ is measured along the classical orbit $x_-\le x\le x_+$ ($x=n/L$), the interval where the Fermi level lies inside the local band, from end to end, and beyond a
turning point $\cos\pi\tau$ is continued by $\pm\cosh$ of $\omega_0$ times the travel time through the forbidden region. With
$D(x)=4a(x)^2-(\mu_F-b(x))^2$, so that $\sqrt D=v_F$ on the orbit, the profile is $g_n=\mathcal G(n/L)-\frac12(\mathcal G_{n_0}+\mathcal G_{n_0+1})$ with
\begin{equation}
 \mathcal G(x)=\begin{cases}
 \cosh\Bigl(\omega_0\displaystyle\int_x^{x_-}\frac{\dd x'}{\sqrt{-D(x')}}\Bigr), & x<x_-,\\[1ex]
 \cos\pi\tau(x), & x_-\le x\le x_+,\\[1ex]
 -\cosh\Bigl(\omega_0\displaystyle\int_{x_+}^{x}\frac{\dd x'}{\sqrt{-D(x')}}\Bigr), & x>x_+,
 \end{cases}
 \qquad \omega_0=\frac\pi{\mathcal T_{\rm orb}},\quad \mathcal T_{\rm orb}=\int_{x_-}^{x_+}\frac{\dd x}{v_F(x)},                  \label{eq:mainprofile}
\end{equation}
where $\tau(x)$ is the travel time from $x_-$ divided by $\mathcal T_{\rm orb}$ (accumulated with the link weights of \eqref{eq:mainT} between the turning
layers), and $\mathcal G$ is held constant
deep in the forbidden region (Definition~\ref{def:tt}, where the variable is $t=n/L$). This continuation is forced (Lemma~\ref{lem:trapprofile}). The hyperbolic continuation is not a real flight time outside the cloud: it is the regular continuation of the same profile equation through the band edge. In the
travel time on the allowed orbit the profile obeys $\partial_s^2\mathcal G=-\omega_0^2\mathcal G$, which in the coordinate $x$ has a regular singular point at each turning
point; regularity at both ends quantizes the frequency to integer multiples of $\pi/\mathcal T_{\rm orb}$. The unique strictly monotone profile uses the fundamental frequency
$\omega_0=\pi/\mathcal T_{\rm orb}$ (Lemma~\ref{lem:trapprofile}), and $\omega_0/L=\pi/(L\mathcal T_{\rm orb})$, with $L\mathcal T_{\rm orb}$ the travel time in units of sites, is
also the level spacing at the Fermi energy. A Dirichlet end inside the allowed region is a hard reflecting boundary of the orbit, so the one-orbit class
(Definition~\ref{def:globalclass}) covers open chains, traps and half traps: each end of the orbit is a chain end or a simple turning point, the
coefficients are $C^4$ near the turning points, and the Fermi level is outside the band with a margin beyond them. Below, ``the one-orbit class'' means
this class, with the cut at distance $\ge\kappa L$ from both ends of the orbit.

The operator \eqref{eq:mainT} is the lattice form of the conformal entanglement Hamiltonian. For an interval
adjacent to the boundary of a finite open system, conformal field theory gives
$\rho_A\propto\exp[-2\pi\int_A\beta(x)\,\mathsf h(x)\dd x]$, where $\mathsf h$ is the energy density and the weight $\beta$ is proportional to
$\cos\pi\tau-\cos\pi\tau_c$ in a coordinate $\tau$ that runs from $0$ to $1$ across the system~\cite{CardyTonni}, and in an inhomogeneous gas the flat
coordinate is the travel time~\cite{DSVC,TRS}. The anticommutator $\{g,H\}$ is the symmetric lattice version of
``weight times energy density'', measured from the Fermi level. The cosine has a direct reading: reflecting the orbit at its ends turns the
right and left movers into one chiral fermion on the doubled orbit circle $u\in\mathbb R/2\mathbb Z$ ($u=\tau$ on the orbit, $u=-\tau$ on its mirror
image), on which $A$ is the arc $|u|<\tau_c$. The modular flow of an arc of a chiral conformal field theory is the M\"obius flow fixing its
endpoints~\cite{HislopLongo}, the conformal image of the Bisognano--Wichmann boost; in the angle $\pi u$ its vector field is
$2\pi(\cos\pi u-\cos\pi\tau_c)/\sin\pi\tau_c$. Thus the normalized weight, rather than the bare cosine, generates modular time in the continuum limit, and Appendix~\ref{sec:mk} uses the same circle for
several cuts.

\begin{figure*}[tbp]
\centering\includegraphics[width=\textwidth]{figures/w1_traveltime_hamiltonian.pdf}
\caption{Level and mode accuracy for $a_n=1+0.3\sin^2(2\pi n/N)$, $b_n=0.3\cos(n/N)$, filling to $\mu=0.2$, and a central cut.
(a) Error of the nearest predicted energy $2\pi x_r$ at each exact energy $e_j$. Circles use the travel-time weight and squares the local Bisognano--Wichmann (BW) ramp with the same cut slope. With no fitted parameters, the travel-time errors stay below $10^{-3}$. The ramp errors grow away from zero, reflecting its incorrect spacing.
(b) For each exact mode $v$ with $|e|\le8$ we choose the eigenvector $u$ of each candidate operator that maximizes $|\langle u,v\rangle|^2$. The plot gives the largest mismatch $1-|\langle u,v\rangle|^2$ over those exact modes. A fit of the ramp's overall scale cannot change its eigenvectors or improve this comparison.}
\label{fig:traveltime}
\end{figure*}

\begin{result}[Travel-time entanglement Hamiltonian]\label{res:tt}
In the central single-particle window (near half occupation), $2\pi\hat A$ approximates the entanglement Hamiltonian in energies and eigenvectors. Precisely, for chains in the one-orbit class:
\begin{enumerate}
\item[(i)] $\|[T,P]\|=O(L^{-2})$ if the second differences of the coefficients are $O(L^{-2})$ away from finitely many
kinks (always for $C^4$ coefficients, as in a smooth trap), and $\|[T,P]\|=O(L^{-1-\kappa_V})$ in general; thus $\|[\hat A,C]\|=\Omega_T^{-1}\|W[T,P]W\|=O(L^{-1})$, respectively
$O(L^{-\kappa_V})$ (as $\Omega_T\asymp L^{-1}$), far below the level spacing $\asymp1/\log L$ of $\hat A$ (Proposition~\ref{prop:ttcomm});
\item[(ii)] every eigenvector $u$ of $\hat A$ with eigenvalue $|x|\le L^{c_*}$ carries the logistic occupation,
$\langle u,Cu\rangle=(1+\e^{2\pi x})^{-1}+O(L^{-a})$, and $\|(C-\langle u,Cu\rangle)u\|=O(L^{-\kappa_V}\log L)$ (Theorem~\ref{thm:ttcal});
\item[(iii)] for some $0<c<\kappa_V$ the entanglement energies of $C$ in $[-c\log L,c\log L]$ and the numbers $2\pi x_r$, $x_r\in\operatorname{spec}\hat A$,
coincide within $L^{-a'}$, with none missing and none extra. In the interior window $|2\pi x_r|\le E\le c\log L-1$, the matched occupations are simple and the corresponding modes agree, after choosing phases, with error $O(L^{-\kappa_V}\e^E(\log L)^2)$ uniformly for every normalized superposition of the matched modes (Theorem~\ref{thm:cbglobal}). Moreover, the correlation matrix compressed to the orthogonal complement of the eigenvectors of $\hat A$ with $|x|\lesssim L^{c_*}$ has only occupations within $O(L^{-2c_*})$ of $0$ or $1$, with total variance $O(L^{-2c_*}\log L)$ (Theorem~\ref{thm:cbglobal}, Eq.~\eqref{eq:farbound}).
\end{enumerate}
The exponents $a,a',c_*>0$ depend only on the one-orbit class. Item (i), near-commutation, is the weakest statement; (ii) and (iii), the
calibrated occupations and the one-to-one match of levels and modes, are what make $2\pi\hat A$ an entanglement Hamiltonian rather than merely an
approximate symmetry of $C$.

\end{result}

\subsection{Why the cosine of the travel time}
Two facts make $T$ an approximate commutant of the Fermi projection. The first is algebraic. In the eigenbasis of $Y$,
\begin{equation}
 [T,P]_{lk}=(E_l+E_k-2\mu_F)\,g_{lk}\,(P_k-P_l),                                                    \label{eq:maincomm}
\end{equation}
which vanishes unless one of the two levels is occupied and the other empty.

\emph{Why the midpoint of the Fermi gap.} If $g$ connected each level only to its neighbours, the only such pair would be the last occupied and the first empty level, $n_F$ and $n_F+1$, around the
Fermi gap, for which $E_k+E_l-2\mu_F=0$ because $\mu_F$ is the midgap: $T$ would commute with $P$ exactly. With a different centre $\mu$ this entry is proportional to $\mu-\mu_F$ ($g_{n_F,n_F+1}$ is of order one); a shift by a fixed fraction of the gap produces an $O(L^{-1})$ entry. Centring at the midgap $\mu_F$ cancels it exactly. This is
how the commuting tridiagonal matrices of homogeneous chains work~\cite{Peschel,EP2013}, and the algebraic Heun operators of Leonard
pairs (pairs of operators each tridiagonal in an eigenbasis of the other)~\cite{GVZ,CNV}, which commute with both projections exactly (Theorem~\ref{thm:heun}). For bispectral chains, whose travel-time cosine is
affine in a function of the position, the Heun operator is a multiple of $T$ up to $O(L^{-1})$ (Proposition~\ref{prop:bisp}; the Krawtchouk chain is an
example). The leading profile agreement alone loses a factor $L$ on normalization. For Krawtchouk and Hahn, a relative-profile comparison instead proves the same calibration and complete central spectrum for the exact Heun block (Proposition~\ref{prop:bisp}). 

The second fact is semiclassical and explains the cosine. A Fermi particle crosses the chain and returns in a time
$2\sum_n w_n$, and along its orbit $\tau$ runs from $0$ to $1$ and back at a constant rate. The observable $\cos\pi\tau$ is therefore a
single harmonic of the orbital motion: in the Heisenberg picture it oscillates at the orbital frequency $\omega=\pi/\sum_nw_n=\omega_0/L$, which is the spacing of the levels near the Fermi energy. Quantum mechanically, near the Fermi energy the
eigenvectors are WKB waves: their relative phase for levels separated by one spacing advances by $\pi\tau$, so
$\cos\pi\tau$ acts on them as half the shift operator, for Dirichlet and turning ends alike,
$\langle\varphi_l,g\varphi_k\rangle=\frac12\delta_{|l-k|,1}-g_c\,\delta_{lk}$ (up to the signs of the eigenvectors),
$g_c=\frac12(\cos\pi\tau_{n_0}+\cos\pi\tau_{n_0+1})$, up to small errors (Lemmas~\ref{lem:ttwkb}, \ref{lem:ttmat}, Eqs.~\eqref{eq:ttshift}, \eqref{eq:ttgap}). The lattice estimates make this nearest-level picture quantitative (Lemma~\ref{lem:fsdiv}).
In the continuum harmonic trap, the travel-time cosine is affine in position; the cancellation is then exact
(Result~\ref{res:hermite}).

 The natural competitor is the local Bisognano--Wichmann approximation: the tangent of $g$ at the cut, a linear ramp (in Fig.~\ref{fig:traveltime} linear in the position, $x_c-x$; a ramp linear in the travel time also leaves a commutator of the order of the level spacing, Proposition~\ref{prop:rigid}). It agrees
with $g$ near the cut but couples many levels across the Fermi gap. Its commutator with $C$ stays comparable to the level spacing (Remark~\ref{rem:centrallaw}). Figure~\ref{fig:traveltime} shows the resulting errors in the energy spacing and spatial modes.
The link-centred weights make $\tau$ odd about the two Dirichlet nodes, i.e.\ they encode the reflection at the ends.

\paragraph*{How the proof controls the levels.}
Near the cut a second simplification takes over: there the chain looks like a homogeneous one, and $\hat A$ is close to the exact
entanglement Hamiltonian of a homogeneous Fermi sea cut in half. Take an infinite homogeneous chain with Fermi momentum $\varphi=q_F(x_0)$, the
Fermi momentum at the cut, and let $A$ be a half-line; its restricted correlation matrix is the Toeplitz matrix $P_{\rm arc}$ of the occupied arc
$[\varphi,2\pi-\varphi]$ of momenta. Its single-particle entanglement Hamiltonian is exactly $2\pi\mathsf J$, where, in the coordinate $j\ge0$ counted
from the cut,
\begin{equation}
 \mathsf J:\qquad a_j=\frac{j+1}{2\sin\varphi},\qquad b_j=-\Bigl(j+\frac12\Bigr)\cot\varphi,                 \label{eq:mainMP}
\end{equation}
that is, $P_{\rm arc}=(1+\e^{2\pi\mathsf J})^{-1}$: a lattice Bisognano--Wichmann boost, with links growing linearly with the distance from the cut. The
spectral transform of $\mathsf J$ is given by Meixner--Pollaczek polynomials, and the identity is Castrigiano's theorem~\cite{Castrigiano}; Eisler~\cite{Eisler2025} discusses it as the exact Bisognano--Wichmann entanglement Hamiltonian of the half-line
(Lemma~\ref{lem:arcidentity} states the form used here). In the coordinate $j=n_0-n$ the coefficients of $\hat A$ are those of $\mathsf J$ to
$O(j^2/L)$ (Lemma~\ref{lem:ttdecouple}), and $C$ is close to $P_{\rm arc}$. The calibration Result~\ref{res:tt}(ii) transfers it
to the inhomogeneous chain, losing only a power of the spectral parameter (Lemma~\ref{lem:polycorner},
Proposition~\ref{prop:calcore}), so the window grows like a power of $L$. Completeness, Result~\ref{res:tt}(iii),
needs one more global input: the cross block weighted by $\hat A$ is bounded (Proposition~\ref{prop:ttfar}), which keeps
every eigenvalue of $C$ not accounted for by the logistic modes out of the logarithmic windows.

At a turning end two facts carry the proof. Because the continued profile solves its equation through the turning layers, the Fermi-surface
division holds uniformly there, with no loss at the edge. And the far end of the block $\hat A$, which now runs through the turning point into
the forbidden region, contributes to its oscillation-counting (Sturm) phase the rest of the orbit's travel time, up to $O((1+|x|)/L)$ (Lemma~\ref{lem:farturn}): the regular solution through the turning layer supplies the reflection condition and the missing allowed-orbit phase, not a real propagation time in the forbidden region. The same mass estimate gives the Bohr--Sommerfeld spacing of the levels near the Fermi energy (Lemma~\ref{lem:ttwkb}).
With several wells these statements hold for the chain of the orbit of the cut, not for the whole chain (Appendix~\ref{sec:traps}); the constants
are given in Result~\ref{res:cuts}(iii).

The chain of Result~\ref{res:nonlocal} is not in the one-orbit class (its satellite bonds are weak, so the levels near $\mu$
are not $\asymp L^{-1}$ apart). Numerically, for the chain of Fig.~\ref{fig:locality}, $\|[T,P]\|\approx3\times10^{-3}$ there and does not decrease with $L$, and
the extra level breaks the orbit quantization law (Result~\ref{res:nonlocal}).

\section{The lattice entanglement spectrum}\label{sec:spectrum}
The phase law determines the central spectrum, including its many-body structure. Summing over the calibrated occupations gives the constant terms of the R\'enyi entropies and number fluctuations; for several cuts the constants combine through the orbit geometry.

\subsection{A quantization law with one effective length}
The central levels are approximately evenly spaced. Equation~\eqref{eq:introlattice} describes two departures from this leading law: the spacing widens with $|e|$ through the digamma function, and the sequence shifts as the mean particle number changes.

The effective length combines the local Fermi speed with the time spent traversing the whole orbit:
\begin{equation}
 LF=\frac4\pi\,\sin q_F(x_0)\;v_F(x_0)\,L\mathcal T_{\rm orb}\;\sin(\pi\tau_c),       \label{eq:mainF}
\end{equation}
in lattice units (lattice spacing and $\hbar$ set to one; $LF$ is unchanged by an overall rescaling of $Y$). We write it as a product of the size scale $L$ and an orbit factor $F$ of order one; only the product enters, and for continuum gases $LF$ denotes the same dimensionless length. Here $q_F(x_0)$ and $v_F(x_0)=2\bar a_{n_0}\sin q_F(x_0)$ are the Fermi momentum and
Fermi velocity at the cut $x_0=(n_0+\frac12)/L$, $L\mathcal T_{\rm orb}=\int\dd n/v_F$ is the travel time of a Fermi particle across the orbit (from end to end, $n$ the
site coordinate; Eq.~\eqref{eq:mainprofile}), and $\tau_c$ is the fraction of it elapsed at the cut. Thus $LF=2\sin q_F(x_0)\,L_{\rm eff}$, where
$L_{\rm eff}=(2/\pi)\,v_F(x_0)L\mathcal T_{\rm orb}\sin\pi\tau_c$ is the chord length of conformal field theory with
boundaries~\cite{CC2004} in the flat travel-time coordinate, measured in units of the lattice spacing at the cut, and
$2\sin q_F$ is the Fermi factor familiar from homogeneous chains~\cite{JinKorepin}. In the proofs the travel time is discretized with the link weights
$\varpi_r$ of Eq.~\eqref{eq:mainT} (integrated in the turning layers), and the scale appears as $LF=4\sin\varphi\,\sin(\pi\tau_c)/(\pi\delta_c)$, with
$\delta_c=\tau_{n_0+1}-\tau_{n_0}$ the travel-time fraction of the cut link [Definition~\ref{def:tt}, Eq.~\eqref{eq:ttphase}]; since the first differences
of the coefficients are $O(L^{-1})$ and $|\mu_F-\mu|\le C/L$, this changes $LF$ by a factor $1+O(L^{-1})$, far below the errors of the results below. For a homogeneous chain,
$LF=(4(N+1)/\pi)\sin q_F\sin[\pi(n_0+\frac12)/(N+1)]$.

\begin{samepage}
\begin{result}[The entanglement lattice]\label{res:lattice}
The central single-particle entanglement energies form one digamma lattice, with scale $LF$ and offset $\langle N_A\rangle+\frac12$. Precisely, for chains in the one-orbit class there are exponents $b,b'>0$ and a constant $c>0$ such that:
\begin{enumerate}
\item[(i)] the levels are counted by the function $\mathcal N$ of Eq.~\eqref{eq:introlattice}: on $|x|\le L^{c_*}$ ($c_*$ of Result~\ref{res:tt}) there is a continuous increasing
function $\Theta(x)/\pi$ ($\Theta$ is the Sturm, or oscillation, phase of $\hat A$, which increases by $\pi$ between consecutive eigenvalues), an integer exactly at the eigenvalues $x_r$ of $\hat A$, with
$\Theta(x)/\pi=\Theta(0)/\pi+\mathcal N(2\pi x)+O(L^{-b})$ (Theorem~\ref{thm:ttphase}); hence the entanglement energies are spaced by
\begin{equation}
 e_{j+1}-e_j\simeq\frac{2\pi^2}{\log(LF)-\operatorname{Re}\psi\bigl(\frac12+\frac{\mathrm ie_j}{2\pi}\bigr)},       \label{eq:mainspacing}
\end{equation}
with $\psi=\Gamma'/\Gamma$ the digamma function;
\item[(ii)] the offset is fixed by the mean particle number: $\operatorname{dist}(\Theta(0)/\pi-\langle N_A\rangle-\frac12,\mathbb Z)=O(L^{-b'})$, and every entanglement energy with $|e_j|\le c\log L$ obeys the indexed Eq.~\eqref{eq:introlattice} (Theorem~\ref{thm:ttoffset}, Corollary~\ref{cor:intoffset});
\item[(iii)] the entanglement energy of the $(q+1)$-th largest occupation is
\begin{equation}
 e_{q+1}=\frac{2\pi^2\bigl(q+\frac12-\langle N_A\rangle\bigr)}{\log(LF)+\gamma_E+2\log2}
 +O\Bigl(\frac{|q+\frac12-\langle N_A\rangle|^3}{\log^4L}+L^{-b'}\Bigr)                                  \label{eq:mainschmidt}
\end{equation}
whenever $|e_{q+1}|\le c\log L$, informative for $|e_{q+1}|\ll(\log L)^{1/2}$ (Corollary~\ref{cor:intoffset}).
\end{enumerate}

\end{result}
\end{samepage}

Three features distinguish this lattice from the evenly spaced entanglement spectrum of conformal field theory~\cite{CardyTonni}. First, the spacing
depends on $e$ through the digamma function (Fig.~\ref{fig:spectral}a); for $|e|\gg1$,
$\operatorname{Re}\psi(\frac12+\mathrm ie/2\pi)\approx\log(|e|/2\pi)$, so the spacing increases slowly with $|e|$ within the controlled window. Second, the scale is the travel-time length \eqref{eq:mainF}, global but smooth in the data. Third, the
offset is the mean particle number of the block, which depends on the whole state: as the Fermi level or the cut moves
and $\langle N_A\rangle$ grows by one, the offset advances by one lattice period (at fixed $LF$ this shifts the indices by one), an entanglement spectral flow
(Fig.~\ref{fig:spectral}b). The offset cannot be obtained from the calibration near the cut: deeply occupied modes carry integer charge without contributing to entropy, whereas the rounded central ladder fixes the fractional charge. It follows from the trace
identity $\Tr C=\sum_j\lambda_j$ summed over the phase lattice by a contour argument (Proposition~\ref{prop:offsetcore}).

For a Slater determinant the lowest many-body entanglement energy in sector $N_A=q$ fills the $q$ largest occupations, so $e_{q+1}$ is the signed difference between adjacent sector minima. Define the central spacing $\Delta=2\pi^2/(\ell+\gamma_E+2\log2)$, with $\ell=\log(LF)$, and $d=\operatorname{dist}(\langle N_A\rangle,\mathbb Z)$. The low-lying many-body levels form charge towers:
\begin{equation}
 E_{q,m}-E_0=\Delta\left[\frac{(q-\langle N_A\rangle)^2-d^2}{2}+m\right]+O(\ell^{-4}+L^{-b}),
 \qquad m=0,1,2,\ldots .                                             \label{eq:maintowers}
\end{equation}
Here $E_0=-\log\|\rho_A\|$ and each fixed oscillator level $m$ has multiplicity equal to the number of partitions of $m$ ($1,1,2,3,5,\ldots$). The leading finite-size splitting of these clusters is fixed by the cubic curvature of the single-particle phase law. For bounded rescaled excitation energy these towers exhaust the spectrum (Corollary~\ref{cor:towers}). This recovers the conformal charge and oscillator spectrum with its microscopic spacing and filling-dependent offset.

The many-body entanglement gap $\delta_E=\min_j|e_j|$ is $\Delta\,\operatorname{dist}(\langle N_A\rangle,\mathbb Z+\frac12)+O(\ell^{-4}+L^{-b})$. If $w_0\ge w_1$ are the largest two eigenvalues of $\rho_A$, the Schmidt gap is $w_0-w_1=w_0(1-\e^{-\delta_E})$. Both vanish at the same crossings. The formula locates near-degeneracies at half-integer mean particle number, not exact finite-system crossings or equal total charge-sector probabilities. Along a continuous family of ground states satisfying the uniform hypotheses, traversing a half-integer away from the error window gives a crossing; integer fillings and lattice cuts instead sample the flow discretely.
The parity $\langle(-1)^{N_A}\rangle=\prod_j\tanh(e_j/2)$ detects these crossings: a sign change means that the number of negative entanglement energies changes by an odd integer.

\begin{figure*}[tbp]
\centering\includegraphics[width=\textwidth]{figures/w1_spectral_structure.pdf}
\caption{Spacing and spectral flow in the smooth chain of Fig.~\ref{fig:traveltime}.
(a) At $N=1600$ with a central cut, each spacing (circle) is plotted at the midpoint of its two levels. The digamma prediction \eqref{eq:mainspacing} (solid) captures the widening away from $e=0$. The dashed line gives the prediction evaluated at $e=0$.
(b) At $N=800$ with the cut after site $296$, each column shows the exact levels with $|e|\le6$ for one integer filling (397 to 420 particles), at its mean block number $\langle N_A\rangle$. The curves solve the quantization law with $LF$ interpolated between these fillings. They cross zero at half-integer $\langle N_A\rangle$ (dotted lines). The discrete samples test the flow through the crossing region.}
\label{fig:spectral}
\end{figure*}
\FloatBarrier

\subsection{Constants of entanglement measures}
For the trace weights considered here the exact occupation comparison replaces the trace by a lattice sum, whose leading and constant terms are integrals against the density of entanglement levels,
\begin{equation}
 \rho(e)=\frac{\dd\mathcal N}{\dd e}=\frac1{2\pi^2}\Bigl[\log(LF)-\operatorname{Re}\psi\Bigl(\frac12+\frac{\mathrm ie}{2\pi}\Bigr)\Bigr].   \label{eq:mainrhoe}
\end{equation}
For the analytic weights, replacing the sum by an integral discards the offset only to power-law accuracy: its Fourier harmonics give the filling-dependent finite-size corrections (Lemma~\ref{lem:latticesum}), and the eigenvalues
outside the window contribute a negative power of $L$ (Theorem~\ref{thm:tracecore}).

\paragraph*{Symmetry resolution.}
The block particle number $N_A$ commutes with $\rho_A$. Conditioning on a measured charge $q$ gives a normalized state in that sector. Its entropies,
$S_n(q)=(1-n)^{-1}\log[\Tr(\rho_A^n\Pi_q)/p(q)^n]$, with $\Pi_q$ the projection on $N_A=q$ and $p(q)=\Tr(\rho_A\Pi_q)$, follow from the charged
moments $Z_{n}(\theta)$ by a Fourier transform~\cite{GoldsteinSela,BRC}. Below, $c_n$ are the constants
\begin{equation}
 c_n=\gamma_E-\int_0^\infty\frac{\e^{-t}-\e^{-t/2}(t/2n)/\sinh(t/2n)}{1-\e^{-t}}\dd t,\qquad c_1=1+\gamma_E,\quad \frac{\dd c_n}{\dd n}\Big|_{n=1}=\frac12   \label{eq:maincn}
\end{equation}
(Eq.~\eqref{eq:cn}).

\begin{result}[Constants of one cut]\label{res:constants}
The standard one-cut trace measures have the constant terms of a homogeneous chain at the length $LF$, with power-law errors. Precisely, let $A$ be the block of a cut on one orbit, as in Result~\ref{res:tt}, and $\ell=\log(LF)$.
\begin{enumerate}
\item[(i)] For every admissible $h$ (Definition~\ref{def:admissible}: vanishing like a power of $\lambda(1-\lambda)$ at $0$ and $1$, and analytic and exponentially decaying on a strip in the logit variable),
\begin{equation}
 \Tr h(C)=\int_{\mathbb R}h\Bigl(\frac1{1+\e^e}\Bigr)\rho(e)\dd e+O(L^{-b_h})                              \label{eq:maintrace}
\end{equation}
(Theorem~\ref{thm:tracecore} with Proposition~\ref{prop:instances}).
\item[(ii)] The variance, the counting statistics and the R\'enyi entropies are
\begin{align}
 V_L&=\frac{\ell+1+\gamma_E}{2\pi^2}+O(L^{-b}),                                                                     \label{eq:mainvar}\\
 \log\chi_L(\theta)&=\mathrm i\theta\langle N_A\rangle-\frac{\theta^2}{4\pi^2}\,\ell+\log\bigl[G(1+\tfrac\theta{2\pi})G(1-\tfrac\theta{2\pi})\bigr]+O(L^{-b})
 \qquad(|\theta|\le\pi-\eta),                                                                                 \label{eq:mainfcs}\\
 S_L^{(n)}&=\frac{1+n^{-1}}{12}\,\ell+\mathcal E_n+O(L^{-b}),\qquad
 \mathcal E_n=\frac1{1-n}\sum_{m\in\mathcal J_n}\log\Bigl[G\Bigl(1+\frac mn\Bigr)G\Bigl(1-\frac mn\Bigr)\Bigr]\quad(n=2,3,\dots),
                                                                                                             \label{eq:mainentropy}
\end{align}
where $G$ is Barnes' function, $\mathcal J_n=\{-\frac{n-1}2,-\frac{n-1}2+1,\dots,\frac{n-1}2\}$, and for the von Neumann entropy and every real
$n>0$, $\mathcal E_n$ is the convergent integral \eqref{eq:entropyconstant}. The errors are $O(L^{-b})$ for some $b>0$ that depends on the one-orbit class, on $\eta$ in \eqref{eq:mainfcs}
and on $n$ in \eqref{eq:mainentropy} (Theorems~\ref{thm:barnes}, \ref{thm:entropy}). The charged moments have the same form, Eq.~\eqref{eq:integralreplica}.
On the whole counting circle the determinant has two Fisher--Hartwig terms, with counting angles $\theta$ and $\theta-2\pi$ for $0\le\theta\le\pi$ and complex conjugation for negative $\theta$.
The additive error in units of the first term is $O(L^{-b})$ for every $b<b_*$ of Corollary~\ref{cor:ttvar}, uniformly through $\theta=\pi$
(Theorem~\ref{thm:fullcircle}).
In particular the parity of the block is
\begin{equation}
 \langle(-1)^{N_A}\rangle=2G(\tfrac12)G(\tfrac32)\,(LF)^{-1/4}\bigl[\cos(\pi\langle N_A\rangle)+O(L^{-b})\bigr],   \label{eq:mainparity}
\end{equation}
with $2G(\frac12)G(\frac32)=2^{13/12}\e^{1/4}\mathsf A^{-3}=1.2900\ldots$ ($\mathsf A$ the Glaisher--Kinkelin constant).
\item[(iii)] The distribution of $N_A$ obeys a local limit law, $p(q)=(2\pi V_L)^{-1/2}\e^{-(q-\langle N_A\rangle)^2/2V_L}+O(\ell^{-5/2})$
uniformly in $q$, and for $|q-\langle N_A\rangle|\le M\sqrt{\ell}$, any fixed $M$,
\begin{equation}
 S_n(q)=S_L^{(n)}-\frac12\log\frac{\ell+1+\gamma_E}\pi+\frac{\log n}{2(1-n)}+\frac{c_1-c_n}{2(1-n)\ell}
 +\frac{\pi^2n(c_n-c_1)}{1-n}\,\frac{(q-\langle N_A\rangle)^2}{\ell^2}+O(\ell^{-2})                        \label{eq:mainsymres}
\end{equation}
(Theorem~\ref{thm:symres}; $n=1$ is the limit $n\to1$, with the explicit form Eq.~\eqref{eq:symres1}).
\item[(iv)] For a grand-canonical Gaussian thermal state at temperature $1/\beta$ (the reduced-state entropies then include thermal mixing, not just entanglement), with the Fermi function centred at the midgap $\mu_F$ and $\beta\gamma_0\ge1$ ($\gamma_0$ half the Fermi gap), the variance,
counting statistics ($|\theta|\le\pi-\eta$) and R\'enyi entropies with $n>1$ differ from their zero-temperature values by $O(\e^{-\beta\gamma_0})$,
the von Neumann entropy by $O((1+\beta\gamma_0)\e^{-\beta\gamma_0})$, and the R\'enyi entropies with $0<n<1$ by $O(\e^{-n\beta\gamma_0})$. All the constants of (ii) thus persist as soon as $\beta\gamma_0\to\infty$.
Once $\beta\gamma_0-\log\log L$ exceeds a constant, the block parity changes by $O(\log L\,(LF)^{-1/4}\e^{-\beta\gamma_0})$, so the parity law holds once $\beta\gamma_0-\log\log L\to\infty$. The commutator and diagonal calibration bounds persist with additional errors of order $L^{-1}\e^{-\beta\gamma_0}$ and $\e^{-\beta\gamma_0}$, respectively (Proposition~\ref{prop:lowT}).
\end{enumerate}

\end{result}

The integrals behind \eqref{eq:mainvar}--\eqref{eq:mainentropy} are elementary except one: the counting statistics
require the identity
\begin{equation}
 -\frac1{2\pi}\int_{\mathbb R}\Bigl\{\log\bigl[1+(\e^{\mathrm i\theta}-1)f(\xi)\bigr]-\mathrm i\theta f(\xi)\Bigr\}\operatorname{Re}\psi\Bigl(\frac12+\frac{\mathrm i\xi}2\Bigr)\dd\xi=\log[G(1+u)G(1-u)],\qquad f(\xi)=\frac1{1+\e^{-\pi\xi}},\quad u=\frac\theta{2\pi}   \label{eq:mainBG}
\end{equation}
for $|\theta|<\pi$. This Barnes--Gamma identity is the inhomogeneous form of the Fisher--Hartwig counting statistics of homogeneous free fermions~\cite{AIQ}, which we prove by a Fourier--digamma computation (Theorem~\ref{thm:BG}). All
the inhomogeneity collapses to the single length $LF$: the constants are those of a homogeneous open chain, which is a
special case of the theorem, evaluated at the travel-time length. This is the curved-space prescription, now with the
constant terms and the ultraviolet factor fixed and with power-law error bounds. The variance, including its additive constant, is fixed with no adjustable parameter; its effect is included in the variance curves of Figs.~\ref{fig:locality}a, \ref{fig:picture}d and \ref{fig:trap}.

For R\'enyi indices $n>1$ the approach to \eqref{eq:mainentropy} is slow and oscillates with $L$. Numerically, adding
the term $\frac2{1-n}\frac{\Gamma(\frac12+\frac1{2n})}{\Gamma(\frac12-\frac1{2n})}(LF)^{-1/n}\cos(2\pi\langle N_A\rangle)$
reduces the residual of $S^{(2)}_L$ by factors between $10^2$ and $4\times10^5$ (Remark~\ref{rem:renyiosc}). This is the first harmonic of the contribution of the first pole at the lattice offset of Result~\ref{res:lattice}(ii), with the familiar oscillatory form of homogeneous chains~\cite{CalabreseEssler,FagottiCalabrese}. The full correction is $2\operatorname{Re}\log[1+R_n(LF)^{-1/n}\e^{2\pi\mathrm i\langle N_A\rangle}]/(1-n)$, with $R_n=\Gamma(\frac12+\frac1{2n})/\Gamma(\frac12-\frac1{2n})$ (Proposition~\ref{prop:renyiosc}). The first harmonic is resolved above the error bound for large $n$ ($n>6$ on smooth chains), and is generically the leading correction; for smaller $n$ the error bound can exceed it. At $n=\infty$ the poles merge into a kink of the summand at the central level, and the oscillation becomes a correction of order $1/\log L$, proved on the whole class:
the single-copy entanglement is
\begin{equation}
 S^{(\infty)}_L=\frac\ell{12}+\mathcal E_\infty+\frac{\pi^2\tilde B_2(\langle N_A\rangle+\frac12)}{\ell+\gamma_E+2\log2}+O(\ell^{-4}+L^{-b}),   \label{eq:mainsinglecopy}
\end{equation}
with $\tilde B_2$ the periodic Bernoulli polynomial and $\mathcal E_\infty=0.13985\ldots$ (Proposition~\ref{prop:singlecopy}); the displayed asymptotic correction has a cusp at each half-integer $\langle N_A\rangle$, locating the gap closings to the same accuracy. The slope $\frac1{12}$, half that of the von Neumann entropy, is the single-copy scaling of critical chains~\cite{EisertCramer,OLEC,PeschelZhao}; the constant $\mathcal E_\infty$ is not half of $\mathcal E_1$. When $n$ grows with $\log L$, the two regimes are connected by the charge and oscillator partition function of \eqref{eq:maintowers}: with $a=n\Delta$ fixed away from zero and infinity,
\begin{equation}
 (n-1)S_n=n(\ell/12+\mathcal E_\infty)
 -\log\frac{\sum_{q\in\mathbb Z}\e^{-a(q-\langle N_A\rangle)^2/2}}{\e^{-a/24}\prod_{m\ge1}(1-\e^{-am})}+O(\ell^{-3})
 \label{eq:maintowerentropy}
\end{equation}
(Corollary~\ref{cor:towers}). This resolves the nonuniform large-$n$ limit of the fixed-index oscillatory law.

\paragraph*{Cumulants, large deviations and Schmidt truncation.}
The weights of \eqref{eq:mainfcs} continue to complex counting parameters $w$ with $|\operatorname{Im}w|<\pi$, which gives the exponential moments
\begin{equation}
 \log\langle\e^{w(N_A-\langle N_A\rangle)}\rangle=\frac{w^2}{4\pi^2}\ell+\log\Bigl[G\Bigl(1+\frac{\mathrm iw}{2\pi}\Bigr)G\Bigl(1-\frac{\mathrm iw}{2\pi}\Bigr)\Bigr]+O(L^{-b}).   \label{eq:mainexpmom}
\end{equation}
So the cumulants of order
$2m\ge4$ tend to the universal values $(-1)^{m+1}(2m)!\,\zeta(2m-1)/[m(2\pi)^{2m}]$ ($\kappa_4\to-3\zeta(3)/4\pi^4$), as for homogeneous free fermions~\cite{AIQ},
the odd ones tend to zero, and $N_A-\langle N_A\rangle$ obeys a large-deviation principle at speed $\ell$ with rate $\pi^2z^2$ for deviations $z\ell$, beyond the local limit law of
Result~\ref{res:constants}(iii). The R\'enyi entropies alone fix how well the state can be compressed across the cut: the best approximation of Schmidt rank $D=(LF)^\sigma$ loses
a weight $(LF)^{-3(\sigma-1/6)^2+o(1)}$ for $\sigma>\frac16$, and for $\sigma<\frac16$ keeps only that much weight (its fidelity with the state); so the critical rank is $(LF)^{1/6}=\e^{\ell/6}$.
The level counting behind this is the law of Calabrese and Lefevre~\cite{CalabreseLefevre}. The cumulants, the large-deviation principle and the truncation laws are proved in the companion~\cite{companion}, together with the rank needed at a fixed error, in every case of Result~\ref{res:constants} and for the general wells of Sec.~\ref{sec:turning}; the truncation laws hold also for $K$ cuts, with $\ell_\Sigma=\sum_i\log(LF_i)$ of Sec.~\ref{sec:orbitcircle} in place of $\ell$.

\subsection{Several cuts: the orbit circle}\label{sec:orbitcircle}
A bulk interval, or a union of intervals, has several cuts. Proposition~\ref{prop:rigid} rules out a fixed Lipschitz travel-time profile that changes sign at two
interior cuts and whose operator $\{g,H\}$ has commutator norm $o(L^{-1})$ with the Fermi projection. The orbit circle below suggests why: a single cut and its mirror image use the one harmonic
$\cos\pi\tau-\cos\pi\tau_c$ of the circle, whereas a bulk interval unfolds to two disjoint intervals, whose conformal entanglement Hamiltonian is
bi-local~\cite{CasiniHuerta2009}. Its individual levels are therefore not
controlled by our method (except for a symmetric interval, below), but its constants are sums over the cuts, as for disjoint blocks of homogeneous chains~\cite{FagottiCalabrese2010}, whose correlations enter through the combined logarithmic length $\ell_\Sigma$. Let $A$ be a union of
segments with cuts at $x_1<\dots<x_K$ on the classical orbit of a chain in the one-orbit class, at mutual distances and distances from the ends of the orbit at least $\kappa L$.
A particle reflected at an end of the orbit returns as a left mover, so the out-and-back orbit is one chiral circle, as for a boundary conformal theory with images. Unfold the orbit into this circle, of circumference $2\mathcal T_{\rm orb}$, on which cut $i$ sits at its travel-time fraction $\tau_i$
and its mirror image at $-\tau_i$; give cut $i$ the charge $s_i=+1$ if $A$ lies to its left and $-1$ otherwise, and its image the opposite
charge. The length of cut $i$ is the free-boson length of the circle, a product of chord lengths,
\begin{equation}
 LF_i=\frac4\pi\,\sin q_F(x_i)\;v_F(x_i)\,L\mathcal T_{\rm orb}\;\sin(\pi\tau_i)\prod_{j\ne i}
 \Bigl[\frac{\sin\frac\pi2(\tau_i+\tau_j)}{|\sin\frac\pi2(\tau_i-\tau_j)|}\Bigr]^{s_is_j},                \label{eq:mainFK}
\end{equation}
which for $K=1$ is Eq.~\eqref{eq:mainF}. For a homogeneous infinite chain it is the familiar $2\ell_A\sin k_F$ of an interval of $\ell_A$ sites; on an open chain or in
a trap the images and the travel-time metric make it a chord length of the orbit circle, the unfolded geometry of curved-space conformal field theory~\cite{DSVC}.

\begin{result}[Several cuts and several wells]\label{res:cuts}
Each cut contributes its own one-cut constants, at a length fixed by chords of the orbit circle; nonresonant wells decouple up to exponentially small errors. Precisely, let $A$ be a union of segments as above in a chain of the one-orbit class, $\ell_i=\log(LF_i)$ with $LF_i$ of \eqref{eq:mainFK}, and $\ell_\Sigma=\sum_i\ell_i$.
\begin{enumerate}
\item[(i)] The variance, the counting statistics ($|\theta|\le\pi-\eta$) and the R\'enyi entropies are sums over the cuts of the one-cut values \eqref{eq:mainvar}--\eqref{eq:mainentropy}, each at its own length:
\begin{equation}
 V_L=\sum_{i=1}^K\frac{\ell_i+1+\gamma_E}{2\pi^2}+O(L^{-b}),\qquad S_L^{(n)}=\sum_{i=1}^K\Bigl[\frac{1+n^{-1}}{12}\,\ell_i+\mathcal E_n\Bigr]+O(L^{-b}),      \label{eq:mainvarK}
\end{equation}
and $\log\chi_L(\theta)-\mathrm i\theta\langle N_A\rangle$ is the sum of the one-cut terms of \eqref{eq:mainfcs} at $\ell_i$, with errors $O(L^{-b})$ as in Result~\ref{res:constants}(ii) (Theorem~\ref{thm:mkmaster}); the charged moments have the same form.
\item[(ii)] The local limit law holds with $V_L$ of (i) and the error $O(\ell_\Sigma^{-5/2})$, and the symmetry-resolved entropies are \eqref{eq:mainsymres} with $\ell$ replaced by $\ell_\Sigma$ and with $1+\gamma_E$, $c_1-c_n$ and $c_n-c_1$ multiplied by $K$ (Corollary~\ref{cor:mksymres}).
\item[(iii)] If the coefficients are $C^4$, the Fermi sea consists of several classical orbits separated by forbidden barriers of macroscopic
width (each end of an orbit a chain end or a simple turning point), and the Fermi level is at distance $\ge\e^{-\vartheta L}$ from the spectrum
($\vartheta$ below an explicit constant set by the decay margin across the barriers and by the distance $\kappa L$ of barrier cuts from the turning points), then each orbit contributes its own sum with its own circle, cuts in a forbidden region at distance $\ge\kappa L$ from its turning points
contribute nothing, and regions whose cuts lie on different orbits share no mutual information, up to $\e^{-cL}$; the errors are as in (i)
(Theorem~\ref{thm:oc-decouple}, Corollary~\ref{cor:oc-master}).
\end{enumerate}
The low-temperature statement of Result~\ref{res:constants}(iv), without the parity, holds for the configurations of (i) as well (Proposition~\ref{prop:lowT}). For several wells we do not state it: the Fermi gap of $Y$ can then be much smaller than the level spacing.

\end{result}

With two Dirichlet ends and second differences $O(L^{-2})$ the companion~\cite{companion} proves much sharper rates (Remark~\ref{rem:mkrates}).

The normalized charge sectors in the central-limit range have the same entropy to leading order (equipartition), not equal probabilities~\cite{XAS,BRC}.
The quadratic correction has coefficient $\pi^2nK(c_n-c_1)/(1-n)$ ($-\pi^2K/2$ at $n=1$) multiplying $(q-\langle N_A\rangle)^2/\ell_\Sigma^2$; it is resolved on the central-limit scale, not at bounded offsets. The geometric dependence is through $\ell_\Sigma$.

\paragraph*{Why the cuts decouple.}
The number operator of $A$ is an exact signed sum of prefix number operators. This reduces its counting statistics to one-cut contributions and the connected correlations between distant cuts (Lemma~\ref{lem:mkdecomp}). Those correlations involve the
Fermi projection only at distances of order $L$, where it is a smooth chord kernel: the propagator of a chiral fermion on
the orbit circle, with the image at each end of the orbit. On that circle the asymptotic connected contributions between distinct cuts to the log counting statistics are
Gaussian, by Widom's theorem for smooth Toeplitz symbols~\cite{GrenanderSzego,Widom}, so they enter only through the variance, and the
non-Gaussian corner function $\log[G(1+\frac\theta{2\pi})G(1-\frac\theta{2\pi})]$ appears once per cut (Theorem~\ref{thm:cgh}). The mutual information of
two separated regions follows: $I_n(X{:}Y)=\frac{1+n^{-1}}{6}\Lambda+O(L^{-b_n})$, with $\Lambda$ the logarithm of the cross ratio of
their charges on the circle (Corollary~\ref{cor:cg-mi}). Other wells add only eigenvalues exponentially close to $0$ and $1$, unless a level of
another well lies within $\e^{-cL}$ of the Fermi level: the resonant doublets of Result~\ref{res:nonlocal}.

\paragraph*{Levels of a symmetric interval.}
For a reflection-symmetric chain of the one-orbit class (two Dirichlet ends, or two simple turning ends) and an interval symmetric about its centre, with the cuts at distance $\ge\kappa L$ from the ends and
from each other, the reflection splits $C_A=C^+\oplus C^-$, and each parity sector is a one-cut problem on the folded half chain, which does have a travel-time commutant (profile
$\cos2\pi\tau$, Fermi level the sector midgap). The entanglement spectrum is the union of two digamma lattices with the common scale $LF=2\sin\varphi\,\sin(2\pi\tau_1)/(\pi\delta_1)$, which is $LF_1=LF_2$ of \eqref{eq:mainFK}, and the offsets $\Tr C^\pm+\frac12$,
level by level on $|e|\le c\log L$, with power-law errors; each sector has the variance $(\log LF+1+\gamma_E)/2\pi^2+O(L^{-b})$. The same holds for an interval centred in the continuum harmonic trap (Sec.~\ref{sec:turning}). The counting statistics factorize over the sectors on the whole circle, so the parity of the interval is
\begin{equation}
 \langle(-1)^{N_A}\rangle=[2G(\tfrac12)G(\tfrac32)]^2(LF)^{-1/2}\bigl[\cos(\pi\Tr C^+)\cos(\pi\Tr C^-)+O(L^{-b})\bigr],   \label{eq:mainsymparity}
\end{equation}
beyond the range $|\theta|\le\pi-\eta$ of Result~\ref{res:cuts}. On the lattice the parity is explicit (the centred case of the bulk-interval parity, Appendix~\ref{sec:mk}): with $\tau_1$ the travel-time fraction of the left cut and $n_F$ the particle number,
\begin{equation}
 \langle(-1)^{N_A}\rangle=2[G(\tfrac12)G(\tfrac32)]^2(LF)^{-1/2}\bigl[\cos\pi\langle N_A\rangle+(-1)^{n_F}\cos\pi\tau_1+O(L^{-b})\bigr];   \label{eq:mainsymparitylattice}
\end{equation}
the two forms agree because $\cos\pi(\Tr C^+-\Tr C^-)=(-1)^{n_F}\cos\pi\tau_1+O(L^{-b})$. Unlike that of a single cut, the leading parity of a centred interval need not vanish when $\langle N_A\rangle$ is half-integer; there it is set by the position of the cuts and alternates with the parity of $n_F$. Proved in the companion~\cite{companion}.
For a general interval the levels remain open.

\paragraph*{Rings.}
The same $K$-cut constants hold on a ring (a periodic chain with no turning point, a closed filling and an even number of cuts, with chord lengths of the ring itself and no image charges), where for two cuts the levels of an interval also form
a single lattice with the two-corner digamma density $\frac1{2\pi^2}[\ell_\Sigma-2\operatorname{Re}\psi(\frac12+\frac{\mathrm ie}{2\pi})]$, rather than a union of two independent ladders. Its offset depends on the total mean charge: the leading parity is $2[G(\frac12)G(\frac32)]^2\e^{-\ell_\Sigma/4}\cos(\pi\langle N_A\rangle)$, in contrast to the product of sector cosines for a centred open-chain interval (companion~\cite{companion}). Continuum gases with several cuts, general wells and higher dimensions are in Sec.~\ref{sec:turning}.

\section{The trap edge and continuum gases}\label{sec:turning}
The one-orbit class of Sec.~\ref{sec:tt} keeps the cut a fixed fraction of the orbit away from any turning point. We now describe how the spectrum changes
when the cut reaches the edge, and treat the continuum gas in a harmonic trap, whose travel-time commutant is exact.

\subsection{The Airy edge}
In the orbit interior the cut crosses the Fermi surface transversally, at two points of phase space with opposite momenta. When the cut approaches a turning point these two
points merge: the cut becomes tangent to the Fermi surface. On the scale $\ell_{\rm e}\propto L^{1/3}$ of the turning
point, the quadratic band dispersion balances the linear variation of the band edge. Write $u$ for the signed distance from the turn in these units, positive when the cut lies in the forbidden region. The defect operator $K_{\rm d}$ counts particles at a lower band edge or holes at an upper one, in both cases on the outward side of the cut. For the correlation matrix on the inward side, the intermediate occupations are the complements of those of $K_{\rm d}$ at a lower edge and coincide with them at an upper edge.

\begin{result}[Airy edge]\label{res:edge}
For a chain on one classical orbit (Sec.~\ref{sec:trap}) whose turning-layer coefficients are precompact in $C^4$ as $L$ varies (for instance independent of $L$), at a fixed Fermi level $\mu$, with the cut at signed distance $u_L\ell_{\rm e}$ from a simple turning point $n_t$ (so $u_L=(n_0+\frac12-n_t)/\ell_{\rm e}$ at a right turning end and the negative of this at a left turning end) and $u_L\to u$, where
$\ell_{\rm e}=(a/|E_{\rm b}'|)^{1/3}$ is the edge length ($a$ the hopping and $E_{\rm b}'$ the slope per site of the band edge $E_{\rm b}=b\mp2a$ there), $K_{\rm d}$, embedded in $L^2(u_L,\infty)$ by step functions of width $1/\ell_{\rm e}$ (with a staggered sign $(-1)^n$ at a lower band edge), converges in trace norm to the
Airy kernel $K_u(s,t)=\int_0^\infty\Ai(s+\zeta)\Ai(t+\zeta)\dd\zeta$ on $(u,\infty)$. Consequently the defect number
$\Tr K_{\rm d}$ converges to $\mathsf N_{\Ai}(u)=\frac13[2u^2\Ai(u)^2-2u\Ai'(u)^2-\Ai(u)\Ai'(u)]$, the counting statistics of the defects
to $\det[1+(\e^{\mathrm i\theta}-1)K_u]$, the variance to $\Tr K_u(1-K_u)$ and the R\'enyi entropies to $\Tr H_n(K_u)$ for every index $n>0$ ($H_n$ as in Sec.~\ref{sec:hierarchy}; Theorem~\ref{thm:edge}).

\end{result}
At the actual lattice cut the trace-norm error is $O(L^{-1/3}+L^{-\kappa_V})$. On translating to the limiting half-line, the error is $O(L^{-1/3}+L^{-\kappa_V}+|u_L-u|)$ (Theorem~\ref{thm:edge}). The proof centres the turn at the midpoint of the Fermi gap using the site-centred hopping. This shifts the scaled cut by $O(L^{-1/3})$ compared with the turn computed from $\mu$ and the leading band edge.

The tails of $\mathsf N_{\Ai}$ are the phase-space volume $\frac2{3\pi}(-u)^{3/2}$ inside and the tunnelling tail $\e^{-4u^{3/2}/3}/(16\pi u^{3/2})$ outside. The no-defect probability $\det(1-K_u)$ is the Tracy--Widom distribution for the outermost particle or hole~\cite{TW}. The same kernel governs the continuum trapped gas~\cite{Eisler2013}. Trace-norm convergence controls the counting statistics. The uniform geometric decay of the occupations also gives the entropy error bounds in Eq.~\eqref{eq:Aientropy} for every positive index.

\paragraph*{Cuts approaching the edge.}
The orbit formula does not stop at a fixed distance from the turning point. Let the coefficients have second differences $O(L^{-2})$ and put the cut at distance $d$ (in the scaled coordinate $x=n/L$) from a
simple turning point, $L^{-2/3+\epsilon}\le d\le d_0$ for a fixed $\epsilon>0$. Then $LF\asymp Ld^{3/2}$ tends to infinity exactly when $d\gg L^{-2/3}$, and in the edge variable $u$ of Result~\ref{res:edge} it is $LF=8|u|^{3/2}(1+O(d+(Ld)^{-1}))$, which matches the large-$|u|$
form of the Airy variance in Fig.~\ref{fig:trap}. With $d_{\rm e}=|u|\ell_{\rm e}$ the number of sites between the cut and the edge, $\log LF=\frac32\log(d_{\rm e}/\ell_{\rm e})+\log8$: near an edge the logarithms carry $\frac32$ times their bulk prefactor, as Eisler and Peschel found numerically for a linear potential~\cite{EP2014}. Near the turning point $LF=12\pi N_{\rm sc}(1+O(d+(Ld)^{-1}))$, with $N_{\rm sc}$ the mean (semiclassical) number of particles (at a lower band edge) or holes (at an upper one) between the cut and the edge, so the conformal regime $LF\to\infty$ is exactly the one in which this number diverges. With $LF$ as the scale nothing else changes: the travel-time operator commutes with $C$ up to $O(1/LF)$, the entanglement energies with $|e|\le c\log LF$ lie on the lattice of
Result~\ref{res:lattice}, and the variance (with its constant), the counting statistics for $|\theta|\le\pi-\eta$ and the R\'enyi and von Neumann entropies have the constants of Result~\ref{res:constants}(i),(ii), with power-law errors in $LF$. Proved in the companion~\cite{companion}.

\paragraph*{A uniform crossover.}
Under these hypotheses the Airy comparison extends to a growing range of $|u|$, overlapping the orbit regime.
Together the laws cover cuts from the orbit interior through the chosen turning layer into the forbidden region, away from the other orbit end, with uniform power-law errors.
Their overlap identifies the large-negative-$u$ Airy constants with the orbit constants at $LF=8|u|^{3/2}$.
For the variance, centred log counting statistics ($|\theta|\le\pi-\eta$), or any fixed R\'enyi entropy, write $Q_{\Ai}(u)$ for the Airy value and $Q_{\rm orb}(\cdot)$ for the orbit formula as a function of the scale $LF$. A single approximation is
\begin{equation}
 Q_{\rm comp}=Q_{\Ai}(u_L)+Q_{\rm orb}(LF)-Q_{\rm orb}(8|u_L|^{3/2})\qquad(u_L\le-1),\label{eq:edge-composite}
\end{equation}
with $Q_{\rm comp}=Q_{\Ai}(u_L)$ for $u_L>-1$. The subtraction removes the common asymptotic contribution; the error is a negative power of $L$, uniformly over the cuts just described
(companion~\cite{companion}).
Sharper rates are given there.

\paragraph*{The crossover in a lattice trap.}
Figure~\ref{fig:picture}(d) shows the variance across the trap. Figure~\ref{fig:trap} resolves its oscillations near the right turning point, where the smooth large-negative-$u$ approximation loses accuracy.

\begin{figure*}[tbp]
\centering\includegraphics[width=.66\textwidth]{figures/w1_trap_cut_sweep.pdf}
\caption{Number variance at the right turning point of the lattice trap in Fig.~\ref{fig:picture}. Distance $u=(n_0+1/2-n_t)/\ell_{\rm e}$ is measured from the band crossing at $\mu_F$, with $\ell_{\rm e}=(a/b'(n_t))^{1/3}$ and $b'$ the slope per site. Positive $u$ lies outside the cloud. Markers show every bond in the window for two sizes. The Airy variance $\Tr K_u(1-K_u)$ (solid) resolves oscillations averaged out by its large-negative-$u$ asymptote $[\log(8|u|^{3/2})+1+\gamma_E]/(2\pi^2)$ (dashed). Its peaks occur near half-integer Airy mean particle number $\Tr K_u$.}
\label{fig:trap}
\end{figure*}

\subsection{Continuum gases}
\paragraph*{The continuum gas in a harmonic trap.}
Cold-atom experiments observe a continuum gas. For $N$ fermions in $H=-\frac12\partial_x^2+\frac12x^2$ and $A=(-\infty,x_0)$, the matrix
$C_{nm}=\int_A\varphi_n\varphi_m$ on the $N$ lowest Hermite functions has the nonzero spectrum of the correlation operator, and in the Hermite basis $x$ is a
Jacobi matrix. Since $WPW$ and $PWP$ have the same nonzero spectrum (Proposition~\ref{prop:finite}), the roles of the two projections can be exchanged: the
Hermite index plays the site, the $N$ occupied levels form the block, and the cut position $x_0$ plays the Fermi level of a chain of the kind treated in Sec.~\ref{sec:tt}. The operator $\{x-x_0,H-N\}$ commutes with $\Id_A$ and with the projection on the
$N$ lowest levels~\cite{BonsignoriEisler}. In position space it is the travel-time operator \eqref{eq:mainT}: along the classical orbit $|x|<\sqrt{2N}$, $\cos\pi\tau=-x/\sqrt{2N}$ is affine
in $x$, so, writing $H_N=H-N$, the travel-time operator is $T=gH_N+H_Ng=-(2N)^{-1/2}\{x-x_0,H-N\}$. The scale is Eq.~\eqref{eq:mainF} in the continuum limit ($q_F=k_F\times$ lattice spacing $\to0$ at fixed $k_F$), with $N$ now the number of fermions,
\begin{equation}
 LF=4k_F(x_0)^2\sin\pi\tau_c=8N\Bigl(1-\frac{x_0^2}{2N}\Bigr)^{3/2},\qquad k_F(x_0)^2=2N-x_0^2 .                \label{eq:contF}
\end{equation}
Two of the three powers of the local Fermi momentum are the local Fermi data $\sin q_F\,v_F\to k_F^2$; the third is the chord, since on the harmonic orbit $\sin\pi\tau_c=k_F(x_0)/\sqrt{2N}$.
The commutation is exact, so in the harmonic trap the commutator estimates are absent: the block $\{x-x_0,H-N\}$ on the $N$ lowest levels is a
Jacobi matrix with explicit coefficients, the correlation matrix has an explicit Christoffel--Darboux kernel, and Appendix~\ref{app:hermite} verifies the hypotheses of Theorem~\ref{thm:tracecore}
for it.

\begin{result}[The continuum gas in a harmonic trap]\label{res:hermite}
For $N$ free fermions in $H=-\frac12\partial_x^2+\frac12x^2$ and a cut $x_0=\xi\sqrt{2N}$ with $|\xi|\le\xi_0<1$ (including the centre of the trap), every statement of
Results~\ref{res:lattice} and \ref{res:constants}(i)--(iii) holds at the scale \eqref{eq:contF}: the lattice of entanglement energies, the variance, the counting statistics (for $|\theta|\le\pi-\eta$, in the
Barnes form, and on the whole circle with the second Fisher--Hartwig term), every R\'enyi entropy and the von Neumann entropy, and the symmetry-resolved entropies, with errors $O(N^{-b})$ (for the local limit law and the symmetry-resolved entropies, the errors $O(\ell^{-5/2})$ and $O(\ell^{-2})$ of Result~\ref{res:constants}(iii))
(Theorems~\ref{thm:hermite}, \ref{thm:fullcircle}). The scale and the entropy constants were predicted from conformal field theory with a local cut-off~\cite{CMV2011,Vicari2012,DSVC}. 
\end{result}

For $|\theta|<\pi/2$ the counting statistics also follow from the Hankel asymptotics of Its and Krasovsky~\cite{ItsKrasovsky} for the Gaussian weight with a jump
(extended to one-cut regular potentials by Charlier~\cite{Charlier}), which contain exactly this scale: this is an independent check of $LF$ and of the Barnes constant, but it does not reach
$|\theta|\ge\pi/2$ and so not the entropies. As the cut approaches the centre the turning point of the block moves to the end $n=0$ of the Hermite chain; the proof treats it on its own
scale $\xi^2N$, so the centre is included, with $LF=8N$ at $\xi=0$, where parity gives $\Tr C=N/2$ exactly.

\paragraph*{Continuum gases: intervals, general wells and balls.}
The continuum results extend to the geometries most natural in experiments. For an interval $A=[-x_0,x_0]$ centred in the harmonic trap,
$x_0=\xi\sqrt{2N}$ with $0<\xi_{\min}\le\xi\le\xi_0<1$, the reflection splits the correlation operator into two parity sectors, each with an exact
commutant: the entanglement spectrum is the union of two digamma lattices at $LF=8N\xi(1-\xi^2)^{3/2}$, level by level, and the parity of the block is the
product of the two sector parities (Sec.~\ref{sec:orbitcircle}). For any $K$ cuts in the harmonic trap the variance, counting statistics and R\'enyi
entropies are sums of single-cut terms, with the scales $LF_i$ given by chord lengths of the orbit circle of the trap.

For a smooth confining well $H=-\frac{\hbar^2}2\partial_x^2+V$, take a bulk cut at a regular Fermi energy $E_F$ with two simple turning points. Given the eigenfunction asymptotics of Ref.~\cite{Yafaev2011}, continuous symmetric weights $h$ vanishing as a power at $0$ and $1$ have leading term $\frac{\log N}{2\pi^2}\int_0^1h(t)/[t(1-t)]\,\dd t$, with $N\asymp\hbar^{-1}$ particles. The variance is $(\log LF+1+\gamma_E)/(2\pi^2)$ up to a power-law error at
\begin{equation}
 LF=\frac8{\pi\hbar}\,(E_F-V(x_0))\,\mathcal T\sin\pi\tau_c ,                                                            \label{eq:wellF}
\end{equation}
where $\mathcal T$ is the classical travel time across the orbit. With the same input, the companion proves the one-cut phase lattice, its offset and the constants of admissible trace weights, including the centred log counting statistics for $|\theta|\le\pi-\eta$. The logistic calibration comes from the regular solution of the differential travel-time operator near the cut, a generalized eigenfunction of the half-line sine kernel after freezing and rescaling.

In the isotropic harmonic trap in $d\ge2$ dimensions a ball $A=\{r\le r_0\}$ splits into angular channels, each a Laguerre chain whose correlation
matrix has the exact commutant $\{r^2-r_0^2,H_m-\mu_m\}$, so the one-cut theory applies channel by channel, with a scale $LF_m$ for each angular
momentum $m$. Summed over the channels,
\begin{equation}
 S_A=\frac{c_d}6R^{d-1}\log R+s_1(\xi)R^{d-1}+O(R^{d-1-\beta}),\qquad c_d=\frac2{(d-1)!},\quad R=r_0\sqrt{2E_F-r_0^2},          \label{eq:ballS}
\end{equation}
with $R$ the largest angular momentum of a Fermi orbit that reaches the sphere, $\xi^2=r_0^2/2E_F$ and an explicit $s_1$; the same holds for every
R\'enyi entropy, and the entropy is $\frac{\pi^2}3$ times the number variance at leading order, as for a homogeneous gas~\cite{GioevKlich}. The variance
and its $R^{d-1}$ term are the formulas derived, without proof, by Smith, Le Doussal, Majumdar and Schehr~\cite{SLMS}, and the entropies prove their
conjectured relation between the R\'enyi entropies and the variance for the harmonic trap. Spherical shells are treated in the same way. All proved in the
companion~\cite{companion},
the $R^{d-1}$ term and the general wells with a cited uniform asymptotics (of the Laguerre functions, resp.\ of the eigenfunctions~\cite{Yafaev2011}).

\section{Discussion and outlook}\label{sec:discussion}
\paragraph*{Experiments.}
The number variance is the most direct test. It needs only the atom count in $A$ from site-resolved images~\cite{Cheuk,Haller,Parsons}, with no copies of the state and no tomography, and its dependence on
cut position and filling tests the factors $\sin(\pi\tau_c)$, $\sin q_F$ and the orbit travel time in
the length \eqref{eq:mainF} that enters the variance \eqref{eq:mainvar}. Doubling $LF$ changes $V$ by
$\log2/(2\pi^2)\approx0.035$, roughly a tenth of $V$ at the sizes below. With negligible atom loss and nearly Gaussian
counts, a one per cent relative standard error in $V$ takes about $2\times10^4$ independent images. Independent atom loss
with probability $p_{\rm loss}$ thins the count binomially, so the measured variance is $(1-p_{\rm loss})^2V+p_{\rm loss}(1-p_{\rm loss})\langle N_A\rangle$ and
$V$ can be recovered once $p_{\rm loss}$ is calibrated. The loss term increases the number of images needed to reach the same precision
even when $p_{\rm loss}$ is known. For an interval, the chord lengths of Eq.~\eqref{eq:mainFK} also test the image structure of
the unfolded orbit. Charge-resolved statistics and R\'enyi entropies measured by interference of copies~\cite{Islam,Lukin}
carry the same length.

The asymptotic formulas are already accurate for clouds of a few tens of fermions. Table~\ref{tab:smallcloud} compares them, without fitted parameters, with exact values for the lattice trap of Fig.~\ref{fig:picture} holding between $6$ and $104$ fermions. With $26$ or more fermions the variance is within about $2\%$ and the von Neumann entropy within $1\%$. The central entanglement energies follow the quantization law \eqref{eq:introlattice} to within $0.14$ even for the smallest clouds, a small fraction of their spacing. The constants are least accurate for small clouds with the cut close to a turning point, where the errors oscillate with the filling.

\begin{table}[tbp]
\caption{Exact values against the one-orbit predictions in the lattice harmonic trap of Fig.~\ref{fig:picture} ($a_n=1$, $b_n=4(2n/N-1)^2$, levels filled to $\mu=0$), for two cuts at fractions $x_0$ of the chain. $\delta V=(V-V_{\rm pred})/V$ and $\delta S=(S-S_{\rm pred})/S$ are the relative errors, with $LF$ evaluated at the midgap $\mu_F$ and the cut after site $n_0=\operatorname{round}(x_0N)$, of the number variance \eqref{eq:mainvar} and the von Neumann entropy \eqref{eq:mainentropy}; $\delta e$ is the largest error of an entanglement energy with $|e|\le2\pi$ predicted by the quantization law \eqref{eq:introlattice}. At each tested size, the centre cut has smaller variance and entropy errors than the two cuts shown.}\label{tab:smallcloud}
\centering\small
\begin{tabular}{@{}rr@{\quad}rrr@{\quad}rrr@{}}
\toprule
 & & \multicolumn{3}{c}{$x_0\approx0.30$} & \multicolumn{3}{c@{}}{$x_0\approx0.38$}\\
fermions & sites & $\delta V$ & $\delta S$ & $\delta e$ & $\delta V$ & $\delta S$ & $\delta e$\\
\midrule
6 & 24 & $-17\%$ & $-6.6\%$ & $0.03$ & $-5.4\%$ & $-2.0\%$ & $0.05$\\
13 & 48 & $-8.2\%$ & $-2.8\%$ & $0.14$ & $-2.0\%$ & $-0.6\%$ & $0.02$\\
26 & 96 & $1.5\%$ & $0.4\%$ & $0.03$ & $2.2\%$ & $0.7\%$ & $0.01$\\
52 & 192 & $1.8\%$ & $0.5\%$ & $0.01$ & $-1.7\%$ & $-0.4\%$ & $0.003$\\
104 & 384 & $<0.1\%$ & $<0.1\%$ & $0.01$ & $0.1\%$ & $<0.1\%$ & $0.002$\\
\bottomrule
\end{tabular}
\end{table}

The block parity $(-1)^{N_A}$ is available directly from the site-resolved atom count. Its leading mean is
$1.2900\ldots(LF)^{-1/4}\cos(\pi\langle N_A\rangle)$ (Theorem~\ref{thm:fullcircle}), with an envelope of about $0.5$
at $LF\sim50$ and $0.3$ at $LF\sim400$. In a continuous pure-state family its sign changes detect an odd number of zero crossings of single-particle entanglement energies
(Sec.~\ref{sec:spectrum}). This signal is fragile in two ways: missed atoms corrupt it (for independent loss probability $p$ per atom,
$p\langle N_A\rangle\ll1$ is a sufficient condition for a small probability of any loss in $A$), and it needs temperatures below the level spacing.
Under the Jordan--Wigner transformation the chain is an inhomogeneous XX spin chain and
$(-1)^{N_A}=\prod_{n\in A}(-2S^z_n)$, so the same theorem gives the amplitude, power law and filling oscillation of
this string operator.

Entanglement-Hamiltonian tomography reconstructs $\rho_A$ using a local ansatz~\cite{DVZ,Kokail,Joshi}.
The absolute level spacing tests the travel-time profile without fitting. When the scale is fitted, the spatial modes still distinguish the profile from a linear ramp (Fig.~\ref{fig:traveltime}).

Temperature is a restrictive requirement: the entropy of a thermal reduced state is no longer a measure of bipartite entanglement alone. The zero-temperature constants survive when the temperature is small compared with the Fermi gap, with errors depending on the R\'enyi index (Result~\ref{res:constants}(iv)). Preserving the level calibration with a power-law error needs temperature below the single-particle spacing by a factor of order $\log L$. Proposition~\ref{prop:lowT} is proved for the lattice class; in a harmonic trap, whose levels are equally spaced, the same argument would give the basic low-temperature condition
$T/T_F\ll N^{-1}$, with a further $\log\log N$ factor sufficient for the parity law. Small clouds are therefore the
most accessible regime. The crossover to the thermal length at higher temperature remains open, with numerical
evidence described below.

\paragraph*{Open problems.}
The remaining questions concern extensions of the controlled regime and sharper microscopic information.
\begin{enumerate}
\item \emph{Sharp edge rates.} The uniform crossover is proved (Sec.~\ref{sec:turning}); sharp error bounds remain open.
Result~\ref{res:edge} bounds the trace-norm distance from the Airy kernel by $O(L^{-1/3}+L^{-\kappa_V})$; at fixed $u$ the companion improves the bound on the distance between the occupations and their Airy limits to $O(L^{-2/3}(\log L)^{2/3}+L^{-\kappa_V})$.
For the tested lattice trap, the Airy errors in the variance, entropies and centred log counting statistics grow approximately as $L^{-2/3}|u|$ on the allowed side.
The occupation error shows the same growth when the cut position is measured in the exact (Langer) turning-point variable rather than its linearization; with the linearized position it also includes a larger particle-number shift.
The proved bounds for growing $|u|$ and on the orbit side remain weaker than these numerical rates.
\item \emph{Resonance clusters.} An isolated cluster gives a finite-rank correction to the decoupled Fermi sea (Remark~\ref{rem:res-reading}). For larger clusters, a reduced Hamiltonian must resolve gaps inside the cluster to determine its occupied subspace.

\item \emph{Individual levels for several cuts.} The constants are controlled for general unions of intervals,
but their individual levels remain open. Symmetric intervals and a single interval on a ring are exceptions
(Sec.~\ref{sec:spectrum}); a general interval on an open chain lacks a nontrivial fixed scalar-profile commutant of the form \eqref{eq:mainT} to accuracy better than the physical level spacing; this does not exclude more general operators.
\item \emph{Subleading corrections.} The oscillating R\'enyi term of Sec.~\ref{sec:spectrum} is proved to be the
leading correction for $n>6$ on smooth chains (away from zeros of the oscillatory amplitude) in the general one-orbit class, and for $n>19/12$ with two Dirichlet
ends under the sharper hypotheses of Remark~\ref{rem:mkrates}. Below these thresholds our error bounds are too large.
Explicit $L^{-1}$ and $L^{-2}$ calibration corrections for exactly solvable chains follow formally from a normal
form, but controlled finite-chain remainders are still needed.
\item \emph{Finite temperature.} Proposition~\ref{prop:lowT} controls temperatures well below the level spacing.
For fixed $|e|$, Weyl's inequality gives energy shifts $O(\e^{|e|-\beta\gamma_0})$, smaller than the central
spacing once $\beta\gamma_0-\log\log L\to\infty$. At higher temperature the zero-temperature level structure need
not persist. Numerically, in $1\ll\beta\ll L$ the global length gives way to the local thermal scale
$\beta v_F(x_0)\,2\sin q_F/(2\pi)$ plus a volume term set by the travel time $t_A$ of $A$.
Proving this would extend the positive-temperature homogeneous
results~\cite{LSS2016} to the present setting.
\item \emph{General continuum traps.} For the harmonic trap, the one-cut lattice and constants, the $K$-cut
constants and the levels of centred intervals are proved. For a general smooth well the one-cut lattice, the offset and the constants of admissible trace weights, including
the counting statistics for $|\theta|\le\pi-\eta$, hold with power-law rates, given the cited eigenfunction asymptotics (companion~\cite{companion}); their exponents
are below those of the lattice chains, being limited by the local form of the Fermi kernel near the cut. Several cuts in a
general well, the sharp exponents, and a proof that does not use Ref.~\cite{Yafaev2011} remain open.
\item \emph{Stronger operator statements.} Two statements not needed above remain open: a pointwise ordering of
occupations through the entire Heun spectrum, and a trace-norm comparison with a Toeplitz or Hankel operator that
would permit direct application of Fisher--Hartwig theorems~\cite{DIK}.
\item \emph{Interactions.} In an inhomogeneous Luttinger liquid the entropy retains its conformal logarithm while
the number variance acquires the Luttinger parameter~\cite{Song,BDS}. Whether a travel-time operator built with the
renormalized velocity describes the low entanglement spectrum remains a conjecture beyond the present free-fermion methods.
\end{enumerate}

\clearpage
\appendix
\section{Guide to the appendices}\label{app:guide}
For one cut, the recurrence near the cut assigns a Fermi--Dirac occupation
to the eigenvalues in the central window of the travel-time block. The recurrence through the rest of
the orbit determines which eigenvalues occur and how they are spaced. A tail
estimate controls the occupations outside this window, so the calibrated
levels determine the counting statistics and entropies.

{\woneTableSetup
\begin{longtable}{@{}L{\dimexpr.27\textwidth-\tabcolsep\relax}L{\dimexpr.73\textwidth-\tabcolsep\relax}@{}}
\toprule
\textbf{Main-text result} & \textbf{Where to find the proof}\\
\midrule
\endfirsthead
\toprule
\textbf{Main-text result} & \textbf{Where to find the proof}\\
\midrule
\endhead
\midrule
\multicolumn{2}{@{}r@{}}{\small\itshape Continued on next page}\\
\endfoot
\bottomrule
\endlastfoot
Local logarithms and remote levels
(Results~\ref{res:local}, \ref{res:nonlocal})
& Theorem~\ref{thm:lwsmooth} gives the leading logarithms.
Proposition~\ref{prop:cbtrap} constructs the remote-level example, and
Theorem~\ref{thm:res-doublet} gives the tunnelling reduction for smooth wells.\\
\addlinespace[.35em]
Travel-time modes and level quantization
(Results~\ref{res:tt}, \ref{res:lattice})
& Appendix~\ref{sec:cbglobal} constructs the travel-time block.
Theorems~\ref{thm:ttphase} and \ref{thm:ttcal} give its phase and occupations.
Theorems~\ref{thm:cbglobal} and \ref{thm:ttoffset} give the matching to the correlation eigenmodes and the offset.\\
\addlinespace[.35em]
Single-cut observables
(Result~\ref{res:constants})
& Theorem~\ref{thm:tracecore} sums the calibrated occupations.
Appendix~\ref{app:lattice} applies it to counting statistics, entropy and charge sectors.
Lemma~\ref{lem:exactoccupations} supplies the indexed model levels for the parity and many-body results.
Proposition~\ref{prop:lowT} controls the change at low temperature.\\
\addlinespace[.35em]
Several cuts and orbits
(Result~\ref{res:cuts})
& Theorem~\ref{thm:mkmaster} assembles the single-cut constants using the
covariance and separation estimates of Sections~\ref{sec:gluing} and \ref{sec:sr}.
Corollary~\ref{cor:oc-master} sums the contributions of non-resonant orbits.\\
\addlinespace[.35em]
Airy edge and harmonic trap
(Results~\ref{res:edge}, \ref{res:hermite})
& Theorem~\ref{thm:edge} gives the Airy limit using the estimates of Section~\ref{app:airy}.
Appendix~\ref{app:hermite} proves the phase and calibration for the continuum harmonic trap.
Theorem~\ref{thm:heun} and Proposition~\ref{prop:bisp} describe the exact lattice commutants.\\
\end{longtable}}

For the general spectral argument, start with Appendix~\ref{app:lattice}.
The same phase and trace results apply to the one-orbit lattice chains (case (G), Proposition~\ref{prop:instances}) and
the continuum harmonic trap (case (H), Theorem~\ref{thm:hermite}).
The application proofs verify the corner and spectral-tail hypotheses before using the trace formulas.
Appendix~\ref{app:estimates} contains the recurrence estimates, and Appendix~\ref{sec:critical} supplies
the local resolvent estimates used to verify the lattice hypotheses.

The corner calculation uses Castrigiano's arc spectral representation~\cite{Castrigiano}
and the fixed-parameter Darboux asymptotics of Meixner--Pollaczek polynomials
(Sections~\ref{app:arc} and \ref{app:transfer}).
The harmonic trap uses the uniform Hermite asymptotics of Szeg\H{o} and the DLMF (Appendix~\ref{app:hermite}).
At the lattice edge, the Airy expansion of each column uses the discrete turning-point theorem of
Geronimo, Bruno and Van Assche~\cite[Theorem 3.8]{GBVA} in the form of Geronimo~\cite[Theorem 2.6]{Geronimo2009}.
The spectral estimates use low-displacement-rank bounds~\cite{BT}, a Sylvester equation bound~\cite{BDM}
and trace subadditivity~\cite{Rotfeld}.
The separation rates use the $L^p$ norm of the Riesz projection~\cite{HollenbeckVerbitsky}.

\subsection{Notation}\label{app:notation}
The table fixes the main notation. Recurrences for the corner block use $a_j,b_j$ for the entries of that block, with $j$ measured inward from the cut.

{\woneTableSetup
\begin{longtable}{@{}L{\dimexpr.24\textwidth-\tabcolsep\relax}L{\dimexpr.56\textwidth-2\tabcolsep\relax}L{\dimexpr.20\textwidth-\tabcolsep\relax}@{}}
\toprule
\textbf{Symbol} & \textbf{Meaning} & \textbf{Defined in}\\
\midrule
\endfirsthead
\multicolumn{3}{@{}l@{}}{\small\itshape Continued from previous page}\\
\toprule
\textbf{Symbol} & \textbf{Meaning} & \textbf{Defined in}\\
\midrule
\endhead
\midrule
\multicolumn{3}{@{}r@{}}{\small\itshape Continued on next page}\\
\endfoot
\bottomrule
\endlastfoot
$Y$, $a_n$, $b_n$, $\bar a_n$ & single-particle Hamiltonian (Jacobi matrix), hopping, on-site energy, $\bar a_n=\sqrt{a_na_{n-1}}$ & \eqref{eq:mainY}, Def.~\ref{def:tt}\\
\addlinespace[.35em]
$L$, $N$, $n_0$ & length scale, number of sites, last site of the prefix $A$ & Sec.~\ref{sec:hierarchy}\\
\addlinespace[.35em]
$\mu$, $\mu_F$, $q_F$, $\theta_n$ & Fermi level, midpoint of the Fermi gap, local Fermi momentum, and Fermi angle at site $n$ computed at $\mu_F$ & Sec.~\ref{sec:hierarchy}, Def.~\ref{def:tt}\\
\addlinespace[.35em]
$P$, $W$, $C$ & Fermi projection $\Id(Y\le\mu)$, projection on $A$, $C=WPW|_A$ & \eqref{eq:mainrho}, Def.~\ref{def:smoothcut}\\
\addlinespace[.35em]
$K_{\rm d}$ & defect correlation operator on the side of the cut facing away from the orbit, for particles at a lower band edge and holes at an upper one & Sec.~\ref{sec:edge}\\
\addlinespace[.35em]
$K$, $\varkappa$ & number of cuts in a region, and number of corners in a single phase lattice & Def.~\ref{def:mkconfig}, Prop.~\ref{prop:phasecore}\\
\addlinespace[.35em]
$\lambda_j$, $e_j$ & eigenvalues of $C$ and their logits $\log[(1-\lambda_j)/\lambda_j]$ & \eqref{eq:mainrho}\\
\addlinespace[.35em]
$\nu(e)$, $f(\xi)$ & logistic occupations $(1+\e^e)^{-1}$ and $f(\xi)=\nu(-\pi\xi)$ & Prop.~\ref{prop:calcore}, \eqref{eq:arcspectral}\\
\addlinespace[.35em]
$V_L$, $S^{(n)}_L$, $\chi_L$, $Z_{n,L}$ & number variance, R\'enyi entropies, counting statistics, charged moments & Sec.~\ref{sec:hierarchy}, \eqref{eq:observables}, \eqref{eq:replica}\\
\addlinespace[.35em]
$\tau_n$, $\varpi_r$, $\mathcal T$, $\tau_c$, $\delta_c$ & travel-time fraction, link weights, total travel time across the orbit in sites ($\sum_r\varpi_r$ without turning ends), value at the cut, step across the cut link & \eqref{eq:mainT}, Def.~\ref{def:tt}\\
\addlinespace[.35em]
$v_F$, $\mathcal T_{\rm orb}$ & local Fermi velocity $2\bar a_n\sin\theta_n=1/w_n$; travel time across the orbit in the variable $x=n/L$, $\mathcal T_{\rm orb}=\mathcal T/L$ & Sec.~\ref{sec:hierarchy}, \eqref{eq:mainprofile}, \eqref{eq:mainF}\\
\addlinespace[.35em]
$g$, $T$, $\hat A$, $\Omega_T$ & profile, travel-time operator, normalized block $\Omega_T^{-1}WTW|_A$ and its scalar normalization & Def.~\ref{def:tt}\\
\addlinespace[.35em]
$\omega$ & orbital frequency $\pi/\mathcal T$ & Lemma~\ref{lem:fsdiv}\\
\addlinespace[.35em]
$\Theta$, $\mathcal N$ & Sturm phase of $\hat A$ and the model counting function with its constant phase removed & Prop.~\ref{prop:phasecore}, Prop.~\ref{prop:offsetcore}\\
\addlinespace[.35em]
$F$, $LF$, $\ell$ & Fermi--travel-time factor, curved conformal length at the cut, $\ell=\log(LF)$ & \eqref{eq:mainF}, \eqref{eq:ttphase}\\
\addlinespace[.35em]
$N_{\rm eff}$, $\ell'$, $c_n$ & mean block charge $N_{\rm eff}=\langle N_A\rangle=\Tr C$; $\ell'=\ell+\gamma_E+2\log2$; symmetry-resolution constants & Thm.~\ref{thm:barnes}, Prop.~\ref{prop:singlecopy}, \eqref{eq:maincn}\\
\addlinespace[.35em]
$c_*$, $X_L$, $a$, $b$, $b'$ & window exponent, $X_L=L^{c_*}$; calibration, phase and offset exponents & Thms.~\ref{thm:ttphase}, \ref{thm:ttcal}, \ref{thm:ttoffset}\\
\addlinespace[.35em]
$b_1$ & exponent of the lattice sum & Lemma~\ref{lem:latticesum}\\
\addlinespace[.35em]
$\mathcal V$, $\kappa_V$ & total variation of the first differences, $\mathcal V\le C_0L^{-\kappa_V}$ & Def.~\ref{def:globalclass}\\
\addlinespace[.35em]
$C'$, $\Pi$, $\Pi'$ & compression of $C$ to the complement of the window modes; projection on the window modes and its complement & Thm.~\ref{thm:tracecore}, Thm.~\ref{thm:cbglobal}\\
\addlinespace[.35em]
$\tilde B$ & cross block $(1-W)PW|_A$, $\tilde B^*\tilde B=C(1-C)$ & Prop.~\ref{prop:ttfar}\\
\addlinespace[.35em]
$\gamma_F$ & bandwidth over Fermi gap & Prop.~\ref{prop:FMjacobi}\\
\addlinespace[.35em]
$\beta$ & inverse temperature & Result~\ref{res:constants}(iv), Prop.~\ref{prop:lowT}, Sec.~\ref{sec:gluing}\\
\addlinespace[.35em]
$\mathsf H$, $\mu_X$, $\mu_Y$ & Heun operator of a Leonard pair and its midgaps & Thm.~\ref{thm:heun}\\
\addlinespace[.35em]
$\varphi$ & Fermi angle at the cut (Meixner--Pollaczek parameter) & Def.~\ref{def:tt}\\
\addlinespace[.35em]
$\ell_{\rm e}$, $K_u$, $\mathsf N_{\Ai}$ & edge length, Airy kernel, Airy defect number & \eqref{eq:edgescales}, \eqref{eq:edgelimit}, \eqref{eq:Aimean}\\
\end{longtable}}

\subsection{Numerical examples}\label{app:testchains}
The figures use the four chain families below. The sites are $n=1,\ldots,N$,
with hopping $a_n$ on bond $(n,n+1)$ and on-site energy $b_n$. For a prefix
cut, $A=\{1,\ldots,n_0\}$. The filling includes the eigenstates of $Y$ with
energy at most $\mu$. The theoretical curves use the parameters of these
chains and cuts directly.
\begin{center}\woneTableSetup
\begin{tabularx}{\textwidth}{@{}L{.23\textwidth}Y@{}}
\toprule
\textbf{Example} & \textbf{Parameters}\\
\midrule
Smooth open chain (Fig.~\ref{fig:locality}a) & $a_n=1+0.3\sin(2.6n/N)$, $b_n=0.4\cos(4.2n/N)$, $\mu=0.1$, $n_0=N/2$; $N=200,282,400,566,800,1132,1600,2262$.\\
\addlinespace[.35em]
Two remote wells (Fig.~\ref{fig:locality}b,c) & $N=100$, $a_n=1$, $b_n=2.5[1-G_{0.1,0.05}-G_{0.9,0.05}-G_{0.5,0.17}]+\delta\,G_{0.9,0.05}$ with $G_{c,w}=\e^{-((n-1/2)/N-c)^2/w^2}$; doublet at $E\approx0.039$, Fermi level at its midpoint, cut after site $42$, split link after site $21$.\\
\addlinespace[.35em]
Smooth hopping profile (Figs.~\ref{fig:traveltime}, \ref{fig:spectral}) & $a_n=1+0.3\sin^2(2\pi n/N)$, $b_n=0.3\cos(n/N)$; sizes, cuts and fillings are specified in the captions.\\
\addlinespace[.35em]
Harmonic lattice trap (Figs.~\ref{fig:picture}, \ref{fig:locality}a, \ref{fig:trap}) & $a_n=1$, $b_n=4(2n/N-1)^2$, $\mu=0$. Fig.~\ref{fig:picture}(b),(c): $N=1200$, $n_0=456$; Fig.~\ref{fig:picture}(d): the cut is swept at $N=1000,4000$; Fig.~\ref{fig:locality}a: $n_0$ nearest $0.4N$, $N=500,707,1000,1414,2000,2828$; Fig.~\ref{fig:trap}: $N=1000,8000$.\\
\bottomrule
\end{tabularx}
\end{center}

\section{Calibrated phase lattices}\label{app:lattice}
A \emph{calibrated phase lattice} pairs each block eigenvalue $x$ in a spectral window with an occupation close to
$(1+\e^{2\pi x})^{-1}$. The eigenvalues are the points where a continuous phase reaches an integer multiple of $\pi$.
For a single cut the phase, up to its value at zero, is close to $x\log(LF)-\arg\Gamma(\frac12+\mathrm ix)$.

Proposition~\ref{prop:calcore} gets the occupation from the recurrence near the cut. Proposition~\ref{prop:phasecore} follows the phase to the far end, where the boundary condition selects the eigenvalues. Lemma~\ref{lem:logitcount} transfers this count to the correlation spectrum when the remaining occupations are nearly zero or one. The trace formulas then follow by summing the model occupations against the phase density (Theorem~\ref{thm:tracecore}). Appendices~\ref{sec:cbglobal} and \ref{app:hermite} verify these hypotheses for the lattice and continuum applications.

\subsection{The Meixner--Pollaczek corner}\label{sec:logistic}
The blocks below are real Jacobi matrices in a corner coordinate $n=0,1,\dots$ measured inward from the cut, whose vanishing cut link is the
boundary condition $a^L_{-1}=0$; in a spectral variable $x$ their eigenvalue equation is $a^L_nu_{n+1}+a^L_{n-1}u_{n-1}+b^L_nu_n=xu_n$.
For an angle $\varphi\in(0,\pi)$ the Meixner--Pollaczek coefficients are
\begin{equation}
 a_n=\frac{n+1}{2\sin\varphi},\qquad
 b_n=-(n+\tfrac12)\cot\varphi.                         \label{eq:MP}
\end{equation}
They define the order-$1/2$ Meixner--Pollaczek Jacobi operator $J$.
Its polynomial solution is $P_n^{(1/2)}(x;\varphi)$, with spectral weight
\begin{equation}
 w_\varphi(x)=\frac{\sin\varphi}{\pi}
 \e^{(2\varphi-\pi)x}|\Gamma(\tfrac12+ix)|^2.
\end{equation}
It is essentially self-adjoint and unitarily equivalent to multiplication by $x$ in $L^2(w_\varphi\dd x)$
(Lemma~\ref{lem:arcidentity}(a)).

The half-line kernel appropriate to the occupied orientation is
\begin{equation}
 P_{\rm arc}(n,m)=
 \begin{cases}1-\varphi/\pi,&n=m,\\
 -\sin[\varphi(n-m)]/[\pi(n-m)],&n\ne m.
 \end{cases}                                            \label{eq:arc}
\end{equation}
This operator is the compression to $\ell^2(\mathbb N_0)$ of multiplication by the indicator of the arc
$[\varphi,2\pi-\varphi]$, so $0\le P_{\rm arc}\le1$. Its spectral representation is
\begin{equation}
 P_{\rm arc}=(1+\e^{2\pi J})^{-1}=f(-2J),\qquad
 f(\xi)=(1+\e^{-\pi\xi})^{-1}.                         \label{eq:arcspectral}
\end{equation}
This is Castrigiano's theorem~\cite[Section 3.2, (3.7)--(3.8), Theorem (15)]{Castrigiano} with arc parameters $\alpha=0$, $\beta=\varphi$;
Rosenblum's arc theorem~\cite{Rosenblum} is an antecedent. Lemma~\ref{lem:arcidentity} records it, with the generalized-eigenvector form at every real $x$ (part (b)) that is needed at moving finite eigenvalues.
The logistic function is familiar from homogeneous time--frequency limiting~\cite{Slepian,EP2013,Peschel}; what is new is the
control of a finite inhomogeneous lattice on a growing window.

\subsection{Transfer and corner comparison}
Proofs of the following lemmas, including the initial transfer segment, are in Appendix~\ref{app:transfer}.

\begin{lemma}[Uniform corner transfer]\label{lem:transfer}
In unit-flux variables $\Psi_n=\sqrt{a_n}(v_{n+1},v_n)^T$, the MP transfer
and its inverse obey
\begin{equation}
 \norm{T_{n\leftarrow m}(x)}+\norm{T_{n\leftarrow m}(x)^{-1}}
 \le 2\mathfrak K(x),\qquad
 \log\mathfrak K(x)\le C(1+|x|)\log(2+|x|).             \label{eq:transfer}
\end{equation}
After $n\ge C(1+|x|)$, the transfer between any two such indices has a
uniform constant bound. For $n\ge C(1+|x|)$ the polynomial solution $v_n=P_n^{(1/2)}(x;\varphi)$ obeys
\begin{equation}
 \left|\sqrt{w_\varphi(x)\,n}\;v_n-\sqrt{2/\pi}\cos\Phi_n(x)\right|
 \le C\frac{1+x^2}{n},\quad
 \Phi_n=(n+\tfrac12)\varphi-\tfrac\pi4
 -x\log(2n\sin\varphi)+\arg\Gamma(\tfrac12+ix).        \label{eq:Darboux}
\end{equation}
The Gamma argument is continued from $x=0$.
\end{lemma}
An arbitrary transfer vector can have a large amplification before the elliptic region. The boundary condition $v_{-1}=0$, $v_0=1$ selects a solution whose ratios are controlled there by a scalar recurrence. The next lemma uses this fact to obtain an error polynomial in $|x|$.

\begin{lemma}[Corner comparison with polynomial loss]\label{lem:polycorner}
Let $\eta\in(0,\frac\pi2)$, $\varphi\in[\eta,\pi-\eta]$ and $K_0>0$, and let $(a_j,b_j)$ be the Meixner--Pollaczek coefficients
\eqref{eq:MP} of angle $\varphi$. Let $(a^L_j,b^L_j)_{j\ge0}$ be Jacobi coefficients, $a^L_j>0$, with
\begin{equation}
 |a^L_j-a_j|+|b^L_j-b_j|\le K_0\frac{(j+1)^2}L,\qquad0\le j\le N+1.        \label{eq:cornerform}
\end{equation}
There are $C,\delta>0$, depending only on $\eta$ and $K_0$, such that the following holds for every real $x$ and $N\ge1$ with
$\varepsilon:=(1+|x|)^{2}(N+1)(N+1+|x|)/L\le\delta$. Let $u$ solve
$a^L_ju_{j+1}+a^L_{j-1}u_{j-1}+b^L_ju_j=xu_j$ $(j\ge0)$ with $u_{-1}=0$, $u_0=1$, and let $v$ solve the same recurrence with the
coefficients $a_j,b_j$ and the same initial values. Put $\Psi^w_n=\sqrt{a^w_n}(w_{n+1},w_n)^{\mathsf T}$ with the coefficients of the
respective chain. Then for $0\le m\le n$
\begin{equation}
 |\Psi^v_m|\le C(1+|x|)^{1/2}\,|\Psi^v_n|,                                   \label{eq:polymono}
\end{equation}
and for $0\le n\le N$
\begin{equation}
 |\Psi^u_n-\Psi^v_n|\le C\varepsilon\,|\Psi^v_n|.                            \label{eq:polycompare}
\end{equation}
In particular $|\Psi^u_m|\le C(1+|x|)^{1/2}|\Psi^u_n|$ for $0\le m\le n\le N$.
\end{lemma}
The proof is in Appendix~\ref{app:polycorner}.

\subsection{Calibration from a corner comparison}
\begin{proposition}[Calibration from a corner comparison]\label{prop:calcore}
Let $\eta\in(0,\frac\pi2)$, $\varphi\in[\eta,\pi-\eta]$, and let $\hat A$ be a real Jacobi matrix on the corner sites $j=0,\dots,J$, $J\le C_JL$,
with $a^L_j\le C_a(j+1)$ for all $j$, $a^L_j\ge c_a(j+1)$ for $j<J'$, where $N_1<J'\le J$, and the corner form \eqref{eq:cornerform} (with a constant $K_0$) for $0\le j\le N_1+1$. Let $C$ be a self-adjoint matrix on the same sites,
$P_{\rm arc}$ the arc kernel \eqref{eq:arc} of angle $\varphi$, $\nu(e)=(1+\e^e)^{-1}$, and $\chi_N$ the projection on the sites $j\le N$.
Let $|x|\le M$ and let $u$ be a unit vector with $\hat Au=xu$; put $\lambda=\langle u,Cu\rangle$, $q=(C-\lambda)u$, $n_1=\lceil C_1(1+M)\rceil$ with $C_1$ so large that the
Meixner--Pollaczek chain is uniformly elliptic beyond $n_1$ (Lemma~\ref{lem:transfer}), and $\mathfrak a=|\Psi^u_{n_1}|$ in the unit-flux variables of
Lemma~\ref{lem:transfer}. Let $2n_1\le N_0\le\frac12N_1<J$ and $\varepsilon:=(1+M)^2(N_1+1)(N_1+1+M)/L\le\delta$, with $\delta$ of Lemma~\ref{lem:polycorner}. Assume
\begin{enumerate}
\item[(E)] (elliptic envelope) $c_E\,\mathfrak a\le|\Psi^u_n|\le C_E\,\mathfrak a$ for $n_1\le n<J'$, and, if $J'<J$, $\sum_{n\ge J'}u_n^2\le C_E^2\mathfrak a^2$;
\item[(K)] (corner kernel) $\|\chi_{N_0}(C-P_{\rm arc})\chi_{N_1}\|\le\kappa_K$;
\item[(T)] (tail) $\|\chi_{N_0}C\,\Id_{m>N_1}u\|\le C_T\,\mathfrak a\,(N_0/N_1)^{1/2}$.
\end{enumerate}
Then, with a constant $C'$ depending only on $\eta$, $K_0$, $C_J$, $c_a,C_a$, $c_E,C_E$, $C_T$,
\begin{equation}
 |\lambda-\nu(2\pi x)|\le C'(1+M)^{1/2}(\log L)^{1/2}\Bigl[\|q\|+\kappa_K+\Bigl(\frac{N_0}{N_1}\Bigr)^{2}\varepsilon+\frac{N_0}L\Bigr]+C'\Bigl(\frac{N_0}{N_1}\Bigr)^{1/2}.      \label{eq:corebound}
\end{equation}
\end{proposition}
\begin{proof}
Phase $u$ to be real (the Jacobi spectrum is simple). Let $v$ be the Meixner--Pollaczek solution of Lemma~\ref{lem:polycorner} with $v_0=u_0$, so that $P_{\rm arc}v=\nu v$, $\nu:=\nu(2\pi x)$, by \eqref{eq:arcspectral} for the full half-line solution.
Since $\chi_{N_0}\Id_{m>N_1}=0$ and $\chi_{N_0}\chi_{N_1}=\chi_{N_0}$, the exact identity
\begin{align}
 (\lambda-\nu)\chi_{N_0}u+\chi_{N_0}q=\chi_{N_0}(C-\nu)u={}&
 \chi_{N_0}(C-P_{\rm arc})\chi_{N_1}u
 +\chi_{N_0}(P_{\rm arc}-\nu)\chi_{N_1}(u-v)\notag\\
 &+\chi_{N_0}C\,\Id_{m>N_1}u
   -\chi_{N_0}P_{\rm arc}\Id_{m>N_1}v                \label{eq:fourterms}
\end{align}
holds.

\emph{Mass at the cut.} By (E) and $a^L_n\asymp n+1$, the pair $u_n,u_{n+1}$ has squared mass $|\Psi^u_n|^2/a^L_n\asymp\mathfrak a^2/(n+1)$ for $n_1\le n<J'$. If $J'<J$, (E) bounds the remaining mass. If $J'=J$, the pair at $n=J-1$ already controls the last site. For $n<n_1$, Lemma~\ref{lem:polycorner} gives $|\Psi^u_n|\le C(1+M)^{1/2}\mathfrak a$. Summing the pair bounds gives
\begin{equation}
 \|\chi_{N_0}u\|\ge c\,\mathfrak a,\qquad
 \|\chi_{N_1}u\|\le C(1+M)^{1/2}\mathfrak a\sqrt{\log L},\qquad
 1=\|u\|^2\le C(1+M)\mathfrak a^2\log L.                  \label{eq:mass}
\end{equation}
\emph{Kernel and recurrence errors.} Hypothesis (K) bounds the first term of \eqref{eq:fourterms} by $\kappa_K\|\chi_{N_1}u\|$. For the second, $\|P_{\rm arc}-\nu\|\le1$, and
\eqref{eq:polycompare} at $n=n_1$ gives $|\Psi^v_{n_1}|\le2\mathfrak a$, so $|\Psi^v_n|\le C(1+M)^{1/2}\mathfrak a$ for $n\le N_1$ (by \eqref{eq:polymono} and the uniform transfer beyond $n_1$).
Apply \eqref{eq:polycompare} with endpoint $n$ for $1\le n\le N_1$, using $\varepsilon_n:=(1+M)^2(n+1)(n+1+M)/L\le\varepsilon\le\delta$. The hopping bound $|a^L_n-a_n|\le C(n+1)^2/L$ converts the flux estimate to $|u_n-v_n|\le C(\varepsilon_n+(n+1)/L)|\Psi^v_n|/\sqrt{n+1}$. At $n=0$ the two values agree. Split the second term at $2N_0$. For $m\le2N_0$, $\varepsilon_m\le C\varepsilon(N_0/N_1)^2$ since $M\le N_0$, so its near part has norm at most
$C(1+M)^{1/2}\sqrt{\log L}\,\mathfrak a\,[(N_0/N_1)^2\varepsilon+N_0/L]$. For $m>2N_0$ and $n\le N_0$ the $\nu$-part vanishes, $|P_{\rm arc}(n,m)|\le2/(\pi m)$, and $|\Psi^v_m|\le C\mathfrak a$ (uniform transfer, $m\ge n_1$), so each row of the far part is at most
$C\mathfrak a\sum_{2N_0<m\le N_1}m^{-3/2}(\varepsilon m^2/N_1^2+m/L)\le C\mathfrak a(\varepsilon+N_1/L)N_1^{-1/2}$, and the $\ell^2$ norm over $n\le N_0$ is at most $C\mathfrak a(N_0/N_1)^{1/2}$ since $N_1/L\le\varepsilon\le\delta$.

\emph{Tails and normalization.} Hypothesis (T) bounds the third term. For the last, $|P_{\rm arc}(n,m)|\le C/m$ for $n\le N_0\le\frac12N_1<m$ and, by the uniform transfer beyond $n_1$,
$|v_m|\le C\mathfrak a/\sqrt{m+1}$ for $m>N_1$, so it is at most $C\mathfrak a(N_0+1)^{1/2}\sum_{m>N_1}m^{-3/2}\le C\mathfrak a(N_0/N_1)^{1/2}$.
Dividing by $\|\chi_{N_0}u\|\ge c\mathfrak a$, and using $\mathfrak a^{-1}\le C(1+M)^{1/2}(\log L)^{1/2}$ from \eqref{eq:mass} for the term $\chi_{N_0}q$, gives \eqref{eq:corebound}.
\end{proof}
The amplitude $\mathfrak a$ cancels. Exact common modes, as for the harmonic trap (Appendix~\ref{app:hermite}), have $q=0$; the travel-time block of a general chain in the global class need only have small $q$ (Theorem~\ref{thm:ttcal}).

\subsection{The Sturm phase}\label{sec:phase}
The Sturm phase counts eigenvalues by matching the solutions from the two
ends of the block. The Meixner--Pollaczek end supplies the Gamma phase, the
elliptic stretch supplies the main slope, and the far boundary can contribute
either a further slope or a second Gamma phase. Theorem~\ref{thm:ttphase} and
Proposition~\ref{prop:Hcal} apply the estimate to one-orbit chains and the
harmonic trap. We use the angles $\theta_j$, ratios $r_j$, matrices $S_j$ and
variations $e_j$ of Appendix~\ref{app:phase}, with
$\Psi_j=\sqrt{a_j}(u_{j+1},u_j)^{\mathsf T}$ and $Z_j=S_j^{-1}\Psi_j$.

\begin{proposition}[Sturm phase from a corner comparison]\label{prop:phasecore}
Let $\eta\in(0,\frac\pi2)$, $\varphi\in[\eta,\pi-\eta]$ and $M\ge1$. Let $\hat A$ be a Jacobi matrix on the sites $0\le j\le J$ with links
$a_j>0$, extended by one fictitious link $a_J>0$, so that $x\in\operatorname{spec}\hat A$ iff the solution of
$a_ju_{j+1}+a_{j-1}u_{j-1}+b_ju_j=xu_j$ with $u_{-1}=0$, $u_0=1$ has $u_{J+1}(x)=0$. Let $C_1(1+M)\le n_*\le L^{1/2}$ and $cL\le J'\le J$, and assume, for $|x|\le M$:
\begin{enumerate}
\item[(C)] (corner) the corner form \eqref{eq:cornerform}, relative to the Meixner--Pollaczek coefficients of angle $\varphi$, for $j\le n_*+1$, with $\varepsilon_C:=(1+M)^2(n_*+2)(n_*+2+M)/L\le\delta$, $\delta$ of Lemma~\ref{lem:polycorner};
\item[(R)] (regular side) for $n_*\le j\le J'$: $c(j+1)\le a_j\le C(j+1)$, $\theta_j(x)\in[\eta,\pi-\eta]$, $r_j\in[r_-,r_+]$; $\sum_{n_*<j\le J'}e_j\le C$;
the right side of \eqref{eq:adiabatic} with $m=n_*$, $N=J'$ is at most $\varepsilon_R$; and, with $cL\le\Lambda\le CL$,
\[
 -\sum_{n_*<j\le J'}\partial_x\theta_j(0)=\log\frac\Lambda{n_*}+O(\varepsilon_S);
\]
\item[(F)] (far end) let $f$ solve the recurrence with $f_{J+1}=0$, $f_J=1$ and $\beta$ be a continuous lift of the angle of $Z^f_{J'}$. One of the following holds, with $\varkappa=1$ and $\lambda_*=0$ unless stated:
\begin{enumerate}
\item[(D)] (Dirichlet end) the map $D(x):Z_{J'}\mapsto\Psi_J$ satisfies $\|D\|+\|D^{-1}\|\le C$ and $\|\partial_xD\|\le C/L$; $\varepsilon_F=M/L$.
\item[(D$'$)] (turning end) $\beta(x)-\beta(x')=-\lambda_*(x-x')+O(\varepsilon_D)$ for $|x|,|x'|\le M$, with $0\le\lambda_*\le C$; $\varepsilon_F=\varepsilon_D$.
\item[(C2)] (second corner) $\tilde J=J-J'\ge cL$, and the reversed chain $\tilde a_j=a_{J-1-j}$, $\tilde b_j=b_{J-j}$ satisfies (C) and (R) with $\varphi',n_*',\Lambda',\varepsilon'_C,\varepsilon'_R,\varepsilon'_S$ in place of $\varphi,n_*,\Lambda,\varepsilon_C,\varepsilon_R,\varepsilon_S$ and $J'$ replaced by $\tilde J$; $\varkappa=2$, $\varepsilon_F=(1+M^2)/n'_*+\varepsilon'_C+\varepsilon'_R+M\varepsilon'_S$.
\end{enumerate}
\end{enumerate}
Let $LF_1=2\Lambda\e^{\lambda_*}\sin\varphi$ and, in case (C2) only,
$LF_2=2\Lambda'\sin\varphi'$. Use the continuous argument of the Gamma function
that vanishes at $x=0$, and put
\begin{align}
 G(x)&=\sum_{i=1}^{\varkappa}\bigl[x\log(LF_i)-\arg\Gamma(\tfrac12+ix)\bigr],\notag\\
 \varepsilon_\Theta&=\frac{1+M^2}{n_*}+\varepsilon_C+\varepsilon_R+M\varepsilon_S+\varepsilon_F.        \label{eq:phaseerror}
\end{align}
Then:
\begin{enumerate}
\item[(i)] There is a continuous increasing phase $\Theta$ on $[-M,M]$ with $\operatorname{spec}\hat A\cap[-M,M]=\{x:\Theta(x)\in\pi\mathbb Z\}$, so that
$\#\{r:x_r>x\}=c_\Theta-\lfloor\Theta(x)/\pi\rfloor$ off the spectrum for an integer $c_\Theta$, and, if $\varepsilon_\Theta\le c_0$ for a small $c_0>0$ depending only on $\eta$ and the constants of the hypotheses, for $|x|,|x'|\le M$
\begin{equation}
 \Theta(x)-\Theta(x')=G(x)-G(x')+O(\varepsilon_\Theta).        \label{eq:phasecore}
\end{equation}
\item[(ii)] If $\varepsilon_\Theta\le L^{-b}$ for some $b>0$, then for large $L$ consecutive eigenvalues $x_r<x_{r+1}$ in $[-M,M]$ are between
$c/\log L$ and $C/\log L$ apart, there are at most $CM\log L$ of them, and
\[
 x_{r+1}-x_r=\frac\pi{G'(x_r)}+O\Bigl(\frac{L^{-b}}{\log L}+\frac1{(\log L)^3}\Bigr),\qquad
 G'(x)=\sum_{i=1}^{\varkappa}\bigl[\log(LF_i)-\operatorname{Re}\psi(\tfrac12+ix)\bigr];
\]
in particular $\varkappa(x_{r+1}-x_r)\log L=\pi\bigl(1+O(\frac{\log\log L}{\log L})\bigr)$ for $|x_r|\le C'\log L$.
\end{enumerate}
The constants depend only on $\eta$, $C'$ and the constants of the hypotheses; $c\le F_i\le C$. The proof is in Appendix~\ref{app:phasecore}.
\end{proposition}

\subsection{Logit counting}
Calibration and phase are turned into a statement on the exact logits by the following counting lemma, used for chains in the global class
(Theorem~\ref{thm:cbglobal}); $\nu$ is as in Proposition~\ref{prop:calcore}.

\begin{lemma}[Logit counting from a sorted pairing]\label{lem:logitcount}
Let $0\le C\le1$ be a self-adjoint matrix with eigenvalues $\lambda_j$ and logits $e_j=\log[(1-\lambda_j)/\lambda_j]$. Let $\tilde C$ be
self-adjoint, $\|C-\tilde C\|\le\delta$, with eigenvalues (with multiplicity) $\tilde\lambda_r=\nu(2\pi x_r)+\varepsilon_r$, $r\in\mathcal R$, and
$\mu_s$, $s\in\mathcal S$, where $x_r\in\mathbb R$, $|\varepsilon_r|\le\varepsilon$ and $\mu_s(1-\mu_s)\le\rho$. Let $E>0$ with
$\delta+\varepsilon\le\e^{-E}/8$ and $\rho\le\e^{-E}/8$, put $\eta=8\e^E(\delta+\varepsilon)$, and for an interval $I\subset[-E,E]$ let $I^-$ and $I^+$
be $I$ shrunk and enlarged by $\eta$ at both ends. Then
\begin{enumerate}
\item[(i)] $\#\{r:2\pi x_r\in I^-\}\le\#\{j:e_j\in I\}\le\#\{r:2\pi x_r\in I^+\}$;
\item[(ii)] $\sum_{e_j\in I}\lambda_j(1-\lambda_j)\ge\sum_{2\pi x_r\in I^-}\tilde\lambda_r(1-\tilde\lambda_r)-\delta\,\#\{r:2\pi x_r\in I^+\}$;
\item[(iii)] if $\delta=0$, each $\lambda_j$ with $e_j\in I$ is a $\tilde\lambda_r$ with $2\pi x_r\in I^+$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $I=[e_-,e_+]$, so that $e_j\in I$ iff $\lambda_j\in[p,q]:=[\nu(e_+),\nu(e_-)]$, and put $\sigma=\delta+\varepsilon$. By Weyl's inequality
the $k$-th smallest eigenvalues $\lambda_{(k)}$ of $C$ and $\tilde\lambda_{(k)}$ of $\tilde C$ differ by at most $\delta$, so
$\tilde\lambda_{(k)}\in[p+\delta,q-\delta]$ implies $\lambda_{(k)}\in[p,q]$, which implies $\tilde\lambda_{(k)}\in[p-\delta,q+\delta]$.
Since $\nu(E)\ge\e^{-E}/2$ and $\mu_s\notin(2\rho,1-2\rho)$, no $\mu_s$ lies in $[p-\delta,q+\delta]\subset[\nu(E)-\delta,1-\nu(E)+\delta]$.
On $[-E,E]$, $|\nu'|=\nu(1-\nu)\ge\e^{-E}/4$, so $2\pi x_r\in I^-$ gives $\nu(2\pi x_r)\in[p+2\sigma,q-2\sigma]$ and
$\tilde\lambda_r\in[p+\delta,q-\delta]$. On $[\nu(E)-\sigma,1-\nu(E)+\sigma]$, $t(1-t)\ge\e^{-E}/8$, so the logit is $8\e^E$-Lipschitz there,
and $\tilde\lambda_r\in[p-\delta,q+\delta]$, that is $\nu(2\pi x_r)\in[p-\sigma,q+\sigma]$, gives $2\pi x_r\in I^+$. This proves (i), and (iii)
is the case $\tilde C=C$. For (ii), keep only the terms in the variance
sum paired with a $\tilde\lambda_r$ for which $2\pi x_r\in I^-$. The other
terms are nonnegative. The function $t(1-t)$ is $1$-Lipschitz on $[0,1]$, so
each retained term is at least $\tilde\lambda_r(1-\tilde\lambda_r)-\delta$.
There are at most $\#\{r:2\pi x_r\in I^+\}$ such errors.
\end{proof}

The phase estimate resolves spacings below the accuracy of a fixed-threshold counting law~\cite{LandauWidom}. For example, the sequence $e_j=j/a+(-1)^j/(4a)$ has count $ae+O(1)$ on $e\ge0$ for $j\ge1$, with gaps alternating between $1/(2a)$ and $3/(2a)$.

\subsection{Summation over a phase lattice}\label{sec:tails}
The derivative of the phase gives the density of levels. Integration against this density gives the smooth part of a weighted sum, and the fractional part of the phase gives the discretization error. The same formula gives the charge offset by comparing the sum of occupations with the number of negative logits.
We allow a single phase with $\varkappa$ corner contributions. Each uses the same $\arg\Gamma(\frac12+\mathrm is)$ and its own scale $\ell_i=\log(LF_i)$. The single-cut applications have $\varkappa=1$. Write $\psi=\Gamma'/\Gamma$.

For an increasing phase $\pi\tau$ on $I=[a,b]$ with integer levels $x_j$, the counting function is
$\lfloor\tau(s)\rfloor$ plus a constant away from the endpoints. Integration by parts, for any absolutely continuous $\varphi$, gives
\begin{equation}\label{eq:phasecount}
 \sum_{x_j\in I}\varphi(x_j)=\int_I\varphi\,\dd\tau+
 \int_I\varphi'(s)(\{\tau(s)\}-\tfrac12)\dd s+O(|\varphi(a)|+|\varphi(b)|).
\end{equation}
The first integral is Stieltjes, and the boundary estimate also allows a level at either endpoint.

\begin{lemma}[Summation over a phase lattice]\label{lem:latticesum}
Let $\varkappa\ge1$ be an integer, $b>0$, $0<c_*<\frac12$, $L^{c_*/2}\le X\le L^{c_*}$, $F_-\le F_1,\dots,F_\varkappa\le F_+$ positive constants, $\theta_0\in\mathbb R$,
$\ell_i=\log(LF_i)$, $\ell_\Sigma=\sum_{i=1}^\varkappa\ell_i$ and
\[
 G(s)=\theta_0+\sum_{i=1}^\varkappa\bigl[s\ell_i-\arg\Gamma(\tfrac12+\mathrm is)\bigr]=\theta_0+s\ell_\Sigma-\varkappa\arg\Gamma(\tfrac12+\mathrm is),
\]
so that $G'(s)=\ell_\Sigma-\varkappa\operatorname{Re}\psi(\frac12+\mathrm is)\ge\frac \varkappa 2\log L$ on $[-X,X]$ for large $L$. (For $\varkappa=1$, $\ell_1=\log(LF)$ is the single corner.)
Let $\Theta:[-X,X]\to\mathbb R$ be continuous and strictly increasing with $|\Theta-G|\le L^{-b}$, and let $x_1<\dots<x_n$ be the points of
$[-X,X]$ with $\Theta(x_r)\in\pi\mathbb Z$. Let $\varphi$ be analytic in $|\operatorname{Im}s|\le\delta$ (complex values allowed), with $|\varphi(s)|\le C_\varphi\e^{-\kappa_{\rm d}|\operatorname{Re}s|}$ there.
Let $0<b_1<\min\bigl(b,2\varkappa\min(\delta,\frac12)\bigr)$. Then for large $L$, with implied constants depending only on $\varkappa,b_1,b,c_*,\delta,\kappa_{\rm d},C_\varphi,F_\pm$:
\begin{enumerate}
\item[(o)] consecutive levels are between $c/(\varkappa\log L)$ and $C/(\varkappa\log L)$ apart, so each unit interval contains at most $C\varkappa\log L$ of them and $n\le C\varkappa X\log L$ ($c,C$ depending only on $c_*,F_\pm$);
\item[(i)] $\displaystyle\int_{-X}^X\varphi(s)\{\Theta(s)/\pi\}\dd s=\frac12\int_\mathbb R\varphi\dd s+O(L^{-b_1})$, where $\{\cdot\}$ is the fractional part;
\item[(ii)] $\displaystyle\sum_{r}\varphi(x_r)=\frac1\pi\int_\mathbb R\varphi G'\dd s+O(L^{-b_1})=\sum_{i=1}^\varkappa\frac1\pi\int_\mathbb R\varphi(s)\bigl[\ell_i-\operatorname{Re}\psi(\tfrac12+\mathrm is)\bigr]\dd s+O(L^{-b_1})$;
\item[(iii)] with $\nu(y)=(1+\e^y)^{-1}$, $S=\sum_r[\nu(2\pi x_r)-\Id_{x_r<0}]$ and $t_0=\Theta(0)/\pi$: $S=t_0-\lceil t_0\rceil+\frac12+O(L^{-b_1})$ (equal to $\{t_0\}-\frac12+O(L^{-b_1})$ off the integers), and in all cases
$\operatorname{dist}\bigl(S-t_0+\frac12,\mathbb Z\bigr)\le CL^{-b_1}$; the offset does not depend on $\varkappa$.
\end{enumerate}
\end{lemma}
\begin{proof}
Shift both phases by the same integer multiple of $\pi$ to make $|\theta_0|\le\pi$.
Put $\tau=\Theta/\pi$, $\tau_0=G/\pi$, and choose $b_1/(2\varkappa)<y_0<\min(\delta,\frac12)$. In the strip $|\operatorname{Im}s|<\frac12$ we continue the Gamma
argument by $(\log\Gamma(\frac12+\mathrm is)-\log\Gamma(\frac12-\mathrm is))/(2\mathrm i)$.
For $|\operatorname{Re}s|\le X+1$, $|\operatorname{Im}s|\le y_0$, the bound $\operatorname{Re}\psi(z)\le\log(1+|z|)+C$ on $\operatorname{Re}z\ge\frac12-y_0$ gives $\operatorname{Re}G'\ge\frac\varkappa2\log L$ for large $L$.
On the real axis $G'\le2\varkappa\log L$, since $\operatorname{Re}\psi(\frac12+\mathrm is)\ge\psi(\frac12)$.
Consecutive $\Theta$-levels have $G$-increments $\pi+O(L^{-b})$, proving (o).

For (i), $\{\tau\}-\{\tau_0\}$ is $O(L^{-b})$ away from the $O(L^{-b}/(\varkappa\log L))$-neighbourhoods of the
integer levels of $\tau_0$, and bounded by one everywhere. There are $O(\varkappa\log L)$ such levels per unit interval,
so integrating against the exponentially decaying weight costs $O(L^{-b})$.
Expand $\{\tau_0\}-\frac12=-\sum_{k\ge1}\sin(2\pi k\tau_0)/(\pi k)$, using the bounded partial sums and dominated convergence.
Shift each term with $\e^{\pm2\pi\mathrm ik\tau_0}$ to height $\pm y_0$. The lower bound on $\operatorname{Re}G'$ gives $|\e^{\pm2\mathrm ikG(u\pm\mathrm iy)}|\le L^{-\varkappa ky}$ on the end segments, $0\le y\le y_0$. On a horizontal line use the sharper bound
\[
 |\e^{2\mathrm iG(u+\mathrm iy_0)}|=\e^{-2y_0\ell_\Sigma}
 \left|\frac{\Gamma(\frac12+y_0-\mathrm iu)}{\Gamma(\frac12-y_0+\mathrm iu)}\right|^\varkappa
 \le C L^{-2\varkappa y_0}(1+|u|)^{2\varkappa y_0}.
\]
The ratio bound follows by integrating $\operatorname{Re}\psi$ between the two real parts; the lower line is its conjugate. The right side is uniformly $o(1)$ on $|u|\le X$ because $c_*<1/2$, so summing the powers with $1/k$ costs at most twice this bound. The exponential weight makes the horizontal integral $O(L^{-2\varkappa y_0})$, and integrating $L^{-\varkappa ky}$ over $y\in[0,y_0]$ makes the two end segments cost $O(\e^{-\kappa_{\rm d} X}/(k\log L))$ before the Fourier factor $1/(\pi k)$, which sums over $k$. This proves (i).

For (ii), in \eqref{eq:phasecount} replace $\dd\tau$ by $\dd\tau_0$ using integration by parts, at cost
$O(L^{-b}\|\varphi'\|_1)$ plus exponentially small boundary terms. Use (i) with $\varphi'$ to bound the second integral by $O(L^{-b_1})$.
Cauchy's estimate gives the required decay on a slightly smaller strip with $b_1<2\varkappa\min(\delta',\frac12)$.
Extending the first integral to $\mathbb R$ proves (ii).

For (iii) put $w(s)=-\frac{\dd}{\dd s}\nu(2\pi s)=\pi/(2\cosh^2\pi s)$. It is even, has integral one and meets the hypotheses in (i)
on every closed strip of height less than $\frac12$. If $N(s)=\lfloor\tau(s)\rfloor+k_0$ counts the levels at most $s$, then
$\sum_r\nu(2\pi x_r)=\int_{-X}^Xw(s)N(s)\dd s+O(n\e^{-2\pi X})$.
The strict negative count is $N(0^-)=\lceil t_0\rceil-1+k_0$. Using (i) and the oddness of $G(s)-G(0)$ gives
$\int w\tau=t_0+O(L^{-b})$ and $\int w\{\tau\}=\frac12+O(L^{-b_1})$. Hence
$S=t_0-\lceil t_0\rceil+\frac12+O(L^{-b_1})$, which includes a level at zero and proves both claims.
\end{proof}

\begin{proposition}[Offset of a calibrated phase lattice]\label{prop:offsetcore}
In the setting of Lemma~\ref{lem:latticesum} put $\Theta_{\rm mod}(s)=s\ell_\Sigma-\varkappa\arg\Gamma(\frac12+\mathrm is)$ and $\mathcal N(e)=\Theta_{\rm mod}(e/2\pi)/\pi$. Let $\mathfrak t\in\mathbb R$ and suppose
\[
 \mathfrak t=\sum_{r=1}^n\lambda_r+k_0+\sum_s\mu_s,\qquad|\lambda_r-\nu(2\pi x_r)|\le\varepsilon_\lambda,\qquad k_0\in\mathbb Z,\quad\mu_s\in[0,1],\quad\sum_s\mu_s(1-\mu_s)\le\varepsilon_\mu
\]
(a finite sum over $s$). In the application to $\Tr C$, $k_0$ counts exact
unit occupations, and the last sum accounts for the remaining
occupations outside the window. With $b_1$ of Lemma~\ref{lem:latticesum} and
$\varepsilon_{\mathfrak t}=L^{-b_1}+\varkappa X(\log L)\varepsilon_\lambda+\varepsilon_\mu$,
\begin{enumerate}
\item[(i)] with $t_0=\Theta(0)/\pi$, $r_0=\#\{r:x_r<0\}$ and $K_+=\#\{s:\mu_s>\frac12\}$: $\mathfrak t=k_0+K_++r_0+t_0-\lceil t_0\rceil+\frac12+O(\varepsilon_{\mathfrak t})$ (including a level at zero), and in all
cases $\operatorname{dist}\bigl(t_0-\mathfrak t-\frac12,\mathbb Z\bigr)\le C\varepsilon_{\mathfrak t}$;
\item[(ii)] if $|e-2\pi x_r|\le\varepsilon_e$ for some $r$, then $\operatorname{dist}\bigl(\mathcal N(e)+\mathfrak t+\frac12,\mathbb Z\bigr)\le C(\varepsilon_{\mathfrak t}+L^{-b}+\varkappa\varepsilon_e\log L)$.
\end{enumerate}
\end{proposition}
\begin{proof}
With $S$ of Lemma~\ref{lem:latticesum}(iii), $\mathfrak t-S=\sum_r[\lambda_r-\nu(2\pi x_r)]+r_0+k_0+\sum_s\mu_s$. By Lemma~\ref{lem:latticesum}(o), $n\le C\varkappa X\log L$, and
$|\mu-\Id_{\mu>1/2}|\le2\mu(1-\mu)$ on $[0,1]$, so $\mathfrak t-S=k_0+K_++r_0+O(n\varepsilon_\lambda+2\varepsilon_\mu)$. Adding Lemma~\ref{lem:latticesum}(iii) gives (i). For (ii), $\Theta(x_r)\in\pi\mathbb Z$ and
$|\Theta-G|\le L^{-b}$ give $\mathcal N(2\pi x_r)=[\Theta(x_r)-\Theta(0)]/\pi+O(L^{-b})\in-\Theta(0)/\pi+\mathbb Z+O(L^{-b})$.
For $\varepsilon_e\le1$, integrate $|\mathcal N'|\le C\varkappa\log L$
between $2\pi x_r$ and $e$, then use (i). For $\varepsilon_e>1$, the distance
to the nearest integer is at most $1/2$, which is within the stated bound.
\end{proof}

\begin{lemma}[Variance integral, VI]\label{lem:VI}
For $w(\xi)=f(\xi)(1-f(\xi))=[4\cosh^2(\pi\xi/2)]^{-1}$,
\begin{equation}
 \int_\mathbb Rw\dd\xi=\frac1\pi,\qquad
 \int_\mathbb R w(\xi)\operatorname{Re}\psi(\tfrac12+\tfrac{i\xi}2)\dd\xi
 =-\frac{1+\gamma_E}\pi.                              \label{eq:VI}
\end{equation}
\end{lemma}
\begin{proof}
Since $f'=\pi f(1-f)=\pi w$, $\int w\dd\xi=[f/\pi]_{-\infty}^\infty=1/\pi$. For the second integral divide \eqref{eq:BGderiv} and
\eqref{eq:BGpsi}, from the proof of Theorem~\ref{thm:BG} below (which does not use this lemma), by $\theta$ and let $\theta\to0$. As
$(\cosh\pi\xi+1)^{-1}=2w(\xi)$ and the integrand of \eqref{eq:BGderiv} is dominated by $C\log(2+|\xi|)/\cosh\pi\xi$ for $|\theta|\le\pi/2$, this gives
$\frac1{2\pi}\int w(\xi)\operatorname{Re}\psi(\frac12+\frac{i\xi}2)\dd\xi=\frac{2\psi(1)-2}{4\pi^2}=-\frac{1+\gamma_E}{2\pi^2}$, since $\psi(1)=-\gamma_E$.
\end{proof}

\begin{lemma}[Variance over a calibrated phase lattice]\label{lem:varcore}
In the setting of Lemma~\ref{lem:latticesum} let $\lambda_1,\dots,\lambda_n\in[0,1]$ with $|\lambda_r-\nu(2\pi x_r)|\le\varepsilon_\lambda$. Then, with $b_1$ of
that lemma,
\begin{enumerate}
\item[(i)] $\displaystyle\sum_r\lambda_r(1-\lambda_r)=\frac{\ell_\Sigma+\varkappa(1+\gamma_E)}{2\pi^2}+O(L^{-b_1}+\varkappa X\log L\,\varepsilon_\lambda)$;
\item[(ii)] $\displaystyle\sum_{|x_r|\ge y_0}\lambda_r(1-\lambda_r)\le C\varkappa(\e^{-2\pi y_0}\log L+X\log L\,\varepsilon_\lambda)$ for every $y_0\ge0$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:latticesum}(o) and since $t(1-t)$ is $1$-Lipschitz,
replacing $\lambda_r$ by $\nu(2\pi x_r)$ costs $O(\varkappa X\log L\,\varepsilon_\lambda)$. The weight $h(s)=\nu(2\pi s)(1-\nu(2\pi s))=[4\cosh^2\pi s]^{-1}$ is
analytic with $|h(s)|\le C_y\e^{-2\pi|\operatorname{Re}s|}$ on every closed strip $|\operatorname{Im}s|\le y<\frac12$. Choose $y>b_1/(2\varkappa)$ for the application of Lemma~\ref{lem:latticesum}. On the real axis $h(s)\le\e^{-2\pi|s|}$, so summation over unit intervals gives (ii).
By Lemma~\ref{lem:latticesum}(ii), $\sum_rh(x_r)=\frac1\pi\int_\mathbb Rh\,G'\dd s+O(L^{-b_1})$ with $G'(s)=\ell_\Sigma-\varkappa\operatorname{Re}\psi(\frac12+\mathrm is)$,
and Lemma~\ref{lem:VI} with $\xi=2s$ gives $\int h=\frac1{2\pi}$ and $\int h(s)\operatorname{Re}\psi(\frac12+\mathrm is)\dd s=-\frac{1+\gamma_E}{2\pi}$, so the main term is $\frac1\pi[\frac{\ell_\Sigma}{2\pi}+\varkappa\frac{1+\gamma_E}{2\pi}]$. This is (i).
\end{proof}

\subsection{Trace functionals over a calibrated phase lattice}\label{sec:constants}
The constants are proved once, for any cut correlation matrix whose central spectrum is a calibrated phase lattice with a small remainder
(Theorem~\ref{thm:tracecore}); this gives Result~\ref{res:constants}(i)--(iii) for one cut and the Schmidt-gap law \eqref{eq:mainschmidt}
(Corollary~\ref{cor:intoffset}). Write $d=t(1-t)$ and $\nu(e)=(1+\e^e)^{-1}$.

\begin{lemma}[Trace perturbation]\label{lem:traceperturb}
For self-adjoint matrices $A,B$ with spectra in $I$ and Lipschitz $\phi:I\to\mathbb C$,
$|\Tr\phi(A)-\Tr\phi(B)|\le\operatorname{Lip}(\phi)\|A-B\|_1$.
\end{lemma}
\begin{proof}
Pair the ordered eigenvalues and use Lidskii's trace-norm bound
$\sum_j|\lambda_j(A)-\lambda_j(B)|\le\|A-B\|_1$.
\end{proof}
For the binary entropy and positive contractions of rank at most $m$, put $\delta=\|A-B\|_1\le m/2$. Then
\begin{equation}\label{eq:entropycont}
 |\Tr H_1(A)-\Tr H_1(B)|\le mH_1(\delta/m)\le\delta[1+\log(m/\delta)].
\end{equation}
Indeed, concavity and $H_1(0)=H_1(1)=0$ give $|H_1(t)-H_1(s)|\le H_1(|t-s|)$. Pad the ordered eigenvalue lists with zeros to length $m$ and apply Jensen's inequality. The sum of the differences is at most $\delta$ by the trace-norm eigenvalue bound, and $H_1$ increases on $[0,1/2]$.

\begin{definition}[Admissible weights]\label{def:admissible}
Let $\sigma\in(0,1]$ and $\delta,\kappa_{\rm d}>0$. A function $h:[0,1]\to\mathbb C$ is \emph{$(\sigma,\delta,\kappa_{\rm d})$-admissible with constant
$C_h$} if it is continuous, continuously differentiable on $(0,1)$, and
\begin{enumerate}
\item[(a)] $|h(t)|\le C_hd^\sigma(1+|\log d|)$ and $|h'(t)|\le C_hd^{\sigma-1}(1+|\log d|)$ for $0<t<1$;
\item[(b)] $s\mapsto h(\nu(2\pi s))$ extends analytically to $|\operatorname{Im}s|\le\delta$, with $|h(\nu(2\pi s))|\le C_h\e^{-\kappa_{\rm d}|\operatorname{Re}s|}$ there.
\end{enumerate}
\end{definition}
Condition (a) follows from a decay bound in the logit: if $h$ is continuous and $g(s)=h(\nu(2\pi s))$ is analytic in $|\operatorname{Im}s|\le\delta$ with
$|g(s)|\le C(1+|\operatorname{Re}s|)\e^{-2\pi\sigma|\operatorname{Re}s|}$, then $h$ is $(\sigma,\delta,\pi\sigma)$-admissible, with a constant depending on $C,\sigma,\delta$. Indeed for $t=\nu(2\pi s)$,
$d\in[\frac14\e^{-2\pi|s|},\e^{-2\pi|s|}]$, $h'(t)=-g'(s)/(2\pi d)$, and $g'$ obeys the same bound on the real axis (Cauchy's estimate).

\begin{theorem}[Trace functionals over a calibrated phase lattice]\label{thm:tracecore}\classP
Assume the setting of Lemma~\ref{lem:latticesum}. Let $C$ be a self-adjoint matrix with $0\le C\le1$, let $u_1,\dots,u_n$ be orthonormal
vectors, $\Pi$ the projection onto their span, $\Pi'=1-\Pi$, $\lambda_r=\langle u_r,Cu_r\rangle$, $D=\sum_r\lambda_ru_ru_r^*$ and
$C'=\Pi'C\Pi'$. Suppose that, for some $a>0$, $\sigma\in(0,1]$ and $M\ge1$,
\begin{align}
 &\max_r|\lambda_r-\nu(2\pi x_r)|+\|C-D-C'\|+\|C'(1-C')\|\le L^{-a},          \tag{TC$_{\rm op}$}\label{eq:TCop}\\
 &\Tr[C(1-C)]^{\sigma/2}\le M\log L.                                            \tag{FM$_\sigma$}\label{eq:FMalpha}
\end{align}
The trace-norm condition
\begin{equation*}
 X\max_r|\lambda_r-\nu(2\pi x_r)|+\|C-D-C'\|_1+\|C'(1-C')\|\le L^{-a}
 \tag{TC}\label{eq:TC}
\end{equation*}
implies \eqref{eq:TCop}. Then for every $(\sigma,\delta,\kappa_{\rm d})$-admissible $h$,
\begin{equation}
 \Tr h(C)=\frac1\pi\int_\mathbb Rh(\nu(2\pi s))\Bigl[\ell_\Sigma-\varkappa\operatorname{Re}\psi(\tfrac12+\mathrm is)\Bigr]\dd s+O(L^{-b_h}),\qquad
 b_h=\min\Bigl(\frac{\sigma a}3,b_1\Bigr),                                    \label{eq:tracecore}
\end{equation}
with $b_1$ of Lemma~\ref{lem:latticesum}. If instead $\Tr[C(1-C)]^p\le M_p\log L$ for some $0<p<\sigma$, every $b_h<\min((\sigma-p)a,b_1)$ is allowed; in particular, with such bounds for all fixed $p>0$, every $b_h<\min(\sigma a,b_1)$ is allowed. The main term is $\sum_{i=1}^\varkappa T_h(\ell_i)$ with $T_h$ of \eqref{eq:mkweight} (for $\varkappa=1$, $T_h(\log(LF))$). The implied constant depends on $C_h$, $M$, $\sigma$, $a$ and the constants of that lemma (including $\varkappa$), and for the improved exponent also on $p,M_p$ and the chosen exponent.
\end{theorem}
\begin{proof}
\emph{Pairing the spectra.} Replace $D$ by $D_\nu=\sum_r\nu(2\pi x_r)u_ru_r^*$. Under \eqref{eq:TC}, Lemma~\ref{lem:latticesum}(o) gives the trace-norm estimate
\begin{equation}\label{eq:calibratedblock}
 \|C-(D_\nu+C')\|_1=O(L^{-a}\log L).
\end{equation}
For \eqref{eq:TCop}, round each eigenvalue of $C'$ to its nearest endpoint, at a cost of at most $2\|C'(1-C')\|$ per eigenvalue. The model list $(p_j)_j$ consists of the occupations $\nu(2\pi x_r)$ with these endpoints added. Sort both spectra. Weyl's inequality gives $|\lambda_j(C)-p_j|\le\rho=3L^{-a}$ for each pair.

There are $O((\log L)^2)$ model occupations with $d(p_j)>2\rho$, since they lie in a logit range of width $O(\log L)$ with $O(\log L)$ levels per unit interval. On the remaining pairs, $d(\lambda_j(C))\le3\rho$ and both occupations are near the same endpoint. Their difference is bounded by $2(d(\lambda_j(C))+d(p_j))$. Using $d\le(3\rho)^{1-p}d^p$ there, the available moment bound of order $p$ (at least $p=\sigma/2$) and $\sum_jd(p_j)^p=O_p(\log L)$ give
\begin{equation}\label{eq:roundedblock}
 \epsilon_{\rm pair}:=\sum_j|\lambda_j(C)-p_j|
 \le C_p(\rho\log^2 L+\rho^{1-p}\log L).
\end{equation}
Under \eqref{eq:TC} and $\Tr C'(1-C')\le\varepsilon_\mu$, \eqref{eq:calibratedblock} and the trace-norm eigenvalue bound give $\epsilon_{\rm pair}=O(L^{-a}\log L+\varepsilon_\mu)$.

\emph{Offset.} Write $\Theta(x_r)/\pi=m_0+r$, $t_0=\Theta(0)/\pi$ and let $K_+$ be the number of rounded ones. The number of strictly negative $x_r$ is $\lceil t_0\rceil-1-m_0$. Adding this count and $K_+$ to the offset sum of Lemma~\ref{lem:latticesum}(iii) gives
\begin{equation}\label{eq:pairedoffset}
 \Tr C=K_++t_0-m_0-\tfrac12+O(L^{-b_1}+\epsilon_{\rm pair}),
\end{equation}
including the case of a level at zero.

\emph{Weighted trace.} For the pairs with $d(p_j)>2\rho$, the derivative bound in Definition~\ref{def:admissible} gives a total error for $h$ of $O(\rho^\sigma(1+|\log\rho|)\log^2 L)$. On the remaining pairs $|h(t)|\le C_{\sigma,p}\rho^{\sigma-p}(1+|\log\rho|)d(t)^p$ for either occupation. Their total contribution is $O(\rho^{\sigma-p}(1+|\log\rho|)\log L)$. Take $p=\sigma/2$, or any available $p<\sigma$, and apply Lemma~\ref{lem:latticesum}(ii) to the model sum.
\end{proof}
The two applications below have $\varkappa=1$ and $\ell_1=\log(LF)$.
Case (G) is the global lattice class (Proposition~\ref{prop:instances}), and case (H) is the harmonic trap (Theorem~\ref{thm:hermite}).
The proofs of Proposition~\ref{prop:instances} and Theorem~\ref{thm:hermite} use none of the results from Theorem~\ref{thm:integral} on, so these
forward references are not circular.

\subsection{Transition moments}
Hypothesis \eqref{eq:FMalpha} of Theorem~\ref{thm:tracecore} is a bound on fractional transition moments. We first record the finite identities of a
Slater determinant. Let $W$ (the block) and $P$ (the Fermi sea) be orthogonal projections on a finite-dimensional space and $C=WPW|_{\operatorname{Ran}W}$,
with eigenvalues $\lambda_j\in[0,1]$. The observables of Sec.~\ref{sec:hierarchy} are
\begin{align}
 \chi_L(\theta)&=\det[1+(\e^{i\theta}-1)C],&
 N_{\rm eff}&=\Tr C,\label{eq:observables}\\
 V_L&=\Tr C(1-C),&
 e_j&=\log\frac{1-\lambda_j}{\lambda_j},\notag\\
 S_L^{(n)}&=\Tr H_n(C),&
 H_n(t)&=\frac{\log[t^n+(1-t)^n]}{1-n}\quad(n\ne1),\notag
\end{align}
where $H_1(t)=-t\log t-(1-t)\log(1-t)$. Exact zero and unit occupations
have infinite logits and contribute zero entropy and variance.

\begin{proposition}[Finite projector dictionary]\label{prop:finite}
The nonzero spectra of $WPW$ and $PWP$ agree, and the strictly intermediate eigenvalues of $C$ and of $K=(1-W)(1-P)(1-W)$ agree. With $A=(1-W)PW$,
\begin{equation}
 A^*A=C(1-C),\qquad V_L=\norm{A}_2^2
 =\tfrac12\norm{[P,W]}_2^2.                          \label{eq:varianceexact}
\end{equation}
If $P$ is the Fermi projection of a Slater determinant and $W$ the projection on the block $A$, then for every real $n>0$
\begin{equation}
 Z_{n,L}(\theta):=\Tr(\rho_A^n\e^{i\theta N_A})
 =\det[(1-C)^n+\e^{i\theta}C^n].          \label{eq:replica}
\end{equation}
\end{proposition}
\begin{proof}
Put $C=WPW$ and $K=(1-W)(1-P)(1-W)$ as operators on the whole space, so that their nonzero parts live on $\operatorname{Ran}W$ and $\operatorname{Ran}(1-W)$, and
$A=(1-W)PW$, $B=WP(1-W)$ ($B=A^*$ for orthogonal projections). Using only $W^2=W$, $P^2=P$, $(1-W)W=0$ and $(1-P)P=0$,
\begin{equation}
 KA=AC,\qquad CB=BK,\qquad BA=C-C^2,\qquad A^2=0.                                         \label{eq:finitealg}
\end{equation}
These identities follow by expansion using the two projection identities. For $0<\lambda<1$, $A$ sends a $C$-eigenvector of eigenvalue $\lambda$ to a nonzero $K$-eigenvector since $BAu=\lambda(1-\lambda)u$; the reverse map follows by interchanging $(W,P)$ with $(1-W,1-P)$. Thus multiplicities agree. The nonzero spectra of $WPW=(WP)(PW)$ and $PWP=(PW)(WP)$ are the same squared singular values. Since $[P,W]=A-A^*$ and $A^2=0$, $\|[P,W]\|_2^2=2\Tr A^*A$, giving \eqref{eq:varianceexact}.
Finally $\rho_A$ is the Gaussian state \eqref{eq:mainrho}: in the eigenmodes $f_j$ of $C$ it is the product of the
one-mode states with occupations $\lambda_j$, and $N_A=\sum_jf_j^\dagger f_j$, so $\Tr(\rho_A^n\e^{i\theta N_A})=\prod_j[(1-\lambda_j)^n+\e^{i\theta}\lambda_j^n]$, which is
\eqref{eq:replica} (the eigenvalues $0$ and $1$ give the factors $1$ and $\e^{i\theta}$).
\end{proof}

\begin{lemma}[Low-rank displacement]\label{lem:displacement}
Let $X_{\rm in}$, $X_{\rm out}$ be self-adjoint matrices with spectra in $[a,b]$ and $[c,d]$, $b<c$, of cross-ratio
$\gamma=(c-a)(d-b)/[(c-b)(d-a)]$, and let $\|A\|\le\frac12$ and $\operatorname{rank}(X_{\rm out}A-AX_{\rm in})\le r$. Then for every $p>0$
\begin{equation}
 \sum_js_j(A)^{2p}\le r\,2^{2p}\left(1+\frac{\log(16\gamma)}{2p\pi^2}\right).
                                                               \label{eq:displacement}
\end{equation}
\end{lemma}
\begin{proof}
If $r=0$, the separated spectra imply $A=0$. Otherwise, by Beckermann--Townsend~\cite[Theorem~2.1]{BT}, applied to $A$ or to $A^*$
according to the shape (in the eigenbases of $X_{\rm in}$, $X_{\rm out}$ the coefficient matrices are real diagonal),
$s_{j+rk}(A)\le Z_k\,s_j(A)$, $Z_k$ the Zolotarev number of the two intervals
(if one side is one-dimensional, $A$ has a single singular value and
there is nothing to prove). Möbius invariance, \cite[Corollary~3.2]{BT} and Gauss'
transformation give $Z_k\le4\exp[-\pi^2k/\Lambda]$, $\Lambda=\log(16\gamma)$, as in the proof of \cite[Corollary~4.2]{BT}.
Hence $s_{rk+i}(A)\le2\e^{-\pi^2k/\Lambda}$ for $1\le i\le r$, and
\begin{equation}
 \sum_js_j(A)^{2p}
 \le r\sum_{k\ge0}\bigl(2\e^{-\pi^2k/\Lambda}\bigr)^{2p}
 =r\,2^{2p}\sum_{k\ge0}\e^{-2p\pi^2k/\Lambda},
\end{equation}
and $\sum_{k\ge0}\e^{-ck}\le1+c^{-1}$.
\end{proof}

The next proposition uses only the rank of the cross-commutator.
\begin{proposition}[Transition moments from low-rank displacement]\label{prop:FMjacobi}
Let $Y$ be self-adjoint with eigenvalues $\lambda_1\le\cdots\le\lambda_N$, $1\le R<N$, $\lambda_R<\lambda_{R+1}$, $P$ its spectral projection onto the first $R$ eigenvectors, and $W$ any orthogonal projection. Set $C=WPW|_{\operatorname{Ran}W}$, $r=\operatorname{rank}((1-P)[Y,W]P)$ and
\[
 \gamma=\frac{(\lambda_{R+1}-\lambda_1)(\lambda_N-\lambda_R)}{(\lambda_{R+1}-\lambda_R)(\lambda_N-\lambda_1)}
 \le\gamma_F=\frac{\lambda_N-\lambda_1}{\lambda_{R+1}-\lambda_R}.
\]
Then $\Tr[C(1-C)]^p\le r\,2^{2p}(1+\log(16\gamma)/(2p\pi^2))$ for every $p>0$.
In particular, for a tridiagonal $Y$ (also periodic) and $W$ the projection onto a set of sites with $b$ boundary links,
\begin{equation}
 \Tr[C(1-C)]^p\le b\,2^{1+2p}\left(1+\frac{\log(16\gamma)}{2p\pi^2}\right)\le b\,2^{1+2p}\left(1+\frac{\log(16\gamma_F)}{2p\pi^2}\right).
 \label{eq:FMjacobi}
\end{equation}
\end{proposition}
\begin{proof}
For $B=(1-P)WP$, Proposition~\ref{prop:finite} gives $\Tr[C(1-C)]^p=\sum_js_j(B)^{2p}$, and $\|B\|=\|(1-P)(W-\frac12)P\|\le\frac12$.
Since $Y$ commutes with $P$, $YB-BY=(1-P)[Y,W]P$, of rank $r$. Lemma~\ref{lem:displacement} applies with the spectral intervals $[\lambda_1,\lambda_R]$ and $[\lambda_{R+1},\lambda_N]$ (enlarge a degenerate interval and take the limit). For a coordinate cut of a nearest-neighbour chain, $[Y,W]$ is a sum of $b$ rank-two link terms, so $r\le2b$.
\end{proof}
Proposition~\ref{prop:FMjacobi} gives $O_p(\log L)$ for a bounded number of boundary links and $\gamma_F\le L^C$; for the global class $\gamma_F\le CL$ (Lemma~\ref{lem:tttrace}).

\subsection{Counting statistics: integral and Barnes forms}
For $|\theta|<\pi$, all logarithms below are continued from $\theta=0$.
Put
\begin{equation}
 g_\theta(t)=\log[1+(\e^{i\theta}-1)t]-i\theta t,
 \qquad
 \mathcal B(\theta)=-\frac1{2\pi}\int_\mathbb R
 g_\theta(f(\xi))\operatorname{Re}\psi(\tfrac12+\tfrac{i\xi}2)\dd\xi.
                                                               \label{eq:Btheta}
\end{equation}

\begin{theorem}[Integral counting formula]\label{thm:integral}
Let $C_L$ be as in case (G) or (H) (Proposition~\ref{prop:instances}, Theorem~\ref{thm:hermite}), with the $F$ of that case, $N_{\rm eff}=\Tr C_L$ and
$\chi_L(\theta)=\det[1+(\e^{i\theta}-1)C_L]$. For every $\eta>0$ there is $b_\eta>0$ such that, uniformly for $|\theta|\le\pi-\eta$,
\begin{equation}
 \log\chi_L(\theta)=i\theta N_{\rm eff}
 -\frac{\theta^2}{4\pi^2}\log(LF)+\mathcal B(\theta)+O(L^{-b_\eta}).
                                                               \label{eq:integralFCS}
\end{equation}
For real $n>0$ put $Z_{n,L}(\theta)=\det[(1-C_L)^n+\e^{i\theta}C_L^n]$, which is $\Tr(\rho_A^n\e^{i\theta N_A})$ for the Gaussian
reduced state $\rho_A$ of any Slater determinant (Proposition~\ref{prop:finite}),
\begin{equation}
 k_{n,\theta}(t)=\log[(1-t)^n+\e^{i\theta}t^n]-i\theta t,\qquad
 \mathcal B_n(\theta)=-\frac1{2\pi}\int_\mathbb Rk_{n,\theta}(f(\xi))\operatorname{Re}\psi(\tfrac12+\tfrac{i\xi}2)\dd\xi,
                                                               \label{eq:Bn}
\end{equation}
so that $\mathcal B_1=\mathcal B$. Then, uniformly for $|\theta|\le\pi-\eta$, for some $b_{n,\eta}>0$,
\begin{equation}
 \log Z_{n,L}(\theta)=i\theta N_{\rm eff}
 -\left[\frac{n-n^{-1}}{12}+\frac{\theta^2}{4\pi^2n}\right]\log(LF)
 +\mathcal B_n(\theta)+O(L^{-b_{n,\eta}}).                           \label{eq:integralreplica}
\end{equation}
For an integer $n\ge1$, with $\mathcal J_n=\{-(n-1)/2,\ldots,(n-1)/2\}$ in unit steps and $\theta_m=(\theta+2\pi m)/n$,
$\mathcal B_n(\theta)=\sum_{m\in\mathcal J_n}\mathcal B(\theta_m)$.
\end{theorem}
\begin{proof}
\emph{The weight.} For $|\theta|<\pi$ and $t\in[0,1]$ the number $(1-t)^n+\e^{i\theta}t^n$ is real only at $\theta=0$ or $t=0$, where it
is positive, so $k_{n,\theta}$ is the principal logarithm, continuous on $[0,1]$, and $\log Z_{n,L}(\theta)=i\theta N_{\rm eff}+\Tr k_{n,\theta}(C_L)$. In the logit $x=\log[(1-t)/t]$, $(1-t)^n+\e^{i\theta}t^n=(1+\e^x)^{-n}(\e^{nx}+\e^{i\theta})$, so
\[
 k_{n,\theta}(\nu(2\pi s))=\log(\e^{2\pi ns}+\e^{i\theta})-n\log(1+\e^{2\pi s})-\frac{i\theta}{1+\e^{2\pi s}},
\]
continued from the real axis. It is analytic where $\e^{2\pi ns}\ne-\e^{i\theta}$ and $\e^{2\pi s}\ne-1$, hence on
$|\operatorname{Im}s|\le\delta_{n,\eta}:=\min(\frac14,\frac\eta{4\pi n})$, and there it is $O(\e^{-2\pi n_1|\operatorname{Re}s|})$, $n_1:=\min(n,1)$: for
$\operatorname{Re}s\to+\infty$ it equals $\log(1+\e^{i\theta-2\pi ns})-n\log(1+\e^{-2\pi s})-i\theta(1+\e^{2\pi s})^{-1}$, and symmetrically; for bounded $\operatorname{Re}s$ it is continuous on a compact set of $(s,\theta)$.
So $k_{n,\theta}$ is $(n_1,\delta_{n,\eta},\pi n_1)$-admissible, uniformly in $|\theta|\le\pi-\eta$, by the remark after Definition~\ref{def:admissible}.

\emph{The model integral.} We show
\begin{equation}
 \int_\mathbb Rk_{n,\theta}(\nu(x))\dd x=\frac{\pi^2}6\Bigl(\frac1n-n\Bigr)-\frac{\theta^2}{2n}\qquad(|\theta|<\pi).
                                                               \label{eq:kintegral}
\end{equation}
At $\theta=0$, $k_{n,0}=(1-n)H_n$, and for $n\ne1$, $(1-n)H_n(\nu(x))=\log(1+\e^{-n|x|})-n\log(1+\e^{-|x|})$; with
$\int_0^\infty\log(1+\e^{-cx})\dd x=\pi^2/(12c)$ this is $\frac{\pi^2}6(\frac1n-n)$ (and $0$ at $n=1$). Next, $\partial_\theta k_{n,\theta}(\nu(x))|_{\theta=0}=i[(1+\e^{nx})^{-1}-(1+\e^x)^{-1}]$ is odd in $x$, and
$\partial_\theta^2k_{n,\theta}(\nu(x))=-\e^{i\theta}\e^{nx}(\e^{nx}+\e^{i\theta})^{-2}$, whose integral is
$-\frac{\e^{i\theta}}n\int_0^\infty(y+\e^{i\theta})^{-2}\dd y=-\frac1n$. These derivatives are $O(\e^{-n_1|x|})$ uniformly on
$|\theta|\le\pi-\eta$, so differentiation under the integral is justified, which proves \eqref{eq:kintegral}.

\emph{Conclusion.} By Proposition~\ref{prop:instances} or Theorem~\ref{thm:hermite}, and Theorem~\ref{thm:tracecore},
$\Tr k_{n,\theta}(C_L)=\frac1\pi\int k_{n,\theta}(\nu(2\pi s))[\log(LF)-\operatorname{Re}\psi(\frac12+\mathrm is)]\dd s+O(L^{-b_{n,\eta}})$.
By \eqref{eq:kintegral} with $x=2\pi s$ the first part is $-[(n-n^{-1})/12+\theta^2/(4\pi^2n)]\log(LF)$. In the second put $s=-\xi/2$, so
that $\nu(2\pi s)=f(\xi)$; since $\operatorname{Re}\psi$ is even it is $\mathcal B_n(\theta)$. For $n=1$, $k_{1,\theta}=g_\theta$ and this is
\eqref{eq:integralFCS}. For integer $n$ the elementary factorization
\begin{equation}
 (1-t)^n+\e^{i\theta}t^n
 =\prod_{m\in\mathcal J_n}[1+(\e^{i\theta_m}-1)t]
                                                               \label{eq:factorreplica}
\end{equation}
holds for both even and odd $n$. Both sides of $\log[(1-t)^n+\e^{i\theta}t^n]=\sum_m\log[1+(\e^{i\theta_m}-1)t]$ are continuous on $[0,1]$
and vanish at $t=0$, and $\sum_m\theta_m=\theta$, so $k_{n,\theta}=\sum_mg_{\theta_m}$ and $\mathcal B_n(\theta)=\sum_m\mathcal B(\theta_m)$.
\end{proof}

\begin{theorem}[Barnes/Gamma identity, BG]\label{thm:BG}
Let $G$ denote Barnes' function, normalized by $G(1)=1$ and
$G(z+1)=\Gamma(z)G(z)$. For real $|\theta|<\pi$ and $u=\theta/(2\pi)$,
\renewcommand{\theHequation}{BG}%
\begin{equation}
 \mathcal B(\theta)=-\frac1{2\pi}\int_\mathbb R g_\theta(f(\xi))
 \operatorname{Re}\psi(\tfrac12+\tfrac{i\xi}2)\dd\xi
 =\log[G(1+u)G(1-u)].                                \tag{BG}\label{eq:BG}
\end{equation}
\end{theorem}
\begin{proof}
\emph{Reduction to a real even integrand.} For $t\in[0,1]$ the point $1+(\e^{i\theta}-1)t$ lies on the chord from $1$ to $\e^{i\theta}$, which
avoids $(-\infty,0]$, so the continuation from $\theta=0$ is the principal logarithm. Now $1+(\e^{i\theta}-1)(1-t)=\e^{i\theta}w$ with
$w=1+(\e^{-i\theta}-1)t$; the arguments of $w$ and $\e^{i\theta}w$ lie in $[-\theta,0]$ and $[0,\theta]$, so $\log(\e^{i\theta}w)=i\theta+\log w$ and
$g_\theta(1-t)=g_{-\theta}(t)=\overline{g_\theta(t)}$. Since $f(-\xi)=1-f(\xi)$, $\operatorname{Im}g_\theta(f(\xi))$ is odd and $\operatorname{Re}g_\theta(f(\xi))$
even in $\xi$, while $\operatorname{Re}\psi(\frac12+\frac{i\xi}2)$ is even, so only the real part contributes. From
$|1+(\e^{i\theta}-1)t|^2=1-2(1-\cos\theta)t(1-t)$, $f(1-f)=[4\cosh^2(\pi\xi/2)]^{-1}$ and $2\cosh^2(\pi\xi/2)=1+\cosh\pi\xi$,
\begin{equation}
 \mathcal B(\theta)=-\frac1{4\pi}\int_\mathbb R
 \log\frac{\cosh\pi\xi+\cos\theta}{\cosh\pi\xi+1}\,
 \operatorname{Re}\psi(\tfrac12+\tfrac{i\xi}2)\dd\xi,   \label{eq:BGreal}
\end{equation}
which is even in $\theta$ and vanishes at $\theta=0$.

\emph{Derivative.} Fix $\eta\in(0,\pi)$ and $|\theta|\le\pi-\eta$. Distinguishing $\cosh\pi\xi\le2$ and $>2$ gives
$\cosh\pi\xi+\cos\theta\ge\tfrac14(1-\cos\eta)\cosh\pi\xi$. Since $\operatorname{Re}\psi(\frac12+\frac{i\xi}2)=O(\log(2+|\xi|))$
\cite[5.11.2]{DLMF}, the $\theta$-derivative of the integrand of \eqref{eq:BGreal} is dominated by an integrable function, and
\begin{equation}
 \mathcal B'(\theta)=\frac{\sin\theta}{4\pi}\int_\mathbb R
 \frac{\operatorname{Re}\psi(\frac12+\frac{i\xi}2)}
 {\cosh\pi\xi+\cos\theta}\dd\xi.                      \label{eq:BGderiv}
\end{equation}

\emph{Contour shift.} In \eqref{eq:BGderiv} the real part may be dropped: $(\cosh\pi\xi+\cos\theta)^{-1}$ is even in $\xi$ and $\operatorname{Im}\psi(\frac12+\frac{i\xi}2)$ is odd. Let $Q=(\log G)'$. Termwise differentiation of the Weierstrass product \cite[5.17.3]{DLMF}
$G(1+z)=(2\pi)^{z/2}\e^{-\frac12z(z+1)-\frac12\gamma_Ez^2}\prod_{k\ge1}(1+\frac zk)^k\e^{-z+z^2/(2k)}$
(locally uniformly convergent for $|z|<1$, logarithmic terms $O(|z|^3/k^2)$), with $\psi(1+z)+\gamma_E=\sum_{k\ge1}z/[k(k+z)]$ \cite[5.7.6]{DLMF}, gives
$Q(1+z)=\frac12\log2\pi-\frac12-z+z\psi(1+z)$, and by analytic continuation this holds on $\operatorname{Re}z>-1$, where $G(1+z)\ne0$; so $Q$ is holomorphic on $\operatorname{Re}z>0$ with $|Q(z)|\le C(1+|z|)\log(2+|z|)$ on $\frac12\le\operatorname{Re}z\le\frac32$, and $Q(z+1)-Q(z)=\psi(z)$ by $G(z+1)=\Gamma(z)G(z)$.
Let $0<|\theta|<\pi$, $z(\xi)=\frac12+\frac{i\xi}2$, and integrate $Q(z(\xi))/(\cosh\pi\xi+\cos\theta)$ around the rectangle with vertices $\pm X$, $\pm X-2i$. The vertical sides are $O(X\log X\,\e^{-\pi X})$; on the lower side $z(\xi-2i)=z(\xi)+1$ while $\cosh\pi(\xi-2i)=\cosh\pi\xi$, so the two horizontal sides combine into $-\int_\mathbb R\psi(z(\xi))(\cosh\pi\xi+\cos\theta)^{-1}\dd\xi$. Inside, $\cosh\pi\xi+\cos\theta$ has the two simple zeros $\xi_\pm=-i(1\mp2u)$, where $z(\xi_\pm)=1\mp u$ and $\pi\sinh\pi\xi_\pm=\mp i\pi\sin\theta$. By the residue theorem
$\int_\mathbb R\psi(z(\xi))(\cosh\pi\xi+\cos\theta)^{-1}\dd\xi=2[Q(1+u)-Q(1-u)]/\sin\theta$, so \eqref{eq:BGderiv} reads
\begin{equation}
 \mathcal B'(\theta)=\frac{Q(1+u)-Q(1-u)}{2\pi}=\frac{\dd}{\dd\theta}\log[G(1+u)G(1-u)]=\frac u{2\pi}\bigl[\psi(1+u)+\psi(1-u)-2\bigr],     \label{eq:BGpsi}
\end{equation}
the last form by the formula for $Q(1+z)$. Both sides of \eqref{eq:BG} are continuous on $|\theta|<\pi$ and vanish at $\theta=0$, so they agree. (The mechanism: the shift $\xi\mapsto\xi-2i$ leaves the kernel invariant and moves the Meixner--Pollaczek argument $z$ by one, so the digamma phase of the levels integrates to the function whose difference quotient is $\psi$, Barnes' $G$.)
\end{proof}

\begin{theorem}[Barnes products]\label{thm:barnes}
In each of the cases (G), (H) of Theorem~\ref{thm:integral}, with $u=\theta/(2\pi)$, uniformly for $|\theta|\le\pi-\eta$, $\eta>0$, and $b_\eta$ as there,
\begin{equation}
 \log\chi_L(\theta)=i\theta N_{\rm eff}-u^2\log(LF)
 +\log[G(1+u)G(1-u)]+O(L^{-b_\eta}),
\end{equation}
and \eqref{eq:integralreplica} holds for integer $n$ with $\mathcal B_n(\theta)=\sum_{m\in\mathcal J_n}\log[G(1+u_m)G(1-u_m)]$, $u_m=\theta_m/(2\pi)$.
\end{theorem}
\begin{proof}
Substitute Theorem~\ref{thm:BG} in \eqref{eq:integralFCS} and \eqref{eq:integralreplica}; every $\theta_m$ satisfies
$|\theta_m|\le\pi-\eta/n$.
\end{proof}

\subsection{Von Neumann and real R\'enyi indices}
Define the convergent constants
\begin{equation}
 \mathcal E_n=-\frac1{2\pi}\int_\mathbb R
 H_n(f(\xi))\operatorname{Re}\psi(\tfrac12+\tfrac{i\xi}2)\dd\xi,
 \qquad n>0.                                        \label{eq:entropyconstant}
\end{equation}
\begin{theorem}[Entropy constants]\label{thm:entropy}
Let $C_L$ be as in case (G) or (H) (Proposition~\ref{prop:instances}, Theorem~\ref{thm:hermite}), with the $F$ of that case. For the von Neumann entropy and each fixed real $n>0$,
\begin{equation}
 S_L^{(n)}=\frac{1+n^{-1}}{12}\log(LF)+\mathcal E_n+O(L^{-b_n}),
                                                               \label{eq:entropy}
\end{equation}
for some $b_n>0$, where at $n=1$ the coefficient is $1/6$. For integer $n\ge2$,
\begin{equation}
 \mathcal E_n=\frac1{1-n}\sum_{m\in\mathcal J_n}
 \log\Bigl[G\Bigl(1+\frac mn\Bigr)G\Bigl(1-\frac mn\Bigr)\Bigr].
                                                               \label{eq:entropyBarnes}
\end{equation}
\end{theorem}
\begin{proof}
For $n\ne1$, $\Tr\rho_A^n=Z_{n,L}(0)$ and $k_{n,0}=(1-n)H_n$, so $\mathcal B_n(0)=(1-n)\mathcal E_n$ by \eqref{eq:Bn} and \eqref{eq:entropyconstant}. Hence \eqref{eq:integralreplica} at $\theta=0$
(with $\eta=\frac\pi2$), divided by $1-n$, is \eqref{eq:entropy}, since $-(n-n^{-1})/[12(1-n)]=(1+n^{-1})/12$.
For $n=1$, $H_1(\nu(2\pi s))=\frac{\log(1+\e^{2\pi s})}{1+\e^{2\pi s}}+\frac{\log(1+\e^{-2\pi s})}{1+\e^{-2\pi s}}$ is analytic in $|\operatorname{Im}s|\le\frac18$ (there $\operatorname{Re}(1+\e^{\pm2\pi s})\ge1$) and
$O((1+|s|)\e^{-2\pi|\operatorname{Re}s|})$, so $H_1$ is $(1,\frac18,\pi)$-admissible by the remark after Definition~\ref{def:admissible}. For $x>0$, $H_1(\nu(x))=\log(1+\e^{-x})+x/(\e^x+1)$, and $H_1(\nu(-x))=H_1(\nu(x))$, so
$\int_\mathbb RH_1(\nu(x))\dd x=2\bigl(\frac{\pi^2}{12}+\frac{\pi^2}{12}\bigr)=\frac{\pi^2}3$. Theorem~\ref{thm:tracecore}, in case (G) or (H), then gives \eqref{eq:entropy} at $n=1$:
$\Tr H_1(C_L)=\frac1\pi\int H_1(\nu(2\pi s))[\log(LF)-\operatorname{Re}\psi(\frac12+\mathrm is)]\dd s+O(L^{-b_n})=\frac16\log(LF)+\mathcal E_1+O(L^{-b_n})$, with $s=-\xi/2$ as in the proof of Theorem~\ref{thm:integral}.
For integer $n\ge2$, $\mathcal E_n=(1-n)^{-1}\mathcal B_n(0)=(1-n)^{-1}\sum_{m\in\mathcal J_n}\mathcal B(2\pi m/n)$ by Theorem~\ref{thm:integral}, with $|2\pi m/n|<\pi$, and Theorem~\ref{thm:BG} gives \eqref{eq:entropyBarnes}.
\end{proof}

\subsection{Finite-size corrections from the exact phase lattice}
For cases (G) and (H) put $N_{\rm eff}=\Tr C_L$, $\ell=\log(LF)$, and use the exponent $b_*$ from Corollary~\ref{cor:ttvar}
($b_*=\frac16$ in case (H)). Define the model phase
\begin{equation}\label{eq:exactphase}
 \Phi(s)=\pi(N_{\rm eff}+\tfrac12)+s\ell-\arg\Gamma(\tfrac12+\mathrm is).
\end{equation}
We use the branch from Lemma~\ref{lem:latticesum}, with zero argument at $s=0$.
In the strip $|\operatorname{Im}z|<\frac12$ the argument continues as
$[\log\Gamma(\frac12+\mathrm iz)-\log\Gamma(\frac12-\mathrm iz)]/(2\mathrm i)$,
using the logarithm real on the positive real axis.

\begin{lemma}[Comparison with the exact model occupations]\label{lem:exactoccupations}
There is an interval $I=[s_-,s_+]$ with $-s_-\asymp s_+\asymp L^{b_*/2}$. Put $p_r=\nu(2\pi s_r)$ at each point $s_r\in I$ with
$\Phi(s_r)\in\pi\mathbb Z$, and pad the list with zeros and ones. The padded list and the eigenvalues $\lambda_j$ of $C_L$, both in decreasing order, satisfy $\Phi(s_r)=\pi j$ at the model occupation $p_j=\nu(2\pi s_r)$ (not a padded endpoint), and
for every $b<b_*$,
\begin{equation}\label{eq:exactoccupationerror}
 \epsilon_L:=\sum_j|\lambda_j-p_j|=O(L^{-b}).
\end{equation}
\end{lemma}
\begin{proof}
Take the window $[-X,X]$ with $c_*=b_*/2$. Proposition~\ref{prop:instances} and the proof of Theorem~\ref{thm:hermite} give \eqref{eq:TCop} for every $a<b_*$, with all fractional moments and phase error of any exponent below $b_*$. Thus \eqref{eq:roundedblock} gives the pairing with the unshifted model occupations at cost $O(L^{-b})$ for every $b<b_*$. By \eqref{eq:pairedoffset}, shifting $\Theta$ by $\pi(K_+-m_0)$ yields $\sup_{|s|\le2X}|\Theta(s)-\Phi(s)|=O(L^{-b})$ by the phase estimates.
Choose $s_\pm=\Phi^{-1}(\Theta(\pm X))$, which exist near $\pm X$ since $\Phi'\ge c\log L$ there.
Each level $x_r$ in the window pairs with the unique $s_r\in I$ with $\Phi(s_r)=\Theta(x_r)=\pi(K_++r)$ after the shift (its ordered index is $j=K_++r$), and
$|s_r-x_r|\le CL^{-b}/\log L$. The derivative of $s\mapsto\nu(2\pi s)$ is $O(\e^{-2\pi|s|})$.
There are $O(\log L)$ levels per unit interval by Lemma~\ref{lem:latticesum}(o), so the cost of this last replacement is $O(L^{-b})$.
\end{proof}

For a Lipschitz weight $h$ with $h(0)=h(1)=0$, the model sum with $\varphi=h\circ\nu(2\pi\cdot)$ gives $\Tr h(C_L)$ up to
$\operatorname{Lip}(h)\epsilon_L$. The three corrections below use the same contour rule. Write $X=\min(-s_-,s_+)$ and set
$K_\pm(z)=\log(1-\e^{\pm2\mathrm i\Phi(z)})$ above and below $I$, respectively,
at heights less than $\frac12$. On a fixed closed substrip, the digamma
asymptotics give $\operatorname{Re}\Phi'(z)\ge\ell-\log(1+|\operatorname{Re}z|)-C$.
This is positive above and below $I$ for large $L$, since
$|s_\pm|\asymp L^{b_*/2}$. Integrating vertically gives
$\pm\operatorname{Im}\Phi(z)>0$ in the respective open half-rectangles,
so the logarithm there is given by its convergent power series. Then
\begin{equation}\label{eq:phasecorrection}
 \sum_r\varphi(s_r)-\frac1\pi\int_\mathbb R\varphi\Phi'\dd s
 =\frac1{2\pi\mathrm i}\int_I\varphi'(s)[K_+(s+\mathrm i0)-K_-(s-\mathrm i0)]\dd s+O(\e^{-cX}).
\end{equation}
This is \eqref{eq:phasecount} and the Fourier series of the sawtooth. We apply it to continuous, piecewise analytic weights
with exponential decay at the ends. When the integrals move out to heights $\pm y_\pm$, $0<y_\pm<\frac12$, a simple pole of $\varphi'$ with residue $r$
contributes $rK_\pm(z)$ in either half-strip. On an upper vertical cut from $0$ to $\mathrm i y_+$ the integrand is
$(2\pi\mathrm i)^{-1}(\varphi'_+-\varphi'_-)K_+$, where the subscripts on $\varphi'$ denote the right and left limits.
For the exponentially decaying weights used below, the shifted lines cost $O(L^{-2y_+}+L^{-2y_-})$ by the Gamma-ratio bound and the summation of powers in Lemma~\ref{lem:latticesum}.
The deformation may be performed term by term before summing. Each end segment at $s=s_\pm$ then costs $O(\e^{-cX}/k)$ before the Fourier factor $1/k$,
which justifies the boundary values even if an endpoint is a lattice point.

\begin{proposition}[Oscillating R\'enyi term]\label{prop:renyiosc}\classP
Let $C_L$ be as in case (G) or (H) and $n>1$ be real. Put $R_n=\Gamma(\frac12+\frac1{2n})/\Gamma(\frac12-\frac1{2n})$.
For every $b<\min(b_*,\frac3n)$,
\begin{equation}\label{eq:renyiosc}
 S_L^{(n)}=\frac{1+n^{-1}}{12}\ell+\mathcal E_n+
 \frac2{1-n}\operatorname{Re}\log\bigl(1+R_n(LF)^{-1/n}\e^{2\pi\mathrm iN_{\rm eff}}\bigr)+O(L^{-b}).
\end{equation}
In particular, expanding the logarithm gives the first harmonic $2R_n(LF)^{-1/n}\cos(2\pi N_{\rm eff})/(1-n)$ with remainder $O(L^{-b})$ for every $b<\min(b_*,2/n)$. For $n>1/b_*$ this resolves the oscillatory correction to \eqref{eq:entropy}. It has order $L^{-1/n}$ along sequences with
$|\cos(2\pi N_{\rm eff})|\ge c>0$.
\end{proposition}
\begin{proof}
$H_n$ is Lipschitz for $n>1$. For $\varphi=H_n\circ\nu(2\pi\cdot)$ the bulk term in \eqref{eq:phasecorrection} is given by Theorem~\ref{thm:entropy}.
Shift to $y_+=y_-=y$ with $\max(b/2,1/(2n))<y<\min(1/2,3/(2n))$.
In the upper strip $\varphi'$ has just the pole $\mathrm i/(2n)$ of residue $1/(1-n)$, from $(1-n)^{-1}\log(1+\e^{2\pi ns})$.
The lower contribution is its conjugate. With $z_n=\e^{2\mathrm i\Phi(\mathrm i/(2n))}=-\e^{2\pi\mathrm iN_{\rm eff}}(LF)^{-1/n}R_n$,
the correction is $2\operatorname{Re}\log(1-z_n)/(1-n)$ up to $O(L^{-b})$.
This is \eqref{eq:renyiosc}; the linearized form follows since $|z_n|^2=O(L^{-2/n})$.
\end{proof}

\begin{proposition}[Single-copy entanglement]\label{prop:singlecopy}\classP
Let $C_L$ be as in case (G) or (H), with the $F$ of that case and $b_*$ as in Proposition~\ref{prop:renyiosc}, $\ell=\log(LF)$, $\ell'=\ell+\gamma_E+2\log2$, and let $\tilde B_2(u)=\{u\}^2-\{u\}+\frac16$ be the periodic Bernoulli polynomial. Then for every $b<b_*$ the single-copy entanglement $S_L^{(\infty)}=\Tr H_\infty(C_L)=-\log\|\rho_A\|$ is
\begin{equation}
 \begin{aligned}
 S_L^{(\infty)}&=\frac{\ell}{12}+\mathcal E_\infty+\frac{\pi^2\tilde B_2\bigl(\Tr C_L+\frac12\bigr)}{\ell'}+O\bigl(\ell^{-4}+L^{-b}\bigr),\\
 \mathcal E_\infty&=-\frac1\pi\int_\mathbb R\log(1+\e^{-2\pi|s|})\operatorname{Re}\psi(\tfrac12+\mathrm is)\dd s=0.1398500754\ldots .
 \end{aligned}
                                                                                  \label{eq:singlecopy}
\end{equation}
So at $n=\infty$ the oscillation is of order $1/\log L$ and is the leading correction on the whole class, with no condition on the index; the displayed asymptotic term has slope jumps $-2\pi^2/\ell'$ at half-integer $\langle N_A\rangle$, predicting the gap closings to the stated finite-size accuracy (Result~\ref{res:lattice}(iii)).
\end{proposition}
\begin{proof}
Here $H_\infty$ is $2$-Lipschitz and $\varphi(s)=\log(1+\e^{-2\pi|s|})$ has integral $\pi/12$, giving the bulk term.
Shift \eqref{eq:phasecorrection} to heights $\pm y$ for $b/2<y<\frac12$. The jump $\varphi'_+-\varphi'_-=-2\pi$ on the upper cut
and the conjugate lower contribution give $-2\operatorname{Re}\int_0^y K_+(\mathrm it)\dd t$. Write $2\mathrm i(\Phi(\mathrm it)-\Phi(0))=-2\ell' t+g(t)$, where $g(t)=\log\Gamma(\frac12+t)-\log\Gamma(\frac12-t)-2\psi(\frac12)t$. Since $g(0)=g'(0)=0$ and $g''(t)=\psi'(\frac12+t)-\psi'(\frac12-t)<0$ on $(0,\frac12)$ (as $\psi'$ decreases), we have $-Ct^3\le g(t)\le0$ on $[0,y]$.
Thus $0\le\e^{-2k\ell't}-\e^{-2k\ell't+kg(t)}\le Ckt^3\e^{-2k\ell't}$ for every $k\ge1$ on $[0,y]$. In the series for $K_+$, replacing the $k$th power of $\e^{2\mathrm i(\Phi(\mathrm it)-\Phi(0))}$ by $\e^{-2k\ell't}$ and integrating to infinity therefore costs $O(k^{-4}\ell'^{-4})$ after the Fourier factor $1/k$ (plus the exponential tail), which sums over $k$ to $O(\ell^{-4})$.
The correction is therefore $\ell'^{-1}\sum_{k\ge1}\cos(2k\Phi(0))/k^2=\pi^2\tilde B_2(N_{\rm eff}+\frac12)/\ell'$ up to $O(\ell^{-4}+L^{-b})$.
\end{proof}

\begin{remark}[Small indices]\label{rem:renyiosc}
For $n\le1/b_*$ the term is not separated from the proved remainder. Numerically it is already the dominant correction: adding it reduces the residual of \eqref{eq:entropy} for $S_L^{(2)}$ on two test chains by factors $100$--$4\times10^5$ at $L=400$--$3200$. It has the form known for homogeneous chains.
\end{remark}

\begin{theorem}[Counting statistics on the whole circle]\label{thm:fullcircle}\classP
Let $C_L$ be as in case (G) or (H). For $0\le\theta\le\pi$ write $u=\theta/(2\pi)$ and define, by continuity at $\theta=0$,
\begin{equation}
 \sigma_\theta=(LF)^{-u^2}G(1+u)G(1-u),\qquad
 \zeta(\theta)=\e^{-2\pi\mathrm i N_{\rm eff}}(LF)^{-(1-2u)}\frac{\Gamma(1-u)}{\Gamma(u)} .
\end{equation}
\begin{enumerate}
\item[(i)] For every $0<\beta<b_*$ and $0<\beta'<b_*-\beta$ (in particular $\beta'=\beta$ for any $0<\beta<b_*/2$), uniformly for $0\le\theta\le\pi-L^{-\beta}$,
\begin{equation}\label{eq:fullcircle}
 \log\chi_L(\theta)=\mathrm i\theta N_{\rm eff}+\log\sigma_\theta+\log(1+\zeta(\theta))+O(L^{-\beta'}).
\end{equation}
Here $\log\chi_L$ is continued from zero and $\log(1+\zeta)$ is principal. At $\theta=\pi$, where $1+\zeta$ may vanish, only (ii) applies.
\item[(ii)] For every $0<b<b_*$, uniformly for $0\le\theta\le\pi$,
\begin{equation}\label{eq:fullcircledet}
 \chi_L(\theta)=\e^{\mathrm i\theta N_{\rm eff}}\sigma_\theta\bigl[1+\zeta(\theta)+O(L^{-b})\bigr].
\end{equation}
For $-\pi\le\theta<0$ take complex conjugates. In particular
\begin{equation}
 \langle(-1)^{N_A}\rangle=
 2G(\tfrac12)G(\tfrac32)(LF)^{-1/4}\bigl[\cos(\pi N_{\rm eff})+O(L^{-b})\bigr],
\end{equation}
with $2G(\frac12)G(\frac32)=2^{13/12}\e^{1/4}A^{-3}=1.2900\ldots$, where $A$ is Glaisher's constant.
\end{enumerate}
\end{theorem}
The Barnes recurrence rewrites $\sigma_\theta\zeta$ as the second Fisher--Hartwig representation, with counting angle $\theta-2\pi$.
The two representations have the same magnitude at $\theta=\pi$. For integer $n$, the factorization \eqref{eq:factorreplica}
at the extreme angles $m=\pm\frac{n-1}{2}$ gives the same first R\'enyi correction as \eqref{eq:renyiosc}.

\begin{proof}
Put $a_\theta(t)=1+(\e^{\mathrm i\theta}-1)t$ and $d_\theta(t)=a_\theta(t)\e^{-\mathrm i\theta t}$. First evaluate the exact model
product $M(\theta)=\prod_jd_\theta(p_j)$. The padded endpoints contribute factors of one. For $\theta<\pi$ take $\varphi=g_\theta\circ\nu(2\pi\cdot)$ in \eqref{eq:phasecorrection}.
The bulk term is $\log\sigma_\theta$ by \eqref{eq:kintegral} and Theorem~\ref{thm:BG}.
Take $y_+=1/4$ and take $y_-=1/8$ for $u\le1/4$, or $y_-=1/3$ for $u>1/4$.
Only the latter crosses a pole, at $s_1=-\mathrm i(\frac12-u)$ with residue one. Its contribution is $K_-(s_1)=\log(1+\zeta)$, since
$\e^{-2\mathrm i\Phi(s_1)}=\e^{-2\mathrm i\Phi(0)}(LF)^{-(1-2u)}\Gamma(1-u)/\Gamma(u)=-\zeta$.
In the first range $|\zeta|=O(L^{-1/2})$. The contours stay uniformly clear of the poles, so exponentiating gives
\begin{equation}\label{eq:exactmodelproduct}
 M(\theta)=\sigma_\theta[1+\zeta(\theta)+O(L^{-1/4})].
\end{equation}
This holds at $\pi$ by continuity and allows any model phase constant, with $\zeta=-\e^{-2\mathrm i\Phi(0)}(LF)^{-(1-2u)}\Gamma(1-u)/\Gamma(u)$.

For the transfer to $C_L$, set $\theta_0=\min(\theta,\pi-\ell^{-1})$ and $m_j=|a_{\theta_0}(p_j)|$.
The moduli $|a_\theta(t)|$ decrease with $\theta$ on $[0,\pi]$, and $m_j\ge\cos(\theta_0/2)\ge c/\ell$.
Each factor has $|d_\theta'(t)|\le2+\pi$. In a telescoping difference of the two products, the factors other than the one
being differenced have moduli at most $m_j+2|\lambda_j-p_j|$. The missing factor costs at most $C\ell$ in the product of the $m_j$.
Thus
\begin{equation}
 \left|\e^{-\mathrm i\theta N_{\rm eff}}\chi_L(\theta)-M(\theta)\right|
 \le C\ell\epsilon_L\,\e^{C\ell\epsilon_L}|M(\theta_0)|.
\end{equation}
Here $|M(\theta_0)|\le C\sigma_{\theta_0}\le C'\sigma_\theta$, since $|\theta-\theta_0|\le\ell^{-1}$.
By Lemma~\ref{lem:exactoccupations} and $b_*\le1/6$, this proves (ii).
At $\theta=\pi$, $\zeta=\e^{-2\pi\mathrm iN_{\rm eff}}$, which gives the parity formula.

Finally, for $\theta\le\pi-L^{-\beta}$ we have $|1+\zeta|\ge1-|\zeta|\ge cL^{-\beta}$.
Here $\Gamma(1-u)/\Gamma(u)\le1$ on $0\le u\le\frac12$: since $\psi$ is concave, $\psi(u)+\psi(1-u)\le2\psi(\frac12)<0$,
so the ratio increases to $1$ at $u=\frac12$. Dividing the bracket in (ii) by $1+\zeta$ with any $b\in(\beta+\beta',b_*)$ gives
$1+O(L^{-\beta'})$. Taking its logarithm and continuing from zero proves (i).
\end{proof}

\subsection{Symmetry-resolved entropies}\label{sec:symres}
The particle number $N_A$ of the end segment commutes with $\rho_A$. Let $\Pi_q$ project on $N_A=q\in\mathbb Z$ and put
\[
 \mathcal Z_{n,L}(q)=\Tr(\rho_A^n\Pi_q)=\frac1{2\pi}\int_{-\pi}^\pi Z_{n,L}(\theta)\e^{-i\theta q}\dd\theta,\qquad p_L(q)=\mathcal Z_{1,L}(q),
\]
so $p_L$ is the distribution of $N_A$. The symmetry-resolved entropies are $S_n(q)=\frac1{1-n}\log[\mathcal Z_{n,L}(q)/p_L(q)^n]$ for $n\ne1$ and
$S_1(q)=-\Tr\rho_q\log\rho_q$, $\rho_q=\Pi_q\rho_A\Pi_q/p_L(q)$. Write $\ell=\log(LF)$, $S_n=S_L^{(n)}$ and, for real $n>0$,
\begin{equation}
 c_n=-2\pi^2n\,\mathcal B_n''(0)=\gamma_E-\int_0^\infty\frac{\e^{-t}-\e^{-t/2}\,\frac{t/2n}{\sinh(t/2n)}}{1-\e^{-t}}\dd t,\qquad
 s_n^2=\frac{\ell+c_n}{2\pi^2n}.                                           \label{eq:cn}
\end{equation}
Thus $c_1=1+\gamma_E$, $s_1^2$ is the variance constant of Corollary~\ref{cor:ttvar}, $\frac{\dd c_n}{\dd n}|_{n=1}=\frac12$, and for
integer $n$
\begin{equation}
 c_n=-\frac1{2n}\sum_{m\in\mathcal J_n}\Bigl[\psi\bigl(1+\tfrac mn\bigr)+\psi\bigl(1-\tfrac mn\bigr)-2
 +\tfrac mn\bigl(\psi'(1+\tfrac mn)-\psi'(1-\tfrac mn)\bigr)\Bigr].                    \label{eq:cnBarnes}
\end{equation}

\begin{theorem}[Symmetry-resolved entropies]\label{thm:symres}\classP
Let $C_L$ be as in case (G) or (H) (Proposition~\ref{prop:instances}, Theorem~\ref{thm:hermite}), with the $F$ of that case, $N_{\rm eff}=\Tr C_L$, and fix $n>0$.
\begin{enumerate}
\item[(i)] There is $\beta_n>0$ such that, uniformly in $q\in\mathbb Z$,
\[
 \frac{\mathcal Z_{n,L}(q)}{Z_{n,L}(0)}=\frac1{2\pi}\int_{-\pi/2}^{\pi/2}
 \exp\Bigl[-i\theta(q-N_{\rm eff})-\frac{\theta^2\ell}{4\pi^2n}+\mathcal B_n(\theta)-\mathcal B_n(0)\Bigr]\dd\theta+O(L^{-\beta_n}).
\]
\item[(ii)] (Local limit law.) Uniformly in $q\in\mathbb Z$,
$\mathcal Z_{n,L}(q)/Z_{n,L}(0)=(2\pi s_n^2)^{-1/2}\exp[-(q-N_{\rm eff})^2/(2s_n^2)]+O(\ell^{-5/2})$.
\item[(iii)] For every $A>0$, uniformly for $|q-N_{\rm eff}|\le A\sqrt\ell$: if $n\ne1$,
\begin{equation}
 S_n(q)=S_n-\frac12\log(2\pi s_1^2)+\frac{\log(s_1^2/s_n^2)}{2(1-n)}+\frac{(q-N_{\rm eff})^2}{2(1-n)}\Bigl(\frac n{s_1^2}-\frac1{s_n^2}\Bigr)+O_A(\ell^{-2}),
                                                                             \label{eq:symresn}
\end{equation}
and
\begin{equation}
 S_1(q)=S_1-\frac12\log(2\pi s_1^2)-\frac12+\frac1{4(\ell+1+\gamma_E)}\Bigl(1-\frac{(q-N_{\rm eff})^2}{s_1^2}\Bigr)+O_A(\ell^{-2}),
                                                                             \label{eq:symres1}
\end{equation}
where $2\pi s_1^2=(\ell+1+\gamma_E)/\pi$ and $S_n$ is given by Theorem~\ref{thm:entropy}.
\end{enumerate}
\end{theorem}
Expanded in $\ell$, \eqref{eq:symresn} reads
$S_n(q)=S_n-\frac12\log\frac{\ell+1+\gamma_E}\pi+\frac{\log n}{2(1-n)}+\frac{c_1-c_n}{2(1-n)\ell}+\frac{\pi^2n(c_n-c_1)}{1-n}\frac{(q-N_{\rm eff})^2}{\ell^2}+O_A(\ell^{-2})$,
and \eqref{eq:symres1} is its limit $n\to1$: equipartition holds to leading order. The displayed quadratic coefficient $\pi^2n(c_n-c_1)/(1-n)$ ($-\pi^2/2$ at $n=1$) resolves its leading charge dependence on the central-limit scale $|q-N_{\rm eff}|\asymp\sqrt\ell$; at bounded offsets the quadratic term is only of the order of the remainder.
\begin{proof}

\emph{Fourier tail.} For one occupation $t$ and $p_0=(1-t)^n$, $p_1=t^n$, $|p_0+\e^{i\theta}p_1|^2=(p_0+p_1)^2[1-2(1-\cos\theta)u_n(t)]$ with $u_n=p_0p_1/(p_0+p_1)^2$, so
\begin{equation}
 |Z_{n,L}(\theta)|\le Z_{n,L}(0)\exp[-(1-\cos\theta)\Tr u_n(C_L)]\qquad(\theta\in\mathbb R),                    \label{eq:farfield}
\end{equation}
The weight $u_n(\nu(2\pi s))=[4\cosh^2(\pi ns)]^{-1}$ is admissible, and Theorem~\ref{thm:tracecore} gives $\Tr u_n(C_L)=s_n^2+O(L^{-b})$. The integral over $\pi/2\le|\theta|\le\pi$ therefore contributes $O((LF)^{-1/(2\pi^2n)})$ after normalization by $Z_{n,L}(0)$.

\emph{Central Gaussian.} For $|\theta|\le\pi/2$, Theorem~\ref{thm:integral} gives
\begin{equation}
 \frac{\e^{-i\theta N_{\rm eff}}Z_{n,L}(\theta)}{Z_{n,L}(0)}
 =\exp\Bigl[-\frac{\theta^2\ell}{4\pi^2n}+\mathcal B_n(\theta)-\mathcal B_n(0)\Bigr](1+O(L^{-b})).
\end{equation}
Fourier inversion gives (i). Since $\mathcal B_n$ is even and real analytic, its quadratic term is $-c_n\theta^2/(4\pi^2n)$ and the remaining exponent is $O(\theta^4)$. Integrating this error against the Gaussian costs $O(\ell^{-5/2})$, uniformly in $q$, which gives (ii). For $|q-N_{\rm eff}|\le A\sqrt\ell$ the Gaussian is at least $c_A\ell^{-1/2}$, so the error there is relative $O_A(\ell^{-2})$. Taking the logarithm of the ratio in $S_n(q)$ gives \eqref{eq:symresn}.

\emph{Von Neumann entropy.} At $n=1$ use the Fourier coefficients of
$Y(\theta)=\Tr(\rho_A\log\rho_A\,\e^{i\theta N_A})=\sum_j\hbar_\theta(\lambda_j)\prod_{i\ne j}[1+(\e^{i\theta}-1)\lambda_i]=\chi_L(\theta)\Tr h_\theta(C_L)$, with $\hbar_\theta(t)=(1-t)\log(1-t)+\e^{i\theta}t\log t$ and $h_\theta=\hbar_\theta/(1+(\e^{i\theta}-1)t)=\partial_nk_{n,\theta}|_{n=1}$. In the logit, $h_\theta(\nu(x))=[\e^x(x-\log(1+\e^x))-\e^{i\theta}\log(1+\e^x)]/(\e^x+\e^{i\theta})$, which for $x=2\pi s$ is analytic in $|\operatorname{Im}s|\le\frac18$ and $O((1+|\operatorname{Re}s|)\e^{-2\pi|\operatorname{Re}s|})$ uniformly in $|\theta|\le\frac\pi2$: an admissible family. On $\frac\pi2\le|\theta|\le\pi$, $|\hbar_\theta|\le H_1$ and the single-mode bound behind \eqref{eq:farfield} with $u_1=t(1-t)$ give $|Y|+S_1|\chi_L|\le3S_1\e^{-V_L}$. Its model integral is
$\partial_n$ of \eqref{eq:kintegral} at $n=1$, so Theorem~\ref{thm:tracecore} and \eqref{eq:entropy} give
$\Tr h_\theta(C_L)+S_1=\frac{\theta^2\ell}{4\pi^2}+\mathcal D(\theta)-\mathcal D(0)+O(L^{-b})$ with $\mathcal D=\partial_n\mathcal B_n|_{n=1}$, even and
real-analytic, $\mathcal D''(0)=(c_1-\frac12)/(2\pi^2)$ by $\frac{\dd c_n}{\dd n}|_{n=1}=\int_0^\infty\frac{u(u\cosh u-\sinh u)}{\sinh^3u}\dd u=\bigl[-\frac{u^2}{2\sinh^2u}\bigr]_0^\infty=\frac12$ (differentiate \eqref{eq:cn} at $n=1$, $t=2u$); so $\Tr h_\theta(C_L)+S_1=(\ell+\frac12+\gamma_E)\theta^2/(4\pi^2)+O(\theta^4+L^{-b})$.
Multiply by the central expression for $\chi_L$ above and take the $q$th Fourier coefficient. By differentiating the Gaussian transform twice in $q$,
\begin{equation}
 \frac1{2\pi}\int_\mathbb R \theta^2\e^{-s^2\theta^2/2-i\theta(q-N_{\rm eff})}\dd\theta
 =\frac{\e^{-y^2/2}}{\sqrt{2\pi s^2}}\frac{1-y^2}{s^2},\qquad
 y=(q-N_{\rm eff})/s.
\end{equation}
The omitted integrals are $O(\ell^{-5/2})$: the fourth-order remainder in $\Tr h_\theta(C_L)+S_1$ gives an $O(\theta^4)$ integrand against the Gaussian, and the fourth-order remainder in the Gaussian approximation gives $O(\ell\theta^6)$. On the central scale, dividing by $p_L(q)$ costs at most $O_A(\sqrt\ell)$. Using the exact conditional-entropy identity
\begin{equation}
 S_1(q)=\log p_L(q)+S_1-\frac{1}{2\pi p_L(q)}
 \int_{-\pi}^{\pi}\e^{-i\theta q}[Y(\theta)+S_1\chi_L(\theta)]\dd\theta
\end{equation}
then gives \eqref{eq:symres1}.

\emph{The constant $c_n$.} For $0<|\theta|<\pi$ and real $s$,
\begin{equation}
 \int_\mathbb R\frac{\cos(s\xi)\dd\xi}{\cosh\pi\xi+\cos\theta}
 =\frac{2\sinh(\theta s/\pi)}{\sin\theta\,\sinh s},       \label{eq:sechFT}
\end{equation}
read as $2\theta/(\pi\sin\theta)$ at $s=0$. Both sides are even in $\theta$ and continuous in $s$, so take $0<\theta<\pi$, $s\ne0$. Put
$x=\pi\xi$, $\omega=s/\pi$, $h(x)=\e^{i\omega x}/(\cosh x+\cos\theta)$ and integrate $h$ around the rectangle with vertices $\pm X$, $\pm X+2\pi i$.
The vertical sides are $O(\e^{2\pi|\omega|-X})$, and $h(x+2\pi i)=\e^{-2\pi\omega}h(x)$. The poles inside are
$x=i(\pi\mp\theta)$, where $\sinh x=\pm i\sin\theta$, with residues $\pm\e^{-\omega(\pi\mp\theta)}/(i\sin\theta)$. Hence
$(1-\e^{-2\pi\omega})\int_\mathbb Rh=4\pi\e^{-\pi\omega}\sinh(\omega\theta)/\sin\theta$, which is \eqref{eq:sechFT} after dividing by $\pi$.
\emph{Digamma integral.} By \cite[5.9.16]{DLMF}, $\psi(z)+\gamma_E=\int_0^\infty(\e^{-t}-\e^{-zt})(1-\e^{-t})^{-1}\dd t$ for $\operatorname{Re}z>0$, so
\begin{equation}
 \operatorname{Re}\psi(\tfrac12+\tfrac{i\xi}2)=-\gamma_E+\int_0^\infty
 \frac{\e^{-t}-\e^{-t/2}\cos(\xi t/2)}{1-\e^{-t}}\dd t.
\end{equation}
For $t\le1$ the integrand is at most $1+|\xi|$ in modulus (as $|\e^{-t}-\e^{-t/2}|\le t/2$, $|1-\cos(\xi t/2)|\le|\xi|t/2$, $1-\e^{-t}\ge t/2$), and for $t\ge1$ at most
$4\e^{-t/2}$, so Fubini applies. As $\mathcal B_n''(0)=\frac1{2\pi}\int_\mathbb R[4\cosh^2(n\pi\xi/2)]^{-1}\operatorname{Re}\psi(\frac12+\frac{i\xi}2)\dd\xi$ ($\partial_\theta^2k_{n,\theta}|_{\theta=0}=-u_n$) and, letting $\theta\to0$ in \eqref{eq:sechFT} and rescaling, $\int_\mathbb R\cos(s\xi)[4\cosh^2(n\pi\xi/2)]^{-1}\dd\xi=s/(\pi n^2\sinh(s/n))$, inserting the digamma integral gives \eqref{eq:cn}; \eqref{eq:cnBarnes} follows from \eqref{eq:BGpsi}.
\end{proof}

\begin{corollary}[Integer-resolved logit lattice]\label{cor:intoffset}\classP
Let $C_L$ be as in case (G) or (H) (Proposition~\ref{prop:instances}, Theorem~\ref{thm:hermite}), $N_{\rm eff}=\Tr C_L$, $\mathcal N(e)=[\frac e{2\pi}\log(LF)-\arg\Gamma(\frac12+\frac{\mathrm ie}{2\pi})]/\pi$,
and let $\lambda_{q+1}$ be the $(q+1)$-th largest eigenvalue of $C_L$ (with multiplicity), $e_{q+1}$ its logit. There are $c,b'>0$ such that for
all large $L$ and every $q$ with $|e_{q+1}|\le c\log L$,
\begin{equation}
 \mathcal N(e_{q+1})=q+\tfrac12-N_{\rm eff}+O(L^{-b'}),\qquad
 e_{q+1}=\frac{2\pi^2(q+\frac12-N_{\rm eff})}{\log(LF)+\gamma_E+2\log2}+O\Bigl(\frac{|q+\frac12-N_{\rm eff}|^3}{\log^4L}+L^{-b'}\Bigr).          \label{eq:intoffset}
\end{equation}
\end{corollary}
The cubic error of the linear form is small relative to $|e_{q+1}|$
when $|e_{q+1}|\ll(\log L)^{1/2}$. At a gap closing, the power-law
remainder gives the absolute accuracy. The first relation applies
throughout the window. Section~\ref{sec:spectrum} relates the crossings
to the Schmidt gap, and Theorem~\ref{thm:ttoffset} gives the offset
modulo one.
\begin{proof}
By Lemma~\ref{lem:exactoccupations}, the ordered occupation $\lambda_{q+1}$ differs by $O(L^{-b})$ from the padded model occupation $p_{q+1}$ for every $b<b_*$. If $|e_{q+1}|\le c\log L$ with $0<c<b<b_*$, this occupation is not a padded endpoint and its logit $2\pi s$ differs from $e_{q+1}$ by $O(L^{-b+c})$. Since $\Phi(s)/\pi=q+1$, $\mathcal N(2\pi s)=q+\frac12-N_{\rm eff}$ exactly. The bound $|\mathcal N'|\le C\log L$ proves the first statement, including the case of a level at zero. The second follows by inverting the odd analytic function $\mathcal N$ at zero, with $\mathcal N'(0)=[\log(LF)-\psi(\frac12)]/(2\pi^2)$, $\psi(\frac12)=-\gamma_E-2\log2$ and $\mathcal N'''=O(1)$ on the window.
\end{proof}

\begin{corollary}[Many-body towers and large-index R\'enyi crossover]\label{cor:towers}\classP
In cases (G) and (H) put $M=N_{\rm eff}$, $\ell'=\ell+\gamma_E+2\log2$, $\Delta=2\pi^2/\ell'$ and $d=\operatorname{dist}(M,\mathbb Z)$.
Write $E_0=-\log\|\rho_A\|$ for the lowest many-body entanglement energy. For bounded $|q-M|$ and fixed nonnegative integer $m$, the charge-$q$ tower has $p(m)$ states, where $p(m)$ is the partition number of $m$, at energies
\begin{equation}
 E_{q,m}-E_0=\Delta\Bigl[\frac{(q-M)^2-d^2}{2}+m\Bigr]+O(\ell^{-4}+L^{-b}),                 \label{eq:towers}
\end{equation}
for some $b>0$, with the error uniform on bounded sets of $|q-M|$ and $m$. These clusters exhaust the spectrum at bounded $(E-E_0)/\Delta$. Different towers may overlap. The leading curvature contribution to the splitting within a tower is obtained by adding
\[
 \frac{14\pi^4\zeta(3)}{3(\ell')^4}\sum_j\left(n_j-\Id_{j\le q_0}\right)(j-\tfrac12-M)^3
\]
to the leading term of \eqref{eq:towers}, with remainder $O(\ell^{-6}+L^{-b})$, where $n_j\in\{0,1\}$ are the mode occupations of that state and $q_0$ is a nearest integer to $M$ (either at a tie).
In particular $\min_j|e_j|=\Delta\operatorname{dist}(M,\mathbb Z+\tfrac12)+O(\ell^{-4}+L^{-b})$.

For real $n$ with $a=n\Delta$ in a fixed compact subset of $(0,\infty)$, let
$\Theta_a(M)=\sum_{q\in\mathbb Z}\e^{-a(q-M)^2/2}$ and $\eta_a=\e^{-a/24}\prod_{m\ge1}(1-\e^{-am})$.
Then
\begin{equation}
 (n-1)S_L^{(n)}=n\Bigl(\frac{\ell}{12}+\mathcal E_\infty\Bigr)
              -\log\frac{\Theta_a(M)}{\eta_a}+O(\ell^{-3}),                              \label{eq:towerentropy}
\end{equation}
uniformly in $a$ and the fractional part of $M$. This is the charge/oscillator partition function of the open conformal spectrum at the microscopic scale $\ell'$, including its particle-number offset.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:exactoccupations}, all indices $j$ with bounded $|j-M|$ are in the central window of Corollary~\ref{cor:intoffset}. Fill the $q$ lowest energies for the minimum in charge $q$.
Summing $e_j=\Delta(j-\frac12-M)+O(\ell^{-4}+L^{-b})$ between two nearby charge minima gives $\frac{\Delta}{2}[(q-M)^2-(q'-M)^2]$ with that error. A nearest integer $q'$ to $M$ gives the true ground energy to the same accuracy: monotonicity and the central formula fix the signs away from the nearest zero, including at a half-integer tie. In charge $q$, moving the ordered occupied indices $1,\ldots,q$ to $j_1<\cdots<j_q$ costs $\Delta m$ to this accuracy if $m=\sum_i(j_i-i)$ is bounded; the nondecreasing shifts are partitions of $m$ (only the last $m$ indices move, and there is room at both ends of the central window). Conversely, any excitation of energy at most $B\Delta$ above the actual ground can change only indices $|j-M|\le C_B$: flipping any mode outside this set costs more than $B\Delta$ by monotonicity and the central formula at the boundary. Thus $|q-M|$ and $m$ are bounded, proving exhaustiveness and \eqref{eq:towers}. The minimum single-particle gap follows by the same formula at the indices nearest $M+\frac12$. For the splitting, $\psi''(1/2)=-14\zeta(3)$ gives $\mathcal N(e)=e/\Delta-7\zeta(3)e^3/(24\pi^4)+O(e^5)$. Inverting at bounded $v=j-\frac12-M$ gives $e_j=\Delta v+14\pi^4\zeta(3)v^3/[3(\ell')^4]+O(\ell^{-6}+L^{-b})$. The exact model occupations of Lemma~\ref{lem:exactoccupations} have the ground filling $q_0$, including a tie; the true ground energy differs from the energy of that filling only by $O(L^{-b})$ since only the nearest-zero mode can have the wrong sign. Summing the cubic correction over the finitely many changed occupations yields the stated splitting.

For the uniform R\'enyi limit use the exact identity $(n-1)S_L^{(n)}=nS_L^{(\infty)}-\sum_j\log(1+\e^{-n|e_j|})$ (padded occupations contribute zero to the sum). As a function of occupation the summand is $\log[1+(\min(t,1-t)/\max(t,1-t))^n]$, with Lipschitz constant at most $4n$ for $n\ge1$. Lemma~\ref{lem:exactoccupations} therefore permits replacing all occupations by the model at cost $O(nL^{-b})$.
On its phase interval, $\mathcal N'(e)\asymp\ell$ and $\mathcal N'''(e)=O(1)$; writing $v=j-\frac12-M$ and using the odd phase gives $|e|\asymp |v|/\ell$ and $|e-\Delta v|\le C|v|^3/\ell^4$. The error of the replacement by the linear ladder is bounded by $Cn\ell^{-4}\sum_{j\in\mathbb Z}|v|^3\e^{-c|v|}=O(\ell^{-3})$, by the derivative of the summand, and the omitted ends of the ladder are exponentially small. The linear-ladder particle/hole product equals
\[
 \prod_{j\in\mathbb Z}(1+\e^{-a|j-\frac12-M|})
 =\e^{ad^2/2}\Theta_a(M)\prod_{m\ge1}(1-\e^{-am})^{-1}.
\]
Indeed the charge minima and partition counting above are exact for the linear infinite ladder; summation over all finite particle/hole excitations gives the product identity. Finally $\tilde B_2(M+\frac12)=d^2-\frac1{12}$, and Proposition~\ref{prop:singlecopy} gives $nS_L^{(\infty)}=n(\ell/12+\mathcal E_\infty)+a(d^2-\frac1{12})/2+O(\ell^{-3})$. Cancellation of the $d^2$ term gives \eqref{eq:towerentropy}.
\end{proof}

\begin{remark}[Homogeneous chains; scope]\label{rem:symres}
For homogeneous free-fermion chains, Goldstein and Sela~\cite{GoldsteinSela} introduced the charged moments $Z_n(\theta)$ and the
Fourier route to $S_n(q)$, and Bonsignori, Ruggiero and Calabrese~\cite{BRC} evaluated them through Fisher--Hartwig asymptotics, finding
equipartition at leading order with corrections in inverse powers of the logarithm. Theorem~\ref{thm:symres} is the corresponding statement
for one interface of an inhomogeneous chain, with the travel-time scale $LF$ and explicit $\mathcal B_n$, $c_n$.
The expansions (ii), (iii) are in powers of $\ell^{-1}$ because the Fourier integral is decided on $|\theta|\lesssim s_n^{-1}\asymp\ell^{-1/2}$, where the non-Gaussian part $\mathcal B_n(\theta)-\mathcal B_n(0)+c_n\theta^2/(4\pi^2n)=\frac1{24}\mathcal B_n^{(4)}(0)\theta^4+O(\theta^6)$ is of order $\ell^{-2}$; the far fields $\frac\pi2\le|\theta|\le\pi$, where \eqref{eq:farfield} replaces the Barnes form, cost only a power of $L$. Keeping the quartic term, the same proof gives (ii) with the Edgeworth factor $1+\mathcal B_n^{(4)}(0)H_4(y_n)/(24s_n^4)$, $H_4(y)=y^4-6y^2+3$, $y_n=(q-N_{\rm eff})/s_n$, and error $O(\ell^{-7/2}+L^{-\beta_n})$, hence the explicit $\ell^{-2}$ term of (iii). Deviations
$|q-N_{\rm eff}|\gg\sqrt\ell$ need the counting parameter off the unit circle: the weights continue to a band of complex parameters, which gives the cumulants and a large-deviation principle at speed $\ell$ (Sec.~\ref{sec:spectrum}; companion~\cite{companion}); the asymptotics of $p(q)$ itself in that range are not covered.
\end{remark}

\section{Chains on one classical orbit}\label{sec:cbglobal}
The travel-time operator splits at the cut into two tridiagonal blocks.
The Sturm phase determines the eigenvalues of the block on $A$. The
commutator bound controls mixing between these modes, and calibration
assigns their occupations. The weighted cross-block estimate of
Proposition~\ref{prop:ttfar} controls the remaining modes. Together these
estimates give the central spectrum in Theorem~\ref{thm:cbglobal} and
the trace formulas via Proposition~\ref{prop:instances}.

\subsection{The global class and the travel-time operator}
The orbit ends at a Dirichlet boundary or a simple turning point. We centre $Y$ at the midpoint $\mu_F$ of its Fermi gap and multiply it symmetrically by a shifted cosine of the travel-time coordinate. The shift cancels the single hopping across the cut, making $T$ commute with $W$. The cosine is a single harmonic of the orbit and concentrates the coupling between occupied and empty levels at the Fermi pair (Lemma~\ref{lem:fsdiv}). Midgap centring cancels the contribution of that pair to the commutator. The remaining commutator is $O(L^{-1-\kappa_V})$, below the central spacing of order $(L\log L)^{-1}$ of the unnormalized block.

\begin{definition}[Global class, or one-orbit class]\label{def:globalclass}
A family $(Y_L,\mu_L,n_0)$ is in the \emph{global class} if $N\le C_0L$ and there are constants $c_0,C_0,\kappa,\eta_0>0$,
$\delta_0\in(0,\kappa/4]$, $\kappa_V\in(0,1]$ and, for each $L$, an interval $[t_-,t_+]\subset[0,\ell_0]$, $\ell_0=(N+1)/L$ (the \emph{orbit}), and
integers $0\le n_-\le n_+\le N+1$ such that:
\begin{enumerate}
\item[(S$_1$)] $c_0\le a_n\le C_0$, $|b_n|\le C_0$, $|\Delta a_n|+|\Delta b_n|\le C_0L^{-1}$ for all $n$ outside the far zones $\Phi_\pm$ below;
\item[(V)] $\mathcal V:=\sum_{n\notin\Phi_\pm}(|\Delta^2a_n|+|\Delta^2b_n|)\le C_0L^{-\kappa_V}$;
\item[(L)] (smooth layers) $a_n=A(n/L)$ and $b_n=B(n/L)$ for $n_-^0\le n\le n_-$ and for $n_+\le n\le n_+^0$, with $A,B$ of class $C^4$ on
$[n_-^0/L,n_-/L]\cup[n_+/L,n_+^0/L]$ and norms at most $C_0$; here $n_-^0=0$ at a Dirichlet end and $n_-^0=\lceil L(t_--\delta_0)\rceil$ at a turning end (mirror for $n_+^0$);
\item[(O)] (ends) each end of the orbit is either a \emph{Dirichlet end}, $t_-=0$ (resp.\ $t_+=\ell_0$), or a \emph{turning end}: $t_-\ge2\delta_0$,
$n_-\ge L(t_-+2\delta_0)$, $D_\mu=4A^2-(\mu-B)^2$ satisfies $D_\mu(t_-)=0$ and $D_\mu'\ge c_0$ on $[t_--\delta_0,t_-+\delta_0]$, $0<a_n\le C_0$, $|b_n|\le C_0$ on the \emph{far zone}
$\Phi_-=\{1\le n<n_-^0\}$, and the Fermi level is outside the band with a margin, $\sigma(b_n-\mu)\ge a_n+a_{n-1}+c_0$, for $1\le n\le n_-^0$ (the junction
site included: its link $a_{n_-^0-1}$ is a far-zone one), where
$\sigma=\pm1$ is the sign of $B-\mu$ at $t_-$ (resp.\ the mirror conditions at $t_+$; $\Phi_\pm=\emptyset$ at a Dirichlet end);
\item[(F$_g$)] $|\mu-b_n|\le2(1-\eta_0)\bar a_n$ on the \emph{orbit bulk} $\mathfrak B$, the sites $1\le n\le N$ with $n/L\in[t_-,t_+]$ at distance at
least $\delta_0$ from every turning end; here $\bar a_n=\sqrt{a_na_{n-1}}$, $a_0:=a_1$, $a_N:=a_{N-1}$;
\item[(C)] (cut) $L(t_-+\kappa)\le n_0\le L(t_+-\kappa)$.
\end{enumerate}
\end{definition}
With two Dirichlet ends and no layers ($n_-=0$, $n_+=N+1$) these are the chains with no turning point at the Fermi level.
Layers are needed only at turning ends; elsewhere they are optional and every statement holds for every admissible choice. If $A,B\in C^4([0,\ell_0])$ one may take $n_-=n_+$, a single layer, and (V) holds with $\kappa_V=1$; a single-well trap
has two turning ends and a half trap one of each (Sec.~\ref{sec:trap}). In the far zones nothing but the margin is asked: the hopping has no
lower bound there and its profile may vanish at the chain end, as for the Krawtchouk chain (Proposition~\ref{prop:bisp}(i)).

The bound $|\Delta^2a_n|+|\Delta^2b_n|\le C_0L^{-2}$ (called (S$_2$) below) implies (V) with $L^{-1}$. Condition (V) bounds only the total variation of the first differences, so
it also allows finitely many kinks (jumps of size $O(L^{-1})$ in $\Delta a$, $\Delta b$) and independent perturbations of every coefficient up to size $L^{-1-\kappa_V}$.
By Lemma~\ref{lem:ttwkb} below (with two Dirichlet ends, by Lemma~\ref{lem:noturn}, to which (F$_g$) gives the band
condition with $\eta_0/2$), consecutive levels near $\mu$ are $\asymp L^{-1}$ apart and the eigenvectors there are delocalized on the orbit bulk. So the
global class satisfies (S), (F), (N) of Definition~\ref{def:smoothcut}; the midgap $\mu_F$ of Definition~\ref{def:tt} satisfies $|\mu_F-\mu|\le C/L$, and
(F$_g$) and (O) hold at $\mu_F$ with $\eta_0/2$ and $c_0/2$ for large $L$.

\begin{definition}[Travel-time operator]\label{def:tt}
Let $n_F=\operatorname{rank}P$, $\mu_F=\frac12(E_{n_F}+E_{n_F+1})$ and $H=Y-\mu_F$, so that $P=\Id(H\le0)$; put $D=D_{\mu_F}$ on the layers,
and let $t_\pm$ now denote its zeros at turning ends. Define $\theta_n\in(0,\pi)$ by $2\bar a_n\cos\theta_n=\mu_F-b_n$ and
$w_n=(2\bar a_n\sin\theta_n)^{-1}$ for $n\in\mathfrak B$, with $w_0=w_1$ and $w_{N+1}=w_N$ at Dirichlet ends, and give the link joining $r-1$ and $r$
the weight $\varpi_r=\frac12(w_{r-1}+w_r)$, $n_-<r\le n_+$. The travel time from the left end of the orbit, in units of sites, is
\[
 \mathcal S(t)=L\int_{t_-}^t\frac{\dd t'}{\sqrt{D(t')}}\quad\Bigl(t_-\le t\le\frac{n_-}L\Bigr),\qquad
 \mathcal S_n=\mathcal S\Bigl(\frac{n_-}L\Bigr)+\sum_{n_-<r\le n}\varpi_r\quad(n_-\le n\le n_+),
\]
continued by $\mathcal S(t)=\mathcal S_{n_+}+L\int_{n_+/L}^t\dd t'/\sqrt D$ for $n_+/L\le t\le t_+$, and $\mathcal S_n=\mathcal S(n/L)$ on the layers. Put
$\mathcal T=\mathcal S(t_+)$, $\tau=\mathcal S/\mathcal T$ and $\omega_0=\pi L/\mathcal T$. The profile is $\mathcal G_n=\cos\pi\tau_n$ for $n/L\in[t_-,t_+]$, and
beyond a turning end $\mathcal G_n=\mathcal G(n/L)$ with $\mathcal G(t)=\cosh(\omega_0\int_t^{t_-}\dd t'/\sqrt{-D})$ for $n_-^0/L\le t<t_-$ and
$\mathcal G(t)=-\cosh(\omega_0\int_{t_+}^t\dd t'/\sqrt{-D})$ for $t_+<t\le n_+^0/L$, and $\mathcal G_n$ is constant on each far zone, equal to its value at
$n_-^0$ (resp.\ $n_+^0$). Put
\[
 g_n=\mathcal G_n-\tfrac12(\mathcal G_{n_0}+\mathcal G_{n_0+1}),\qquad T=gH+Hg,
\]
$\varphi=\theta_{n_0}$, $\Omega_T=2\sin\varphi\,(g_{n_0-1}+g_{n_0})a_{n_0-1}$ and $\hat A=\Omega_T^{-1}WTW|_{\operatorname{Ran}W}$.
Write $\tau_c=\frac12(\tau_{n_0}+\tau_{n_0+1})$, $\delta_c=\tau_{n_0+1}-\tau_{n_0}$ and $\nu(e)=(1+\e^{e})^{-1}$.
\end{definition}
With two Dirichlet ends and no layers, $\tau_n=\sum_{r\le n}\varpi_r/\sum_{r\le N+1}\varpi_r$. Here $w_n$ is the local inverse Fermi velocity, so $\tau$ is
the fraction of the classical travel time at the Fermi energy across the orbit, from its left end; in the layers it is the continuum travel time
and $\mathcal G$ extends through each simple turn as a $C^3$ function
(Lemma~\ref{lem:trapprofile}). With reflection through a Dirichlet node,
the travel-time increment from that node is odd. For the homogeneous
chain $\tau_n=n/(N+1)$ and $[T,P]=0$ exactly.

\subsection{The Sturm phase of the block}
\begin{lemma}[Exact decoupling and corner form]\label{lem:ttdecouple}
$[T,W]=0$, and $\hat A$ is a Jacobi matrix with positive links. In corner coordinates $j=n_0-n$ its entries are
$a^{\hat A}_j=(g_{n-1}+g_n)a_{n-1}/\Omega_T$ and $b^{\hat A}_j=2g_n(b_n-\mu_F)/\Omega_T$, with $c\le L\Omega_T\le C$. For
$j\le\kappa L/2$,
\begin{equation}
 \Bigl|a^{\hat A}_j-\frac{j+1}{2\sin\varphi}\Bigr|+\bigl|b^{\hat A}_j+(j+\tfrac12)\cot\varphi\bigr|
 \le C\frac{(j+1)^2}L .                                    \label{eq:ttcorner}
\end{equation}
Let $J'=n_0-1$ if the left end of the orbit is a Dirichlet end, and $J'=n_0-m_-$, $m_-=\lceil L(t_-+\delta_0)\rceil$, if it is a turning end. For
$C(1+|x|)\le j\le J'$ the block is elliptic at $x$, uniformly, and its coefficients (indexed by the corner coordinate, written $n$ as in Appendix~\ref{app:coeffdiff})
satisfy $|\Delta t_n|\le C[(1+|x|)n^{-2}+|x|L^{-1}n^{-1}+L^{-1}]$ and $|\Delta r_n|\le C(n^{-2}+L^{-2}+\varsigma_n)$ in the notation of \eqref{eq:coeffdiff}, where $\varsigma_n=\sum_{|m-(n_0-n)|\le2}|\Delta^2a_m|$ is the local second difference of the hopping ($r_n$ is built from $a_{n-1}/a_n$ and the ratio of two profile sums, so only $\Delta^2\log a$ enters; $\varsigma_n\le C/L$ by (S$_1$) and $\sum_n\varsigma_n\le5\mathcal V$), while the sums of
$|\Delta r_n|$ and of $|\Delta^2t_n|$ over $n_*<n\le J'$, which are what \eqref{eq:adiabatic} uses, are at most $C[(1+|x|)n_*^{-2}+|x|L^{-1}n_*^{-1}+n_*^{-1}+L^{-1}+\mathcal V]$
(the second differences contain cumulative averages of $|\Delta^2a|+|\Delta^2b|$, whose sum is bounded by Fubini).
\end{lemma}
\begin{proof}
$T_{n_0,n_0+1}=(g_{n_0}+g_{n_0+1})a_{n_0}=0$, and $T$ is tridiagonal, so $[T,W]=0$. Since $\mathcal G$ decreases (Lemma~\ref{lem:trapprofile}),
$g_n>0$ for $n\le n_0$. Write $G(\tau)=\cos\pi\tau$ and $\hat\varpi_r=\tau_r-\tau_{r-1}$. By (S$_1$) and (F$_g$),
$w_n$ is a smooth function of $(a_n,a_{n-1},b_n)$ on a compact set, and on the layers $\hat\varpi_r$ is a cell integral of the $C^4$ function
$L/(\mathcal T\sqrt D)$, with $D\ge c$ on $\mathfrak B$. So on $\mathfrak B$, $\hat\varpi\asymp L^{-1}$, $|\Delta\hat\varpi|\le CL^{-2}$
and $|\Delta^2\hat\varpi|\le CL^{-1}(|\Delta^2a|+|\Delta^2b|+L^{-2})$ at nearby sites, except at the junctions $n_\pm$ of a layer with the
discrete weights, where it is $O(L^{-2})$ (Lemma~\ref{lem:trapprofile}); the sum is $\le CL^{-1}(\mathcal V+L^{-1})$. Hence $s_j:=\tau_c-\tau_{n_0-j}=(j+\frac12)\delta_c(1+O((j+1)/L))$, with
$s_j/(j+\frac12)$ a weighted average of $\hat\varpi$ with relative first differences $O(L^{-1})$ and second differences of total mass $O(\mathcal V+L^{-1})$. Expanding $G$ about $\tau_c$ gives $g_{n_0-j}=\pi\sin(\pi\tau_c)s_j+O(s_j^2+\delta_c^2)$, and
$\Omega_T=2\sin\varphi\cdot2\pi\sin(\pi\tau_c)\delta_c\,a_{n_0-1}(1+O(L^{-1}))$. With $b_n-\mu_F=-2\bar a_n\cos\theta_n$ and
$\theta_{n_0-j}=\varphi+O(j/L)$ this gives \eqref{eq:ttcorner}. For the elliptic part,
\[
 \cos\theta^{\hat A}_j(0)=\frac{-b^{\hat A}_j}{2\sqrt{a^{\hat A}_ja^{\hat A}_{j-1}}}
 =\cos\theta_n\,\frac{2g_n}{\sqrt{(g_{n-1}+g_n)(g_n+g_{n+1})}}=\cos\theta_n\,(1+O(j^{-2}+L^{-1})),
\]
and $|x|/(2\sqrt{a^{\hat A}_ja^{\hat A}_{j-1}})\le C|x|/(j+1)$. Thus (F$_g$) gives
$|\cos\theta^{\hat A}_j(x)|\le1-\eta_0/2$ for $C(1+|x|)\le j\le J'$. Finally
$a^{\hat A}_j=(j+1)\mathfrak a_j$ and $b^{\hat A}_j=(2j+1)\mathfrak b_j$, where $\mathfrak a_j,\mathfrak b_j$ are built from
$a_n$, $b_n$, $s_j/(j+\frac12)$ and the smooth difference quotient $(G(\tau_c-s)-G(\tau_c))/s$, plus
$O(\delta_c/(j+1))$ relative terms from $\cos\pi\tau_c-\frac12(G(\tau_{n_0})+G(\tau_{n_0+1}))=O(\delta_c^2)$. Their relative
first differences are $O(L^{-1}+(Lj^2)^{-1})$, and the relative second differences are $O(L^{-2}+(Lj^3)^{-1})$ plus a term of total mass $O(\mathcal V+L^{-1})$. The computation of Appendix~\ref{app:coeffdiff} then gives the stated bounds.
\end{proof}

\begin{theorem}[Sturm phase of the travel-time block]\label{thm:ttphase}
In the global class, for every $0<c_*<1/6$ and $0<b<\min(1/3-2c_*,\kappa_V)$, with $X_L=L^{c_*}$, there is a continuous increasing phase
$\Theta$ on $[-2X_L,2X_L]$ whose integer-$\pi$ levels are exactly the eigenvalues $x_r$ of $\hat A$ in $[-2X_L,2X_L]$, such that for $|x|,|x'|\le2X_L$
\begin{equation}
 \Theta(x)-\Theta(x')=(x-x')\log(LF)-\arg\Gamma(\tfrac12+ix)+\arg\Gamma(\tfrac12+ix')+O(L^{-b}),\qquad
 F=\frac{4\sin\varphi\,\sin\pi\tau_c}{\pi L\delta_c}.                                              \label{eq:ttphase}
\end{equation}
Here $c\le F\le C$, and the spacing and counting statements of Proposition~\ref{prop:phasecore}(ii) hold on $[-2X_L,2X_L]$; so every eigenvalue in
$[-X_L,X_L]$ has both neighbours at distance $\ge c/\log L$, and $2\pi(x_{r+1}-x_r)=\frac{2\pi^2}{\log L}(1+o(1))$ on $|x|\le C'\log L$.
\end{theorem}
\begin{proof}
Apply Proposition~\ref{prop:phasecore}, with (D) if the left end of the orbit is a Dirichlet end and (D$'$) if it is a turning end,
to $\hat A$ in the corner coordinate $j$, with $J=n_0-1$, $J'$ of Lemma~\ref{lem:ttdecouple}, $M=2X_L$ and $n_*=\lceil L^{1/3}\rceil$
(so that $C_1(1+M)\le n_*\le L^{1/2}$ for $c_*$ small; the window is doubled so that the neighbours of eigenvalues in $[-X_L,X_L]$ are covered by (ii)).
Hypothesis (C) is \eqref{eq:ttcorner}. For (R), by Lemma~\ref{lem:ttdecouple} the block is uniformly elliptic for $C(1+|x|)\le j\le J'$,
$a^{\hat A}_j\asymp j+1$, and its coefficient bounds give $\sum_je_j\le C$ and $\varepsilon_R\le C(n_*^{-1}+L^{-1}+\mathcal V)$. For the slope, the
expansion of $\cos\theta^{\hat A}_j$ in the proof of Lemma~\ref{lem:ttdecouple} gives
$-\partial_x\theta^{\hat A}_j(0)=\Omega_T w_n(2g_n)^{-1}(1+O(j^{-2}+L^{-1}))$, and
$\Omega_T\mathcal T=2\pi\sin(\pi\tau_c)(1+O(L^{-1}))$, since $2a_{n_0-1}\sin\varphi\,w_{n_0}=1+O(L^{-1})$ and $w_n/\mathcal T=(\tau_n-\tau_{n-1})(1+O(L^{-1}))$ on $\mathfrak B$. The
sum over $n_*<j\le J'$ is therefore a Riemann sum for $\int_{\tau_{n_0-J'}}^{\tau_c-s_{n_*}}\pi\sin\pi\tau_c\,\dd\tau/(\cos\pi\tau-\cos\pi\tau_c)$,
with error $O(n_*^{-1}+n_*/L+L^{-1}\log L)$. The integrand has an elementary primitive,
\begin{equation}
 \int\frac{\pi\sin\pi\tau_c\,\dd\tau}{\cos\pi\tau-\cos\pi\tau_c}=\log\frac{\sin\frac\pi2(\tau_c+\tau)}{\sin\frac\pi2|\tau_c-\tau|}+\text{const}:                                  \label{eq:chordprim}
\end{equation}
differentiating, $\frac\pi2[\cot\frac\pi2(\tau_c+\tau)+\cot\frac\pi2(\tau_c-\tau)]=\frac\pi2\sin\pi\tau_c/(\sin\frac\pi2(\tau_c+\tau)\sin\frac\pi2(\tau_c-\tau))$ and $2\sin\frac\pi2(\tau_c+\tau)\sin\frac\pi2(\tau_c-\tau)=\cos\pi\tau-\cos\pi\tau_c$.
At a Dirichlet end $\tau_{n_0-J'}=\tau_1=O(L^{-1})$, and (D) holds: the far end is the Dirichlet end $n=0$ with the fictitious
link $(g_0+g_1)a_1/\Omega_T\asymp L$, so $D=S_J$ and $\|\partial_xD\|\le C/L$. At a turning end (D$'$) is Lemma~\ref{lem:farturn}, with $\lambda_*$ the same
integral over $[0,\tau_{m_-}]$ and $\varepsilon_D=(1+M)^2L^{-1}$ (integrate $\partial_x\beta=-\lambda_D+O(L^{-1})$ with $\lambda_D(x)-\lambda_D(0)=O((1+|x|)/L)$). Either way the integrals add up to, by \eqref{eq:chordprim},
\[
 \int_0^{\tau_c-s_{n_*}}\frac{\pi\sin\pi\tau_c\,\dd\tau}{\cos\pi\tau-\cos\pi\tau_c}
 =\log\frac{\sin\pi(\tau_c-\frac12s_{n_*})}{\sin\frac\pi2s_{n_*}}=\log\frac{2\sin\pi\tau_c}{\pi s_{n_*}}+O(s_{n_*}),
\]
and with $s_{n_*}=(n_*+\frac12)\delta_c(1+O(n_*/L))$ this is (R) with $\Lambda=2\sin(\pi\tau_c)/(\pi\delta_c)$ (with $\Lambda\e^{-\lambda_*}$, which the scale $LF_1$ of Proposition~\ref{prop:phasecore} turns back into $\Lambda$, at a turning end)
and $\varepsilon_S=n_*^{-1}+n_*/L+L^{-1}\log L$, and $2\Lambda\sin\varphi=LF$. The two largest matching errors in \eqref{eq:phaseerror}, $(1+M^2)/n_*$ and $(1+M)^2n_*^2/L$, are both $O(L^{2c_*-1/3})$ with this choice of $n_*$; all other terms are smaller, apart from $\mathcal V=O(L^{-\kappa_V})$. This gives the stated exponent, for either end. Part (i) of the proposition is \eqref{eq:ttphase} and (ii) the remaining
statements, with $c\le F\le C$ since $\delta_c\asymp L^{-1}$.
\end{proof}
The phase scale agrees with $LF$ in Eq.~\eqref{eq:mainF}, using the
orbit travel time $\mathcal T_{\rm orb}=\mathcal T/L$. With smooth
coefficients, $\mathcal T_{\rm orb}$ equals
$\int_{x_-}^{x_+}\dd x/v_F$ up to $O(L^{-1})$. Theorem~\ref{thm:cbglobal}
transfers the phase law to the central logits by matching them to
$2\pi x_r$.

\subsection{Levels near the Fermi energy and the commutator}
\begin{lemma}[Levels and eigenvectors near the Fermi energy]\label{lem:ttwkb}
In the global class let $\rho_n=\min(d_n^{-1/2},L^{1/3})$, with $d_n$ the distance of $n/L$ from the nearest turning end ($\rho_n=1$ if there is
none), and let $\mathcal T(E)$ be the travel time $\mathcal T$
of Definition~\ref{def:tt} computed at the energy $E$ in place of $\mu_F$. There are $\delta_1,C>0$ such that for large $L$:
\begin{enumerate}
\item[(i)] consecutive levels in $[\mu-\delta_1,\mu+\delta_1]$ satisfy $(E_{k+1}-E_k)\,\mathcal T(E_k)=\pi(1+O(L^{-1}+\mathcal V))$; in particular they are
$\asymp L^{-1}$ apart and $|\mu_F-\mu|\le C/L$. Moreover, for $0<\kappa'\le\frac12$, $\eta_0'=L^{\kappa'-1}$ and $k<l$ with $|E_k-\mu_F|,|E_l-\mu_F|\le\eta_0'$,
\begin{equation}
 (E_l-E_k)\,\mathcal T=\pi(l-k)\bigl(1+O(\eta_0')\bigr)+O(L^{-1}+\mathcal V).                                  \label{eq:ttgap}
\end{equation}
\item[(ii)] Let $\rho_n(E)$ be $\rho_n$ with $d_n$ replaced by the distance $d_n(E)$ of $n/L$ from the nearest turning end at the energy $E$ (the zero of
$D_E=4A^2-(E-B)^2$ near $t_\pm$), so $\rho_n=\rho_n(\mu)$. For all $n$ and $|E_k-\mu|\le\delta_1$, $\varphi_k(n)^2\le C\rho_n(E_k)/L$; hence
$\varphi_k(n)^2\le C\rho_n/L$ if moreover $|E_k-\mu|\le c_1\max(d_n,L^{-2/3})$, and in general only $\varphi_k(n)^2\le CL^{-2/3}$. For $T\in[L^{-1},\delta_1]$,
\begin{equation}
 \sum_{|E_k-\mu|\le T}\varphi_k(n)^2\le CT\rho_n.                                  \label{eq:ttwindow}
\end{equation}
In particular $\varphi_k(n)^2\le C/L$ on $\mathfrak B$ (delocalization), and $\sum_n\rho_n(E)\le CL$, $\sum_{d_n<\delta}\rho_n(E)\le C(L\sqrt\delta+L^{1/3})$ (in particular $\le C'L\sqrt\delta$ if $\delta\ge L^{-1}$), uniformly in $|E-\mu|\le\delta_1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $|E-\mu|\le2\delta_1$, with $\delta_1$ so small that (F$_g$) and (O) hold at $E$ with $\eta_0/2$ and $c_0/2$. Let $u(E)$ solve the recurrence with
$u_0=0$, $u_1=1$, and $f(E)$ the one with $f_{N+1}=0$, $f_N=1$, and use the unit-flux variables of Appendix~\ref{app:phase}:
$\Psi_n=\sqrt{a_n}(u_{n+1},u_n)^{\mathsf T}=S_nZ_n$, $Z_n=|Z_n|(\cos\alpha_n,\sin\alpha_n)^{\mathsf T}$, so that
$u_n=|Z_n|\cos\alpha_n/\sqrt{a_{n-1}}$.

\emph{(a) The orbit bulk.} On $\mathfrak B$, by (S$_1$), (V) and (F$_g$), $\sin\theta_n\ge c$, $\epsilon_n\le C/L$ and $\sum_n(|\Delta^2\theta_n|+|r_n-r_{n-1}|)\le C(L^{-1}+\mathcal V)$, so Lemma~\ref{lem:adtransport}(iii) (Eq.~\eqref{eq:adiabatic}) gives, for $n'<n$ in $\mathfrak B$ (starting at $n'=1$ at a Dirichlet left end),
\begin{equation}
 \alpha_n=\alpha_{n'}-\sum_{n'<r\le n}\theta_r+\tfrac12(\theta_n-\theta_{n'})+O(L^{-1}+\mathcal V),                    \label{eq:ttadiab}
\end{equation}
and $\mathcal N_n=|Z_n|^2r_n\sin\theta_n$ is constant on $\mathfrak B$ up to a factor $1+O(L^{-1}+\mathcal V)$. By the exact relation $u_n^2=\mathcal N_nw_n(E)(1+\cos2\alpha_n)$ (with $w_n=(2\bar a_n\sin\theta_n)^{-1}$),
$u_n^2=\mathcal N\,w_n(E)\,(1+\cos2\alpha_n)(1+O(L^{-1}+\mathcal V))$ there. Lemma~\ref{lem:adtransport}(ii) with $p_n=w_n$ (whose variation is $O(L^{-1})$ per step, and $\epsilon_n\le C/L$) gives $\sum w_n\cos2\alpha_n=O(1)$ over any stretch of $\mathfrak B$, so a stretch of $\mathfrak B$ carries the mass $\mathcal N[\sum w_n(E)+O(1)](1+O(L^{-1}+\mathcal V))$.

\emph{(b) The ends.} At a Dirichlet end (a) holds up to the end. At a turning left end Lemma~\ref{lem:turnmass} applies to the sites $i\le m_-=\lceil L(t_-+\delta_0)\rceil$ (in the layer or the far zone;
$\alpha(t,h)=A(t)$, $\beta(t,h)=B(t)$, $t_1=n_-^0/L$), and its $\mathcal N_u$ is comparable with $\mathcal N_{m_-}$ of (a). It gives
$\sum_{i\le m_-}u_i^2=\mathcal N[L\int_{t_-(E)}^{m_-/L}D_E^{-1/2}\dd t+O(1)]$ and $u_i^2\le C\mathcal N\rho_i$ for $i\le m_-$. The same holds for $f$ at the right end.

\emph{(c) Levels.} $E$ is an eigenvalue iff $Z^u_{n_0}\parallel Z^f_{n_0}$, i.e.\ iff
$\Theta(E)=\alpha^u_{n_0}(E)-\alpha^f_{n_0}(E)\in\pi\mathbb Z$ for continuous lifts of the two angles. The Wronskian identity \eqref{eq:wronskian}, with $E$ in place of $x$, for $u$ and $f$ at $j=n_0$ gives
$\Theta'(E)=\sum_{i\le n_0}u_i^2/\mathcal N_u+\sum_{i>n_0}f_i^2/\mathcal N_f+O(1)$ (the $O(1)$ is the $E$-dependence of $S_{n_0}$), which lies between $cL$ and $CL$ by (a), (b).
So $\Theta$ increases and consecutive eigenvalues are between $c/L$ and $C/L$ apart; hence $|\mu_F-\mu|\le C/L$.
For the spacing let $m=m_-$ at a turning left end and $m=1$ (where $u_1=1$, $u_2=(E-b_1)/a_1$, so $\alpha^u_1$ is smooth in $E$) at a Dirichlet one. By \eqref{eq:ttadiab} on $[m,n_0]$,
since $\partial_E\theta_r=-w_r(E)$ and $\partial_Ew_r=O(1)$,
\[
 \alpha^u_{n_0}(E')-\alpha^u_{n_0}(E)=\alpha^u_m(E')-\alpha^u_m(E)+(E'-E)\sum_{m<r\le n_0}w_r(E)+O\bigl(L|E'-E|^2+L^{-1}+\mathcal V\bigr),
\]
and at a turning end $\partial_E\alpha^u_m=\sum_{i\le m}u_i^2/\mathcal N_u+O(1)=L\int_{t_-(E)}^{m/L}D_E^{-1/2}\dd t+O(1)$ by (b), smooth
in $E$. Likewise from the right; and sums of $w_r(E)$ over a stretch of $\mathfrak B$ differ from its travel time in Definition~\ref{def:tt} by $O(1)$. Since
$\Theta$ increases by exactly $\pi$ between consecutive eigenvalues,
\[
 \pi=(E_{k+1}-E_k)\bigl[\mathcal T(E_k)+O(1+L|E_{k+1}-E_k|)\bigr]+O(L^{-1}+\mathcal V),
\]
which is the first statement of (i), since $E_{k+1}-E_k\le C/L$. The same identity between $E_k$ and $E_l$, with $\mathcal T(E_k)=\mathcal T+O(L\eta_0')$ and
$E_l-E_k\le C(l-k)/L$, is \eqref{eq:ttgap}.

\emph{(d) Eigenvectors.} At an eigenvalue the eigenvector is $u/\|u\|$, and on the right $u$ is the multiple of $f$ with the same $Z_{n_0}$. By (a), (b),
$u_i^2\le C\mathcal N\rho_i(E)$ for all $i$ (in (b) the layer, its turning end and $\rho$ are those of the energy $E$), while the stretch of $\mathfrak B$ of length $\ge\kappa L$ around the cut gives $\|u\|^2\ge c\mathcal NL$.
This is the first bound of (ii); the two sums over $n$ follow by comparing the truncated inverse-square-root singularity with its integral on each side of the turn, allowing $O(L^{1/3})$ for the nearest mesh points, and using $\int_I|t-t_\pm(E)|^{-1/2}\dd t\le C|I|^{1/2}$.
By (O) the turning ends move with the energy at a rate between $c$ and $C$, so $d_n(E)\ge\frac12 d_n$ for $|E-\mu|\le c_1d_n$, and
$d_n(E)\ge c|E-E^*_n|$ with $E^*_n$ the energy whose turning end is at $n/L$. For \eqref{eq:ttwindow}: if $T\le c_1\max(d_n,L^{-2/3})$, each level in the
window has $\varphi_k(n)^2\le C\rho_n/L$ and by (i) there are at most $C(1+LT)\le CLT$ of them; otherwise, the levels being $\ge c/L$ apart,
$\sum_{|E_k-\mu|\le T}\varphi_k(n)^2\le C\int_{|E-\mu|\le2T}\min(L^{1/3},|E-E^*_n|^{-1/2})\dd E\le C\sqrt T\le C'T\rho_n$, because then
$T\ge c_1\max(d_n,L^{-2/3})=c_1\rho_n^{-2}$. The pointwise bound with $\rho_n$ in place of $\rho_n(E_k)$ is false for $|E_k-\mu|\gg d_n$: a level whose own
turning end lies at $n/L$ has $\varphi_k(n)^2\asymp L^{-2/3}$ there.
\end{proof}

\begin{lemma}[Schur multipliers]\label{lem:schur}
Let $x_k>0$ and $y_l>0$ be two families of numbers, and for a function $M$ of the pairs put $(M\circ Z)_{lk}=M(x_k,y_l)Z_{lk}$. Write $\|M\|_{\rm S}$ for the norm of $Z\mapsto M\circ Z$ on
operators; it is submultiplicative, and $\|M\|_{\rm S}\le\int\sup|\phi_t||\psi_t|\,\dd|\mu|(t)$ if $M(x,y)=\int\phi_t(x)\psi_t(y)\,\dd\mu(t)$.
\begin{enumerate}
\item[(i)] $\bigl\|\tfrac{(y-x)^2}{(x+y)^2}\bigr\|_{\rm S}\le2$.
\item[(ii)] Let $\chi$ be smooth, $\chi=0$ on $(-\infty,\frac54]$ and $\chi=1$ on $[\frac32,\infty)$, and $\psi(r)=1+\chi(r)/(r^2-1)$. There is an absolute constant $C_\psi$ with
$\|\psi((x+y)/\omega)\|_{\rm S}\le C_\psi$ for every $\omega>0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) $\frac{(y-x)^2}{(x+y)^2}=\tanh^2\frac u2=1-\operatorname{sech}^2\frac u2$ with $u=\log(y/x)$, and $\operatorname{sech}^2\frac u2=\int\hat s(t)\e^{\mathrm itu}\dd t$ with
$\hat s(t)=2t/\sinh\pi t>0$ and $\int\hat s=1$. Since $\e^{\mathrm itu}=y^{\mathrm it}x^{-\mathrm it}$ has norm one as a multiplier, $\|\cdot\|_{\rm S}\le1+\int\hat s=2$.
(ii) $\psi-1=\chi/(r^2-1)$ is smooth with $O(r^{-2})$ decay of all derivatives, so $\hat\varphi\in L^1$ for $\varphi=\psi-1$, and $\psi((x+y)/\omega)=1+\int\hat\varphi(t)\e^{\mathrm it x/\omega}\e^{\mathrm ity/\omega}\dd t$.
\end{proof}

The commutator bound rests on an identity at the Fermi surface. For the symbol $E(x,\xi)=b+2a\cos\xi-\mu_F$ the principal symbol of $\operatorname{ad}_H^2(g)$ is a polynomial of degree two in $\cos\xi$, equal on $E=0$ to
$\omega^2\cos\pi\tau$, because $E_\xi\,\partial_x\tau=1/\mathcal T$ is constant along the Fermi orbit. A degree-two polynomial vanishing at the zero of
the linear polynomial $E$ is $E$ times a linear polynomial, i.e.\ $\{H,B_1\}$ with a tridiagonal $B_1$; the lemma makes this exact on the lattice, with an error one order smaller.

\begin{lemma}[Fermi-surface division]\label{lem:fsdiv}
In the global class put $\varsigma_n=|\Delta^2a_n|+|\Delta^2b_n|$, $\omega=\pi/\mathcal T\asymp L^{-1}$, $c=\operatorname{diag}(\mathcal G_n)$ and
\[
 Q=\operatorname{ad}_H^2(g)-\omega^2c .
\]
There are a real symmetric tridiagonal matrix $B_1$ and a real symmetric pentadiagonal matrix $R$ with
\[
 Q=\{H,B_1\}+R,\qquad\|B_1'\|\le CL^{-2},\qquad\sum_{n,m\notin\mathcal E_t}\sqrt{\rho_n\rho_m}\,|R_{nm}|\le C(L^{-2}+L^{-1}\mathcal V),
\]
with $\rho$ of Lemma~\ref{lem:ttwkb}, $\mathcal E_t$ the far zones together with the sites within distance $8$ of them, and $B_1'$ the matrix $B_1$ with the entries that have an index in
$\mathcal E_t$ set to $0$ (those entries are $O(L^{-1})$: $\mathcal G$ is frozen at the edge of a far zone, so $\Delta^2g=O(L^{-1})$ there; $B_1'=B_1$ without turning ends).
More precisely, all entries of $R$ are $O(L^{-2})$, except that those with an index in $\mathcal E_t$ are $O(1)$; and
$R_{nm}=O\bigl(L^{-1}(L^{-2}+\sum_{|j-n|\le6}\varsigma_j)\bigr)$ for $9\le n,m\le N-8$ at distance at least $5$ from the junctions $n_\pm$ of a layer with the discrete weights.
\end{lemma}
\begin{proof}
Write $h=L^{-1}$, $B_n=b_n-\mu_F$, $\Delta B_n=B_{n+1}-B_n$, $p_n=g_{n+1}-g_n$, $\Delta^2g_n=p_{n+1}-p_n$ (at a Dirichlet end $g_0$ and $g_{N+1}$ are the node values).
Let $\mathcal E=\mathcal E_t\cup\{n\le8\}\cup\{n\ge N-8\}\cup\{n:|n-n_\pm|\le4\}$, the last set only for a junction $0<n_-<n_+$ or $n_-<n_+<N+1$. For $n\notin\mathcal E$ put
$\varepsilon_2=\varepsilon_2(n)=L^{-2}+\sum_{|j-n|\le6}\varsigma_j$: the entries $R_{nm}$, $|m-n|\le2$, involve the coefficients only at sites within distance $4$ of $n$, and
$\varepsilon_2$ bounds their second differences there.

\emph{Step 1: the data.} By (S$_1$), $|\Delta a|,|\Delta b|\le Ch$ off the far zones. Between the junctions, $w_n=(4a_na_{n-1}-B_n^2)^{-1/2}$ is a smooth function of
$(a_n,a_{n-1},b_n)$ on a compact set by (F$_g$), so $|\Delta w|,|\Delta\varpi|\le Ch$ and $|\Delta^2w|,|\Delta^2\varpi|\le C\varepsilon_2$ near $n\notin\mathcal E$. There
$u_n=\pi\tau_n$ has the increments $\delta_n=u_{n+1}-u_n=\omega\varpi_{n+1}$, so $\delta_n\asymp h$, $|\Delta\delta|\le Ch^2$, $|\Delta^2\delta|\le Ch\varepsilon_2$, and, for
$g=\cos u-c_{\rm cut}$, $|p_n|\le Ch$, $|\Delta^2g_n|\le Ch^2$ and $|\Delta^3g_n|\le Ch\varepsilon_2$. On a layer, Lemma~\ref{lem:trapprofile} and $A,B\in C^4$ give
$|\Delta^kg_n|\le Ch^k$ and $|\Delta^ka_n|+|\Delta^kb_n|\le Ch^k$ for $k\le3$, so the same bounds hold there with $\varepsilon_2\ge h^2$; and across a junction
$|p_n|\le Ch$, $|\Delta^2g_n|\le Ch^2$ still hold (Lemma~\ref{lem:trapprofile}). The matrix $\operatorname{ad}_H^2(g)$ has the entries
$(\operatorname{ad}_H^2g)_{nm}=\sum_pH_{np}H_{pm}(g_m-2g_p+g_n)$, namely
\[
 Q_{n,n+2}=a_na_{n+1}\Delta^2g_n,\quad Q_{n,n+1}=-a_np_n\Delta B_n,\quad Q_{nn}=-2(a_n^2p_n-a_{n-1}^2p_{n-1})-\omega^2c_n,
\]
(at the ends the term with the absent link is missing). All of them are $O(h^2)$, except that $Q_{11}$ and $Q_{NN}$
contain $p_1$ and $p_{N-1}$ alone. These are $O(h^2)$ at a Dirichlet end, because $\tau_1,\tau_2=O(h)$ there and $\cos'(0)=0$ or, in a layer, $\mathcal G'=0$ at the node
(Lemma~\ref{lem:trapprofile}); a chain end beyond a turning end lies in $\mathcal E_t$.

\emph{Step 2: the matrix $B_1$.} For $1\le n\le N-1$ put $\kappa_n=\frac14(\Delta^2g_{n-1}+\Delta^2g_n)$, $\gamma_n=a_n\kappa_n$ and $r_n=-p_n\Delta B_n-\kappa_n(B_n+B_{n+1})$; put $\beta_n=\frac14(r_{n-1}+r_n)$ for $2\le n\le N-1$,
$\beta_1=\frac12r_1$, $\beta_N=\frac12r_{N-1}$. Let $B_1$ have diagonal $\beta_n$ and off-diagonal entries $\gamma_n$ at $(n,n+1)$. All entries with no index in $\mathcal E_t$ are $O(h^2)$, so $\|B_1'\|\le CL^{-2}$; the others are $O(h)$. For the anticommutator,
\begin{align*}
 \{H,B_1\}_{n,n+2}&=a_n\gamma_{n+1}+a_{n+1}\gamma_n,\\
 \{H,B_1\}_{n,n+1}&=a_n(\beta_n+\beta_{n+1})+\gamma_n(B_n+B_{n+1}),\\
 \{H,B_1\}_{nn}&=2B_n\beta_n+2a_n\gamma_n+2a_{n-1}\gamma_{n-1}.
\end{align*}
Let $R=Q-\{H,B_1\}$. It is pentadiagonal, and by Steps 1 and 2 every entry is $O(h^2)$, except those with an index in $\mathcal E_t$, which are $O(1)$.
It remains to show $|R_{nm}|\le Ch\varepsilon_2(n)$ for $n,m\notin\mathcal E$. Then the sum follows: where $d_n\ge\delta_0$, $\rho_n\le\delta_0^{-1/2}$, and
$N\le C_0L$ and $\sum_n\sum_{|j-n|\le6}\varsigma_j\le13\mathcal V$ give $Ch\sum_n\varepsilon_2(n)\le C(L^{-2}+L^{-1}\mathcal V)$; where $d_n<\delta_0$ the sites lie
inside a layer, by (O), so $\varepsilon_2\le Ch^2$, and $\sum_n\rho_n\le CL$ (Lemma~\ref{lem:ttwkb}(ii)) gives $CL^{-2}$; and the $O(1)$ entries with an
index in $\mathcal E\setminus\mathcal E_t$ are $O(h^2)$, with $\rho\le C$.

\emph{Step 3: the off-diagonal entries.} Since $\gamma_n=a_n\kappa_n$, $R_{n,n+2}=a_na_{n+1}(\Delta^2g_n-\kappa_n-\kappa_{n+1})=-\frac14a_na_{n+1}(\Delta^3g_n-\Delta^3g_{n-1})=O(h\varepsilon_2)$.
By the definition of $r_n$, $Q_{n,n+1}-\gamma_n(B_n+B_{n+1})=a_nr_n$, so $R_{n,n+1}=a_n[r_n-\frac14(r_{n-1}+2r_n+r_{n+1})]=-\frac14a_n(r_{n+1}-2r_n+r_{n-1})$, and $|r_{n+1}-r_n|\le C(|\Delta p||\Delta B|+|p||\Delta^2B|+|\Delta\kappa|+|\kappa||\Delta B|)\le Ch\varepsilon_2$, so $R_{n,n+1}=O(h\varepsilon_2)$.

\emph{Step 4: the diagonal entries reduce to a symbol at the Fermi point.} Put $\cos\theta_n:=-B_n/(2\bar a_n)$ and $\cos2\theta_n:=2\cos^2\theta_n-1$; on
$\mathfrak B$ these are the cosines of the Fermi angle, and on the forbidden side of a layer they are rational in the coefficients and need not lie in
$[-1,1]$. By the same relation $a_nr_n=Q_{n,n+1}-\gamma_n(B_n+B_{n+1})$, and $a_n=\bar a_n(1+O(h))$, $B_{n\pm1}=B_n+O(h)$,
\[
 2B_n\beta_n=\tfrac12B_n(r_{n-1}+r_n)=-\cos\theta_n(Q_{n-1,n}+Q_{n,n+1})-\frac{B_n^2}{\bar a_n}(\gamma_{n-1}+\gamma_n)+O(h^3).
\]
Moreover $\bar a_n(\gamma_{n-1}+\gamma_n)=\bar a_n^2(\kappa_{n-1}+\kappa_n)+O(h^3)=\bar a_n^2\Delta^2g_{n-1}+O(h\varepsilon_2)=Q_{n-1,n+1}+O(h\varepsilon_2)$, since $\kappa_{n-1}+\kappa_n=\Delta^2g_{n-1}+\frac14(\Delta^3g_{n-1}-\Delta^3g_{n-2})$ and $a_{n-1}a_n=\bar a_n^2$. With $B_n^2/\bar a_n-2\bar a_n=2\bar a_n\cos2\theta_n$ this gives
\[
 R_{nn}=q_n+O(h\varepsilon_2),\qquad q_n:=Q_{nn}+\cos\theta_n(Q_{n-1,n}+Q_{n,n+1})+2\cos2\theta_n\,Q_{n-1,n+1}.
\]
(Up to $O(h^3)$, $q_n$ is the symbol $\sum_kQ_{n,n+k}\e^{\mathrm ik\theta_n}$ of $Q$ at the Fermi momentum.)

\emph{Step 5: $q_n=O(h\varepsilon_2)$ between the junctions.} Put $s=\sin u_n$, $c=\cos u_n$, $\delta_+=\delta_n$, $\delta_-=\delta_{n-1}$. Then $p_n=-s\sin\delta_+-c(1-\cos\delta_+)$, $p_{n-1}=-s\sin\delta_-+c(1-\cos\delta_-)$, and inserting the entries of Step 1 gives $q_n=s\,S_n+c\,C_n$ with
\begin{align*}
 S_n&=2(a_n^2\sin\delta_+-a_{n-1}^2\sin\delta_-)+\cos\theta_n\bigl(a_n\Delta B_n\sin\delta_++a_{n-1}\Delta B_{n-1}\sin\delta_-\bigr)\\
 &\quad-2a_{n-1}a_n\cos2\theta_n(\sin\delta_+-\sin\delta_-),\\
 C_n&=2\bigl[a_n^2(1-\cos\delta_+)+a_{n-1}^2(1-\cos\delta_-)\bigr]-\omega^2\\
 &\quad+\cos\theta_n\bigl(a_n\Delta B_n(1-\cos\delta_+)-a_{n-1}\Delta B_{n-1}(1-\cos\delta_-)\bigr)\\
 &\quad-2a_{n-1}a_n\cos2\theta_n(2-\cos\delta_+-\cos\delta_-).
\end{align*}
\emph{The coefficient $C_n$.} Up to $O(h^3)$, $C_n=a_n^2\delta_+^2+a_{n-1}^2\delta_-^2-\omega^2-a_{n-1}a_n\cos2\theta_n(\delta_+^2+\delta_-^2)$. With $\delta_\pm=\omega\varpi_{n+1},\omega\varpi_n$, $\varpi_{n+1},\varpi_n=w_n+O(h)$ and $a_n,a_{n-1}=\bar a_n+O(h)$,
\[
 C_n=\omega^2\bigl[2\bar a_n^2(1-\cos2\theta_n)w_n^2-1\bigr]+O(h^3)=\omega^2\bigl[(2\bar a_nw_n\sin\theta_n)^2-1\bigr]+O(h^3)=O(h^3),
\]
because $2\bar a_nw_n\sin\theta_n=1$. This is the statement that $\omega^2$ is the square of the Fermi frequency.

\emph{The coefficient $S_n$.} Since $\sin\delta=\delta+O(h^3)$, $S_n=\omega\Sigma_n+O(h^3)$, with
$\Sigma_n=2(a_n^2\varpi_{n+1}-a_{n-1}^2\varpi_n)+\cos\theta_n(a_n\Delta B_n\varpi_{n+1}+a_{n-1}\Delta B_{n-1}\varpi_n)-2a_{n-1}a_n\cos2\theta_n(\varpi_{n+1}-\varpi_n)$, and we show $\Sigma_n=O(\varepsilon_2)$.
Put $A'=a_n-a_{n-1}$, $B'=\frac12(B_{n+1}-B_{n-1})$, $W=\varpi_{n+1}-\varpi_n=\frac12(w_{n+1}-w_{n-1})$, $w=w_n$. All first differences are $O(h)$ and all second differences $O(\varepsilon_2)$, and
$a_n^2-a_{n-1}^2=2\bar a_nA'+O(h^3)$, $\varpi_{n+1}+\varpi_n=2w+O(\varepsilon_2)$. Hence
\[
 \Sigma_n=4\bar a_nwA'+2\bar a_n^2W(1-\cos2\theta_n)+2\bar a_nw\cos\theta_nB'+O(\varepsilon_2)=4\bar a_nwA'+w^{-2}W-wB_nB'+O(\varepsilon_2),
\]
using $4\bar a_n^2\sin^2\theta_n=w^{-2}$ and $2\bar a_n\cos\theta_n=-B_n$. The exact relation $w_j^{-2}=4a_ja_{j-1}-B_j^2$ gives
$w_{n+1}^{-2}-w_{n-1}^{-2}=4(a_{n+1}a_n-a_{n-1}a_{n-2})-(B_{n+1}^2-B_{n-1}^2)$. Here $a_{n+1}a_n-a_{n-1}a_{n-2}=2A'(a_n+a_{n-1})+O(\varepsilon_2)=4\bar a_nA'+O(\varepsilon_2)$
and $B_{n+1}^2-B_{n-1}^2=4B_nB'+O(\varepsilon_2)$, while the left side is $-4w^{-3}W+O(h\varepsilon_2)$. So $w^{-2}W=-w(4\bar a_nA'-B_nB')+O(\varepsilon_2)$, and
$\Sigma_n=4\bar a_nwA'-4\bar a_nwA'+wB_nB'-wB_nB'+O(\varepsilon_2)=O(\varepsilon_2)$. Therefore $S_n=O(h\varepsilon_2)$ and $q_n=O(h\varepsilon_2)$.

\emph{Step 5$'$: $q_n=O(h^3)$ on a layer.} Inserting the entries of $Q$ and $a_{n-1}a_n=\bar a_n^2$, with $D_n=4a_na_{n-1}-B_n^2$,
\[
 q_n=-D_n\Delta^2g_{n-1}-2(a_n-a_{n-1})(a_np_n+a_{n-1}p_{n-1})+\frac{B_n}{2\bar a_n}(a_np_n\Delta B_n+a_{n-1}p_{n-1}\Delta B_{n-1})-\omega^2c_n
\]
exactly, with no $w_n$. Taylor expansion at $t=n/L$ (primes on $A,B,D,\mathcal G$ now denote $t$-derivatives; $\Delta^2g_{n-1}=h^2\mathcal G''+O(h^3)$, $a_np_n+a_{n-1}p_{n-1}=2\bar a_nh\mathcal G'+O(h^3)$,
$a_np_n\Delta B_n+a_{n-1}p_{n-1}\Delta B_{n-1}=2\bar a_nh^2B'\mathcal G'+O(h^4)$, $D_n=D(t)+O(h)$) gives, with $\omega=h\omega_0$,
$q_n=-h^2[D\mathcal G''+(4AA'-(B-\mu_F)B')\mathcal G'+\omega_0^2\mathcal G]+O(h^3)=-h^2[D\mathcal G''+\frac12D'\mathcal G'+\omega_0^2\mathcal G]+O(h^3)$,
which is $O(h^3)$ by \eqref{eq:trapode}. With Step 4 this gives $R_{nn}=O(h\varepsilon_2)$ for $n\notin\mathcal E$.
\end{proof}
No third difference of $a$ or $b$ enters between the junctions; $C^4$ is used only on the layers.

\begin{proposition}[Commutator bound]\label{prop:ttcomm}
In the global class,
\[
 \|[T,P]\|\le C(L^{-2}+L^{-1}\mathcal V)\le CL^{-1-\kappa_V},\qquad\|[\hat A,C]\|\le C(L^{-1}+\mathcal V)\le CL^{-\kappa_V}.
\]
In particular, if $|\Delta^2a_n|+|\Delta^2b_n|\le\nu_*$ at all but $m_0$ sites, then $\|[T,P]\|\le C(L^{-2}+\nu_*)$ and $\|[\hat A,C]\|\le C(L^{-1}+L\nu_*)$, with $C$ depending on $m_0$; under (S$_2$) at all but finitely many sites (for instance for $C^4$ coefficients) these are $CL^{-2}$ and $CL^{-1}$.
\end{proposition}
\begin{proof}
Consider the cross pairs $(l,k)$, $l>n_F\ge k$, with $x_k=\mu_F-E_k>0$, $y_l=E_l-\mu_F>0$ and $s=x_k+y_l=E_l-E_k$. Since $[H,P]=0$, $[T,P]=X-X^*$ with $X=(1-P)TP$, $X_{lk}=(y_l-x_k)g_{lk}$ on the cross block, and $\|[T,P]\|=\|X\|$.

\emph{Spacing.} (a) For levels in $[\mu-\delta_1,\mu+\delta_1]$, $E_l-E_k\ge c(l-k)/L$ by Lemma~\ref{lem:ttwkb}(i). (b) For $(l,k)\ne(n_F+1,n_F)$ one has $s\ge\frac32\omega$ for large $L$: if $E_k,E_l$ lie within $\eta_0'=L^{-4/5}$ of
$\mu_F$, then \eqref{eq:ttgap} with $l-k\ge2$ and $\mathcal V\le C_0L^{-\kappa_V}$ gives $s=\omega(l-k)(1+O(\eta_0'))+O(L^{-1-\kappa_V})\ge1.9\,\omega$; otherwise $s>\eta_0'\gg\omega$.
(c) The pair $(n_F+1,n_F)$ has $x=y$ by the choice of $\mu_F$, so $X_{n_F+1,n_F}=0$.

\emph{The identity.} Let $l\ne k$. Then $(\operatorname{ad}_H^2g)_{lk}=s^2g_{lk}$, $(\omega^2c)_{lk}=\omega^2g_{lk}$ and $\{H,B_1\}_{lk}=(E_l+E_k-2\mu_F)(B_1)_{lk}=(y_l-x_k)(B_1)_{lk}$. So Lemma~\ref{lem:fsdiv} gives, on the cross block,
$(s^2-\omega^2)g_{lk}=(y-x)(B_1)_{lk}+R_{lk}$. With $\psi$ of Lemma~\ref{lem:schur}, $\psi(s/\omega)=s^2/(s^2-\omega^2)$ for $s\ge\frac32\omega$, so for all cross pairs (both sides vanish for the pair of (c))
\[
 X_{lk}=M_b(x_k,y_l)(B_1)_{lk}+M_a(x_k,y_l)R_{lk},\qquad M_b=\frac{(y-x)^2}{(x+y)^2}\,\psi\bigl(\tfrac{x+y}\omega\bigr),\quad M_a=\frac{y-x}{(x+y)^2}\,\psi\bigl(\tfrac{x+y}\omega\bigr).
\]
By Lemma~\ref{lem:schur}, $\|M_b\|_{\rm S}\le2C_\psi$, so the $B_1'$-part of the $B_1$-term has norm at most $2C_\psi\|B_1'\|\le CL^{-2}$; its part $B_1-B_1'$, $O(L)$ entries $O(L^{-1})$ with an index in $\mathcal E_t$, is bounded with the $R$-entries in $\mathcal E_t$ below ($\|M_b\|_{\rm S}\le2C_\psi$ in place of $\|M_a\|_{\rm S}\le CL$).

\emph{The $R$-term.} It is $\sum_{i,j}R_{ij}Z^{ij}$ with $Z^{ij}_{lk}=M_a(x_k,y_l)\varphi_l(i)\varphi_k(j)$ on the cross pairs. Let first $i,j\notin\mathcal E_t$.
If $E_k,E_l\in[\mu-\delta_1,\mu+\delta_1]$, then $|M_a|\le(\sup\psi)/s$ by $|y-x|\le s$, so $|Z^{ij}_{lk}|\le Ca_lb_k/(x_k+y_l)$ with $a_l=|\varphi_l(i)|$, $b_k=|\varphi_k(j)|$.
By \eqref{eq:ttwindow} (with $x_k,y_l\ge c/L$ and $|\mu_F-\mu|\le C/L$) the measures $\beta=\sum_kb_k^2\delta_{x_k}$, $\alpha=\sum_la_l^2\delta_{y_l}$ satisfy
$\beta([0,T])\le C\rho_jT$, $\alpha([0,T])\le C\rho_iT$ for all $T>0$. For a decreasing $f$ with $Tf(T)\to0$ at $0$ and $\infty$,
$\int f\dd\beta=\int_0^\infty\beta([0,T])(-f'(T))\dd T\le C\rho_j\int_0^\infty f$; with $f(x)=x^{-1/2}/(x+y)$ this gives
$\sum_kb_k^2x_k^{-1/2}/(x_k+y)\le\pi C\rho_jy^{-1/2}$, and likewise for $\alpha$. So the Schur test with the vectors $(a_ly_l^{-1/2})$, $(b_kx_k^{-1/2})$ bounds this part
by $\pi C\sqrt{\rho_i\rho_j}$ (a weighted Hilbert inequality; the pointwise bound of Lemma~\ref{lem:ttwkb}(ii) with $\rho_i$ fails for the levels far from $\mu$). For the remaining pairs $s\ge\delta_1/2$, so $|M_a|\le C$ and $\|Z^{ij}\|_{\rm HS}\le C(\sum_l\varphi_l(i)^2)^{1/2}(\sum_k\varphi_k(j)^2)^{1/2}=C$.
So $\|Z^{ij}\|\le C\sqrt{\rho_i\rho_j}$, and by Lemma~\ref{lem:fsdiv} these entries contribute at most $C(L^{-2}+L^{-1}\mathcal V)$.
Let now $i$ or $j$ lie in $\mathcal E_t$, at the left end say, beyond the turning end $t_-$; then both lie in $\mathcal E_t$ or within $2$ sites of it.
By (O), and by $D\le-c$ on $[t_--\delta_0,t_--\delta_0/2]$, the Fermi level is outside the local band on the sites $n\le L(t_--\delta_0/2)$ with a margin,
$\sigma(b_n-E)\ge a_n+a_{n-1}+c$ for $|E-\mu_F|\le\delta_1$. Let $\sigma=1$. Then the margin holds at every level $E\le\mu_F$, and by Lemma~\ref{lem:margin}(a) the eigenvector, which vanishes at $n=0$, has
$|\varphi(n+1)|\ge(1+c/C_0)|\varphi(n)|$ there, so it decays geometrically from $L(t_--\delta_0/2)$
towards the chain end, and $\|Pe_n\|^2=\sum_{E_k\le\mu_F}\varphi_k(n)^2\le CL\e^{-cL}$ for $n$ in or near $\mathcal E_t$; if $\sigma=-1$, the same holds for $\|(1-P)e_n\|$. Here $Z^{ij}=M_a\circ((1-P)e_ie_j^{\mathsf T}P)$, and since $x_k,y_l\ge\gamma_0=\frac12(E_{n_F+1}-E_{n_F})\ge c/L$, the representation
$\frac{y-x}{(x+y)^2}=\int_0^\infty(t\,y\e^{-ty})\e^{-tx}\dd t-\int_0^\infty\e^{-ty}(t\,x\e^{-tx})\dd t$ with Lemma~\ref{lem:schur} gives
$\|M_a\|_{\rm S}\le C_\psi\cdot2\int_0^\infty\sup_{y\ge\gamma_0}(ty\e^{-ty})\e^{-t\gamma_0}\dd t\le C/\gamma_0\le CL$. So $\|Z^{ij}\|\le CL^{3/2}\e^{-cL/2}$, and these $O(L)$
entries, each $O(1)$, contribute at most $CL^{5/2}\e^{-cL/2}$. The end $n=N$ is treated in the same way.
Altogether $\|[T,P]\|=\|X\|\le C(L^{-2}+L^{-1}\mathcal V)$, which is at most $CL^{-1-\kappa_V}$ since $\kappa_V\le1$ and $\mathcal V\le C_0L^{-\kappa_V}$, and $[\hat A,C]=\Omega_T^{-1}W[T,P]W$ with $\Omega_T\ge c/L$.
For the last statement, $|\Delta^2a_n|+|\Delta^2b_n|\le2C_0/L$ by (S$_1$) gives $\mathcal V\le Cm_0L^{-1}+C_0L\nu_*$.
\end{proof}
The exponent is sharp: numerically, on four test chains $L^2\|[T,P]\|$ does not decay; the term $M_b\circ B_1$ is of exactly this size, since $\cos\pi\tau$ is a commutant only to the order at which $B_1=0$.
The profile itself is forced: no other smooth function of the travel time gives a commutator below the level scale (Proposition~\ref{prop:rigid}, proved in Sec.~\ref{sec:gluing} from the matrix elements of Lemma~\ref{lem:ttmat}).

\subsection{Calibration and the far block}
\begin{lemma}[Kernel decay]\label{lem:kd}
In the global class, for each integer $i\ge0$ and $F_i(E)=E^i\Id(E\le0)$,
$|F_i(H)(n,m)|\le C_i\sqrt{\rho_n\rho_m}\,(1+|n-m|)^{-i-1}$ for all $n,m$, with $\rho$ of Lemma~\ref{lem:ttwkb} ($\rho=1$ without turning ends).
\end{lemma}
\begin{proof}
Split $F_i=F_i\chi+F_i(1-\chi)$ with $\chi$ smooth, $\chi=1$ on $[-\delta_1/2,\delta_1/2]$, $\operatorname{supp}\chi\subset[-\delta_1,\delta_1]$.
The second function is smooth on the spectrum, so its kernel decays faster than any power (and $\rho\ge c$), by the
Helffer--Sjöstrand formula, Combes--Thomas bounds~\cite{CombesThomas}, and the expansion of $\operatorname{ad}^k_X(H-z)^{-1}$ into
products of $k+1$ resolvents and $k$ copies of $[H,X]$. Write
$F_i\chi=\sum_{s\ge0}\psi_s$ with $\psi_s(E)=E^i\chi(E)\beta(2^s|E|/\delta_1)\Id(E<0)$, $\beta$ a smooth dyadic partition, so that
$\psi_s$ is supported where $|E|\asymp\eta_s=2^{-s}\delta_1$ and $|\psi_s^{(q)}|\le C_q\eta_s^{i-q}$. If $\eta_s<c/(4L)$, then
$\psi_s(H)=0$ by Lemma~\ref{lem:ttwkb}(i). Otherwise the spectral sum, the Cauchy--Schwarz inequality and \eqref{eq:ttwindow} with $T=3\eta_s$ ($|\mu_F-\mu|\le C/L\le C'\eta_s$) give
$|\psi_s(H)(n,m)|\le C\eta_s^{i+1}\sqrt{\rho_n\rho_m}$. For $k\ge1$ use the Helffer--Sjöstrand formula~\cite{Davies} with an almost-analytic
extension of order $k+1$ supported in $|\operatorname{Im}z|\le2\eta_s$. Then $|\bar\partial\tilde\psi_s|\le C\eta_s^{i-k-2}|\operatorname{Im}z|^{k+1}$,
and $|\bar\partial\tilde\psi_s|\le C\eta_s^{i-1}$ where the cutoff varies. On the support, $|\operatorname{Re}z-\mu_F|\le C\eta_s$ and $0<y=|\operatorname{Im}z|\le2\eta_s$; splitting the levels into the shells $|E_k-\operatorname{Re}z|\in[2^jy,2^{j+1}y)$,
each inside a window of half-width $C\eta_s+2^{j+1}y$ around $\mu$, \eqref{eq:ttwindow} gives
$\operatorname{Im}G(n,n;z)\le C\rho_n\sum_j(\eta_s+2^jy)y/(4^jy^2)\le C\rho_n(1+\eta_s/y)$ (the levels farther than $\delta_1$ from $\mu$ contribute $Cy$). The Ward identity
$\|(H-z)^{-1}e_n\|^2=\operatorname{Im}G(n,n;z)/\operatorname{Im}z$, applied to the two outer resolvents, gives
$|(\operatorname{ad}_X^k(H-z)^{-1})(n,m)|\le C\sqrt{\rho_n\rho_m}\,y^{-k}(1+\eta_s/y)$. Integrating (the integrand is $\le C\eta_s^{i-k-2}(y+\eta_s)\sqrt{\rho_n\rho_m}$) gives $|n-m|^k|\psi_s(H)(n,m)|=|(\operatorname{ad}^k_X\psi_s(H))(n,m)|\le C\eta_s^{i+1-k}\sqrt{\rho_n\rho_m}$. Summing
$\eta_s^{i+1}\min(1,(\eta_s|n-m|)^{-k})$ over $s$ with $k=i+2$ gives the claim.
\end{proof}

\begin{lemma}[Corner kernel]\label{lem:ttkc}
In the global class there are $\delta,C>0$ such that
$\|\chi_{M_0}(C-P_{\rm arc})\chi_M\|\le C[(M_0+1)(M+1)]^{1/2}(M+\log L)L^{-1}$ for $1\le M_0\le M\le\delta L$, where
$\chi_M$ projects on the $M+1$ sites $n_0-M\le n\le n_0$, and $P_{\rm arc}$ is \eqref{eq:arc} with angle $\varphi$ in corner
coordinates.
\end{lemma}
\begin{proof}
Shrink $\delta$ so that the block $\mathcal B_M=\{n_0-M,\ldots,n_0\}$ lies well inside $\mathfrak B$, and let $H^0$ be the infinite frozen chain with hopping $\bar a_{n_0}$ and diagonal $b_{n_0}-\mu_F$. Extend $H$ by a bounded decoupled operator outside the chain. Its midgap and the absolutely continuous band of $H^0$ ensure that neither has a spectral atom at zero on the block. Writing $G(z)=(H-z)^{-1}$ and $G^0(z)=(H^0-z)^{-1}$, the spectral theorem gives
\[
 (P-P^0)(n,m)=-\frac1\pi\int_0^\infty\operatorname{Re}(G-G^0)(n,m;\mathrm iy)\,\dd y,
 \qquad P^0=\Id(H^0\le0),
\]
by $\int_0^\infty E/(E^2+y^2)\dd y=\frac\pi2\operatorname{sgn}E$ (first integrate over finite intervals, then use bounded convergence). On the block $P^0=P_{\rm arc}$. We bound the integral entrywise.

\emph{Local Weyl comparison.} Put $y_1=C_1L^{-1}\log L$ and fix $\delta_1>0$ sufficiently small for Lemmas~\ref{lem:locallaw} and \ref{lem:ttwkb}, with $C_1$ as in the former. Its Riccati proof at every site in the block gives \eqref{eq:drift} and \eqref{eq:sitelocal} for $y_1\le y\le\delta_1$ at $z=\mathrm iy$ (energy measured from $\mu_F$), with its notation $m_r,\tilde m_r,w_r,\tilde w_r,\omega_r,\tilde\omega_r$. The site-local roots satisfy $|w_r|,|\tilde w_r|\le\e^{-cy}$ and $\sin\operatorname{Re}q_r,\sin\operatorname{Re}\tilde q_r\ge c$. 
For $n\le m$ in $\mathcal B_M$ the Schur complement gives
\[
 G(n,m)=G(m,m)\prod_{r=n}^{m-1}x_r,\quad x_r=-a_r\tilde m_r,\qquad G(m,m)^{-1}=b_m-\mu_F-z-a_{m-1}^2\tilde m_{m-1}-a_m^2m_{m+1}.
\]
The \emph{local WKB Green function} $G^{\rm WKB}(n,m;z)$ is the same expression with $\tilde m_r,m_{m+1}$ replaced by $\tilde m_r^+,m_{m+1}^+$, and $x_r^+=-a_r\tilde m_r^+=-(a_r/a_{r-1})\tilde w_r$. Its denominator is $a_m(w_m^{-1}-w_m)+O(L^{-1})$, bounded away from $0$ on $z=\mathrm iy$, $0<y\le\delta_1$, so $|G^{\rm WKB}|\le C$ there, and $\prod_{r=n}^{m-1}|x_r^+|\le C\e^{-cy(m-n)}\le C$. By \eqref{eq:sitelocal} the diagonals differ by $|G(m,m)-G^{\rm WKB}(m,m)|\le C/(Ly)$ for $y\ge y_1$. For the product we do not telescope the factors one by one, which would cost $M/(Ly)$ and need a bound on the exact $|x_r|$. The ratio is exact: $x_r/x_r^+=\tilde m_r/\tilde m_r^+=(1-\tilde\omega_r\tilde w_r^{-2})/(1-\tilde\omega_r)$ with $\tilde\omega_r=\tilde\omega_r(\tilde m_r)$, because $\tilde m^-_r/\tilde m_r^+=\tilde w_r^{-2}$, and $\tilde\omega_r(\tilde m_r)\tilde w_r^{-2}=\tilde\omega_r(\tilde m_{r-1})=\tilde\omega_{r-1}(\tilde m_{r-1})+\Delta_r$ with $|\Delta_r|\le C/L$ by \eqref{eq:drift}. Hence, writing $\tilde\omega_r$ for $\tilde\omega_r(\tilde m_r)$, the product telescopes:
\[
 \prod_{r=n}^{m-1}\frac{x_r}{x_r^+}=\frac{1-\tilde\omega_{n-1}}{1-\tilde\omega_{m-1}}\prod_{r=n}^{m-1}\Bigl(1-\frac{\Delta_r}{1-\tilde\omega_{r-1}}\Bigr)=1+O\Bigl(\frac1{Ly}+\frac ML\Bigr)
\]
by \eqref{eq:sitelocal} and $M\le\delta L$. Therefore
\begin{equation}
 |G(n,m;z)-G^{\rm WKB}(n,m;z)|\le C\Bigl(\frac1{Ly}+\frac ML\Bigr)\qquad(y_1\le y\le\delta_1,\ n,m\in\mathcal B_M),                \label{eq:GWKB}
\end{equation}
with no factor $M$ on $1/(Ly)$ and no use of (V).

The diagonal amplitudes of $G^{\rm WKB}$ and $G^0$ differ by $O((M+1)/L)$, also after extracting the telescoping factor $a_{m-1}/a_{n-1}=1+O(M/L)$ from the product. Each remaining local root differs from the frozen root by $O((M+1)/L)$ by (S$_1$) and the interior-band margin. Telescoping these root products, with $d=m-n\ge1$, gives
\[
 |G^{\rm WKB}(n,m;\mathrm iy)-G^0(n,m;\mathrm iy)|
 \le C(M+1)L^{-1}\bigl(1+d\e^{-cy(d-1)}\bigr).
\]
For $d=0$ use the amplitude bound. The integral of this estimate on $[y_1,\delta_1]$ is $O((M+1)/L)$, uniformly in $d$, and \eqref{eq:GWKB} contributes $O((M+\log L)/L)$.

\emph{Small $y$.} The midgap, level separation and bulk delocalization of Lemma~\ref{lem:ttwkb} give, for $n\in\mathcal B_M$,
\[
 \|G(\mathrm iy)e_n\|^2\le C\left(1+L^{-1}\sum_{j\ge1}\frac1{(cj/L)^2+y^2}\right)
 \le C\min(L,y^{-1})\quad(0<y\le y_1).
\]
By symmetry of the real Jacobi matrix the same bound holds for $G(-\mathrm iy)$. Hence $|\partial_yG(n,m;\mathrm iy)|\le C\min(L,y^{-1})$. At $y_1$, \eqref{eq:GWKB} and the bounded WKB Green function give $|G(n,m;\mathrm iy_1)|\le C$. Integrating first the derivative and then in $y$ costs at most $Cy_1+C\int_0^{y_1}t\min(L,t^{-1})\dd t=O(y_1)$; the frozen resolvent is bounded on this interval.

\emph{Large $y$.} For $y\ge\delta_1$, Combes--Thomas bounds give $|G(n,r;\mathrm iy)|,|G^0(n,r;\mathrm iy)|\le Cy^{-1}\e^{-c|n-r|}$ with a fixed exponential rate. In the resolvent identity $G-G^0=G(H^0-H)G^0$ the coefficient differences within $\kappa L/4$ of the cut are $O((|r-n_0|+1)/L)$, and outside this window they are bounded with at least one resolvent distance macroscopic. Summation therefore gives $|(G-G^0)(n,m;\mathrm iy)|\le Cy^{-2}[(M+1)/L+\e^{-c'L}]$, integrable on $[\delta_1,\infty)$.

Combining the three ranges gives $|(P-P^0)(n,m)|\le C(M+\log L)/L$. The rectangular block norm is at most its largest entry times $[(M_0+1)(M+1)]^{1/2}$.
\end{proof}
\begin{theorem}[Calibration]\label{thm:ttcal}
In the global class let $0<c_*<\frac16$, $X_L=L^{c_*}$ and $a_{\rm cal}=\min(\frac14-c_*,\kappa_V-\frac12c_*)$. Let $0<a<a_{\rm cal}$. Then for large $L$ every normalized eigenvector $u$ of $\hat A$, $\hat Au=xu$, with
$|x|\le X_L$ satisfies $|\langle u,Cu\rangle-\nu(2\pi x)|\le L^{-a}$, and $u$ is a quasimode of $C$: $\|(C-\langle u,Cu\rangle)u\|\le K_qL^{-\kappa_V}\log L$ with $K_q$ depending only on the class.
\end{theorem}
For example, $c_*=\frac1{100}$ and $\kappa_V\ge\frac14$ allow every $a<\frac6{25}$, in particular $a=\frac15$.
\begin{proof}
Work in the corner coordinate $j$, so that $u_j$ is a multiple of the regular solution of Lemma~\ref{lem:polycorner}, with $J=n_0-1$ and $J'$ of Lemma~\ref{lem:ttdecouple}. We apply Proposition~\ref{prop:calcore} to $\hat A$ and to $C$ on the sites $0\le j\le J$,
with $q=(C-\lambda)u$, $\lambda=\langle u,Cu\rangle$, $M=\max(1,|x|)\le X_L$, $n_1=\lceil C_1(1+M)\rceil$, $\mathfrak a=|\Psi^u_{n_1}|$, $N_1=\lfloor\delta_1L^{\rho_1}\rfloor$ with $\rho_1=\frac12-c_*$, $\delta_1>0$ small, and $N_0=\lceil5C_1L^{c_*}\rceil$ (so $2n_1\le N_0\le\frac12N_1<J$ for large $L$, as $c_*<\frac16$). The corner form is \eqref{eq:ttcorner}
and $a^{\hat A}_j\asymp j+1$ (Lemma~\ref{lem:ttdecouple}); $\varepsilon=(1+M)^2(N_1+1)(N_1+1+M)/L\le C\delta_1^2\le\delta$ for $\delta_1$ small. The three hypotheses hold as follows.

\emph{(E).} Beyond $n_1$ the block is uniformly elliptic
up to $J'$ (Lemma~\ref{lem:ttdecouple}), and the elliptic argument of Appendix~\ref{app:transfer} bounds the transfer matrices between indices
$\ge n_1$ independently of $x$. Hence $|\Psi^u_n|\asymp\mathfrak a$ for $n_1\le n<J'$, which is (E) at a Dirichlet left end, where $J'=J$. At a turning
left end, $J'<J$, (E) also asks for $\sum_{n\ge J'}u_n^2\le C\mathfrak a^2$ (and $a^{\hat A}_j\asymp j+1$ is needed only for $j<J'$). This bound holds because at $J'$,
$u\propto f$, and Lemma~\ref{lem:farturn} gives $\sum_{n>J'}u_n^2=\lambda_D|\det S_{J'}||Z^u_{J'}|^2\le C\mathfrak a^2$ and $u_{J'}^2\le C\mathfrak a^2/L$.

\emph{(K).} This is Lemma~\ref{lem:ttkc} with $M_0=N_0$, $M=N_1$: $\kappa_K=C(N_0N_1)^{1/2}(N_1+\log L)L^{-1}\le CL^{-1/4-c_*}$.

\emph{(T).} For $m>N_1\ge2N_0$ and $n\le N_0$, Lemma~\ref{lem:kd} with $i=0$ gives $|C(n,m)|\le C\sqrt{\rho_m}/m$, with $\rho_m\le C$ for $m<J'$, and by (E) $|u_m|\le C\mathfrak a/\sqrt{m+1}$ there, so
$\|\chi_{N_0}C\Id_{N_1<m<J'}u\|\le C\mathfrak a(N_0/N_1)^{1/2}$. At a turning left end the sites $m\ge J'$ have $|C(n,m)|\le C\sqrt{\rho_m}/L$, $\sum_m\rho_m\le CL$ and
mass $\le C\mathfrak a^2$, which adds $C\mathfrak a(N_0/L)^{1/2}$ by Cauchy--Schwarz.

It remains to bound $q$. Since $q\perp u$ and $(\hat A-x)q=[\hat A,C]u$,
$\|q\|\le\|[\hat A,C]\|/\operatorname{dist}(x,\operatorname{spec}\hat A\setminus\{x\})\le CL^{-\kappa_V}\log L$ by Proposition~\ref{prop:ttcomm} and
Theorem~\ref{thm:ttphase} (its spacing bound covers the neighbours of every $x$ with $|x|\le X_L$). So \eqref{eq:corebound} gives
\[
 |\lambda-\nu(2\pi x)|\le C(1+|x|)^{1/2}(\log L)^{3/2}\bigl[L^{-\kappa_V}+\kappa_K+(N_0/N_1)^2+N_0/L\bigr]+C(N_0/N_1)^{1/2}
\]
(with $\varepsilon\le C$). The tail is $O(L^{c_*-1/4})$, the kernel term before the logarithm is $O(L^{-1/4-c_*/2})$, the local comparison term is $O(L^{9c_*/2-1})$, and the residual term is $O(L^{-\kappa_V+c_*/2})$. Since $c_*<1/6$, the bound is $O(L^{-a_{\rm cal}}(\log L)^{3/2})$, proving the claim.
\end{proof}

\begin{proposition}[Polynomial weight]\label{prop:ttfar}
Let $\tilde B=(1-W)PW|_{\operatorname{Ran}W}$, so that $\tilde B^*\tilde B=C(1-C)$. In the global class
$\|\tilde B\hat A\|\le C_1$ and $\|\tilde B\hat A\|_{\rm HS}^2\le C\log L$.
\end{proposition}
\begin{proof}
Since $[T,W]=0$ and $gH=Hg-\operatorname{ad}_H(g)$, $\tilde B\hat A=\Omega_T^{-1}(1-W)PTW=\Omega_T^{-1}(1-W)\bigl(2F_1(H)g-F_0(H)\operatorname{ad}_H(g)\bigr)W$,
with $F_i$ as in Lemma~\ref{lem:kd}. By (S$_1$), $|\mathcal G'|\le C$ on the layers (Lemma~\ref{lem:trapprofile}) and $g_{n_0}+g_{n_0+1}=0$, $|g_n|\le C(1+|n-n_0-\frac12|)/L$, and $\operatorname{ad}_H(g)$ has the
entries $a_n(g_{n+1}-g_n)=O(L^{-1})$ on the two neighbouring diagonals. With $j=n_0-n\ge0$ and $j'=n'-n_0\ge1$, Lemma~\ref{lem:kd} and $\Omega_T\ge c/L$ bound
the kernel of $\tilde B\hat A$ at $(n',n)$ by $C\sqrt{\rho_n\rho_{n'}}[(1+j)(1+j+j')^{-2}+(1+j+j')^{-1}]\le C\sqrt{\rho_n\rho_{n'}}(1+j+j')^{-1}$. On the pairs with $n,n'\in\mathfrak B$,
$\rho\le C$; Hilbert's inequality bounds this part by a
constant, and its squared Hilbert--Schmidt norm is at most $C\sum_{j\le n_0}\sum_{j'\ge1}(1+j+j')^{-2}\le C\sum_{j\le n_0}(1+j)^{-1}\le C\log L$. Every other pair has
$|n-n'|\ge3\kappa L/4$, so its entry is at most $C\sqrt{\rho_n\rho_{n'}}/L$, and these entries have squared Hilbert--Schmidt norm at most $CL^{-2}(\sum_n\rho_n)^2\le C$.
\end{proof}
A weight of order one suffices: the window of Theorem~\ref{thm:ttcal} is a power of $L$, so $X^{-2}$ is already a negative power of $L$. Higher
weights are not bounded in general, as numerical tests show: $\|\tilde B\hat A^p\|$ grows for $p\ge3$ under independent perturbations of the coefficients, and for $p=4$ for a kink at the reflected end site.

\subsection{Central branch, lattice offset and constants}
\begin{theorem}[Central spectrum for chains on one orbit]\label{thm:cbglobal}\classP
Let $(Y_L,\mu_L,n_0)$ be in the global class, and let $c_*$ and $a_{\rm cal}$ be as in Theorem~\ref{thm:ttcal} with also $c_*<\frac12\kappa_V$. Let $0<c_{\rm w}<\min(2c_*,a_{\rm cal})$ and $0<a<a_{\rm cal}-c_{\rm w}$. Then for all large $L$ the logits $e_j=\log[(1-\lambda_j)/\lambda_j]$ of $C_L$ in
$[-c_{\rm w}\log L,c_{\rm w}\log L]$ and the numbers $2\pi x_r$, $x_r\in\operatorname{spec}\hat A$, lie within $L^{-a}$ of each other. Precisely, for every interval
$I\subset[-c_{\rm w}\log L,c_{\rm w}\log L]$,
\[
 \#\{r:2\pi x_r\in I^{-}\}\le\#\{j:e_j\in I\}\le\#\{r:2\pi x_r\in I^{+}\},
\]
where $I^{\mp}$ is $I$ shrunk or enlarged by $L^{-a}$. In particular CB$_{\rm c}$ of Definition~\ref{def:cbc} holds, for every $K$.
For $0\le E\le c_{\rm w}\log L-1$, the matched occupations with $|2\pi x_r|\le E$ are simple. Choose unit eigenvectors $u_r$ of $\hat A$
and $v_r$ of $C$ in that matching order. Their column maps $U_E$ and $V_E$ can be phased so that
\[
 \|V_E-U_E\|\le C L^{-\kappa_V}\e^E(\log L)^2 .
\]
In particular this bounds each mode and the norm difference of their span projections (the latter with an additional factor at most two).
\end{theorem}
For $\kappa_V\ge\frac14$, $c_*=c_{\rm w}=\frac1{100}$ gives every $a<\frac{23}{100}$; the widest window $c_{\rm w}\to\frac16$ (at $c_*=\frac1{12}$, for $\kappa_V\ge\frac5{24}$) comes with $a\to0$.
\begin{proof}
\emph{Separate the blocks.}
Let $X_L=L^{c_*}$, $\epsilon=\|[\hat A,C]\|\le CL^{-\kappa_V}$ and $\gamma_L=c_0/\log L$ with $c_0$ of Theorem~\ref{thm:ttphase}'s spacing bound. By the spacing bound of Theorem~\ref{thm:ttphase}, choose $X\in[X_L/4,X_L/2]$ with $\operatorname{dist}(\{\pm X\},\operatorname{spec}\hat A)\ge\gamma_L/8$: the excluded intervals, for either sign together, have total length at most half the available length plus $O(\gamma_L)$. Let $\Pi=\Id_{[-X,X]}(\hat A)$ and $\Pi'=1-\Pi$. The Bhatia--Davis--McIntosh bound~\cite{BDM} for the Sylvester equation across this gap gives $\|\Pi'C\Pi\|\le C\epsilon/\gamma_L$. In the eigenbasis $\{u_r\}$ of $\hat A\Pi$, the off-diagonal part of $\Pi C\Pi$ is $K\circ(\Pi[\hat A,C]\Pi)$, where $K_{rs}=(x_r-x_s)^{-1}$ for $r\ne s$ and $K_{rr}=0$. The spacing gives $\sup_r\sum_s|K_{rs}|^2\le C/\gamma_L^2$. For unit vectors $v,w$, Cauchy--Schwarz first in $s$ and then in $r$ bounds $|\langle v,(K\circ Y)w\rangle|$ by $(\sup_r\sum_s|K_{rs}|^2)^{1/2}\|Y\|$. Hence, with $n_X=\operatorname{rank}\Pi\le CX_L\log L$,
\begin{equation}
 \|C-(D\oplus C')\|\le\delta:=CL^{-\kappa_V}\log L,\qquad D=\operatorname{diag}(\lambda_r)_{|x_r|\le X},\quad
 C'=\Pi'C\Pi',                                                       \label{eq:blockdiag}
\end{equation}
with $\lambda_r=\langle u_r,Cu_r\rangle$. Theorem~\ref{thm:ttcal} calibrates each diagonal entry to $\nu(2\pi x_r)$.

\emph{Control the far block.} The restriction of $\hat A$ to $\operatorname{Ran}\Pi'$ has an inverse of norm at most $X^{-1}$. Applying Proposition~\ref{prop:ttfar} with this inverse gives $\|\tilde B\Pi'\|\le C_1X^{-1}$ and $\|\tilde B\Pi'\|_{\rm HS}^2\le C(\log L)X^{-2}$. As
$C'(1-C')=(\tilde B\Pi')^*\tilde B\Pi'+\Pi'C\Pi C\Pi'$ and $\operatorname{rank}\Pi=n_X$, every eigenvalue $\lambda$ of $C'$ and the trace satisfy
\begin{equation}
 \lambda(1-\lambda)\le C_1^2X^{-2}+(C\epsilon/\gamma_L)^2\le CL^{-2c_*},\qquad
 \Tr C'(1-C')\le C(\log L)X^{-2}+n_X(C\epsilon/\gamma_L)^2\le CL^{-2c_*}\log L,                  \label{eq:farbound}
\end{equation}
for $c_*<\kappa_V/2$.

\emph{Match the logits.} Choose $a_0$ with $a+c_{\rm w}<a_0<a_{\rm cal}$. Lemma~\ref{lem:logitcount} applies with $\tilde C=D\oplus C'$, $\delta\le CL^{-\kappa_V}\log L\le L^{-a_0}$, $\varepsilon=L^{-a_0}$,
$\rho=CL^{-2c_*}$ and $E=c_{\rm w}\log L$: for large $L$ its conditions hold ($c_{\rm w}<a_0$ and $c_{\rm w}<2c_*$), and $\eta=8\e^E(\delta+\varepsilon)\le CL^{c_{\rm w}-a_0}\le L^{-a}$, so
(i) is the displayed counting. Theorem~\ref{thm:ttphase} gives the mesh
$\frac{2\pi^2}{\log L}(1+o(1))$ of the $2\pi x_r$ on $|x|\le c_{\rm w}\log L$, which yields Definition~\ref{def:cbc} for every $K$.

\emph{Match the eigenvectors.} The counting inequalities give one simple occupation in each disjoint interval of radius $2L^{-a}$ about an interior model logit. Logit spacings are $\ge c/\log L$, and $|\nu'(e)|\ge c\e^{-E}$ for $|e|\le E+1$. Thus the matched occupations $\mu_{j(r)}$ and the diagonal entries $\lambda_r$ for $|2\pi x_r|\le E$ each have gaps $\ge\gamma_C=c\e^{-E}/\log L$. Every other occupation is at least $\gamma_C$ from $\lambda_r$ after reducing $c$. Here the error $L^{-a_0}$ of $\lambda_r$ is $o(\gamma_C)$ and the logit error changes the occupation by $O(|\nu'(2\pi x_r)|L^{-a})$, using $|\nu'(e+z)|\le\e^{|z|}|\nu'(e)|$. The unit margin covers the neighbours even at the edge of the window.
By \eqref{eq:blockdiag}, the rectangular residual $R=CU_E-U_E D_E$, $D_E=\operatorname{diag}(\lambda_r)$, has norm $\le\delta$. In a full eigenbasis $(v_j)$ of $C$ the matrix of $U_E$ off its matched entries $(j(r),r)$ is the Schur product of the matrix of $R$ with $K_{jr}=(\mu_j-\lambda_r)^{-1}$ for $j\ne j(r)$ and zero otherwise. The separation of the $\lambda_r$ and the unmatched gap give $\sup_j\sum_r|K_{jr}|^2\le C/\gamma_C^2$, even if exterior occupations are repeated. The same row-square Schur estimate as above bounds its norm by $\eta=C\delta/\gamma_C$. Each column has norm one, so its matched entry after phasing is in $[\sqrt{1-\eta^2},1]$. The norm difference of the column maps is at most $\eta+O(\eta^2)$, as claimed.
\end{proof}

\begin{lemma}[Trace-norm block form]\label{lem:tttrace}\classP
In the global class let $c_*$, $X$, $\Pi$, $\Pi'$, $C'=\Pi'C\Pi'$ and $D=\sum_r\lambda_ru_ru_r^*$ be as in the proof of Theorem~\ref{thm:cbglobal},
with $u_r$ the normalized eigenvectors of $\hat A$ with $|x_r|\le X$ and $c_*<\kappa_V/2$. Then
\[
 \|C-D-C'\|_1\le CL^{c_*-\kappa_V}(\log L)^2,\qquad\|C'(1-C')\|\le CL^{-2c_*},\qquad\Tr[C(1-C)]^p\le C_p\log L\quad(p>0).
\]
\end{lemma}
\begin{proof}
The difference $C-D-C'$ has rank at most $2n_X$ (its $\Pi'$--$\Pi'$ block vanishes) and norm bounded by \eqref{eq:blockdiag}. This gives the first bound.
The second is \eqref{eq:farbound}. For the third, the levels of $Y$ near $\mu$ are $\asymp L^{-1}$ apart and both $E_{n_F}$, $E_{n_F+1}$ lie
within $C/L$ of $\mu$ (Lemma~\ref{lem:ttwkb}(i)), so $1\le n_F<N$ and $E_{n_F+1}-E_{n_F}\ge c/L$,
while $E_N-E_1\le2\|Y\|\le C$ by (S$_1$). Thus $\gamma_F\le CL$ in Proposition~\ref{prop:FMjacobi}, and \eqref{eq:FMjacobi} gives the bound.
\end{proof}
\begin{proposition}[The global instance, case (G)]\label{prop:instances}\classP
For the cut correlation matrix $C_L$ of a family in the global class (Definition~\ref{def:globalclass}), with $F$ of \eqref{eq:ttphase},
let $0<c_*<\min(\frac16,\frac12\kappa_V)$ and $a_{\rm cal}$ be as in Theorem~\ref{thm:ttcal}. Then for every $a<\min(a_{\rm cal},2c_*)$ and all large $L$ the hypotheses \eqref{eq:TCop}, \eqref{eq:FMalpha} of Theorem~\ref{thm:tracecore} hold for $C=C_L$, with a phase $\Theta$ of
the form of Lemma~\ref{lem:latticesum} with $\varkappa=1$ on a window $[-X,X]$, $L^{c_*}/4\le X\le L^{c_*}/2$, and \eqref{eq:FMalpha} for every
$\sigma\in(0,1]$ with $M=M_\sigma$. The stronger \eqref{eq:TC} holds for every $a<\min(a_{\rm cal}-c_*,2c_*)$. Hence the full counting statistics, Barnes and entropy constants and symmetry-resolved entropies of Appendix~\ref{app:lattice}
(Theorems~\ref{thm:integral}, \ref{thm:barnes}, \ref{thm:entropy}, \ref{thm:symres}) hold for the global class with the travel-time $F$.
\end{proposition}
\begin{proof}
Let $X\in[X_L/4,X_L/2]$, $\Pi$, $u_r$ be as in the proof of Theorem~\ref{thm:cbglobal}, and $b$ the exponent of Theorem~\ref{thm:ttphase} (whose statements persist on a
smaller window). By \eqref{eq:ttphase} with $x'=0$, $\Theta=G+O(L^{-b})$ on $[-X,X]$ with $\theta_0=\Theta(0)$. Theorem~\ref{thm:ttcal}, \eqref{eq:blockdiag} and \eqref{eq:farbound} give \eqref{eq:TCop} for $a<\min(a_{\rm cal},2c_*)$. Lemma~\ref{lem:tttrace} gives all fractional moments and the stronger trace-norm bound, implying \eqref{eq:TC} for $a<\min(a_{\rm cal}-c_*,2c_*)$.
\end{proof}

\begin{theorem}[The lattice offset]\label{thm:ttoffset}\classP
In the global class let $\Theta$ be the phase of Theorem~\ref{thm:ttphase} and $\Theta_{\rm mod}(x)=x\log(LF)-\arg\Gamma(\frac12+ix)$.
Then $\Theta(0)+\Theta_{\rm mod}(x_r)\in\pi\mathbb Z+O(L^{-b})$ for every eigenvalue $x_r$ of $\hat A$ with $|x_r|\le X_L$, and for some $b'>0$
\[
 \operatorname{dist}\bigl(\Theta(0)/\pi-\Tr C_L-\tfrac12,\ \mathbb Z\bigr)\le CL^{-b'}.
\]
Equivalently the logits $e_j=\log[(1-\lambda_j)/\lambda_j]$ in the window satisfy $\mathcal N(e_j)+\Tr C_L+\frac12\in\mathbb Z+O(L^{-b'})$
with $\mathcal N(e)=\Theta_{\rm mod}(e/2\pi)/\pi$ (for $e'=-e$, $\mathcal N(e'_j)-\Tr C_L-\frac12\in\mathbb Z+O(L^{-b'})$).
\end{theorem}
\begin{proof}
The first statement is \eqref{eq:ttphase} at the eigenvalues. Put $b_*=\min(\frac16,\frac45\kappa_V)$ and take $c_*=b_*/2$. Proposition~\ref{prop:instances} gives \eqref{eq:TCop} for every $a<b_*$, the phase error has exponent arbitrarily close to or above $b_*$, and all fractional moments are bounded. Thus \eqref{eq:roundedblock}--\eqref{eq:pairedoffset} give the offset with every $b'<b_*$. For the actual logits apply Theorem~\ref{thm:cbglobal} and the $O(\log L)$ bound on $\mathcal N'$; every $b'<b_*$ is attained by choosing $c_{\rm w}>0$ sufficiently small.
\end{proof}

\begin{corollary}[Number variance with its constant]\label{cor:ttvar}\classP
In the global class put $b_*=\min(\frac16,\frac45\kappa_V)$. For every $b<b_*$,
\[
 \Tr C_L(1-C_L)=\frac{\log(LF)+1+\gamma_E}{2\pi^2}+O(L^{-b}),
\]
with $F$ as in \eqref{eq:ttphase}. Moreover, for every $c<b_*$ the eigenvalues with logit $|e_j|>c\log L$ contribute $O(L^{-c}\log L)$ to the left side.
\end{corollary}
For $\kappa_V\ge5/24$ the exponent is any $b<1/6$. This sharpens Theorem~\ref{thm:lwsmooth}(i) to a power of $L$ for the global class.
\begin{proof}
Take $c_*=b_*/2$. Proposition~\ref{prop:instances} gives \eqref{eq:TCop} for every $a<b_*$, with all fractional moments, and the phase exponent in Theorem~\ref{thm:ttphase} is arbitrarily close to or above $b_*$. By \eqref{eq:roundedblock}, the occupations pair with the padded model list at total cost $O(L^{-b})$ for every $b<b_*$. The function $d(t)=t(1-t)$ is $1$-Lipschitz, so Lemma~\ref{lem:varcore}(i) with $\varepsilon_\lambda=0$ gives the formula.
If $|e_j|>c\log L$, then $d(\lambda_j)\le L^{-c}$. Choose $c<b<b_*$; the matched model occupation $p_j$ has $d(p_j)\le2L^{-c}$. Unless it is a padded endpoint, this requires $|2\pi x_r|\ge c\log L-O(1)$. Lemma~\ref{lem:varcore}(ii) with $\varepsilon_\lambda=0$ bounds the sum of these model weights by $CL^{-c}\log L$; adding the pairing error proves the tail claim.
\end{proof}

\begin{proposition}[Temperature below the level spacing]\label{prop:lowT}\classP
In the global class let $P_\beta=(1+\e^{\beta H})^{-1}$ with $H=Y-\mu_F$ (the Fermi function centred at the midgap), $C_\beta=WP_\beta W|_{\operatorname{Ran}W}$ with $W$ the projection on \emph{any} set of sites (a prefix as in (i), or a union of segments with any number $K$ of cuts, as in Definition~\ref{def:mkconfig}), $C_L=WPW|_{\operatorname{Ran}W}$, $\gamma_0=\frac12(E_{n_F+1}-E_{n_F})$ (so $\gamma_0\ge c/L$ by
Lemma~\ref{lem:ttwkb}), and $\beta\gamma_0\ge1$. Then $\varepsilon_1:=\|P_\beta-P\|_1\le C\e^{-\beta\gamma_0}$, $\|P_\beta-P\|\le\e^{-\beta\gamma_0}$, and
\begin{enumerate}
\item[(i)] $\|[T,P_\beta]\|\le\|[T,P]\|+CL^{-1}\e^{-\beta\gamma_0}$;
\item[(ii)] $\sum_j|\lambda_j(C_\beta)-\lambda_j(C_L)|\le\varepsilon_1$ (eigenvalues in decreasing order), so $|\Tr h(C_\beta)-\Tr h(C_L)|\le\sup|h'|\,\varepsilon_1$ for every $h\in C^1[0,1]$ (in particular the variance, the R\'enyi entropies with $n>1$, and $\log\chi(\theta)$ for $|\theta|<\pi$). With $T_0=\beta\gamma_0$, the entropy differences for arbitrary $W$ satisfy
\[
 |\Tr H_n(C_\beta)-\Tr H_n(C_L)|\le C_n
 \begin{cases}
 \e^{-nT_0},&0<n<1,\\
 (1+T_0)\e^{-T_0},&n=1,\\
 \e^{-T_0},&n>1.
 \end{cases}
\]
The block parity changes by at most $2\varepsilon_1$.
\item[(iii)] For one cut with the zero-temperature full-circle law of Theorem~\ref{thm:fullcircle}(ii), if $T_0\ge\log\log L+C_0$, the block parity changes by at most $C\log L\,(LF)^{-1/4}\e^{-T_0}$.
\end{enumerate}
Hence all the variance, counting statistics ($|\theta|\le\pi-\eta$) and R\'enyi constants in Results~\ref{res:constants}(ii) and \ref{res:cuts}(i) hold for $C_\beta$ with an additional $o(1)$ once $T_0\to\infty$. For $T_0\ge b'\log L$ the additional error is $O(L^{-b'})$ for the smooth weights, $O(L^{-b'}\log L)$ for $H_1$, and $O(L^{-nb'})$ for $0<n<1$. The block parity law holds once $T_0-\log\log L\to\infty$. For every $T_0\ge1$ the commutator bound of Proposition~\ref{prop:ttcomm} holds for $P_\beta$ with an additional $O(L^{-1}\e^{-T_0})$ error and the diagonal calibration of Theorem~\ref{thm:ttcal} holds for $C_\beta$ with an additional $\e^{-T_0}$ error (matching or beating the smooth-chain errors once $T_0\ge\log L$).
\end{proposition}
\begin{proof}
Let $D=P_\beta-P=\sum_kd_k\varphi_k\varphi_k^{\mathsf T}$, $|d_k|=(1+\e^{\beta|e_k|})^{-1}\le\e^{-\beta|e_k|}$, $e_k=E_k-\mu_F$. Number the levels on each side outwards from the midgap by $j=1,2,\ldots$. Lemma~\ref{lem:ttwkb} gives $|e_k|\ge\gamma_0+c(j-1)/L$ near the gap. Reducing $c$ makes this true also for $|e_k|\ge\delta_1$, since $N=O(L)$ and $\gamma_0=O(L^{-1})$. As $\beta c/L\ge c'>0$, summing the geometric majorants gives the bounds on $\varepsilon_1$ and $\|D\|$.
(i) $[T,D]=A-A^{\mathsf T}$ with $A=TD=\sum_kd_k(T\varphi_k)\varphi_k^{\mathsf T}$, so $\|[T,D]\|\le2\|A\|_2=2(\sum_kd_k^2\|T\varphi_k\|^2)^{1/2}$. As
$T\varphi_k=2e_kg\varphi_k+[H,g]\varphi_k$ and $\|g\|_\infty\le C$, $\|[H,g]\|\le C\max_n|\Delta g_n|\le C/L$ (Lemma~\ref{lem:trapprofile}), $\|T\varphi_k\|\le C(|e_k|+L^{-1})$, and
the same geometric sums give $\sum_kd_k^2\|T\varphi_k\|^2\le CL^{-2}\e^{-2\beta\gamma_0}$.
(ii) Lidskii's inequality and Lemma~\ref{lem:traceperturb} give the first two bounds. For $0<n\le1$ put $f(t)=H_n(\min(t,1/2))$ on $[0,\infty)$: it is increasing, concave, and $f(0)=0$. For positive contractions $A,B$ write $D'=A-B=D'_+-D'_-$; $A\le B+D'_+$ and $1-A\le1-B+D'_-$, so eigenvalue monotonicity and Rotfel'd's trace subadditivity~\cite{Rotfeld}, applied to $H_n(t)=f(t)+f(1-t)-\log 2$, give
\[
 |\Tr H_n(A)-\Tr H_n(B)|\le\Tr f(|A-B|).
\]
Here $s_j(WDW)\le s_j(D)$, and the preceding geometric majorants give $\Tr f(|D|)\le C_n\e^{-nT_0}$ for $n<1$, using $f(t)\le C_nt^n$, and $\le C(1+T_0)\e^{-T_0}$ for $n=1$, using $f(t)\le Ct(1+|\log t|)$ for $0<t\le1$. For parity use the telescoping product of $1-2\lambda_j$, whose moduli are at most one.
(iii) Write $\ell=\log(LF)$, $\theta_0=\pi-\ell^{-1}$ and $m_j=|1+(\e^{i\theta_0}-1)\lambda_j(C_L)|\ge c/\ell$. Since $|1+(\e^{i\theta}-1)\lambda|^2=(1-2\lambda)^2+2\lambda(1-\lambda)(1+\cos\theta)$, every parity factor $|1-2\lambda_j(C_L)|$ is at most $m_j$. In the telescoping parity difference, all retained factors have modulus at most $m_j+2|\lambda_j(C_\beta)-\lambda_j(C_L)|$ and omitting one $m_j$ costs $C\ell$. Thus the difference is at most $C\ell\varepsilon_1\e^{C\ell\varepsilon_1}|\chi_L(\theta_0)|$, and Theorem~\ref{thm:fullcircle}(ii) bounds the last factor by $C(LF)^{-1/4}$. The final calibration follows from $\|C_\beta-C_L\|\le\e^{-T_0}$.
\end{proof}
At $\beta\gamma_0=O(1)$, a temperature comparable with the level spacing, the travel-time operator no longer commutes with $C_\beta$ to the level
scale, and numerically the entanglement levels move by $O(1)$. The regime $1\ll\beta\ll L$ is discussed in Sec.~\ref{sec:discussion}.

\subsection{Turning ends and several orbits}\label{sec:traps}
At a turning end the inverse velocity has an integrable square-root
singularity. The cosine profile is smooth through the turn, and the
mass beyond an interior matching site determines the far-end phase.
In a chain with several orbits, decay across the forbidden regions
allows the Fermi projection to be reduced to orbit projections, with
a separate treatment when two levels form a resonant doublet.

\begin{lemma}[The profile in a layer]\label{lem:trapprofile}
On each layer of Definition~\ref{def:globalclass}, $\mathcal G\in C^3$ with $\|\mathcal G\|_{C^3}\le C$, it is strictly decreasing, $\mathcal G'=0$ at a
Dirichlet end, and it solves
\begin{equation}
 D\mathcal G''+\tfrac12D'\mathcal G'+\omega_0^2\mathcal G=0 .                                  \label{eq:trapode}
\end{equation}
At every site $|\Delta g_n|\le CL^{-1}$, and the centred second difference satisfies $|g_{n+1}-2g_n+g_{n-1}|\le CL^{-2}$ at every site not adjacent to a far zone (the junctions $n_\pm$ of a layer with the discrete weights included). If $A,B\in C^4([0,\ell_0])$
and there is a single layer ($n_-=n_+$), then $\omega_0=\pi/\mathcal T_{\rm orb}$ with $\mathcal T_{\rm orb}=\int_{t_-}^{t_+}\dd t/\sqrt D$, and for
$\omega_0\mathcal T_{\rm orb}\notin\pi\mathbb Z$ the solution of \eqref{eq:trapode} that is $C^1$ at $t_-$, with $\mathcal G(t_-)=1$ (and $\mathcal G'(t_-)=0$ if $t_-$ is
a Dirichlet end), fails to be $C^1$ at $t_+$ (or fails $\mathcal G'(t_+)=0$ if $t_+$ is a Dirichlet end); $\omega_0=\pi/\mathcal T_{\rm orb}$ is the only positive frequency for which it satisfies these boundary conditions at both ends
and is strictly monotone.
\end{lemma}
\begin{proof}
Let $\Phi(z)=\sum_{m\ge0}(-z)^m/(2m)!$, an entire function with $\Phi(w^2)=\cos w$ and $\Phi(-w^2)=\cosh w$. At a turning end $t_-$ write
$D(y)=(y-t_-)E_-(y)$ with $E_-(y)=\int_0^1D'(t_-+r(y-t_-))\dd r\in C^3$, $E_-\ge c_0/2$ near $t_-$, and
$H_-(t)=\int_0^1r^{-1/2}E_-(t_-+r(t-t_-))^{-1/2}\dd r\in C^3$. Then $\int_{t_-}^t\dd y/\sqrt D=(t-t_-)^{1/2}H_-(t)$ for $t>t_-$ and
$\int_t^{t_-}\dd y/\sqrt{-D}=(t_--t)^{1/2}H_-(t)$ for $t<t_-$, with the same $H_-$, so near $t_-$, since $\pi\tau=\omega_0\int_{t_-}^t\dd y/\sqrt D$ there,
\[
 \mathcal G(t)=\Phi\bigl(\omega_0^2(t-t_-)H_-(t)^2\bigr),
\]
a $C^3$ function. Near a turning end $t_+$, $\tau(t_+)=1$ gives $\cos\pi\tau=-\cos(\omega_0\int_t^{t_+}\dd y/\sqrt D)$, and the same construction
gives $\mathcal G(t)=-\Phi(\omega_0^2(t_+-t)H_+(t)^2)$, $C^3$ across $t_+$. The equation follows: near $t_-$,
$\mathcal G=\Phi(\omega_0^2u)$ with $u=(t-t_-)H_-^2$ ($=s^2$ on the allowed side, $s$ the travel time from $t_-$, minus the squared forbidden time on the other), and
$Du'^2=4u$, $Du''+\frac12D'u'=2$, so $D\mathcal G''+\frac12D'\mathcal G'+\omega_0^2\mathcal G=\omega_0^2(4z\Phi''+2\Phi'+\Phi)(\omega_0^2u)=0$, an
identity of power series; likewise near $t_+$, and away from both the formulas are $\cos$ and $\pm\cosh$ of $\omega_0$ times a travel time, with
$D\ge c$ or $D\le-c$. They decrease strictly. At a Dirichlet end in a layer $D\ge c$, so $\tau$ and $\mathcal G=\cos\pi\tau$ are $C^4$ there, with
$\mathcal G'=-\omega_0\sin(\pi\tau)/\sqrt D$, which vanishes at the node, where $\tau\in\{0,1\}$. Hence $|\Delta^kg_n|\le CL^{-k}$, $k\le3$, on the layers. Between
the junctions $\tau$ has the increments $\varpi_{r}/\mathcal T\asymp L^{-1}$ with $|\Delta\varpi|\le CL^{-1}$ by (S$_1$) and (F$_g$). At a junction $n_-$ the
increments on its two sides are $(L/\mathcal T)\int_{(n_--1)/L}^{n_-/L}\dd t/\sqrt D$ and $\varpi_{n_-+1}/\mathcal T$; both equal $w_{n_-}/\mathcal T\,(1+O(L^{-1}))$, since
$D\ge c$ there and $4a_na_{n-1}-(\mu_F-b_n)^2=D(n/L)+O(L^{-1})$.
Thus the two increments differ by $O(L^{-2})$, and smoothness of the
cosine gives the second-difference bound for $g$.

For the last statement, with $\mathcal T=L\mathcal T_{\rm orb}$ the profile is the continuum one. The second solution of \eqref{eq:trapode} at a simple zero of
$D$ has exponent $\frac12$ (indicial equation $\rho(\rho-\frac12)=0$): it is bounded but not $C^1$. At $t_+$ the solution that is $C^1$ at $t_-$ is
$\cos(\omega_0\mathcal T_{\rm orb}-\omega_0\int_t^{t_+}\dd y/\sqrt D)$, whose part $\sin(\omega_0\mathcal T_{\rm orb})\sin(\omega_0\int_t^{t_+}\dd y/\sqrt D)$ is that second
solution, absent exactly when $\omega_0\mathcal T_{\rm orb}\in\pi\mathbb Z$; of these values only $\pi$ gives a monotone profile. At a Dirichlet end the derivative
$-\omega_0\sin(\omega_0s)/\sqrt D$ vanishes at $t_-$ ($s=0$), and at $t_+$ ($s=\mathcal T_{\rm orb}$) exactly when $\omega_0\mathcal T_{\rm orb}\in\pi\mathbb Z$.
\end{proof}

\begin{lemma}[Decay under a margin]\label{lem:margin}
Let $a_iu_{i+1}+a_{i-1}u_{i-1}+b_iu_i=Eu_i$ for $p<i<q$, with $0\le a_i\le C$ for $p\le i<q$ and $\sigma(b_i-E)\ge a_i+a_{i-1}+c$ for $p<i<q$, for a
fixed sign $\sigma=\pm1$ (it then holds at every $E'$ with $\sigma(E-E')\ge0$), and put $\varrho=1+c/C$. Then (a) if $u_p=0$ and $a_i>0$,
$|u_{i+1}|\ge\varrho|u_i|$ for $p<i<q$; (b) $|u_i|\le|u_p|\varrho^{-(i-p)}+|u_q|\varrho^{-(q-i)}$ for $p\le i\le q$.
\end{lemma}
\begin{proof}
Put $v_i=(-\sigma)^iu_i$ and $m_i=\sigma(b_i-E)\ge a_i+a_{i-1}+c$; then $a_iv_{i+1}+a_{i-1}v_{i-1}=m_iv_i$ for $p<i<q$, and $|v_i|=|u_i|$.
(a) We may take $v_{p+1}\ge0$. If $v_i\ge v_{i-1}\ge0$, then $a_iv_{i+1}\ge(a_i+c)v_i+a_{i-1}(v_i-v_{i-1})\ge(a_i+c)v_i$, so $v_{i+1}\ge\varrho v_i\ge v_i$;
induction from $v_p=0\le v_{p+1}$ gives (a).
(b) For $w_i=\varrho^{\pm i}$, $a_iw_{i+1}+a_{i-1}w_{i-1}-(a_i+a_{i-1})w_i\le C(\varrho-1)w_i=cw_i$, as one of $\varrho-1$, $\varrho^{-1}-1$ is negative;
so $w_i=|u_p|\varrho^{-(i-p)}+|u_q|\varrho^{-(q-i)}$ has $a_iw_{i+1}+a_{i-1}w_{i-1}\le m_iw_i$, while $m_i|v_i|\le a_i|v_{i+1}|+a_{i-1}|v_{i-1}|$. So
$e=|v|-w$ has $m_ie_i\le a_ie_{i+1}+a_{i-1}e_{i-1}$ for $p<i<q$ and $e_p,e_q\le0$; at an interior positive maximum this gives
$m_ie_i\le(a_i+a_{i-1})e_i<m_ie_i$.
\end{proof}

\paragraph{A turning end.} The levels and eigenvectors of $Y$, and the far end of the block, rest on one estimate: the mass of a
solution that runs from the end of the chain through a forbidden region and a simple turning point into an allowed stretch. Consider a Jacobi
recurrence $a_iu_{i+1}+a_{i-1}u_{i-1}+b_iu_i=Eu_i$ on the sites $1\le i\le m$, $u_0=0$, with $a_i=\alpha(ih,h)$, $b_i=\beta(ih,h)$ for $ih\ge t_1$, where
$\alpha(\cdot,h),\beta(\cdot,h)\in C^3([t_1,t_0])$ have $t$-derivatives up to order three uniformly bounded for $h\in[0,h_0]$, with $|\alpha(t,h)-\alpha(t,0)|+|\beta(t,h)-\beta(t,0)|\le Ch$, $\alpha\ge c$, and $E$ ranges
in a compact set $\mathcal E$ on which $D_E(t)=4\alpha(t,0)^2-(E-\beta(t,0))^2$ is negative on $[t_1,t_*)$ and positive on $(t_*,t_0]$, with
$t_1+c\le t_*\le t_0-c$ and $\partial_tD_E(t_*)\ge c$, and $t_*+c\le mh\le t_0$; on the sites $ih<t_1$ only $0<a_i\le C$, $|b_i|\le C$ and the margin
$\sigma(b_i-E)\ge a_i+a_{i-1}+c$, with $\sigma$ the sign of $\beta-E$ on $[t_1,t_*)$, are assumed, the margin also at the first site $ih\ge t_1$ (whose link $a_{i-1}$ is an outer one). In the allowed region put $\sigma_i=(4a_ia_{i-1}-(E-b_i)^2)^{-1/2}=-\partial_E\theta_i$, and let
$d_i=|ih-t_*|$. For a solution $u$ let $\mathcal N_u=|\det S_m||Z^u_m|^2$, in the notation of \eqref{eq:phaseB}; it equals $a_m(u_m^2+u_{m+1}^2-2\cos\theta_m\,u_mu_{m+1})/\sin\theta_m$ up to a factor $1+O(h)$, so it does not depend on the
orientation of the chain. By compactness of $\mathcal E$, $c|t-t_*|\le|D_E(t)|\le C|t-t_*|$ on $[t_1,t_0]$, uniformly in $E$; constants below depend only on
those of the setting, and $h$ is below such a constant.

\begin{lemma}[Discrete Agmon bound]\label{lem:agmon}
(a) Let $a_iv_{i+1}+a_{i-1}v_{i-1}+b_iv_i=Ev_i$ for $1\le i<q$, $v_0=0$, $0<a_i\le C_a$ ($1\le i<q$), $a_0\ge0$, and $m_i:=\sigma(b_i-E)-a_i-a_{i-1}\ge\mu_i$
($\sigma=\pm1$ fixed) with $\mu_i\ge0$ nonincreasing in $i$; let $a_*>0$ with $a_{i-1}\ge a_*$ whenever $\mu_i<a_*$. Then
$|v_{i+1}|\ge(1+\sqrt{a_*\mu_i}/C_a)|v_i|$ for $1\le i<q$.
(b) In the setting above there are $c,C',\delta'>0$ such that for the solution $u$ with $u_0=0$ and sites $i<q\le m$ with $qh\le t_*-C'h$,
\[
 |u_i|\le|u_q|\exp\Bigl(-c\sum_{i\le j<q}\sqrt{\min(d_j,\delta')}\Bigr);
\]
in particular $|u_i|\le|u_q|\e^{-c\sqrt{\min(d_q,\delta')}\,(q-i)}$, and $|u_i|\le|u_q|\e^{-\frac23ch^{-1}(d_i^{3/2}-d_q^{3/2})}\le|u_q|\e^{-\frac23ch^{-1}(d_i-d_q)^{3/2}}$ if $d_i\le\delta'$.
\end{lemma}
\begin{proof}
(a) If $v_1=0$ then $v\equiv0$ and the bound is trivial; otherwise, as in Lemma~\ref{lem:margin}, $V_i=(-\sigma)^iv_i$ solves $a_iV_{i+1}+a_{i-1}V_{i-1}=(a_i+a_{i-1}+m_i)V_i$; take $V_1>0$, and put $\rho_i=a_i(V_{i+1}-V_i)/V_i$
while $V_i>0$. The recurrence gives $\rho_1=a_0+m_1$ and $\rho_i=m_i+g_{i-1}(\rho_{i-1})$, $g_j(\rho)=\rho a_j/(a_j+\rho)$, which is increasing in $\rho\ge0$ and
in $a_j$. We show $\rho_i\ge s_i:=\sqrt{a_*\mu_i}$. If $\mu_i\ge a_*$, then $\rho_i\ge m_i\ge\mu_i\ge s_i$ (as $g\ge0$). If $\mu_i<a_*$: for $i=1$,
$\rho_1\ge a_0\ge a_*\ge s_1$; for $i\ge2$, by induction $\rho_{i-1}\ge s_{i-1}\ge s_i$ and $a_{i-1}\ge a_*$, so $\rho_i\ge\mu_i+s_ia_*/(a_*+s_i)\ge s_i$, because
$\mu_i(a_*+s_i)\ge s_i^2=a_*\mu_i$. Hence $V_{i+1}/V_i=1+\rho_i/a_i\ge1+s_i/C_a$, and $V_i>0$ throughout.

(b) Let $\sigma$ be as in the setting. At a site $i$ with $t_1\le(i-1)h<ih<t_*$ write $\bar a_i=\sqrt{a_ia_{i-1}}$ and
$\bar D(t)=4\alpha(t,h)\alpha(t-h,h)-(E-\beta(t,h))^2$, so that $4a_ia_{i-1}-(E-b_i)^2=\bar D(ih)$ and $|\bar D-D_E|\le Ch$. Since
$\sigma(\beta(t,0)-E)\ge2\alpha(t,0)$ on $[t_1,t_*]$, $\sigma(b_i-E)+2\bar a_i\in[c,C]$ there, and
\[
 m_i=\sigma(b_i-E)-2\bar a_i-(\sqrt{a_i}-\sqrt{a_{i-1}})^2=\frac{-\bar D(ih)}{\sigma(b_i-E)+2\bar a_i}-O(h^2)\ge c\,d_i-Ch ,
\]
as $-\bar D(ih)\ge-D_E(ih)-Ch\ge c\,d_i-Ch$;
and at the other sites with $ih<t_*$ the margin of the setting gives $m_i\ge c$. So $m_i\ge c_1\min(d_i,1)-C_1h$ at all sites left of the turn. Let
$\delta'=\min(1,\frac c3)$ ($c$ of $t_*-t_1\ge c$), $C'=2C_1/c_1$, $\mu_j=\frac{c_1}2\min(d_j,\delta')$ for $j<q$ (nonincreasing, as $d_j=t_*-jh$, and $\le m_j$,
since $d_j\ge d_q\ge C'h$), and $a_*=\min(\inf\alpha,\frac{c_1}2\delta')$: if $\mu_j<a_*$ then $d_j<\delta'$, so $(j-1)h\ge t_1$ and $a_{j-1}\ge\inf\alpha$. By (a),
$|u_{j+1}|\ge(1+\sqrt{a_*\mu_j}/C)|u_j|\ge\e^{c\sqrt{\min(d_j,\delta')}}|u_j|$ for $1\le j<q$ (the ratios $\sqrt{a_*\mu_j}/C$ are bounded); multiply from $j=i$ to $q-1$. The
first special case uses $d_j\ge d_q$; for the second, $d_j=d_q+(q-j)h$, so $\sum_{i\le j<q}\sqrt{d_j}\ge h^{-1}\int_{d_q}^{d_i}\sqrt s\,\dd s=\frac23h^{-1}(d_i^{3/2}-d_q^{3/2})\ge\frac23h^{-1}(d_i-d_q)^{3/2}$.
\end{proof}

\begin{lemma}[A turning end]\label{lem:turnmass}
In this setting there is $C$, uniform in $E\in\mathcal E$, such that the solution with $u_0=0$ satisfies
\[
 \sum_{i\le m}u_i^2=\mathcal N_u\Bigl[h^{-1}\int_{\bar t_*}^{mh}\frac{\dd t}{\sqrt{\bar D_E(t)}}+O(1)\Bigr],\qquad
 u_i^2\le C\mathcal N_u\min(d_i^{-1/2},h^{-1/3})\quad(i\le m),
\]
where $\bar D_E(t)=4\alpha(t,h)\alpha(t-h,h)-(E-\beta(t,h))^2$ is the site-centred discriminant and $\bar t_*$ its zero near $t_*$. If moreover $\alpha(\cdot,h)-\alpha(\cdot,0)$ and $\beta(\cdot,h)-\beta(\cdot,0)$ are $O(h)$ in $C^1$ (for instance if they do not depend on $h$), $\bar D_E,\bar t_*$ may be replaced by $D_E,t_*$.
\end{lemma}
\begin{proof}
The proof uses only the recurrence: (a)--(c) give the envelope, by transport of the amplitude on the elliptic stretch, a Gr\"onwall bound across a corridor of width
$d_0=Kh^{2/3}$ around the turn, and Lemma~\ref{lem:agmon} on the forbidden side, and (d) gives the mass by a discrete virial identity; $K\ge1$ is a constant fixed in (a). The gauge $u_i\mapsto(-1)^iu_i$, $b_i\mapsto-b_i$,
$E\mapsto-E$ changes neither $u_i^2$, $\sigma_i$, $D_E$, $\mathcal N_u$ nor the margin (it flips $\sigma$), so we may take a band-top turn: $E-\beta(t_*,0)=2\alpha(t_*,0)$
and $\sigma=-1$. Let $\bar D$ be as in the proof of Lemma~\ref{lem:agmon}(b), so $\sigma_i=\bar D(ih)^{-1/2}$, $\sin\theta_i=\bar D(ih)^{1/2}/(2\bar a_i)$, and
$c\,d_i\le\bar D(ih)\le C d_i$ for $ih\ge t_*+d_0/2$.

\emph{(a) The elliptic stretch} $ih\ge t_*+d_0/2$. Here $\cos\theta_i=\gamma(ih)$ with $\gamma=(E-\beta(t,h))/(2\sqrt{\alpha(t,h)\alpha(t-h,h)})$, whose
$t$-derivatives up to order three are bounded, and $1-\gamma^2=\bar D/(4\bar a^2)\asymp d$; differentiating $\arccos\gamma$ twice gives $\sin\theta_i\asymp d_i^{1/2}$, $|\Delta\theta_i|\le Chd_i^{-1/2}$ and
$|\Delta^2\theta_i|\le Ch^2d_i^{-3/2}$, and $|r_i-r_{i-1}|\le Ch^2$, $|\Delta\sigma_i|\le Chd_i^{-3/2}$. Use the unit-flux variables of Appendix~\ref{app:adtransport},
$\Psi_i=S_iZ_i$, with $\phi_i$ the continuous lift of the angle of $Z_i$ (written $\alpha_n$ there) and $\mathcal N_i=r_i\sin\theta_i|Z_i|^2$, so $\mathcal N_m=\mathcal N_u$, and exactly
\[
 u_i^2=\mathcal N_i\,\sigma_i\,(1+\cos2\phi_i).
\]
Here $\epsilon_i\le Chd_i^{-1}$ and $s_i\asymp d_i^{1/2}$, so Lemma~\ref{lem:adtransport}(iii) from a site $i$ of the stretch to $m$ has $\mathfrak e\le Chd_i^{-3/2}$ (the end term $\epsilon_i/s_i$ and the sums of
$\epsilon^2/s$ and $|\Delta^2\theta|/s^2$ are of this size, as $d$ increases towards $m$; the sum of $|r_n-r_{n-1}|/s_n$ is $O(h)$). Fix $K$ so large that $Ch(d_0/2)^{-3/2}\le\frac12$. Then
\[
 \mathcal N_i=\mathcal N_u\bigl(1+O(hd_i^{-3/2})\bigr)\qquad(ih\ge t_*+d_0/2).
\]
Hence $u_i^2\le4\mathcal N_u\sigma_i\le C\mathcal N_ud_i^{-1/2}$ there. Let $n_0$ be the last site with $ih\le t_*+d_0$.

\emph{(b) The corridor} $|ih-t_*|\le d_0$, the sites $n_1\le i\le n_0$. Put $D_n=a_n(u_{n+1}-u_n)$ and $W_n=|u_{n+1}|+h^{-1/3}|D_n|$. The recurrence reads
$D_n-D_{n-1}=e_nu_n$ with $e_n=E-b_n-a_n-a_{n-1}=-\bar D(nh)/(2\bar a_n+E-b_n)-(\sqrt{a_n}-\sqrt{a_{n-1}})^2$, and $E-b_n\ge c$ near the turn, so
$|e_n|\le C(d_n+h)\le CKh^{2/3}$ on the corridor. From $u_n=u_{n+1}-D_n/a_n$, $D_{n-1}=D_n-e_nu_n$ and $a_n\ge c$,
\[
 W_{n-1}\le(1+h^{-1/3}|e_n|)\bigl(|u_{n+1}|+|D_n|/c\bigr)+h^{-1/3}|D_n|\le(1+CKh^{1/3})W_n\qquad(n_1\le n\le n_0),
\]
with $C$ independent of $K$. There are at most $2Kh^{-1/3}+1$ steps, so $W_n\le\e^{3CK^2}W_{n_0}$ for $n_1-1\le n\le n_0$. To start, $n_0$ and $n_0+1$ lie in the stretch of (a)
with $d\asymp d_0$, so $|u_{n_0}|,|u_{n_0+1}|\le C\mathcal N_u^{1/2}d_0^{-1/4}$; and since $|\phi_{n_0+1}-\phi_{n_0}|\le\theta_{n_0+1}+Ch/d_0\le C(d_0^{1/2}+h/d_0)$ (at a band-top turn
$\theta\le C\sin\theta$) while $\mathcal N_i\sigma_i$ changes by a factor $1+O(h/d_0)$, $|u_{n_0+1}-u_{n_0}|\le C\mathcal N_u^{1/2}d_0^{-1/4}(d_0^{1/2}+h/d_0)$. So
$W_{n_0}\le C\mathcal N_u^{1/2}d_0^{-1/4}(1+K^{1/2}+K^{-1})\le C_K\mathcal N_u^{1/2}h^{-1/6}$, and
\[
 u_n^2\le W_{n-1}^2\le C_K\mathcal N_uh^{-1/3}\qquad(n_1\le n\le n_0+1).
\]
On the corridor $h^{-1/3}\le K^{1/2}d_n^{-1/2}$, so this is the envelope there.

\emph{(c) The forbidden side} $i<n_1$. Here $d_{n_1}\in(d_0-h,d_0]$, so Lemma~\ref{lem:agmon}(b) applies with $q=n_1$: $|u_i|\le|u_{n_1}|\e^{-c\sqrt{d_0/2}\,(n_1-i)}$. Hence
$\sum_{i<n_1}u_i^2\le Cu_{n_1}^2d_0^{-1/2}\le C_K\mathcal N_uh^{-2/3}$ (and $u_i^2\le C\e^{-ch^{-2/3}}\mathcal N_u$ for $ih\le t_*-\frac c2$), and $u_i^2\le u_{n_1}^2\le C_K\mathcal N_uh^{-1/3}$, which is the envelope where $d_i\le2d_0$. Where
$d_i\ge2d_0$, $n_1-i\ge d_i/(2h)-1$, so with $x=d_ih^{-2/3}$, $u_i^2\le C_K\mathcal N_uh^{-1/3}\e^{-cK^{1/2}x}=C_K\mathcal N_ud_i^{-1/2}x^{1/2}\e^{-cK^{1/2}x}\le C\mathcal N_ud_i^{-1/2}$.
This covers the sites $ih<t_1$ as well.

\emph{(d) The mass.} By (a)--(c), $\sum_{i\le m}u_i^2\le Ch^{-1}\mathcal N_u$. Extend $\alpha(\cdot,h),\beta(\cdot,h)$ in $C^3$ to $[t_1,t_0+h_0]$ so that site $m+1$ is covered when $mh=t_0$. Keep the gauge of (b), so $D_i-D_{i-1}=e_iu_i$ with $e_i=v(ih)$, $v(t):=E-\beta(t,h)-\alpha(t,h)-\alpha(t-h,h)$, and let
$\mathcal E_i=a_{i-1}(u_i^2-u_{i+1}u_{i-1})=a_iu_{i+1}^2+a_{i-1}u_i^2-(E-b_i)u_{i+1}u_i$. For a sequence $q_i$ put $R_i=(E-b_i)q_i/a_i$, $C_i=-\frac12(R_i-R_{i-1})$,
$G_i=a_iC_i-a_{i-1}q_i+a_i^2q_{i+1}/a_{i+1}$ and $\mathcal J_i=q_i\mathcal E_i+C_iu_iD_i+G_iu_i^2$. Substituting $D_i=D_{i-1}+e_iu_i$, $u_{i+1}=u_i+D_i/a_i$ and $u_{i-1}=u_i-D_{i-1}/a_{i-1}$,
the coefficient of $D_{i-1}^2$ in $\mathcal J_i-\mathcal J_{i-1}$ is $a_{i-1}^{-2}\bigl[a_{i-1}C_{i-1}-a_{i-2}q_{i-1}+a_{i-1}^2q_i/a_i-G_{i-1}\bigr]=0$ (this is the choice of $G$); inserting $G_{i-1}$ in the coefficient of $u_iD_{i-1}$ leaves $\frac12(R_i-2R_{i-1}+R_{i-2})$, so for every solution, exactly,
\[
 \mathcal J_i-\mathcal J_{i-1}=c_iu_i^2+\tfrac12(\Delta^2R_{i-1})\,u_iD_{i-1},\qquad c_i=C_ie_i+G_i-G_{i-1}+q_{i-1}e_{i-1}-\tfrac{a_{i-1}}{a_i}q_ie_i .
\]
Let $D_0(t)=-v(t)(4\alpha(t,h)+v(t))=(t-t_v)W(t)$, with $t_v$ the simple zero of $v$ near $t_*$, $W\in C^2$ and $c\le W\le C$ on $[t_*-\frac c2,mh+h]$ (Hadamard's lemma; $\alpha,\beta\in C^3$), and
\[
 q(t)=\frac{4\alpha(t,h)}{W(t)^{1/2}}\int_0^1W\bigl(t_v+\tau^2(t-t_v)\bigr)^{-1/2}\dd\tau,\qquad\text{so}\qquad\frac{|D_0|^{1/2}q}{2\alpha}=\int_{\min(t,t_v)}^{\max(t,t_v)}|D_0|^{-1/2}\quad(t\ne t_v),
\]
by the substitution $y=t_v+\tau^2(t-t_v)$ on either side of $t_v$. Thus $\|q\|_{C^2}\le C$ uniformly in $E$, and differentiating on both sides (and taking the limit at $t=t_v$) gives $\frac{D_0}{2\alpha}q'+\bigl(\frac{D_0'}{4\alpha}-\frac{D_0\alpha'}{2\alpha^2}\bigr)q\equiv1$ throughout $[t_*-\frac c2,mh+h]$.
For $q_i=q(ih)$, Taylor expansion of $c_i$ and $\Delta^2R$ in $h$ (with $C^2$ control of $\alpha,\beta,q$; the $h^0$ term of $c_i$ vanishes, since $C_i$, $G_i-G_{i-1}$ and $q_{i-1}e_{i-1}-\frac{a_{i-1}}{a_i}q_ie_i$ vanish for constant sequences) gives $c_i=h\bigl[(\frac{D_0}{2\alpha}q'+(\frac{D_0'}{4\alpha}-\frac{D_0\alpha'}{2\alpha^2})q)(ih)+O(h)\bigr]=h(1+O(h))$ and $|\Delta^2R_{i-1}|\le Ch^2$.
For the $\Delta^2R$ sum: on the forbidden stretch $i_0<i<n_1$, $|u_iD_{i-1}|\le C(u_i^2+u_{i-1}^2)$, so $\sum_{i_0<i<n_1}h^2|u_iD_{i-1}|\le C_Kh^{4/3}\mathcal N_u$ by (c); on the corridor $n_1\le i\le n_0$, part (b) already gives $W_{i-1}=|u_i|+h^{-1/3}|D_{i-1}|\le C_Kh^{-1/6}\mathcal N_u^{1/2}$, whence $|u_iD_{i-1}|\le C_K\mathcal N_u$ directly; on the elliptic stretch $i>n_0$,
$\mathcal E_{i-1}=D_{i-1}^2/a_{i-1}+(2a_{i-1}-(E-b_{i-1}))u_iu_{i-1}+(a_{i-2}-a_{i-1})u_{i-1}^2$ with $\mathcal E_{i-1}\le C\sin\theta_{i-1}\mathcal N_u\le Cd_i^{1/2}\mathcal N_u$ by (a) and $|2a-(E-b)|\le Cd_i$ (band-top gauge), so $D_{i-1}^2\le Cd_i^{1/2}\mathcal N_u$ and $|u_iD_{i-1}|\le C\mathcal N_u$.
Sum from $i_0=\lceil(t_*-\frac c2)/h\rceil$ to $m$: $\mathcal J_{i_0}$ and $\sum_{i<i_0}u_i^2$ are $O(\e^{-ch^{-2/3}}\mathcal N_u)$ by (c), the $\Delta^2R$ terms sum to $O(h\mathcal N_u)$, so
$h\sum_{i\le m}u_i^2=\mathcal J_m+O(h\mathcal N_u)$. At $m$, $C_m,G_m=O(h)$, $|u_m|,|u_{m+1}|\le C\mathcal N_u^{1/2}$, and $\mathcal E_m=\sin\theta_m\mathcal N_u(1+O(h))$ (the expression for $\mathcal N_u$ in the setting, with $a_{m-1}=a_m+O(h)$),
$\sin\theta_m=\bar D_E(mh)^{1/2}/(2\bar a_m)=D_0(mh)^{1/2}(1+O(h))/(2\alpha)$; so $\mathcal J_m=\mathcal N_u\int_{t_v}^{mh}D_0^{-1/2}\dd t+O(h\mathcal N_u)$.
Finally $\bar D_E-D_0=2v\,(\alpha(t,h)-\alpha(t-h,h))-(\alpha(t,h)-\alpha(t-h,h))^2$ is $O(h)$ in $C^1$, and so is $D_E-\bar D_E$ under the extra hypothesis; for two such functions with simple zeros, $\int_{\rm zero}^{mh}(\cdot)^{-1/2}$ differs by $O(h)$ (write each as $(t-t_\bullet)W_\bullet$ and substitute $t=t_\bullet+s(mh-t_\bullet)$). This gives the mass formula.
\end{proof}

\paragraph{A turning far end of the block.} Let the left end of the orbit be a turning end. In the corner coordinate $j=n_0-n$ the block $\hat A$ runs
to $j=J=n_0-1$, and by Lemma~\ref{lem:ttdecouple} it is elliptic at $x$ for $C(1+|x|)\le j\le J'=n_0-m_-$, $m_-=\lceil L(t_-+\delta_0)\rceil$; beyond $J'$ it
meets the turning point. Let $f(x)$ solve $(\hat A-x)f=0$ with $f_{J+1}=0$, $f_J=1$ (the Dirichlet end $n=0$), let $\beta(x)$ be a continuous lift of the angle of
$Z^f_{J'}=S_{J'}^{-1}\Psi^f_{J'}$, and put
\[
 \lambda_D(x)=\frac{\sum_{j>J'}f_j(x)^2}{|\det S_{J'}|\,|Z^f_{J'}(x)|^2}.
\]

\begin{lemma}[A turning far end]\label{lem:farturn}
In the global class with a turning left end, for $|x|\le L^{1/4}$,
\[
 \partial_x\beta=-\lambda_D+O(L^{-1}),\qquad
 \lambda_D(x)=\int_0^{\tau_{m_-}}\frac{\pi\sin\pi\tau_c\,\dd\tau}{\cos\pi\tau-\cos\pi\tau_c}+O\Bigl(\frac{1+|x|}L\Bigr)
 =\log\frac{\sin\frac\pi2(\tau_c+\tau_{m_-})}{\sin\frac\pi2(\tau_c-\tau_{m_-})}+O\Bigl(\frac{1+|x|}L\Bigr),
\]
the last form by \eqref{eq:chordprim}.
\end{lemma}
\begin{proof}
\emph{Slope.} This is \eqref{eq:betaslope} (\eqref{eq:wronskian} for $f$ at $j=J'$ and the angle rule for $S_{J'}^{-1}$).

\emph{Mass.} $\Omega_T(\hat A-x)$ is the restriction of $T-x\Omega_T$, and on the layer sites $n_-^0\le n\le m_-$ (in the original coordinate) $T$ is a Jacobi matrix
with links $T_{n,n+1}=\alpha(n/L,h)=(\mathcal G(t)+\mathcal G(t+h)-2c_{\rm cut})A(t)$ and diagonal $\beta(n/L,h)=2(\mathcal G(t)-c_{\rm cut})(B(t)-\mu_F)$, $C^3$ in $t$ by
Lemma~\ref{lem:trapprofile}, with $\alpha\ge c$ since $\mathcal G-c_{\rm cut}\ge c$ on the layer. On the far zone $T$ is $2(\mathcal G_{n_-^0}-c_{\rm cut})$ times
$H$, and at the junction $n_-^0$ it is that up to $O(L^{-1})$, so it inherits the margin of (O), at the first layer site included, at energies $|E|\le c$. At the energy $E=x\Omega_T=O(L^{-3/4})$,
the smooth layer discriminant satisfies
\begin{equation}
 D^T_E=4\alpha^2-(E-\beta)^2=4(\mathcal G-c_{\rm cut})^2D+O_{C^1}(h+|E|).
\end{equation}
The $O(h)$ term comes from the shift $t\mapsto t+h$ in the hopping. The unperturbed discriminant has a simple zero at $t_-$, so the layer turn moves by $O(h+|E|)$. Its inverse-square-root integral changes by the same order, by factoring out the moving zero as in Lemma~\ref{lem:turnmass}.
That lemma gives the mass of the far solution up to the matching site (differing from $\sum_{j>J'}f_j^2$ by the single site $u_{m_-}^2=O(\mathcal N_u)$). The angles and $|\det S|$ are invariant under scaling by $\Omega_T$, and reversing the site coordinate preserves $|\det S_{J'}||Z^f_{J'}|^2$ exactly by Lemma~\ref{lem:reversal}. Thus
\[
 \lambda_D=\Omega_T\Bigl[h^{-1}\int_{t_-}^{m_-/L}\frac{\dd t}{2(\mathcal G(t)-c_{\rm cut})\sqrt{D(t)}}+O(1+h^{-1}|E|)\Bigr],
\]
where the last error includes replacing the finite-mesh discriminant by its unperturbed profile. As in the proof of Theorem~\ref{thm:ttphase},
$\Omega_T\mathcal T=2\pi\sin\pi\tau_c\,(1+O(L^{-1}))$, and on the layer $\dd\tau=L\,\dd t/(\mathcal T\sqrt D)$ and $\mathcal G-c_{\rm cut}=\cos\pi\tau-\cos\pi\tau_c+O(L^{-1})$; so
$\lambda_D$ is the stated integral up to $O((1+|x|)L^{-1})$.
\end{proof}

\paragraph{Several orbits.} If the Fermi level is inside the local band on several disjoint intervals, these are separated by classically
forbidden barriers. Eigenvectors near the Fermi level are exponentially small in the barriers (Lemma~\ref{lem:margin}), so links there can be
removed one at a time at the cost $\e^{-cL}$, provided no level is resonant with the Fermi level. Then the entanglement of any union of segments
is a sum over the orbits, each orbit seeing only the cuts that lie on it; cuts in the barriers drop out (Theorem~\ref{thm:oc-decouple}).

\emph{Setting.} $a_n=A(n/L)$, $b_n=B(n/L)$ ($1\le n\le N$, $N=\ell_0L-1$) with $A,B\in C^4([0,\ell_0])$ (with uniformly bounded $C^4$ norms for an $L$-dependent family), $c_0\le A\le\bar C$, $|B|\le\bar C$, and
$D=4A^2-(\mu-B)^2$ at the Fermi level $\mu=\mu_L$. The set $\{D>0\}\cap[0,\ell_0]$ is a union of $J\le J_0$ open intervals $O_1<\dots<O_J$ (the
\emph{orbits}); the components of positive length of $[0,\ell_0]\setminus\bigcup_jO_j$ are the \emph{forbidden intervals}, each of length $\ge c_0$. Each end of each orbit is a Dirichlet end (an end of $[0,\ell_0]$) or a
turning end with the margins of (O) of Definition~\ref{def:globalclass}: $|D'|\ge c_0$ within $\delta_0$ of it, and $\sigma(b_n-\mu)\ge a_n+a_{n-1}+c_0$
at the forbidden sites at distance $\ge\delta_0L$ from the turning ends, where $\sigma=\operatorname{sign}(B-\mu)$, constant on each
forbidden interval since $|\mu-B|\ge2A>0$ there; (F$_g$) holds on the bulk of each orbit, and $\delta_0\le\frac14\min(\kappa,c_0)$. Since
$|\mu-B|-2A=-D/(2A+|\mu-B|)$, for any fixed $d>0$ and $L\ge L_0(d)$ (indeed whenever $d\ge C/L$)
\begin{equation}\label{eq:oc-margin}
 \sigma(b_n-\mu)\ge a_n+a_{n-1}+c(d),\quad c(d)=c\min(d,\delta_0),\quad\text{at forbidden sites at distance}\ge dL\text{ from the orbits}.
\end{equation}
$P=\Id(Y\le\mu)$, and we assume \emph{non-resonance}:
\begin{equation}\label{eq:oc-nonres}
 \operatorname{dist}(\mu,\operatorname{spec}Y)\ge\e^{-c_1L}.
\end{equation}
Let $m_j$ be the site nearest to the midpoint of the forbidden interval between $O_j$ and $O_{j+1}$ ($m_0=0$, $m_J=N$). The \emph{orbit chain}
$Y^{(j)}$ is the restriction of $Y$ to $\Lambda_j=\{m_{j-1}<n\le m_j\}$, $P_j=\Id(Y^{(j)}\le\mu)$, and $C^{(j)}_S=\Id_SP_j\Id_S|_{\ell^2(S)}$ for
$S\subset\Lambda_j$. Whenever $O_j$ admits a cut at distance $\ge\kappa L$ from both ends (in site units), $|O_j|\ge2\kappa$, and, after translating the site coordinate, $(Y^{(j)},\mu)$ with that cut is in the global class for large $L$, with adjusted class constants, layer width $\tilde\delta_0=\delta_0/2$ and a single layer ($n_-=n_+$ chosen near the midpoint of the orbit). Its chain ends are ends of $[0,\ell_0]$ or lie in forbidden intervals at distance $\ge c_0/2-O(L^{-1})\ge2\tilde\delta_0$ from the turning ends. The junction margins follow from \eqref{eq:oc-margin} (the junction sites have distance at least $\tilde\delta_0/2$ from the orbit for large $L$); (F$_g$) extends to the enlarged bulk by the uniform simple-turn slope on the part at distance between $\tilde\delta_0$ and $\delta_0$ from a turning end and the $O(L^{-1})$ difference between the site-centred and continuum discriminants. The smoothness hypotheses (S$_1$), (V), (L) and (S$_2$) follow from the $C^4$ bounds. No cut condition or one-orbit asymptotics are needed on an orbit carrying no cuts. For $c_1<c_2$ and $L\ge L_0$, $\mu$ is not an eigenvalue of any $Y^{(j)}$ (Lemma~\ref{lem:oc-nonres}).

\emph{Cuts.} Fix $K\ge1$, $\kappa\in(0,\frac14]$. A \emph{$K$-cut region} is a union $A$ of segments of $\{1,\dots,N\}$ whose boundary links
$(n_i,n_i+1)$, $i\le K$, are at mutual distance $\ge\kappa L$, each either an \emph{orbit cut}, with $n_i/L\in O_j$ at distance $\ge\kappa$ from the ends of
$O_j$, or a \emph{barrier cut}, with $n_i/L$ in a forbidden interval at distance $\ge\kappa$ from the orbits. Then $A$ contains all or none of the sites
within $\frac12\kappa L$ of each turning point. Let $A_j\subset\Lambda_j$ agree with $A$ on the sites $n$ with $n/L\in O_j$ and, on each forbidden part
of $\Lambda_j$, contain all sites or none according as $A$ contains the sites next to the turning point of $O_j$ there. So $A_j$ is a configuration
of Definition~\ref{def:mkconfig} for $Y^{(j)}$ if $O_j$ carries any cuts, with cut links precisely those of $A$ on $O_j$, or $A_j\in\{\emptyset,\Lambda_j\}$ if $O_j$ carries none; barrier cuts appear in no $A_j$.

\begin{lemma}[Non-resonance is inherited]\label{lem:oc-nonres}\classP
Let $\mathcal S$ be a set of at most $M$ links $(m,m+1)$ with $m/L$ in a forbidden interval at distance $\ge\kappa'$ from the orbits, and $Y_{\mathcal S}$
the chain $Y$ with the hoppings of the links in $\mathcal S$ set to $0$. There are $c_2,C>0$ depending only on $c_0,\delta_0,\bar C,\kappa'$ such that for $L\ge L_0$, every normalized eigenvector $\psi$ of $Y_{\mathcal S'}$, $\mathcal S'\subset\mathcal S$, satisfies $|\psi_m|+|\psi_{m+1}|\le C\e^{-c_2L}$ at each link $(m,m+1)\in\mathcal S$ with
$\sigma_m(E-\mu)\le\frac12 c(\kappa'/2)$, where $E$ is its eigenvalue and $\sigma_m$ the sign of the barrier.
In particular the estimate holds at all links for $|E-\mu|\le\frac12 c(\kappa'/2)$. If $c_1<c_2$ and $L\ge L_0(M)$, \eqref{eq:oc-nonres} implies
$\operatorname{dist}(\mu,\operatorname{spec}Y_{\mathcal S'})\ge\frac12\e^{-c_1L}$ for every $\mathcal S'\subset\mathcal S$.
\end{lemma}
\begin{proof}
For a link $(m,m+1)\in\mathcal S$, set $p=\max(0,m-\lfloor\frac12\kappa'L\rfloor)$ and $q=\min(N+1,m+\lfloor\frac12\kappa'L\rfloor)$. Every site $i\in(p,q)$ lies in the forbidden interval at distance $\ge\frac12\kappa'L$ from the orbits, so \eqref{eq:oc-margin} gives $\sigma(b_i-\mu)\ge a_i+a_{i-1}+c'$, $c'=c(\kappa'/2)$,
hence $\sigma_m(b_i-E)\ge a_i+a_{i-1}+\frac{c'}2$ under the stated one-sided bound. Removing links only lowers $a_i+a_{i-1}$.
Lemma~\ref{lem:margin}(b), which allows zero links, gives the decay using $|\psi|\le1$ at $p$ and $q$ (with $\psi_0=\psi_{N+1}=0$ whenever $p=0$ or $q=N+1$, so the boundary term at a chain end vanishes identically while the other endpoint is at distance $\ge\lfloor\frac12\kappa'L\rfloor$), with $\varrho=1+c'/(2\bar C)$ and
$c_2=\frac13\kappa'\log\varrho$. For the second, if $Y_{\mathcal S'}\psi=E\psi$ with $\|\psi\|=1$ and $|E-\mu|<\frac12\e^{-c_1L}$, then
$\|(Y-E)\psi\|=\|(Y-Y_{\mathcal S'})\psi\|\le\bar CMC\e^{-c_2L}$, so $Y$ has an eigenvalue within $\frac12\e^{-c_1L}+\bar CMC\e^{-c_2L}<\e^{-c_1L}$ of
$\mu$ for $L\ge L_0(M)$, contradicting \eqref{eq:oc-nonres}.
\end{proof}

\paragraph{Comparing the cut chains.} For $B,D$ obtained by removing subsets of $\mathcal S$, write $B-D=V_++V_-$ according to the barrier signs of the differing links.
Let $P_B=\Id(B\le\mu')$ and $P_D=\Id(D\le\mu')$, with $|\mu'-\mu|\le c(\kappa'/2)/2$. The one-sided decay bound of Lemma~\ref{lem:oc-nonres},
summed in an orthonormal eigenbasis, gives $\|V_+P_D\|+\|V_-(1-P_B)\|\le C\sqrt N\,\e^{-c_2L}$ and the same bound with $B,D$ exchanged.
For $X=(1-P_B)P_D$ the equation $BX-XD=(1-P_B)(V_++V_-)P_D$ has right-hand norm at most this bound, since $V_-$ is self-adjoint.
If the occupied spectrum of each chain is separated by at least $\gamma>0$ from the empty spectrum of the other, the ordered-spectrum Sylvester estimate gives
$\|X\|\le C\sqrt N\,\e^{-c_2L}/\gamma$. Interchanging the chains and subtracting the two cross terms gives
\begin{equation}\label{eq:oc-cutoff}
 \|P_B-P_D\|\le C\sqrt N\,\e^{-c_2L}/\gamma .
\end{equation}

\begin{theorem}[Orbit decomposition]\label{thm:oc-decouple}\classP
In the setting, for $c_1<c_2$ ($c_2$ of Lemma~\ref{lem:oc-nonres} with $\kappa'=\frac12\min(\kappa,c_0/2)$) there are $c>0$ and $L_0$ such that for
$L\ge L_0$ and every $K$-cut region $A$:
\begin{enumerate}
\item[(i)] after padding with eigenvalues $0$ and $1$, the ordered eigenvalues of $C_A$ and of $\bigoplus_{j=1}^JC^{(j)}_{A_j}$ differ by at most $2\e^{-cL}$;
\item[(ii)] for every continuous $h:[0,1]\to\mathbb C$ with $h(0)=h(1)=0$ and modulus of continuity $\omega_h$,
$\bigl|\Tr h(C_A)-\sum_j\Tr h(C^{(j)}_{A_j})\bigr|\le2N\omega_h(2\e^{-cL})$, which is at most $CC_hL^2\e^{-c\sigma L}$ for $(\sigma,\delta,\kappa_{\rm d})$-admissible $h$
with constant $C_h$; and $\Tr C_A-\sum_j\Tr C^{(j)}_{A_j}$ is within $4N\e^{-cL}$ of an integer.
\end{enumerate}
In particular the R\'enyi entropies of every order $n\in(0,\infty]$, $\log\chi_A(\theta)-\mathrm i\theta\Tr C_A$ ($|\theta|\le\pi-\eta$) and $\Tr C_A(1-C_A)$ are sums
over the orbits up to $\e^{-c'L}$, $c'=c\min(n,1)/2$ for the R\'enyi entropies.
\end{theorem}
\begin{proof}
Let $\mathcal S$ consist of the links $(m_j,m_j+1)$, $1\le j<J$, and the barrier cuts of $A$, so $|\mathcal S|\le J_0+K$, and put
$P_{\mathcal S'}=\Id(Y_{\mathcal S'}\le\mu)$.

\emph{Step 1: removing the links.} Lemma~\ref{lem:oc-nonres} gives a gap of at least $\frac12\e^{-c_1L}$ on each side of $\mu$ in every chain
$Y_{\mathcal S'}$. Applying \eqref{eq:oc-cutoff} at $\mu'=\mu$ to $Y$ and $Y_{\mathcal S}$ gives $\|P-P_{\mathcal S}\|\le\e^{-c_3L}$ for any $0<c_3<c_2-c_1$ and $L$ large.
Comparing $Y_{\{(m_j,m_j+1):\,1\le j<J\}}=\bigoplus_jY^{(j)}$ with $Y_{\mathcal S}$ gives $\|P_j-P_{j,\mathcal S}\|\le\e^{-c_3L}$ on each $\Lambda_j$,
where $P_{j,\mathcal S}$ is the Fermi projection of $Y^{(j)}$ with its links in $\mathcal S$ removed.

\emph{Step 2: the pieces.} $Y_{\mathcal S}$ is block diagonal, with \emph{orbit pieces} $R_j\subset\Lambda_j$ (the sites between the links of $\mathcal S$
nearest to $O_j$) and \emph{barrier pieces} $F$ (between consecutive links of $\mathcal S$, or a link of $\mathcal S$ and a chain end, in one forbidden interval). On a barrier piece the margin
\eqref{eq:oc-margin} holds at every site with $c(\kappa')$, so by Gershgorin $\sigma(Y_F-\mu)\ge c(\kappa')$ and $\Id(Y_F\le\mu)$ is $0$ or $1$. Hence
$\Id_AP_{\mathcal S}\Id_A=\bigoplus_j\Id_{A\cap R_j}P_{R_j}\Id_{A\cap R_j}\oplus\Pi$, $P_{R_j}=\Id(Y_{R_j}\le\mu)$, with $\Pi$ diagonal with entries in
$\{0,1\}$, and likewise $\Id_{A_j}P_{j,\mathcal S}\Id_{A_j}=\Id_{A_j\cap R_j}P_{R_j}\Id_{A_j\cap R_j}\oplus(\text{entries }0,1)$. Finally $A_j\cap R_j=A\cap R_j$: the
links of $\mathcal S$ bound $R_j$, so $A$ has no barrier cut in $R_j$ and is constant on each forbidden part of $R_j$, equal to its value next to the
turning point, as $A_j$ is.

\emph{Step 3.} By Steps 1--2, $C_A$ is within $\e^{-c_3L}$ in norm of $M\oplus\Pi$, $M=\bigoplus_jC^{R_j}_{A\cap R_j}$, and $\bigoplus_jC^{(j)}_{A_j}$ is
within $\e^{-c_3L}$ of $M\oplus\Pi'$, with $\Pi'$ diagonal with entries in $\{0,1\}$. Pad $C_A$ by the entries of $\Pi'$ and $\bigoplus_jC^{(j)}_{A_j}$
by those of $\Pi$; Weyl's inequality gives (i) with $c=c_3$. For (ii) pair the ordered eigenvalues (the padding costs nothing, $h(0)=h(1)=0$): there
are at most $2N$ pairs, each within $2\e^{-cL}$; Definition~\ref{def:admissible}(a) gives $\omega_h(\varepsilon)\le CC_h\varepsilon^\sigma(1+|\log\varepsilon|)$.
The padded traces are $\Tr C_A+\Tr\Pi'$ and $\sum_j\Tr C^{(j)}_{A_j}+\Tr\Pi$, with $\Tr\Pi,\Tr\Pi'\in\mathbb Z$. The last statement uses $h=H_n$,
$g_\theta$ and $t(1-t)$.
\end{proof}

\begin{corollary}[One cut]\label{cor:orbits}\classP
In the setting of Theorem~\ref{thm:oc-decouple} ($c_1<c_2$, $L\ge L_0$), let the cut $n_0$ lie on $O_j$, at distance $\ge\kappa L$ from its ends. Then $(Y^{(j)},\mu,n_0)$ is in the global class, and the eigenvalues of the
cut correlation matrix $C_L$ agree, up to $2\e^{-cL}$ and up to eigenvalues within $2\e^{-cL}$ of $0$ or $1$, with those of the cut correlation
matrix of $Y^{(j)}$, and the traces of $C_L$ differ by an integer up to $\e^{-cL/2}$. Hence Theorems~\ref{thm:cbglobal} and \ref{thm:ttoffset},
Corollary~\ref{cor:ttvar} and, through Proposition~\ref{prop:instances}, the full counting statistics, Barnes and entropy constants and
symmetry-resolved entropies of Appendix~\ref{app:lattice} hold for $C_L$ with $\hat A$, $F$ and the orbit travel time of $Y^{(j)}$ (with the modes of $\hat A$ extended by $0$ outside $\Lambda_j$).
\end{corollary}
\begin{proof}
Theorem~\ref{thm:oc-decouple} with $K=1$ ($A=\{1,\dots,n_0\}$ has no barrier cuts, so $\mathcal S=\{(m_k,m_k+1):1\le k<J\}$): for $k\ne j$, $A_k\in\{\emptyset,\Lambda_k\}$ and $C^{(k)}_{A_k}$ has only the eigenvalues $0$ and $1$. Moreover Step~1 of the proof of Theorem~\ref{thm:oc-decouple} gives the operator-norm bound $\|C_L-(\bigoplus_{k<j}P_k\oplus C^{(j)}_{A_j})\|\le\e^{-c_3L}$. This transfers the operator-norm block decomposition \eqref{eq:TCop}, the central eigenvector matching of Theorem~\ref{thm:cbglobal} (the added $P_k$ have spectrum in $\{0,1\}$, separated by $\ge c\e^{-E}/\log L\gg\e^{-c_3L}$ from the central window), the eigenvalues in logit windows $|e|\le c\log L$, the traces of admissible functions and $\Tr C_L$ modulo $1$.
\end{proof}

\begin{corollary}[Mutual information across orbits]\label{cor:oc-mi}\classP
In the setting of Theorem~\ref{thm:oc-decouple} ($c_1<c_2$, $L\ge L_0$), for disjoint $K$-cut regions $X,Y$ with $X\cup Y$ a $2K$-cut region and every continuous $h:[0,1]\to\mathbb C$ with $h(0)=h(1)=0$,
$\Tr h(C_X)+\Tr h(C_Y)-\Tr h(C_{X\cup Y})=\sum_j\bigl[\Tr h(C^{(j)}_{X_j})+\Tr h(C^{(j)}_{Y_j})-\Tr h(C^{(j)}_{X_j\cup Y_j})\bigr]+O(L\omega_h(2\e^{-cL}))$. If no orbit
carries cuts of both $X$ and $Y$, every R\'enyi mutual information $I_n(X{:}Y)$, $n\in(0,\infty]$, is $O(\e^{-c'L})$: entanglement between regions is carried
only by orbits on which both have cuts.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:oc-decouple}(ii) for $X$, $Y$ and $X\cup Y$, with $(X\cup Y)_j=X_j\cup Y_j$ (on a forbidden part of $\Lambda_j$ the union contains the
part iff one of $X$, $Y$ does). If $O_j$ carries no cut of $Y$, then $Y_j\in\{\emptyset,\Lambda_j\}$; for $Y_j=\Lambda_j$ also $X_j=\emptyset$, and
$C^{(j)}_{\Lambda_j}=P_j$ has only the eigenvalues $0,1$. Either way the $j$-th bracket vanishes; likewise with $X$ and $Y$ exchanged.
\end{proof}

\begin{corollary}[Several cuts on several orbits]\label{cor:oc-master}\classP
In the setting of Theorem~\ref{thm:oc-decouple} ($c_1<c_2$, $L\ge L_0$), for a $K$-cut region $A$ let $\mathcal C_j$ be its orbit cuts on $O_j$, and $\ell^{(j)}_i$ ($i\in\mathcal C_j$) the scales \eqref{eq:mkscale} of
$Y^{(j)}$: on the doubled circle of $O_j$, with the charges of the cuts in $\mathcal C_j$ and their images only. Then
Theorem~\ref{thm:mkmaster}(i)--(iv) hold for $A$ with the sums over cuts replaced by $\sum_j\sum_{i\in\mathcal C_j}$ and $K$ replaced by the number
$\sum_j|\mathcal C_j|$ of orbit cuts; for instance
\[
 S^{(n)}_A=\sum_{j=1}^J\sum_{i\in\mathcal C_j}\Bigl[\frac{1+n^{-1}}{12}\,\ell^{(j)}_i+\mathcal E_n\Bigr]+O(L^{-b}),
\]
with $b>0$ as in Theorem~\ref{thm:mkmaster}. Barrier cuts contribute nothing. If moreover $(X,Y)$ in Corollary~\ref{cor:oc-mi} is separated (distance $\ge\kappa L$ between $X$ and $Y$), then, for every fixed real $n>0$, the R\'enyi mutual information $I_n(X{:}Y)$ is the sum over $j$ of the corresponding orbit-chain mutual informations of Corollary~\ref{cor:cg-mi}, up to $O(\e^{-c'L})$ (in addition to the power-law errors in their chord formulas).
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:oc-decouple}(ii) to the endpoint-vanishing trace weights of Theorem~\ref{thm:mkmaster}, in particular to $k_{n,\theta}$ for fixed $n>0$ (including $g_\theta=k_{1,\theta}$), whose admissibility bounds are uniform in $|\theta|\le\pi-\eta$. Thus the centred logarithm $\log Z_{n,A}(\theta)-\mathrm i\theta\Tr C_A=\Tr k_{n,\theta}(C_A)$, rather than the uncentred logarithm, is a sum of the corresponding centred orbit logarithms up to $O(\e^{-c'L})$. For $\mathcal C_j\ne\emptyset$, $(Y^{(j)},\mu)$ is in the global class with (S$_2$) and $A_j$ is a configuration of Definition~\ref{def:mkconfig}
with those cut links, so Theorem~\ref{thm:mkmaster} applies. An orbit with no cut contributes zero to every such trace weight because its compression has only endpoint eigenvalues. Restore the counting and charged-moment phases with the exact global $N_{\rm eff}=\Tr C_A$; the integer discrepancy of the padded traces need not vanish. For the mutual information, use Corollary~\ref{cor:oc-mi}, whose error is exponentially small for $H_n$. On any orbit carrying cuts of both $X$ and $Y$, the extensions into the forbidden parts preserve separation: any gap between their pieces within the orbit is unchanged, and at each forbidden end at most one extension is nonempty. Thus Corollary~\ref{cor:cg-mi} applies to the nonempty orbit pairs, with all other orbit brackets zero.
\end{proof}
Without non-resonance a level within $\e^{-c_1L}$ of the Fermi level can hybridize across the barriers with a level of another orbit; a
resonant pair is treated in Theorem~\ref{thm:res-doublet} and Proposition~\ref{prop:res-twolevel} below. Cuts within $o(L)$ of a turning point are not
covered. The commutant must be centred at the Fermi gap $\mu_F$ of the orbit chain; centred at the mid-gap of $Y$, which can lie between a level of
another orbit and one of $O_j$, the commutator is numerically not small.

\paragraph{A resonant pair.}
Tunnelling mixes an isolated pair of levels supported on different
orbits. When the Fermi level lies in the doublet gap, the Fermi
projection is the sum of the decoupled projection with the pair empty
and the projector onto the lower member, up to an exponentially small
error (Theorem~\ref{thm:res-doublet}). A cut that keeps one resonant orbit intact
and excludes the other sees an extra occupation equal, up to an
exponentially small error, to the weight of this mode on the included
orbit. Proposition~\ref{prop:res-twolevel} computes that weight from an
energy-dependent $2\times2$ matrix. An entirely filled or empty doublet
gives the corresponding filling on both orbit chains.

\emph{Resonance.} In the setting above, replace \eqref{eq:oc-nonres} by the following: for $c_1>0$ and $g=\e^{-c_1L}$ there are orbits $p<q$ with
\begin{equation}\label{eq:res-R}
 \operatorname{spec}Y^{(j)}\cap(\mu-g,\mu+g)=\begin{cases}\{E_j\},&j\in\{p,q\},\\ \emptyset,&j\notin\{p,q\},\end{cases}
 \qquad|E_p-\mu|\le\tfrac g8,\quad|E_q-\mu|\le\tfrac g8 .
\end{equation}
Let $\varphi_p$, $\varphi_q$ be real normalized eigenvectors of $Y^{(p)}$, $Y^{(q)}$ for $E_p$, $E_q$, extended by $0$ to $\{1,\dots,N\}$. Put
$P^\circ_j=\Id(Y^{(j)}\le\mu-\frac g2)$ and $P^\bullet_j=\Id(Y^{(j)}\le\mu+\frac g2)$. Thus $P^\circ_j=P^\bullet_j=P_j$ for $j\notin\{p,q\}$, while for
$j\in\{p,q\}$ the resonant level is empty in $P^\circ_j$ and filled in $P^\bullet_j=P^\circ_j+\varphi_j\varphi_j^{\mathsf T}$. Write $C^{\circ(j)}_S$ and
$C^{\bullet(j)}_S$ for the corresponding correlation matrices of $S\subset\Lambda_j$. Under \eqref{eq:res-R} the level $\mu$ may be an eigenvalue of
$Y^{(p)}$ or $Y^{(q)}$; the levels $\mu\mp\frac g2$ are eigenvalues of no $Y^{(j)}$. Let $\mathcal S_0$ be the set of links $(m_j,m_j+1)$, $1\le j<J$, write $\sigma_m$ for the sign of the barrier containing $m/L$, and let $\kappa'=\frac12\min(\kappa,c_0/2)$ and $c'=c(\kappa'/2)$ as in
Theorem~\ref{thm:oc-decouple} and \eqref{eq:oc-margin}.

\begin{lemma}[Counting a separated cluster]\label{lem:res-count}\classP
Let $\mathcal S_0\subset\mathcal S$ with $\mathcal S$ as in Lemma~\ref{lem:oc-nonres}.
Suppose $Y_{\mathcal S_0}$ has exactly $r$ eigenvalues (counted with multiplicity) in $(\mu-g,\mu+g)$, all in $[\mu-g/8,\mu+g/8]$, with $r$ fixed.
If $c_1<c_2$ and $L\ge L_0$, then for every $\mathcal S'\subset\mathcal S$, $Y_{\mathcal S'}$ has exactly $r$ eigenvalues, counted with multiplicity, in
$(\mu-\frac78g,\mu+\frac78g)$, all in $(\mu-\frac g4,\mu+\frac g4)$.
\end{lemma}
\begin{proof}
Let $A=Y_{\mathcal S_0}$ and $B=Y_{\mathcal S'}$. Then $B-A$ is a sum of at most $M$ link terms
$\pm a_m(e_me_{m+1}^{\mathsf T}+e_{m+1}e_m^{\mathsf T})$ with $(m,m+1)\in\mathcal S$, so Lemma~\ref{lem:oc-nonres} gives $\|(B-A)\psi\|\le\delta:=2\bar CMC\e^{-c_2L}$ for every
normalized eigenvector $\psi$ of $A$ or of $B$ with eigenvalue within $\frac{c'}2$ of $\mu$. Let $Q$ be the spectral projection of $A$ on
$[\mu-\frac g8,\mu+\frac g8]$, of rank $r$, and $Q_B$ that of $B$ on $(\mu-\frac g4,\mu+\frac g4)$. For each eigenvector $A\psi=E\psi$ in $Q$,
the spectral theorem gives $\|(1-Q_B)\psi\|\le8\|(B-E)\psi\|/g\le8\delta/g$. Thus $\|(1-Q_B)Q\|\le8\sqrt r\,\delta/g<1$ and $\operatorname{rank}Q_B\ge r$.
If $B$ had $r+1$ eigenvalues in $(\mu-\frac78g,\mu+\frac78g)$, exchanging $A,B$ and projecting those eigenvectors onto the spectrum of $A$ in $(\mu-g,\mu+g)$ would similarly give rank at least $r+1$.
\end{proof}

\begin{theorem}[Resonant doublet]\label{thm:res-doublet}\classP
In the setting, with \eqref{eq:res-R} in place of \eqref{eq:oc-nonres} and $c_1<c_2$ ($c_2$ of Lemma~\ref{lem:oc-nonres}), there are $c>0$ and
$L_0$ such that for $L\ge L_0$ and every $K$-cut region $A$ the following hold.
\begin{enumerate}
\item[(i)] \emph{The doublet.} $Y$ has exactly two eigenvalues $E_-<E_+$ in $(\mu-\frac78g,\mu+\frac78g)$, both in $(\mu-\frac g4,\mu+\frac g4)$. For
real normalized eigenvectors $\psi_\pm$, with $\alpha=\langle\varphi_p,\psi_-\rangle$, $\beta=\langle\varphi_q,\psi_-\rangle$ and a suitable sign of $\psi_+$,
\begin{equation}
 \|\psi_--\alpha\varphi_p-\beta\varphi_q\|+\|\psi_++\beta\varphi_p-\alpha\varphi_q\|\le\e^{-cL},\qquad 1-\e^{-cL}\le\alpha^2+\beta^2\le1 .
\end{equation}
\item[(ii)] \emph{The Fermi projection.} With $n_\pm=\Id(E_\pm\le\mu)$,
\begin{equation}\label{eq:res-P}
 \Bigl\|P-\bigoplus_{j=1}^JP^\circ_j-n_-\psi_-\psi_-^{\mathsf T}-n_+\psi_+\psi_+^{\mathsf T}\Bigr\|\le\e^{-cL}.
\end{equation}
\item[(iii)] \emph{A doublet on one side.} If $E_+\le\mu$ (resp.\ $\mu<E_-$), the conclusions of Theorem~\ref{thm:oc-decouple} hold with $P_p,P_q$
replaced by $P^\bullet_p,P^\bullet_q$ (resp.\ $P^\circ_p,P^\circ_q$) in the definition of the $C^{(j)}$: each orbit is decoupled, and no eigenvalue is added.
\item[(iv)] \emph{A straddling doublet.} If $E_-\le\mu<E_+$, put $\psi^\circ=\alpha\varphi_p+\beta\varphi_q$ and
\begin{equation}
 C^{pq}_A=\Id_{A_p\cup A_q}\bigl(P^\circ_p+P^\circ_q+\psi^\circ\psi^{\circ\mathsf T}\bigr)\Id_{A_p\cup A_q}\big|_{\ell^2(A_p\cup A_q)} .
\end{equation}
After padding with eigenvalues $0$ and $1$, the ordered eigenvalues of $C_A$ and of $\bigoplus_{j\notin\{p,q\}}C^{(j)}_{A_j}\oplus C^{pq}_A$ differ by at
most $2\e^{-cL}$, and Theorem~\ref{thm:oc-decouple}(ii) holds with $\sum_j\Tr h(C^{(j)}_{A_j})$ replaced by
$\sum_{j\notin\{p,q\}}\Tr h(C^{(j)}_{A_j})+\Tr h(C^{pq}_A)$.
\item[(v)] \emph{The extra level.} If in (iv) neither $O_p$ nor $O_q$ carries a cut of $A$, so that $A_p\in\{\emptyset,\Lambda_p\}$ and
$A_q\in\{\emptyset,\Lambda_q\}$, put
\begin{equation}
 \lambda_*=\alpha^2\,\Id(A_p=\Lambda_p)+\beta^2\,\Id(A_q=\Lambda_q),\qquad\text{so}\qquad\bigl|\lambda_*-\|\Id_A\psi_-\|^2\bigr|\le\e^{-cL}.
\end{equation}
After padding, the ordered eigenvalues of $C_A$ and of $\bigoplus_{j\notin\{p,q\}}C^{(j)}_{A_j}\oplus(\lambda_*)$ differ by at most $2\e^{-cL}$. Hence, for
every continuous $h$ on $[0,1]$ with $h(0)=h(1)=0$,
\begin{equation}\label{eq:res-trace}
 \Bigl|\Tr h(C_A)-\sum_{j\notin\{p,q\}}\Tr h(C^{(j)}_{A_j})-h(\lambda_*)\Bigr|\le2N\omega_h(2\e^{-cL}):
\end{equation}
in particular, up to $\e^{-c'L}$ ($c'=c\min(n,1)/2$ for the R\'enyi entropies, uniformly in $|\theta|\le\pi-\eta$), $\Tr C_A(1-C_A)$ gains
$\lambda_*(1-\lambda_*)$, the R\'enyi entropy of order $n\in(0,\infty]$ gains $H_n(\lambda_*)$, and $\log\chi_A(\theta)-\mathrm i\theta\Tr C_A$ ($|\theta|\le\pi-\eta$)
gains $g_\theta(\lambda_*)=\log(1-\lambda_*+\lambda_*\e^{\mathrm i\theta})-\mathrm i\theta\lambda_*$. If $A$ contains $O_p$ and not $O_q$, then
$\lambda_*=\alpha^2$, and when $\alpha^2\beta^2\ge\e^{-cL}$ there is an entanglement level at the logit $\log(\beta^2/\alpha^2)$ up to $\e^{-cL}/(\alpha^2\beta^2)$.
\item[(vi)] \emph{A resonant orbit carrying cuts.} If in (iv) $O_q$ carries no cut and $A_q=\emptyset$, then with $w=\Id_{A_p}\varphi_p$
\begin{equation}
 C^{pq}_A=C^{\circ(p)}_{A_p}+\alpha^2ww^{\mathsf T}=(1-\alpha^2)\,C^{\circ(p)}_{A_p}+\alpha^2\,C^{\bullet(p)}_{A_p},
\end{equation}
the correlation matrix of the mixture of the two fillings of $O_p$ with weights $1-\alpha^2=\beta^2+O(\e^{-cL})$ and $\alpha^2$. This mixture is Gaussian because the two fillings differ only in the occupation of $\varphi_p$. Since
$C^{\bullet(p)}_{A_p}-C^{\circ(p)}_{A_p}=ww^{\mathsf T}$, the ordered eigenvalues interlace,
$\lambda_k(C^{\circ(p)}_{A_p})\le\lambda_k(C^{pq}_A)\le\lambda_k(C^{\bullet(p)}_{A_p})\le\lambda_{k+1}(C^{\circ(p)}_{A_p})$ with eigenvalues in increasing order and the last inequality for $k<|A_p|$. The additional intermediate occupation in (v) is compatible with this interlacing.
The mixture's R\'enyi entropy is $\Tr H_n(C^{pq}_A)$. For concave $h$, including the variance and von Neumann entropy weights, concavity of $X\mapsto\Tr h(X)$ gives $\Tr h(C^{pq}_A)\ge(1-\alpha^2)\Tr h(C^{\circ(p)}_{A_p})+\alpha^2\Tr h(C^{\bullet(p)}_{A_p})$.
The case $A_q=\Lambda_q$ reduces to this one for the complement $A^{\rm c}$, a $K$-cut region with $(A^{\rm c})_j=\Lambda_j\setminus A_j$, since the
eigenvalues of $C_{A^{\rm c}}$ in $(0,1)$ are those of $1-C_A$.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $\mathcal S$ consist of $\mathcal S_0$ and the barrier cuts of $A$, so $|\mathcal S|\le J_0+K$, and Lemma~\ref{lem:res-count} applies to every
$Y_{\mathcal S'}$, $\mathcal S'\subset\mathcal S$. Let $\varepsilon=CN^{1/2}\e^{-(c_2-c_1)L}$, with $C$ adjusted from line to line; we take $c<c_2-c_1$
so that $C\varepsilon\le\e^{-cL}$ for $L\ge L_0$.

\emph{Step 1: projections.} For $B\in\{Y,Y_{\mathcal S_0},Y_{\mathcal S}\}$ put $\Pi_B=\Id_{[\mu-g/4,\mu+g/4]}(B)$ and $P^B_<=\Id(B\le\mu-\frac g2)$.
Lemma~\ref{lem:res-count} gives rank $2$ for $\Pi_B$ and separates the cluster of each chain from the rest of the spectrum of the others by at least $5g/8$.
For $D=Y_{\mathcal S}$ and $B=Y$ or $Y_{\mathcal S_0}$, this gives $\|P^B_<-P^D_<\|\le\varepsilon$ by \eqref{eq:oc-cutoff} at $\mu'=\mu-g/2$.
The same residual argument as in Lemma~\ref{lem:res-count}, now using the gap $5g/8$ and summing over the two cluster eigenvectors of each chain, gives
$\|\Pi_B-\Pi_D\|\le C\e^{-c_2L}/g\le\varepsilon$. Comparing through $D$ and using $P^{Y_{\mathcal S_0}}_<=\bigoplus_jP^\circ_j$ and
$\Pi_{Y_{\mathcal S_0}}=\varphi_p\varphi_p^{\mathsf T}+\varphi_q\varphi_q^{\mathsf T}$ gives
\begin{equation}\label{eq:res-step1}
 \Bigl\|P^Y_<-\bigoplus_jP^\circ_j\Bigr\|\le4\varepsilon,\qquad\bigl\|\Pi_Y-\varphi_p\varphi_p^{\mathsf T}-\varphi_q\varphi_q^{\mathsf T}\bigr\|\le2\varepsilon .
\end{equation}

\emph{(i) and (ii).} By Lemma~\ref{lem:res-count} for $\mathcal S'=\emptyset$, $Y$ has two eigenvalues in the window, distinct because the
eigenvalues of a Jacobi matrix are simple. As $\psi_-=\Pi_Y\psi_-$ and $(\varphi_p\varphi_p^{\mathsf T}+\varphi_q\varphi_q^{\mathsf T})\psi_-=\alpha\varphi_p+\beta\varphi_q$,
\eqref{eq:res-step1} gives $\|\psi_--\alpha\varphi_p-\beta\varphi_q\|\le2\varepsilon$, so $(1-2\varepsilon)^2\le\alpha^2+\beta^2\le1$. The same holds for
$\psi_+$ with $(\alpha_+,\beta_+)=(\langle\varphi_p,\psi_+\rangle,\langle\varphi_q,\psi_+\rangle)$, and $\alpha\alpha_++\beta\beta_+=\langle\psi_-,\psi_+\rangle+O(\varepsilon)=O(\varepsilon)$.
Two nearly orthonormal vectors in $\mathbb R^2$ satisfy $(\alpha_+,\beta_+)=\pm(-\beta,\alpha)+O(\varepsilon)$, which gives (i). Since $Y$ has no
eigenvalue in $(\mu-\frac78g,\mu+\frac78g)$ other than $E_\pm$, exactly $P=P^Y_<+n_-\psi_-\psi_-^{\mathsf T}+n_+\psi_+\psi_+^{\mathsf T}$, and
\eqref{eq:res-step1} gives (ii).

\emph{(iii).} Let $n=n_-=n_+$ and $\mu_n=\mu-\frac g2+ng$. Then $P=\Id(Y\le\mu_n)=P^Y_<+n\Pi_Y$ exactly, and $\Id(Y_{\mathcal S}\le\mu_n)=P^{Y_{\mathcal S}}_<+n\Pi_{Y_{\mathcal S}}$
is block diagonal, with $\|P-\Id(Y_{\mathcal S}\le\mu_n)\|\le3\varepsilon$ by Step 1. Also $\bigoplus_j\Id(Y^{(j)}\le\mu_n)$, which is $\bigoplus_jP^\circ_j$
for $n=0$ and $\bigoplus_jP^\bullet_j$ for $n=1$, equals $\Id(Y_{\mathcal S_0}\le\mu_n)$, within $3\varepsilon$ of $\Id(Y_{\mathcal S}\le\mu_n)$. These are
the conclusions of Step~1 of the proof of Theorem~\ref{thm:oc-decouple} at the Fermi level $\mu_n$. Steps~2 and~3 there use nothing else (on a barrier
piece $F$, $\sigma(Y_F-\mu)\ge c(\kappa')>g$, so $\Id(Y_F\le\mu_n)$ is $0$ or $1$), and give (iii).

\emph{(iv).} Now $P=P^Y_<+\psi_-\psi_-^{\mathsf T}$, so by Step 1 and (i), $\|P-P^{Y_{\mathcal S}}_<-\psi^\circ\psi^{\circ\mathsf T}\|\le7\varepsilon$, and
$\|\bigoplus_jP^\circ_j-P^{Y_{\mathcal S}}_<\|\le2\varepsilon$. As in Step~2 of the proof of Theorem~\ref{thm:oc-decouple}, $Y_{\mathcal S}$ is block diagonal with
orbit pieces $R_j\subset\Lambda_j$ and barrier pieces; $\Id_AP^{Y_{\mathcal S}}_<\Id_A=M\oplus\Pi$ with $M=\bigoplus_j\Id_{A\cap R_j}\Id(Y_{R_j}\le\mu-\frac g2)\Id_{A\cap R_j}$
and $\Pi$ diagonal with entries in $\{0,1\}$ on the sites of $A$ in barrier pieces; and $\bigoplus_j\Id_{A_j}P^{Y_{\mathcal S}}_<\Id_{A_j}=M\oplus\Pi'$, $\Pi'$ of
the same kind, because $A_j\cap R_j=A\cap R_j$. The barrier pieces lie at distance $\ge\kappa'L$ from the orbits, where $\varphi_p$ and $\varphi_q$ are
$O(\e^{-c_2L})$ by Lemma~\ref{lem:margin}(b) (applied to $Y^{(p)}$, $Y^{(q)}$ at $E_p,E_q$ as in Lemma~\ref{lem:oc-nonres}); so
$\|\psi^\circ-\Id_R\psi^\circ\|\le\varepsilon$, $R=\bigcup_jR_j$. Hence, with $w=\Id_{A\cap R}\psi^\circ$, $C_A$ is within $C\varepsilon$ of
$(M+ww^{\mathsf T})\oplus\Pi$, and $\bigoplus_{j\notin\{p,q\}}C^{(j)}_{A_j}\oplus C^{pq}_A=\bigoplus_jC^{\circ(j)}_{A_j}+\tilde w\tilde w^{\mathsf T}$, $\tilde w=\Id_{A_p\cup A_q}\psi^\circ$,
is within $C\varepsilon$ of $(M+ww^{\mathsf T})\oplus\Pi'$. Padding the first by the entries of $\Pi'$ and the second by those of $\Pi$, Weyl's inequality gives
the eigenvalue statement, and the trace statement follows as in Step~3 of the proof of Theorem~\ref{thm:oc-decouple}.

\emph{(v).} If $O_p$ carries no cut, $A_p\in\{\emptyset,\Lambda_p\}$ by the construction of $A_p$. Since $E_p>\mu-\frac g2$, $\varphi_p$ is orthogonal to
$\operatorname{Ran}P^\circ_p$, and likewise for $q$; so for $A_p=\Lambda_p$, $A_q=\emptyset$ the matrix $C^{pq}_A=P^\circ_p+\alpha^2\varphi_p\varphi_p^{\mathsf T}$
on $\ell^2(\Lambda_p)$ has the eigenvalue $\alpha^2$ on $\varphi_p$ and otherwise only $0$ and $1$. The case $A_p=\emptyset$, $A_q=\Lambda_q$ is the same; for
$A_p=A_q=\emptyset$ there is nothing; for $A_p=\Lambda_p$, $A_q=\Lambda_q$ the extra eigenvalue of $C^{pq}_A$ is exactly $\lambda_*=\alpha^2+\beta^2$. With (iv) this gives the
eigenvalue statement, and \eqref{eq:res-trace} follows by pairing the ordered eigenvalues, at most $2N$ pairs (the padding costs nothing as $h(0)=h(1)=0$).
Also $\Id_A\psi_-=\alpha\Id_A\varphi_p+\beta\Id_A\varphi_q+O(\varepsilon)$, and $\Id_A\varphi_p=\Id_{A_p}\varphi_p+O(\varepsilon)$ because $A$ and $A_p$ differ
on $\Lambda_p$ only at forbidden sites at distance $\ge\kappa L$ from $O_p$; so $\|\Id_A\psi_-\|^2=\lambda_*+O(\varepsilon)$. The logit
$\log((1-\lambda)/\lambda)$ has derivative $-1/(\lambda(1-\lambda))$, and $1-\alpha^2=\beta^2+O(\varepsilon)$. Taking $c$ smaller than the exponent
of $\varepsilon$, the hypothesis $\alpha^2\beta^2\ge\e^{-cL}$ gives $\min(\alpha^2,\beta^2)\ge\e^{-cL}\gg\varepsilon$, so $\xi(1-\xi)\ge\frac14\alpha^2\beta^2$ on the
segment between $\lambda$ and $\alpha^2$, and the mean value theorem gives the stated logit error.

\emph{(vi).} $P^\circ_q$ and $\varphi_q$ vanish on $\Lambda_p\supset A_p$, so $C^{pq}_A=\Id_{A_p}(P^\circ_p+\alpha^2\varphi_p\varphi_p^{\mathsf T})\Id_{A_p}$, and
$C^{\bullet(p)}_{A_p}=C^{\circ(p)}_{A_p}+ww^{\mathsf T}$. The mixture on $\Lambda_p$ has the modes of $P^\circ_p$ filled, mode $\varphi_p$ occupied with probability $\alpha^2$, and all remaining modes empty. This is a product of independent mode states, hence Gaussian, and it stays Gaussian when restricted to $A_p$. Monotonicity in the coefficient of $ww^{\mathsf T}$ gives the first two inequalities, and rank-one interlacing gives the last. For the complement, $C_{A^{\rm c}}$ and $C_A$ are the diagonal blocks of the projection $P$, so the eigenvalues of
$C_{A^{\rm c}}$ in $(0,1)$ are those of $1-C_A$, with multiplicities.
\end{proof}

The parameters of the doublet are fixed by the two halves of the chain at a barrier between $O_p$ and $O_q$. For $p\le k<q$ let $m=m_k$ and let
$Y_{\rm L}$, $Y_{\rm R}$ be the restrictions of $Y$ to $\{1,\dots,m\}$ and $\{m+1,\dots,N\}$; for $J=2$ these are the orbit chains $Y^{(1)}$, $Y^{(2)}$.

\begin{proposition}[Two-level formula]\label{prop:res-twolevel}\classP
In the setting of Theorem~\ref{thm:res-doublet}, for $L\ge L_0$:
\begin{enumerate}
\item[(a)] $Y_{\rm L}$ has exactly one eigenvalue $E_{\rm L}$ in $(\mu-\frac78g,\mu+\frac78g)$, and $Y_{\rm R}$ exactly one, $E_{\rm R}$; both lie in
$(\mu-\frac g4,\mu+\frac g4)$. Let $\varphi_{\rm L}$, $\varphi_{\rm R}$ be their real normalized eigenvectors, $u=\varphi_{\rm L}(m)$, $v=\varphi_{\rm R}(m+1)$;
then $0<|u|,|v|\le C\e^{-c_2L}$. For $|E-\mu|\le\frac g4$ let $r_{\rm L}(E)=\sum\varphi(m)^2/(E'-E)$, the sum over the other eigenpairs $(E',\varphi)$ of
$Y_{\rm L}$, let $r_{\rm R}(E)$ be the same sum for $Y_{\rm R}$ at the site $m+1$, $\zeta=(1-a_m^2r_{\rm L}r_{\rm R})^{-1}$, and
\begin{equation}\label{eq:res-h}
 h(E)=\begin{pmatrix}E_{\rm L}-\zeta a_m^2u^2r_{\rm R}&\zeta a_muv\\ \zeta a_muv&E_{\rm R}-\zeta a_m^2v^2r_{\rm L}\end{pmatrix}.
\end{equation}
With $\sigma=\sigma_m$ and $\rho=\bar C/(\bar C+\frac12c(\delta_0))<1$, $\sigma a_mr_{\rm L}$ and $\sigma a_mr_{\rm R}$ lie in
$[-\e^{-cL},\rho+\e^{-cL}]$, so $\zeta$ is well defined, $1-\e^{-cL}\le\zeta\le(1-\rho^2)^{-1}+\e^{-cL}$, and $\|h'(E)\|\le C(u^2+v^2)$.
\item[(b)] For $|E-\mu|\le\frac g4$, $E$ is an eigenvalue of $Y$ if and only if it is an eigenvalue of $h(E)$. If $Y\psi=E\psi$, $\|\psi\|=1$, then
$(\langle\varphi_{\rm L},\psi\rangle,\langle\varphi_{\rm R},\psi\rangle)$ is an eigenvector of $h(E)$ for the eigenvalue $E$, and
$\langle\varphi_{\rm L},\psi\rangle^2+\langle\varphi_{\rm R},\psi\rangle^2\ge1-C\e^{-2c_2L}$.
\item[(c)] $E_-$ is the lower eigenvalue of $h(E_-)$ and $E_+$ the upper eigenvalue of $h(E_+)$. With $\Delta=h_{11}-h_{22}$ and $t=h_{12}$ at $E_-$,
\begin{equation}\label{eq:res-twolevel}
 \frac{\langle\varphi_{\rm L},\psi_-\rangle^2}{\langle\varphi_{\rm L},\psi_-\rangle^2+\langle\varphi_{\rm R},\psi_-\rangle^2}
 =\frac12\Bigl(1-\frac{\Delta}{\sqrt{\Delta^2+4t^2}}\Bigr)
\end{equation}
exactly, and $\alpha^2=\frac12(1-\Delta/\sqrt{\Delta^2+4t^2})+O(\e^{-cL})$, $\beta^2=\frac12(1+\Delta/\sqrt{\Delta^2+4t^2})+O(\e^{-cL})$. In
Theorem~\ref{thm:res-doublet}(v) with $A_p=\Lambda_p$, $A_q=\emptyset$ and $\alpha^2\beta^2\ge\e^{-cL}$, the extra level therefore sits at the logit
$e_*=2\operatorname{arsinh}\bigl(\Delta/(2|t|)\bigr)$, up to $\e^{-cL}/(\alpha^2\beta^2)$.
\item[(d)] $t=\zeta a_muv\ne0$ and $|\Delta-(E_{\rm L}-E_{\rm R})|\le C(u^2+v^2)$; $E_+-E_-=\sqrt{\Delta^2+4t^2}\,(1+O(u^2+v^2))$.
\item[(e)] If $Y$ is mirror symmetric, $a_n=a_{N-n}$ and $b_n=b_{N+1-n}$, the reflection $R:n\mapsto N+1-n$ maps $\mathcal S_0$ onto itself and $O_p$
onto $O_q$, then $\alpha^2,\beta^2=\frac12+O(\e^{-cL})$ and $\lambda_*=\frac12+O(\e^{-cL})$ in Theorem~\ref{thm:res-doublet}(v) when $A$ contains one
of the two orbits and not the other. If moreover $N=2m$ and $(m,m+1)$ is a link of $\mathcal S_0$ between $O_p$ and $O_q$, then $\Delta=0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) $Y_{\rm L}$ with the links of $\mathcal S_0$ in $\{1,\dots,m\}$ removed is $\bigoplus_{j\le k}Y^{(j)}$, which by \eqref{eq:res-R} has the single
eigenvalue $E_p$ in $(\mu-g,\mu+g)$. Since $Y_{\rm L}\oplus Y_{\rm R}=Y_{\{(m,m+1)\}}$ and $\bigoplus_jY^{(j)}=Y_{\mathcal S_0}$, Lemma~\ref{lem:oc-nonres}
applies to their eigenvectors, and the proof of Lemma~\ref{lem:res-count} with rank $1$ gives the count for $Y_{\rm L}$; likewise for
$Y_{\rm R}$. An eigenvector $\varphi$ of a Jacobi matrix with positive links that vanishes at an end vanishes identically: the eigenvalue equation at the end site
reads $a\varphi(\text{neighbour})+(b-E)\varphi(\text{end})=0$ with $a>0$, so $\varphi$ vanishes at the neighbour, and the equation at each next site
gives the next vanishing coordinate in the same way. Hence $u,v\ne0$, and
$|u|,|v|\le C\e^{-c_2L}$ by Lemma~\ref{lem:oc-nonres}.

The other eigenvalues of $Y_{\rm L}$ lie outside $(\mu-\frac78g,\mu+\frac78g)$; those within $\frac{c'}2$ of $\mu$ have eigenvectors $O(\e^{-c_2L})$ at $m$. Let
$R_{\rm L}(E)=\sum(E'-E)^{-1}\varphi\varphi^{\mathsf T}$ over the other eigenpairs, so $r_{\rm L}=\langle e_m,R_{\rm L}e_m\rangle$. Splitting the sum at
$|E'-\mu|=\frac{c'}2$ gives $\|R_{\rm L}e_m\|^2\le C+CN\e^{-2c_2L}/g^2\le C$, whence $|\langle e_m,R_{\rm L}e_n\rangle|\le\|R_{\rm L}e_m\|\le C$ for every $n$ by Cauchy--Schwarz. Let
$B=\{m-\ell+1,\dots,m\}$, $\ell=\lfloor\delta_0L\rfloor-1$. Its sites (and those of its right counterpart $\{m+1,\dots,m+\ell\}$) are at distance $\ge\delta_0L$ from the orbits ($m$ is within one site of the
midpoint of a forbidden interval of length $\ge c_0\ge4\delta_0$), so \eqref{eq:oc-margin} gives $\sigma(b_n-E)\ge a_n+a_{n-1}+\frac12c(\delta_0)$ on
$B$ for $|E-\mu|\le\frac g4$. Let $\gamma_n$ be the last diagonal entry of $(Y_{\{m-\ell+1,\dots,n\}}-E)^{-1}$. Then $\gamma_{m-\ell+1}=(b_{m-\ell+1}-E)^{-1}$ and
$\gamma_n=(b_n-E-a_{n-1}^2\gamma_{n-1})^{-1}$, and by induction $0<\sigma a_n\gamma_n\le\rho$: if $0<\sigma a_{n-1}\gamma_{n-1}\le1$, then
$\sigma(b_n-E-a_{n-1}^2\gamma_{n-1})\ge a_n+\frac12c(\delta_0)$. Let $f=(Y_B-E)^{-1}e_m$, extended by $0$. Then $f_m=\gamma_m$, and
$f_{n}=-a_n\gamma_nf_{n+1}$ for $n<m$ in $B$ (the equations at the sites up to $n$), so $|f_{m-\ell+1}|\le\rho^{\ell-1}|f_m|$, and $\|f\|\le C$. Also
$(Y_{\rm L}-E)f=e_m+a_{m-\ell}f_{m-\ell+1}e_{m-\ell}$; applying $R_{\rm L}(E)$, which inverts $Y_{\rm L}-E$ on $\varphi_{\rm L}^\perp$,
\begin{equation}
 f-\langle\varphi_{\rm L},f\rangle\varphi_{\rm L}=R_{\rm L}e_m+a_{m-\ell}f_{m-\ell+1}R_{\rm L}e_{m-\ell},
\end{equation}
so $r_{\rm L}=\gamma_m-u\langle\varphi_{\rm L},f\rangle+O(\rho^\ell)=\gamma_m+O(\e^{-cL})$ and $\sigma a_mr_{\rm L}\in[-\e^{-cL},\rho+\e^{-cL}]$. The same holds
for $r_{\rm R}$, with the same sign $\sigma$, which gives the bounds on $\zeta$. Finally $r_{\rm L}'=\|R_{\rm L}e_m\|^2\le C$, likewise for $r_{\rm R}$, so
$\dd\zeta/\dd E$ is bounded and the entries of $h'$ are $O(u^2)$, $O(|uv|)$, $O(v^2)$.

(b) Expanding along the link $(m,m+1)$, $\det(Y-E)=\det(Y_{\rm L}-E)\det(Y_{\rm R}-E)-a_m^2\det(Y_{\rm L}^\flat-E)\det(Y_{\rm R}^\flat-E)$, where
$Y_{\rm L}^\flat$, $Y_{\rm R}^\flat$ omit the sites $m$, $m+1$, and $\det(Y_{\rm L}^\flat-E)/\det(Y_{\rm L}-E)=u^2/(E_{\rm L}-E)+r_{\rm L}$ by Cramer's rule.
Write $x=E_{\rm L}-E$, $y=E_{\rm R}-E$ and $\det(Y_{\rm L}-E)=xD_{\rm L}(E)$, $\det(Y_{\rm R}-E)=yD_{\rm R}(E)$, with $D_{\rm L}D_{\rm R}\ne0$ for
$|E-\mu|\le\frac g4$ by (a). Then, as rational functions of $E$ continuous on this interval,
\begin{equation}
 \det(Y-E)=D_{\rm L}D_{\rm R}\bigl[xy-a_m^2(u^2+xr_{\rm L})(v^2+yr_{\rm R})\bigr]=D_{\rm L}D_{\rm R}\,\zeta^{-1}\det\bigl(h(E)-E\bigr),
\end{equation}
the second equality by expanding both sides. This gives the first statement. For an eigenvector $\psi=\psi_{\rm L}\oplus\psi_{\rm R}$ put
$\alpha_{\rm L}=\langle\varphi_{\rm L},\psi\rangle$, $\beta_{\rm R}=\langle\varphi_{\rm R},\psi\rangle$. Then $(Y_{\rm L}-E)\psi_{\rm L}=-a_m\psi_{m+1}e_m$ and
$(Y_{\rm R}-E)\psi_{\rm R}=-a_m\psi_me_{m+1}$, so
\begin{equation}
 x\alpha_{\rm L}=-a_mu\psi_{m+1},\quad \psi_{\rm L}-\alpha_{\rm L}\varphi_{\rm L}=-a_m\psi_{m+1}R_{\rm L}e_m,\quad
 y\beta_{\rm R}=-a_mv\psi_m,\quad \psi_{\rm R}-\beta_{\rm R}\varphi_{\rm R}=-a_m\psi_mR_{\rm R}e_{m+1}.
\end{equation}
Taking the $m$-th and $(m+1)$-th entries, $\psi_m+a_mr_{\rm L}\psi_{m+1}=u\alpha_{\rm L}$ and $\psi_{m+1}+a_mr_{\rm R}\psi_m=v\beta_{\rm R}$, so
$\psi_m=\zeta(u\alpha_{\rm L}-a_mr_{\rm L}v\beta_{\rm R})$ and $\psi_{m+1}=\zeta(v\beta_{\rm R}-a_mr_{\rm R}u\alpha_{\rm L})$. Substituting in the two
equations for $x\alpha_{\rm L}$ and $y\beta_{\rm R}$ gives $h(E)(\alpha_{\rm L},\beta_{\rm R})^{\mathsf T}=E(\alpha_{\rm L},\beta_{\rm R})^{\mathsf T}$.
Finally $1-\alpha_{\rm L}^2-\beta_{\rm R}^2=a_m^2(\psi_{m+1}^2\|R_{\rm L}e_m\|^2+\psi_m^2\|R_{\rm R}e_{m+1}\|^2)\le C\e^{-2c_2L}$ by (a) and
Lemma~\ref{lem:oc-nonres} for $\psi$.

(c) Let $\lambda_-(E)<\lambda_+(E)$ be the eigenvalues of $h(E)$, distinct as $t\ne0$, and Lipschitz with constant $\|h'\|\le\frac12$. By (b) and
Theorem~\ref{thm:res-doublet}(i), each of $E_\pm$ is a fixed point of $\lambda_-$ or of $\lambda_+$. Both cannot be fixed points of the same
$\lambda_\pm$, since $|\lambda_\pm(E_+)-\lambda_\pm(E_-)|\le\frac12(E_+-E_-)$. If $E_-=\lambda_+(E_-)$ and $E_+=\lambda_-(E_+)$, then
$E_+-E_-=\lambda_-(E_+)-\lambda_-(E_-)-(\lambda_+-\lambda_-)(E_-)<\frac12(E_+-E_-)$, which is impossible. So $E_-=\lambda_-(E_-)$, and
\eqref{eq:res-twolevel} is the first-component weight of the lower eigenvector of a real symmetric $2\times2$ matrix. Since
$\|\varphi_{\rm L}\varphi_{\rm L}^{\mathsf T}-\varphi_p\varphi_p^{\mathsf T}\|\le C\varepsilon$ (Step~1 of the proof of Theorem~\ref{thm:res-doublet}, applied to
$Y_{\rm L}$ and $\bigoplus_{j\le k}Y^{(j)}$), $\alpha^2=\langle\varphi_{\rm L},\psi_-\rangle^2+O(\varepsilon)$, and with (b) this gives $\alpha^2$; likewise
$\beta^2$. With $\Delta=2|t|\sinh s$ the right side of \eqref{eq:res-twolevel} is $(1+\e^{2s})^{-1}$, whose logit is $2s$; the logit has
derivative $-1/(\lambda(1-\lambda))$, which, with $\alpha^2\beta^2\ge\e^{-cL}$ as in the proof of Theorem~\ref{thm:res-doublet}(v), gives $e_*$.

(d) $\Delta-(E_{\rm L}-E_{\rm R})=-\zeta a_m^2(u^2r_{\rm R}-v^2r_{\rm L})$ and (a). By (c),
$E_+-E_-=(\lambda_+-\lambda_-)(E_-)+\lambda_+(E_+)-\lambda_+(E_-)$, and the last difference is at most $\|h'\|(E_+-E_-)$.

(e) $R$ commutes with $Y$, and $E_-$ is a simple eigenvalue ($E_+-E_->0$ by (d), the other eigenvalues being at distance $\ge\frac58g$ by
Lemma~\ref{lem:res-count}), so $R\psi_-=\pm\psi_-$. $R$ conjugates $Y^{(p)}$ to $Y^{(q)}$, so by the uniqueness in \eqref{eq:res-R}
$R\varphi_p=\pm\varphi_q$. Hence $\langle\varphi_p,\psi_-\rangle^2=\langle\varphi_q,\psi_-\rangle^2$, and with Theorem~\ref{thm:res-doublet}(i)
($\varphi_p\perp\varphi_q$, $\alpha^2+\beta^2=1+O(\e^{-cL})$) this gives $\alpha^2,\beta^2=\frac12+O(\e^{-cL})$; (v) gives $\lambda_*$. Under the
additional hypothesis, $R$ maps $Y_{\rm L}$ onto $Y_{\rm R}$, so $E_{\rm L}=E_{\rm R}$, $v=\pm u$ and $r_{\rm L}=r_{\rm R}$, hence $h_{11}=h_{22}$.
\end{proof}

\begin{remark}[Reading the formula]\label{rem:res-reading}
The weights depend on the detuning only through $\Delta/t$: as the levels of the two halves cross, the extra eigenvalue $\lambda_*$ of a region
containing $O_p$ and not $O_q$ runs from $\e^{-cL}$-close to $1$ to $\e^{-cL}$-close to $0$, and its logit $e_*=2\operatorname{arsinh}\bigl(\Delta/(2|t|)\bigr)$
crosses every fixed window as $\Delta$ crosses an interval of width $\asymp|t|=\zeta a_m|uv|$, exponentially small. The renormalizations in
\eqref{eq:res-h} matter at this scale: $\zeta\ne1$, and the self-energies $\zeta a_m^2u^2r_{\rm R}$, $\zeta a_m^2v^2r_{\rm L}$ are of order
$u^2$ and $v^2$, comparable with $t\propto uv$ when $|u|\asymp|v|$ and much larger than $t$ when $|u|\ll|v|$ or $|v|\ll|u|$. For an asymmetric pair the
resonance therefore sits at a detuning $E_{\rm L}-E_{\rm R}$ displaced from zero by many widths $|t|$, and the bare level crossing need not give
$\lambda_*\approx\frac12$. The entries of $h$ are evaluated at $E_-$; replacing $E_-$ by $E_{\rm L}$ changes them by $O((u^2+v^2)g)$, which is small
against $t$ only when $|u|\asymp|v|$. The doublet need not be adjacent: for $q>p+1$ the formula holds for every $k$ with $p\le k<q$, and $t$ then includes the
virtual passage through the orbits in between. The same projection reduction holds, with the following proof, for any fixed isolated cluster of rank $r$ as in Lemma~\ref{lem:res-count}: Step~1 of the proof of Theorem~\ref{thm:res-doublet} uses only the cluster separation and the decay estimates on its basis vectors (the factor $\sqrt r$ is bounded). It gives \eqref{eq:res-step1} with the rank-$r$ cluster projection of $Y_{\mathcal S_0}$ in place of the sum of the two rank-one projections. The exact identity $P=P^Y_<+\Pi_{\rm occ}$ then gives $P=\bigoplus_jP^\circ_j+VV^{\mathsf T}+O(\e^{-cL})$, where $V$ is the orthonormal frame obtained by projecting an occupied cluster frame to the decoupled cluster and taking its polar factor. Indeed the projection changes the frame by $O(\e^{-cL})$ and its Gram matrix by the same order. With $W=\Id_A$, $C_0=W(\bigoplus_jP^\circ_j)W$ on $\operatorname{Ran}W$, the FCS of the model $C_0+WVV^{\mathsf T}W$ is that of $C_0$ multiplied, for $z=\e^{\mathrm i\theta}\ne-1$, by $\det[I+(z-1)V^{\mathsf T}W(I+(z-1)C_0)^{-1}WV]$ by the determinant lemma. This reduction does not determine the occupied subspace from an approximation to the internal cluster Hamiltonian if its internal gaps are smaller than the approximation error. In
Theorem~\ref{thm:res-doublet}(iv)--(v) the orbit chains $Y^{(j)}$, $j\notin\{p,q\}$, enter with their own Fermi projection at $\mu$, so the commutant of
a cut on such an orbit is that of $(Y^{(j)},\mu)$, as after Corollary~\ref{cor:oc-master}; a cut on a resonant orbit sees the mixture of (vi). On a
smooth double well and on a chain with a resonant pair and a third orbit carrying a cut, finite-chain diagonalization reproduces the exact identity of
(b) to rounding, $\lambda_*$ against \eqref{eq:res-twolevel} across a sweep of the detuning through resonance, the decoupled remainder and the trace
shifts of (v), the mixture of (vi), and the absence of an extra level in (iii); dropping $\zeta$ and the self-energies misses $\lambda_*$ visibly.
\end{remark}

\subsection{Several cuts on one orbit}\label{sec:mk}
Each cut of a union of segments contributes the single-cut constants at
its own scale $LF_i$. To compute that scale, double the orbit by
reflection and use chord distances between the cuts and their images in
the travel-time coordinate. The signed prefix formula of
Lemma~\ref{lem:mkdecomp} reduces the variance to single-cut variances and
an explicit covariance for each pair. For a general trace weight, the
same covariance fixes the correction to additivity
(Theorem~\ref{thm:cgh}). This gives Theorem~\ref{thm:mkmaster}.

\subsubsection{Setting and the conformal scales}
\begin{definition}[$K$-cut configuration]\label{def:mkconfig}
Fix $K\ge1$ and $\kappa\in(0,\frac14]$. Let $(Y_L,\mu_L)$ be in the global class (Definition~\ref{def:globalclass}, with this $\kappa$ as its constant in (C); each end of the orbit a
Dirichlet end or a turning end). Cut links $(n_i,n_i+1)$, $n_1<\dots<n_K$, each satisfy condition
(C) of Definition~\ref{def:globalclass} (with $n_0=n_i$), and $n_{i+1}-n_i\ge\kappa L$. The subsystem $A\subset\{1,\dots,N\}$ is a union of
segments whose boundary links are exactly the cut links; $s_i=+1$ if $n_i\in A$ and $s_i=-1$ otherwise, so $s_{i+1}=-s_i$. With $P$ the Fermi
projection, $C_A=\Id_AP\Id_A|_{\ell^2(A)}$, $N_{\rm eff}=\Tr C_A$, $\chi_A(\theta)=\det[1+(\e^{\mathrm i\theta}-1)C_A]$, $Z_{n,A}(\theta)=\det[(1-C_A)^n+\e^{\mathrm i\theta}C_A^n]$ and
$S^{(n)}_A=\Tr H_n(C_A)$. The travel-time data are those of Definition~\ref{def:tt}; for cut $i$ put
\[
 \varphi_i=\theta_{n_i},\qquad \tau_i=\tfrac12(\tau_{n_i}+\tau_{n_i+1}),\qquad \delta_i=\tau_{n_i+1}-\tau_{n_i},
\]
the $\varphi$, $\tau_c$, $\delta_c$ of Definition~\ref{def:tt} with $n_0=n_i$ (off the layers $\mathcal T\delta_i=\varpi_{n_i+1}$, the weight of the cut link).
\end{definition}

\begin{definition}[Orbit circle, charges and conformal scales]\label{def:mkscale}
The \emph{orbit circle} is $\Gamma=\mathbb R/2\mathbb Z$ (the orbit and its mirror image: the classical trajectory at the Fermi energy goes out
and back), with chord length $D(u,u')=\frac{2\mathcal T}\pi|\sin\frac{\pi(u-u')}2|$. Cut $i$ carries the charge $s_i$ at $u=\tau_i$ and its image the
charge $-s_i$ at $u=-\tau_i$. Put
\begin{equation}\label{eq:mkscale}
 \ell_i=\log(LF_i),\qquad LF_i=\frac{2\sin\varphi_i}{\mathcal T\delta_i}\,\ell^{\rm conf}_i,\qquad
 \ell^{\rm conf}_i=\prod_{q\ne i}D(\tau_i,u_q)^{-s_is_q},
\end{equation}
the product over all charges $q$ other than cut $i$ itself (including its own image), and $\ell_\Sigma=\sum_{i=1}^K\ell_i$. Explicitly,
\begin{equation}\label{eq:mkscaleI}
 LF_i=\frac{4\sin\varphi_i\,\sin\pi\tau_i}{\pi\delta_i}\prod_{j\ne i}\Bigl[\frac{\sin\frac{\pi(\tau_i+\tau_j)}2}{|\sin\frac{\pi(\tau_i-\tau_j)}2|}\Bigr]^{s_is_j}.
\end{equation}
\end{definition}
The exponents $-s_is_q$ sum to $s_i^2=1$, so $\ell^{\rm conf}_i$ is a length in sites of travel time, and $LF_i$ is the homogeneous $2\ell\sin k_F$
of a single interval with $\ell$ replaced by this conformal length, converted to lattice units by the Fermi velocity at the cut. The self-image
gives $D(\tau_i,-\tau_i)=\frac{2\mathcal T}\pi\sin\pi\tau_i$, and each other cut $j$ with its image gives the bracket in \eqref{eq:mkscaleI}, the exponential of the primitive \eqref{eq:chordprim} at $\tau_j$ with $\tau_c=\tau_i$ (the chord integral $\int_0^{\tau_j}\pi\sin\pi\tau_i\,\dd\tau/(\cos\pi\tau-\cos\pi\tau_i)$, a principal value if $\tau_j>\tau_i$).

\begin{theorem}[Several cuts on one orbit]\label{thm:mkmaster}\classP
Let $A$ be a $K$-cut configuration and $\ell_i$, $\ell_\Sigma$ as in \eqref{eq:mkscale}. As $L\to\infty$, uniformly over the configurations and
chains of Definition~\ref{def:mkconfig} with given $K$, $\kappa$ and class constants, the following hold, with errors $O(L^{-b})$ for some $b>0$ that depends on
$K$, $\kappa$ and the class constants and, in (ii), on $\eta$ (and $n$), in (iii), on $n$, and in (iv), on the admissibility and slit-analytic constants of $h$ (in (i) $b$ is as stated):
\begin{enumerate}
\item[(i)] \emph{Variance.} $\displaystyle\Tr C_A(1-C_A)=\sum_{i=1}^K\frac{\ell_i+1+\gamma_E}{2\pi^2}+O(L^{-b})$ for every $b<b_*$ of Corollary~\ref{cor:ttvar}, the
rate of a single cut (the error of Proposition~\ref{prop:mkcov} is smaller).
\item[(ii)] \emph{Counting statistics and charged moments.} For every $\eta>0$, uniformly for $|\theta|\le\pi-\eta$, with $G$ the Barnes function and $\mathcal B_n$ of \eqref{eq:Bn},
\[
 \chi_A(\theta)=\e^{\mathrm i\theta N_{\rm eff}}\prod_{i=1}^K\Bigl[(LF_i)^{-\theta^2/4\pi^2}\,G\bigl(1+\tfrac\theta{2\pi}\bigr)G\bigl(1-\tfrac\theta{2\pi}\bigr)\Bigr]\,\bigl(1+O(L^{-b})\bigr),
\]
and for every real $n>0$, uniformly for $|\theta|\le\pi-\eta$,
\[
 \log Z_{n,A}(\theta)=\mathrm i\theta N_{\rm eff}-\Bigl[\frac{n-n^{-1}}{12}+\frac{\theta^2}{4\pi^2n}\Bigr]\ell_\Sigma+K\mathcal B_n(\theta)+O(L^{-b}).
\]
\item[(iii)] \emph{Entropies.} For every real $n>0$, $\displaystyle S^{(n)}_A=\sum_{i=1}^K\Bigl[\frac{1+n^{-1}}{12}\,\ell_i+\mathcal E_n\Bigr]+O(L^{-b})$,
with $\mathcal E_n$ of \eqref{eq:entropyconstant} and \eqref{eq:entropyBarnes}.
\item[(iv)] \emph{Logit density.} For every admissible $h$ (Definition~\ref{def:admissible}) that is slit-analytic (Theorem~\ref{thm:cgh}(ii)), uniformly over $h$ with given admissibility and slit-analytic constants,
$\Tr h(C_A)=\int_{\mathbb R}h(\nu(e))\,\rho_K(e)\,\dd e+O(L^{-b})$ with $\rho_K(e)=\frac1{2\pi^2}\bigl[\ell_\Sigma-K\operatorname{Re}\psi(\frac12+\frac{\mathrm ie}{2\pi})\bigr]$. For every admissible $h$, not necessarily slit-analytic, it holds as well (Ref.~\cite{companion}).
\end{enumerate}
\end{theorem}
The constants depend on the configuration only through $K$ and $\ell_\Sigma=\log\prod_iLF_i$. Uniformity holds because the single-cut theorems
depend on the position of the cut only through (C), and Proposition~\ref{prop:mkcov} and Theorem~\ref{thm:cgh} are uniform in the same sense.

\begin{remark}[Instances]\label{rem:mkinstances}
\emph{Bulk interval} $A=\{n_1+1,\dots,n_2\}$ ($s_1=-1$, $s_2=+1$):
\[
 LF_i=\frac{4\sin\varphi_i\sin\pi\tau_i}{\pi\delta_i}\,
 \frac{\sin\frac{\pi(\tau_2-\tau_1)}2}{\sin\frac{\pi(\tau_1+\tau_2)}2},\qquad i=1,2.
\]
For the homogeneous chain
($\tau_n=n/(N+1)$, $\delta_i=1/(N+1)$, $\varphi_i=k_F$), the formula gives
$LF_i/(2\ell\sin k_F)\to1$ if the interval length $\ell=n_2-n_1$ is $o(N)$
and the interval stays in the bulk. This is a limit of the scale itself.
Theorem~\ref{thm:mkmaster} uses macroscopic cut separation. A bulk interval
has two cut bonds, and Proposition~\ref{prop:rigid} rules out a nontrivial
travel-time profile with a sign change at both.
\emph{Block parity.} At $\theta=\pi$ the signs of the charges are immaterial, since $(-1)^{N_A}=(-1)^{\sum_i\sigma_iN_{A_i}+c_An_F}$ for every $\sigma\in\{\pm1\}^K$ (Lemma~\ref{lem:mkdecomp}), and all $2^K$ choices contribute at the same order. For a bulk interval ($K=2$) the form is
$\langle(-1)^{N_A}\rangle=2[G(\frac12)G(\frac32)]^2(LF_1LF_2)^{-1/4}[\cos\pi\langle N_A\rangle+r\cos\pi(\langle N_{A_1}\rangle+\langle N_{A_2}\rangle)+O(L^{-b})]$, $r=\sin\frac{\pi(\tau_2-\tau_1)}2/\sin\frac{\pi(\tau_1+\tau_2)}2$:
proved in the companion~\cite{companion} for every filling; for $K\ge3$ cuts the analogous sum over $\sigma$ is conjectured there, with numerical evidence (the centred interval of a reflection-symmetric chain is Sec.~\ref{sec:spectrum}).
\end{remark}

\subsubsection{Exact identities}
\begin{lemma}[Prefix decomposition]\label{lem:mkdecomp}\classP
Let $A_i=\{1,\dots,n_i\}$. Then $\Id_A=\sum_{i=1}^Ks_i\Id_{A_i}+c_A$, with $c_A=1$ if $N\in A$ and $c_A=0$ otherwise, and
\begin{equation}\label{eq:mkvarid}
 \Tr C_A(1-C_A)=\sum_{i=1}^K\Tr C_{A_i}(1-C_{A_i})+2\sum_{i<j}s_is_j\,\mathrm{Cov}_{ij},\qquad
 \mathrm{Cov}_{ij}=\sum_{x\le n_i<n_j<y}P(x,y)^2 .
\end{equation}
\end{lemma}
\begin{proof}
Both sides of the first identity agree at $N$ and change by $s_i$ from $n_i+1$ to $n_i$ and nowhere else. Hence $N_A=\sum_is_iN_{A_i}+c_An_F$ in
the Slater determinant, whose total number $n_F$ has zero variance, so $\mathrm{Var}(N_A)=\sum_i\mathrm{Var}(N_{A_i})+2\sum_{i<j}s_is_j\mathrm{Cov}(N_{A_i},N_{A_j})$,
and $\mathrm{Var}(N_X)=\Tr C_X(1-C_X)$. By Wick's theorem ($P$ real symmetric, $P^2=P$), for $X\subset Y$,
$\mathrm{Cov}(N_X,N_Y)=\sum_{x\in X,y\in Y}[\delta_{xy}P(x,x)-P(x,y)^2]=\sum_{x\in X,\,y\notin Y}P(x,y)^2$, since $\sum_yP(x,y)^2=P(x,x)$.
\end{proof}
The pairs in $\mathrm{Cov}_{ij}$ are at distance $>n_j-n_i\ge\kappa L$: the cross terms of the variance see $P$ only in the far field. In the
same way $\mathrm{Cov}(N_X,N_Y)=-\|\Id_XP\Id_Y\|_2^2$ for disjoint $X$, $Y$, so
\begin{equation}\label{eq:mkvarpair}
 \Tr C_{X\cup Y}(1-C_{X\cup Y})=\Tr C_X(1-C_X)+\Tr C_Y(1-C_Y)-2\|\Id_XP\Id_Y\|_2^2 .
\end{equation}

\begin{lemma}[Factorisation and complements]\label{lem:mkschur}\classP
Let $X,Y\subset\{1,\dots,N\}$ be disjoint, $|\theta|<\pi$, $\gamma=\e^{\mathrm i\theta}-1$ and $Z=\Id_XP\Id_Y$. Then $1+\gamma C_X$ is invertible,
$\|(1+\gamma C_X)^{-1}\|\le1/\cos\frac\theta2$, and
\begin{equation}\label{eq:mkschur}
 \chi_{X\cup Y}(\theta)=\chi_X(\theta)\,\chi_Y(\theta)\,\det\nolimits_{\ell^2(X)}\bigl[1-\gamma^2(1+\gamma C_X)^{-1}Z(1+\gamma C_Y)^{-1}Z^*\bigr].
\end{equation}
With $G_X=P\Id_XP$ and $R_X=\gamma G_X(1+\gamma G_X)^{-1}$ on $\operatorname{Ran}P$, the last factor is $\det(1-R_XR_Y)$. Moreover, for every
$h:[0,1]\to\mathbb C$ with $h(0)=h(1)=0$, $\Tr h(C_{X^c})=\Tr\tilde h(C_X)$ with $\tilde h(t)=h(1-t)$.
\end{lemma}
\begin{proof}
$C_X$ is self-adjoint with spectrum in $[0,1]$, and $|1+\gamma\lambda|^2=1-4\lambda(1-\lambda)\sin^2\frac\theta2\ge\cos^2\frac\theta2$. Write
$C_{X\cup Y}=\begin{psmallmatrix}C_X&Z\\Z^*&C_Y\end{psmallmatrix}$; the Schur complement gives
$\det(1+\gamma C_{X\cup Y})=\det(1+\gamma C_Y)\det(1+\gamma C_X-\gamma^2Z(1+\gamma C_Y)^{-1}Z^*)$, and we factor out $1+\gamma C_X$. The form with
$R_X$, $R_Y$ follows from $\det(1+AB)=\det(1+BA)$ and $P\Id_X(1+\gamma C_X)^{-1}=(1+\gamma G_X)^{-1}P\Id_X$. For the last statement, $C_X$ and
$G_X$ have the same nonzero spectrum with multiplicities (they are $BB^*$ and $B^*B$ for $B=\Id_XP$), and $G_X+G_{X^c}=1$ on $\operatorname{Ran}P$.
So $\Tr h(C_{X^c})=\Tr_{\operatorname{Ran}P}h(1-G_X)=\Tr_{\operatorname{Ran}P}\tilde h(G_X)=\Tr\tilde h(C_X)$, using $h(0)=\tilde h(0)=0$.
\end{proof}
\emph{All} interaction between two disjoint pieces is this one Fredholm determinant; for separated pieces $Z$ is a far-field block.

\subsubsection{The variance}
\begin{lemma}[The algebra of the scales]\label{lem:mkalg}\classP
With $\ell^{(1)}_i=\log\bigl(\frac{4\sin\varphi_i\sin\pi\tau_i}{\pi\delta_i}\bigr)$, the single-cut scale $\log(LF)$ of \eqref{eq:ttphase} at $n_0=n_i$,
\[
 \ell_\Sigma=\sum_{i=1}^K\ell^{(1)}_i+2\sum_{i<j}s_is_j\log\frac{\sin\frac{\pi(\tau_i+\tau_j)}2}{\sin\frac{\pi(\tau_j-\tau_i)}2}.
\]
\end{lemma}
\begin{proof}
In \eqref{eq:mkscale} the self-image gives $\log\frac{2\sin\varphi_i}{\mathcal T\delta_i}D(\tau_i,-\tau_i)=\ell^{(1)}_i$; the charge $s_j$ at $\tau_j$ contributes
$-s_is_j\log D(\tau_i,\tau_j)$ and its image $-s_j$ at $-\tau_j$ contributes $+s_is_j\log D(\tau_i,-\tau_j)$. The factors $\frac{2\mathcal T}\pi$ cancel in
the ratio, and summing over $i$ each unordered pair appears twice with the same value.
\end{proof}
Lemma~\ref{lem:mkdecomp}, the single-cut variance of each prefix, the far-field covariance of Proposition~\ref{prop:mkcov} and Lemma~\ref{lem:mkalg}
give Theorem~\ref{thm:mkmaster}(i); the proof is at the end of this subsection.

\subsubsection{All constants}
For an admissible $h$ put
\begin{equation}\label{eq:mkweight}
 \langle h\rangle=\int_{\mathbb R}h(\nu(e))\,\dd e,\qquad
 T_h(\ell)=\frac1\pi\int_{\mathbb R}h(\nu(2\pi s))\bigl[\ell-\operatorname{Re}\psi(\tfrac12+\mathrm is)\bigr]\dd s,
\end{equation}
so $\langle t(1-t)\rangle=1$, $\langle g_\theta\rangle=-\frac{\theta^2}2$ by \eqref{eq:kintegral}, and $T_h(\log(LF))$ is the main term of
\eqref{eq:tracecore}. A \emph{separated pair} is a pair $(X,Y)$ of disjoint sets, each a union of at most $K$ segments of $\{1,\dots,N\}$, with $|x-y|\ge\kappa L$ for
all $x\in X$, $y\in Y$. The input from Section~\ref{sec:gluing} is the separation of cuts, Theorem~\ref{thm:cgh}: in the setting of
Definition~\ref{def:mkconfig}, for every separated pair and every admissible $h$ that is slit-analytic (Theorem~\ref{thm:cgh}(ii)),
\begin{equation}\label{eq:mkcg}
 \Tr h(C_{X\cup Y})=\Tr h(C_X)+\Tr h(C_Y)-2\langle h\rangle\,\|\Id_XP\Id_Y\|_2^2+O(L^{-b'}),
\end{equation}
uniformly over separated pairs, chains of the class and $h$ with given constants (every $b'<b=b(h)$, $b>0$ of Theorem~\ref{thm:cgh}(iii)); for every admissible $h$ it holds as well (Ref.~\cite{companion}). Every weight used below is admissible and slit-analytic: $t(1-t)$, $g_\theta$, $H_n$ and the charged-moment and symmetry-resolved weights (Lemmas~\ref{lem:sr-renyi-slit}, \ref{lem:sr-symres-slit}). For $h=t(1-t)$ it is the exact identity
\eqref{eq:mkvarpair}. For the counting weight $g_\theta$, the correction
is quadratic in $\theta$, so the geometry enters the leading centred
counting law through the variance.

\begin{proposition}[Assembly over the cuts]\label{prop:mkassembly}\classP
Let $C^{(i)}$ be the correlation matrix of the prefix $\{1,\dots,n_i\}$ if $s_i=+1$ and of the suffix $\{n_i+1,\dots,N\}$ if $s_i=-1$. For every
admissible and slit-analytic $h$,
\begin{equation}\label{eq:mkPh}
 \Tr h(C_A)=\sum_{i=1}^K\Tr h(C^{(i)})+\langle h\rangle\Bigl(\Tr C_A(1-C_A)-\sum_{i=1}^K\Tr C^{(i)}(1-C^{(i)})\Bigr)+O(L^{-b}),
\end{equation}
with $b>0$ depending on $K$, $\kappa$, the class constants and the admissibility and slit-analytic constants of $h$. For every admissible $h$, not necessarily slit-analytic, the same holds (Ref.~\cite{companion}).
\end{proposition}
\begin{proof}
For a matrix $C$ write $Q_h(C)=\Tr h(C)-\langle h\rangle\Tr C(1-C)$.
Equations \eqref{eq:mkcg} and \eqref{eq:mkvarpair} make $Q_h$ additive on
a separated pair up to $O(L^{-b})$. Complementing a set exchanges $h$
with $\tilde h(t)=h(1-t)$ by Lemma~\ref{lem:mkschur}. Reflection preserves
$\langle h\rangle$ and the regularity bounds on $h$.

For $K=1$ the formula is exact. If $A$ contains site $1$ and $K>1$,
split off the first prefix. It is separated from the remaining
$(K-1)$-cut region, whose cut orientations are unchanged. If $A$ starts
with a gap, apply this step to $A^c$ with $\tilde h$. Each prefix or
suffix contribution then becomes its complement with weight $h$,
restoring the original cut orientation. Induction gives
$Q_h(C_A)=\sum_i Q_h(C^{(i)})+O(L^{-b})$, which is \eqref{eq:mkPh}.
\end{proof}

\begin{theorem}[Reduction to the variance]\label{thm:mkreduction}\classP
For a $K$-cut configuration and admissible, slit-analytic $h$,
\begin{equation}\label{eq:mkgauss}
 \Tr h(C_A)=\langle h\rangle\Tr C_A(1-C_A)+K\Bigl[-\frac1\pi\int_{\mathbb R}h(\nu(2\pi s))\operatorname{Re}\psi(\tfrac12+\mathrm is)\,\dd s-\frac{1+\gamma_E}{2\pi^2}\langle h\rangle\Bigr]+O(L^{-b}).
\end{equation}
If $\Tr C_A(1-C_A)=(\ell_\Sigma+K(1+\gamma_E))/(2\pi^2)+O(L^{-b'})$, then $\Tr h(C_A)=\sum_{i=1}^KT_h(\ell_i)+O(L^{-b''})$, with $b''=\min(b,b')$ (the admissibility and slit-analytic constants of $h$ enter $b$).
\end{theorem}
\begin{proof}
For each prefix cut, Proposition~\ref{prop:instances}, Theorem~\ref{thm:tracecore} and Corollary~\ref{cor:ttvar} give $Q_h(C^{(i)})=T_h(\ell^{(1)}_i)-\langle h\rangle(\ell^{(1)}_i+1+\gamma_E)/(2\pi^2)+O(L^{-b})$. Suffix cuts give the same expression since $T_{\tilde h}=T_h$ by evenness of $\operatorname{Re}\psi(\frac12+\mathrm is)$. The slope of $T_h$ is $\langle h\rangle/(2\pi^2)$, so this difference is independent of the length and equals the bracket in \eqref{eq:mkgauss}. Sum by \eqref{eq:mkPh}; inserting the assumed variance gives $\sum_iT_h(\ell_i)$.
\end{proof}

\begin{corollary}[Gaussian form]\label{cor:mkgauss}\classP
For every $\eta>0$, uniformly for $|\theta|\le\pi-\eta$,
$\log\chi_A(\theta)-\mathrm i\theta N_{\rm eff}=-\frac{\theta^2}2\Tr C_A(1-C_A)+K\Psi(\theta)+O(L^{-b})$, with the non-Gaussian corner function
$\Psi(\theta)=\log\bigl[G(1+\frac\theta{2\pi})G(1-\frac\theta{2\pi})\bigr]+(1+\gamma_E)\frac{\theta^2}{4\pi^2}=O(\theta^4)$. All dependence on the geometry is in the variance.
\end{corollary}
\begin{proof}
\eqref{eq:mkgauss} with $h=g_\theta$ (admissible uniformly in $|\theta|\le\pi-\eta$, proof of Theorem~\ref{thm:integral}, and holomorphic near $[0,1]$, Corollary~\ref{cor:sr-gtheta}), $\Tr g_\theta(C_A)=\log\chi_A(\theta)-\mathrm i\theta N_{\rm eff}$,
$\langle g_\theta\rangle=-\frac{\theta^2}2$, and the first term of the bracket equal to $\log[G(1+\frac\theta{2\pi})G(1-\frac\theta{2\pi})]$ by Theorem~\ref{thm:BG} (with $s=-\xi/2$).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mkmaster}]
(i) Each prefix $A_i$ is the single cut $n_0=n_i$ of the same chain, so Corollary~\ref{cor:ttvar} gives
$\Tr C_{A_i}(1-C_{A_i})=(\ell^{(1)}_i+1+\gamma_E)/(2\pi^2)+O(L^{-b})$, and Proposition~\ref{prop:mkcov} gives
$\mathrm{Cov}_{ij}=\frac1{2\pi^2}\log\frac{\sin\frac{\pi(\tau_i+\tau_j)}2}{\sin\frac{\pi(\tau_j-\tau_i)}2}+O(L^{-1/3}\log L+\mathcal V(\log L)^2)$. Since $b_*=\min(\frac16,\frac45\kappa_V)<\min(\frac13,\kappa_V)$ for every $\kappa_V\in(0,1]$, the covariance error is strictly smaller than $L^{-b}$. Insert both in \eqref{eq:mkvarid} and use
Lemma~\ref{lem:mkalg}.
(ii)--(iv) By (i) and Theorem~\ref{thm:mkreduction}, $\Tr h(C_A)=\sum_iT_h(\ell_i)+O(L^{-b})$ for every admissible, slit-analytic $h$. With $e=2\pi s$ this is (iv). For
$h=k_{n,\theta}$ ($n>0$, $|\theta|\le\pi-\eta$), admissible (proof of Theorem~\ref{thm:integral}) and slit-analytic (Lemma~\ref{lem:sr-symres-slit}) uniformly in $|\theta|\le\pi-\eta$, we have $\log Z_{n,A}(\theta)=\mathrm i\theta N_{\rm eff}+\Tr k_{n,\theta}(C_A)$ and $T_{k_{n,\theta}}(\ell)=-[\frac{n-n^{-1}}{12}+\frac{\theta^2}{4\pi^2n}]\ell+\mathcal B_n(\theta)$ by \eqref{eq:kintegral} and \eqref{eq:Bn}; summing over $i$ gives the charged-moment formula, and setting $n=1$ ($k_{1,\theta}=g_\theta$, $\mathcal B_1(\theta)=\log[G(1+\frac\theta{2\pi})G(1-\frac\theta{2\pi})]$ by Theorem~\ref{thm:BG}) and exponentiating gives $\chi_A(\theta)$. For
$h=H_n$, admissible for every real $n>0$ (proofs of Theorems~\ref{thm:integral} and \ref{thm:entropy}) and slit-analytic (Theorem~\ref{thm:sr-main}(c) at $n=1$ and Lemma~\ref{lem:sr-renyi-slit} for $n\ne1$), $T_{H_n}(\ell)=\frac{1+n^{-1}}{12}\ell+\mathcal E_n$: the slope is
$\langle H_n\rangle/(2\pi^2)$ with $\langle H_n\rangle=\frac{\pi^2}6(1+\frac1n)$ (\eqref{eq:kintegral} at $\theta=0$, and the proof of Theorem~\ref{thm:entropy} at
$n=1$), and the constant is \eqref{eq:entropyconstant} with $s=-\xi/2$. This is (iii).
\end{proof}

\begin{remark}[Power-law errors]\label{rem:mkrates}
The exponents are those of the inputs: the single-cut constants (Theorem~\ref{thm:tracecore}, Proposition~\ref{prop:instances}, Corollary~\ref{cor:ttvar}), the variance, and \eqref{eq:mkcg} for
the weight in question (Theorem~\ref{thm:cgh}(iii); the complement step uses $\tilde h$, with the same constants).

\emph{Chains with two Dirichlet ends.} For two Dirichlet ends, no turning layers, pointwise second differences $O(L^{-2})$ of the coefficients and the Fermi level at mid-gap, the companion~\cite{companion} proves sharper statements: the variance of every $K$-cut configuration is $\sum_i(\ell_i+1+\gamma_E)/2\pi^2+O(L^{-1}\log L)$; the eigenvectors of $\hat A$ with
$|x|\le L^{c_*}$, $c_*<\frac12$, calibrate the occupations with error $CL^{-1}[(1+|x|)^{5/2}+(1+|x|)^2\log L+(\log L)^{3/2}]$; the Sturm phase of Result~\ref{res:lattice}(i) holds with error $O(L^{-1}(1+M)^2\log L)$ on $|x|\le M$; and the offset, the logit counting and the
single-cut constants hold with every exponent $b<\min(1-\frac72c_*,2kc_*)$, where $k\in\{1,2,3\}$ is the order of the far weight $\|\tilde B\hat A^k\|$ used (all three are proved on this class), so the best is $b<\frac{12}{19}$ ($\frac4{11}$, $\frac8{15}$ for $k=1,2$). Hence the oscillating R\'enyi term $(LF)^{-1/n}$ is the leading
correction for $n>\frac{19}{12}$ on such chains, instead of $n>1/b_*$ in the general class ($n>6$ when $\kappa_V\ge5/24$) (Proposition~\ref{prop:renyiosc}).

\emph{Turning ends.} For a cut in the orbit bulk with a simple turning end, turning layers precompact in $C^5$, the same smoothness and the Fermi level at mid-gap, the companion proves the calibration with error $L^{-1}$ up to logarithms for $|x|\le L^{c_1}$, $c_1<\frac13$, and the same exponents $b<\min(1-\frac72c_*,2kc_*)$ for the offset, the logit counting and the single-cut constants, with $k=3$ when the profile is matched to the chain at the layer junctions (for instance a single layer). The one external input is the real-energy Airy form of the simple-turn theorem of Ref.~\cite{GBVA}.
\end{remark}

\begin{corollary}[Symmetry-resolved entropies for several cuts]\label{cor:mksymres}\classP
For a $K$-cut configuration let $N_{\rm eff}=\Tr C_A$, let $\Pi_q$ project onto $N_A=q$, $\mathcal Z_{n,A}(q)=\Tr(\rho_A^n\Pi_q)$, $p_A(q)=\mathcal Z_{1,A}(q)$, and let $S_n(q)$ be the entropies of the charge sectors,
exactly as for one cut. With $c_n$ of \eqref{eq:cn} put
\[
 s_{n,\Sigma}^2=\frac{\ell_\Sigma}{2\pi^2n}-K\mathcal B_n''(0)=\frac{\ell_\Sigma+Kc_n}{2\pi^2n},\qquad 2\pi s_{1,\Sigma}^2=\frac{\ell_\Sigma+K(1+\gamma_E)}\pi .
\]
Fix $n>0$ and $M>0$. Then, uniformly over the configurations of Definition~\ref{def:mkconfig},
\begin{align*}
 &\frac{\mathcal Z_{n,A}(q)}{\Tr\rho_A^n}=(2\pi s_{n,\Sigma}^2)^{-1/2}\exp\Bigl[-\frac{(q-N_{\rm eff})^2}{2s_{n,\Sigma}^2}\Bigr]+O(\ell_\Sigma^{-5/2})\quad\text{uniformly in }q\in\mathbb Z\ (\text{for }n=1\text{ this is }p_A(q)),\\
 &S_n(q)=S^{(n)}_A-\frac12\log(2\pi s_{1,\Sigma}^2)+\frac{\log(s_{1,\Sigma}^2/s_{n,\Sigma}^2)}{2(1-n)}+\frac{(q-N_{\rm eff})^2}{2(1-n)}\Bigl(\frac n{s_{1,\Sigma}^2}-\frac1{s_{n,\Sigma}^2}\Bigr)+O_M(\ell_\Sigma^{-2})\quad(n\ne1),\\
 &S_1(q)=S^{(1)}_A-\frac12\log(2\pi s_{1,\Sigma}^2)-\frac12+\frac{K}{4(\ell_\Sigma+K(1+\gamma_E))}\Bigl(1-\frac{(q-N_{\rm eff})^2}{s_{1,\Sigma}^2}\Bigr)+O_M(\ell_\Sigma^{-2}),
\end{align*}
the last two for $|q-N_{\rm eff}|\le M\sqrt{\ell_\Sigma}$. Expanded, for $n\ne1$,
\[
 S_n(q)=S^{(n)}_A-\frac12\log\frac{\ell_\Sigma+K(1+\gamma_E)}\pi+\frac{\log n}{2(1-n)}+\frac{K(c_1-c_n)}{2(1-n)\ell_\Sigma}+\frac{\pi^2nK(c_n-c_1)}{1-n}\,\frac{(q-N_{\rm eff})^2}{\ell_\Sigma^2}+O_M(\ell_\Sigma^{-2}).
\]
So equipartition holds to leading order, $S_n(q)=S^{(n)}_A-\frac12\log\frac{\ell_\Sigma}\pi+\frac{\log n}{2(1-n)}+O(\ell_\Sigma^{-1})$ (and $S_1(q)=S^{(1)}_A-\frac12\log\frac{\ell_\Sigma}\pi-\frac12+O(\ell_\Sigma^{-1})$). The displayed quadratic term resolves the leading charge dependence on the central-limit scale $|q-N_{\rm eff}|\asymp\sqrt{\ell_\Sigma}$, with $K$ times the single-cut coefficient; for bounded offsets it is of the same order as the remainder.
The same holds on several orbits (Corollary~\ref{cor:oc-master}) provided at least one cut lies on an orbit ($K\ge1$), with $\ell_\Sigma$ the sum over all orbit cuts and $K$ their number.
\end{corollary}
\begin{proof}
The proof of Theorem~\ref{thm:symres} uses $C_L$ only through \eqref{eq:farfield}, which holds for every $0\le C\le1$, and through
$\Tr h(C)=T_h(\ell)+O(L^{-b})$ for the families $k_{n,\theta}$ ($|\theta|\le\frac\pi2$), $u_n$ and, for $n=1$, the von Neumann functions $h_\theta$ of its last step,
each admissible and slit-analytic with constants uniform in $\theta$ (Lemma~\ref{lem:sr-symres-slit}); nothing is used near $|\theta|=\pi$ beyond \eqref{eq:farfield}. By Theorem~\ref{thm:mkmaster}(iv) these hold for $C_A$ with $\sum_iT_h(\ell_i)+O(L^{-b})$ in place of
$T_h(\ell)+O(L^{-b})$, uniformly in $\theta$; as $T_h$ is affine in $\ell$ with slope $\langle h\rangle/(2\pi^2)$, $\sum_iT_h(\ell_i)$ is $T_h$ at $\ell_\Sigma$ with $K$ times its constant.
Thus the proof applies verbatim with $\ell\to\ell_\Sigma$, $\mathcal B_n\to K\mathcal B_n$, $\mathcal D\to K\mathcal D$: the far field is exponentially small in $\ell_\Sigma$, the Gaussian variance is $s_{n,\Sigma}^2$, and the von Neumann coefficient is $-\frac12+K/[4(\ell_\Sigma+Kc_1)]$. This gives all displayed formulas. For several orbits use Corollary~\ref{cor:oc-master} instead; the eigenvalues within $\e^{-cL}$ of $0$ and $1$ give only exponentially small errors for these admissible weights (Theorem~\ref{thm:oc-decouple}(ii)).
\end{proof}

\subsection{The far field and the separation of cuts}\label{sec:gluing}
The covariance between distant cuts comes from the Fermi projector
at macroscopic separations. We extract its chord kernel by smoothing the
Fermi step at temperature $A\log L/L$. The Combes--Thomas estimate
controls the smoothed projector between separated sites. The correction
is determined, up to a small tail, by $O((\log L)^2)$ eigenvectors near
$\mu_F$. We transport their phases from an interior reference site and
keep the phase there as a constant. This gives the far-field kernel and
the covariance in Theorem~\ref{thm:ffK} and Proposition~\ref{prop:mkcov}.

For general trace weights the same eigenvectors identify the lattice
Fermi edge with the chiral projection on the doubled circle. The map
$\bar J$ makes this comparison on low Fourier modes. Widom's Toeplitz
formula gives the exact continuum correction to additivity
(Lemma~\ref{lem:cg-cont}), and Theorem~\ref{thm:cgh} transfers it to the
lattice with a power-law error. Its hypotheses are phrased in terms of
$\bar J$ so that the same argument applies with Dirichlet or turning
ends.

\subsubsection{Setting}\label{sec:ff-setting}
Throughout, $(Y_L,\mu_L)$ is in the global class (Definition~\ref{def:globalclass}), each end of the orbit a Dirichlet end or a turning end,
and $P=\Id(Y\le\mu_F)$ with
$\mu_F$ the mid-gap level of Definition~\ref{def:tt}. Constants $C,c$ depend only on the constants of the class (and on $K,\kappa,\delta$ where
indicated), and $L\ge L_0$ means $L$ larger than such a constant; $h=L^{-1}$.

\emph{Data.} For real $E$ with $|E-\mu_F|\le\delta_1$ ($\delta_1$ of Lemma~\ref{lem:ttwkb}) and an allowed site $n$ ($|E-b_n|<2\bar a_n$) let
$\theta_n(E)\in(0,\pi)$, $2\bar a_n\cos\theta_n=E-b_n$, $w_n(E)=(2\bar a_n\sin\theta_n)^{-1}=-\partial_E\theta_n$ and $\vartheta_n=\frac12(\theta_{n-1}+\theta_n)$;
at $E=\mu_F$ on $\mathfrak B$ these are the $\theta_n$, $w_n$ of Definition~\ref{def:tt}, and we write $\theta_n,w_n$ for their values at $\mu_F$. Let
$\mathcal S_n(E)$, $\mathcal T(E)$ be the travel times of Definition~\ref{def:tt} computed at $E$ (as in Lemma~\ref{lem:ttwkb}), $\mathcal T=\mathcal T(\mu_F)$,
$\tau_n$ as there on the allowed orbit, $\tau_n=0$ (resp.\ $1$) at sites left (resp.\ right) of it, $\tau_{n\pm1/2}=\frac12(\tau_n+\tau_{n\pm1})$, the cell
$I_n=[\tau_{n-1/2},\tau_{n+1/2}]$, and $c_n=w_n/\mathcal T$. $d_n$ is the distance of $n/L$ from the nearest zero of $D_{\mu_F}$ at a turning end
($d_n=\infty$ if there is none), and for $\delta>0$ the allowed sites with $d_n\ge\delta$ form $\mathfrak B_\delta$, all sites (allowed or not) with $d_n<\delta$ form
$T_\delta$, and the remaining sites (beyond a turning end, $d_n\ge\delta$) form $F_\delta$. On a layer $\theta_n=\bar\theta_E(n/L)$ with
$\bar\theta_E(t)=\arccos\frac{E-B(t)}{2\bar A(t)}$, $\bar A(t)=\sqrt{A(t-h)A(t)}$, and $\bar D_E=4\bar A^2-(E-B)^2=D_E+O(h)$; so $\tau$ is
$(L/\mathcal T)\int D^{-1/2}$ there while $c_n=\bar D_{\mu_F}(n/L)^{-1/2}/\mathcal T$, and with (S$_1$), (F$_g$) on $\mathfrak B$, (L) on the layers and the junction
estimate in the proof of Lemma~\ref{lem:trapprofile} one gets, for allowed $n$ with $d_n\ge L^{-2/3}\log L$,
\begin{equation}\label{eq:ff-cells}
 c\le Lc_n\min(d_n,1)^{1/2}\le C,\qquad|I_n|=c_n\bigl(1+O(h(1+d_n^{-1}))\bigr),\qquad\operatorname{mid}I_n=\tau_n+O(h^2(1+d_n^{-3/2})),
\end{equation}
and, since $\theta_n$ (or $\pi-\theta_n$) is $d_n^{1/2}$ times a $C^3$ function bounded below near a turning end (proof of Lemma~\ref{lem:fkt2-tr}), on $\mathfrak B_\delta$:
$\theta_n\in[c\delta^{1/2},\pi-c\delta^{1/2}]$, $|\theta_{n+1}-\theta_n|\le Ch\min(d_n,1)^{-1/2}$, $|c_{n+1}-c_n|\le Ch^2\min(d_n,1)^{-3/2}$, with $C$ independent of $\delta\in(0,\delta_0]$; near a turning left end $\tau_n\le C\sqrt\delta$ on $T_\delta$.

\emph{Phase.} Fix a reference site $m\in\mathfrak B$. Let $u(\cdot;E)$ solve the recurrence with $u_0=0$, $u_1=1$, and for a real solution $y$
write, as in the proof of Lemma~\ref{lem:ttwkb}, $\Psi^y_n=\sqrt{a_n}(y_{n+1},y_n)^{\mathsf T}=S_nZ^y_n$, $\alpha^y_n$ a continuous lift (in $n$ and $E$) of the
angle of $Z^y_n$, $\mathcal N^y_n=r_n\sin\theta_n|Z^y_n|^2$, and $\mathcal N_u=\mathcal N^u_m$. Since $y_n=|Z^y_n|\cos\alpha^y_n/\sqrt{a_{n-1}}$ and
$r_na_{n-1}=\bar a_n$, exactly
\begin{equation}\label{eq:fkt2-E1}
 y_n=\sqrt{2\mathcal N^y_nw_n(E)}\,\cos\alpha^y_n .
\end{equation}
Put $\Phi_x=\sum_{m<r\le x}\vartheta_r(\mu_F)$ for $x\ge m$, $\Phi_x=-\sum_{x<r\le m}\vartheta_r(\mu_F)$ for $x<m$, $\gamma_L=\alpha^u_m(\mu_F)$ and
\[
 \hat\alpha_x=\gamma_L-\Phi_x .
\]
(Its value, the Maslov phase at a turning end, is never used.)

\emph{The doubled circle and the chord kernel.} Let $\Gamma=\mathbb R/2\mathbb Z\cong[-1,1)$, the orbit circle of Definition~\ref{def:mkscale},
$\mathcal H=L^2(\Gamma)$, $e_k(u)=2^{-1/2}\e^{\mathrm i\pi(k+\frac12)u}$ ($k\in\mathbb Z$, an orthonormal basis) and $\Pi=\sum_{k\ge0}|e_k\rangle\langle e_k|$. Abel
summation gives, for $u\ne u'$,
\begin{equation}\label{eq:cg-Pi}
 \Pi(u,u')=\tfrac12\sum_{k\ge0}\e^{\mathrm i\pi(k+\frac12)(u-u')}=\frac{\mathrm i}{4\sin\frac{\pi(u-u')}2}.
\end{equation}
For allowed $x<y$,
\begin{equation}\label{eq:ff-K}
 \cK(y,x)=\frac{\sqrt{c_xc_y}}2\Bigl[-\frac{\sin(\hat\alpha_x-\hat\alpha_y)}{\sin\frac{\pi(\tau_y-\tau_x)}2}+\frac{\sin(\hat\alpha_x+\hat\alpha_y)}{\sin\frac{\pi(\tau_x+\tau_y)}2}\Bigr]
 =\sqrt{c_xc_y}\sum_{\sigma,\sigma'=\pm}\e^{\mathrm i\sigma\hat\alpha_x-\mathrm i\sigma'\hat\alpha_y}\,\Pi(-\sigma\tau_x,-\sigma'\tau_y),
\end{equation}
extended by $\cK(x,y)=\cK(y,x)$: the first term is the chord from $\tau_x$ to $\tau_y$, the second the chord to the mirror image $-\tau_y$.

\emph{Separated pairs.} Fix $K\ge1$, $\kappa\in(0,\frac14]$. A separated pair is a pair $(X,Y)$ of disjoint unions of at most $K$ segments of
$\{1,\dots,N\}$ with $|x-y|\ge\kappa L$ for $x\in X$, $y\in Y$. Put $C_S=\Id_SP\Id_S|_{\ell^2(S)}$, $Z=\Id_XP\Id_Y$, so
$C_{X\cup Y}=\begin{psmallmatrix}C_X&Z\\Z^*&C_Y\end{psmallmatrix}$, and for $f:[0,1]\to\mathbb C$, $\nu(e)=(1+\e^e)^{-1}$,
\begin{equation}\label{eq:cg-weight}
 D_L(f)=\Tr f(C_{X\cup Y})-\Tr f(C_X)-\Tr f(C_Y),\qquad
 \langle f\rangle=\int_{\mathbb R}\bigl[f(\nu(e))-f(0)-(f(1)-f(0))\nu(e)\bigr]\dd e\quad(f\in C^1[0,1]).
\end{equation}
Both kill constants and $t$ ($\Tr C_{X\cup Y}=\Tr C_X+\Tr C_Y$). For $f(0)=f(1)=0$, in particular for admissible $h$, $\langle f\rangle=\int f(\nu(e))\dd e$
is the weight of Section~\ref{sec:mk}; $\langle t(1-t)\rangle=1$, $\langle t^n\rangle=\int(\nu^n-\nu)\dd e=-\sum_{1\le j<n}\frac1j$, and $\langle g_\theta\rangle=-\frac{\theta^2}2$
by \eqref{eq:kintegral}. For every $f\in C^1[0,1]$, writing $f(\nu)-f(0)-(f(1)-f(0))\nu=(1-\nu)(f(\nu)-f(0))-\nu(f(1)-f(\nu))$ bounds the integrand by $2\nu(1-\nu)\sup|f'|$, so
\begin{equation}\label{eq:cg-weightbound}
 |\langle f\rangle|\le2\sup_{[0,1]}|f'| .
\end{equation}

\subsubsection{The continuum}
For measurable $S\subset\Gamma$ let $T_S=\Id_S\Pi\Id_S$ on $L^2(S)$, so $0\le T_S\le1$. A \emph{continuum pair} $(\tilde X,\tilde Y)$ is a pair of
unions of at most $M$ closed arcs of $\Gamma$ at distance $\ge\delta>0$ (no symmetry under $u\mapsto-u$ is assumed); put
$Z_c=\Id_{\tilde X}\Pi\Id_{\tilde Y}:L^2(\tilde Y)\to L^2(\tilde X)$, so $T_{\tilde X\cup\tilde Y}=\begin{psmallmatrix}T_{\tilde X}&Z_c\\Z_c^*&T_{\tilde Y}\end{psmallmatrix}$.

\begin{lemma}[Analytic far-field block]\label{lem:cg-sv}\classP
For a continuum pair there are $C$, $q<1$, depending only on $M,\delta$, and for each $r\ge1$ an operator $F_r=\sum_i|a_i\rangle\langle b_i|$ of rank
$\le(M+1)r$ ($a_i\in L^2(\tilde X)$, $b_i\in L^2(\tilde Y)$) with $\|Z_c-F_r\|_1\le Cq^r$. In particular $\|Z_c\|_1\le C$.
\end{lemma}
\begin{proof}
For $u\in\tilde X$, $u'\mapsto\Pi(u,u')$ is analytic and bounded by $C(\delta)$ on the complex $\frac\delta2$-neighbourhood of $\tilde Y$. For an arc
$I$ of $\tilde Y$ with orthonormal Legendre polynomials $p_{I,n}$, the Bernstein ellipse of $I$ with parameter $1+\delta/8$ lies in that
neighbourhood, so $|\langle p_{I,n},\overline{\Pi(u,\cdot)}\rangle|\le Cq^n$ uniformly in $u$ (Bernstein's estimate), i.e.\ $\|Z_cp_{I,n}\|\le\sqrt2Cq^n$. Split an arc of $\tilde Y$ through $\pm1$ there (at most one arc contains it, so there are at most $M+1$ arcs $I$): the kernel \eqref{eq:cg-Pi} is antiperiodic in $u'$, so it changes sign at $\pm1$ and is analytic only on each piece. Put
$F_r=\sum_I\sum_{n<r}|Z_cp_{I,n}\rangle\langle p_{I,n}|$; then $\|Z_c-F_r\|_1\le\sum_I\sum_{n\ge r}\|Z_cp_{I,n}\|\le C'q^r$.
\end{proof}

\begin{lemma}[Continuum gluing identity]\label{lem:cg-cont}\classP
For a continuum pair and $\gamma\in\mathbb C\setminus(-\infty,-1]$, $1+\gamma T_{\tilde X}$ and $1+\gamma T_{\tilde Y}$ are invertible and
\begin{equation}\label{eq:cg-cont}
 \det\nolimits_{L^2(\tilde X)}\bigl[1-\gamma^2(1+\gamma T_{\tilde X})^{-1}Z_c(1+\gamma T_{\tilde Y})^{-1}Z_c^*\bigr]=\exp\bigl(-(\log(1+\gamma))^2\|Z_c\|_2^2\bigr).
\end{equation}
For every polynomial $p$ with $p(0)=0$, $p(T_{\tilde X\cup\tilde Y})-p(T_{\tilde X})\oplus p(T_{\tilde Y})$ is trace class and
\begin{equation}\label{eq:cg-contpoly}
 D_c(p):=\Tr\bigl[p(T_{\tilde X\cup\tilde Y})-p(T_{\tilde X})\oplus p(T_{\tilde Y})\bigr]=-2\langle p\rangle\|Z_c\|_2^2 .
\end{equation}
\end{lemma}
At $\gamma=\e^{\mathrm i\theta}-1$ the right side of \eqref{eq:cg-cont} is $\e^{\theta^2\|Z_c\|_2^2}$: the continuum interaction is exactly Gaussian.
\begin{proof}
\emph{Invertibility.} $\delta_\gamma:=\min_{\lambda\in[0,1]}|1+\gamma\lambda|>0$, and $\|(1+\gamma T)^{-1}\|\le\delta_\gamma^{-1}$ for self-adjoint $0\le T\le1$.

\emph{Toeplitz form.} Multiplication by $\e^{-\mathrm i\pi u/2}$ commutes with every $\Id_S$ and maps $\Pi$ to the Riesz projection $\Pi_+$ onto
$H^2=\overline{\rm span}\{\e^{\mathrm i\pi ju}:j\ge0\}$. For $a\in L^\infty(\Gamma)$ let $T(a)=\Pi_+a\Pi_+$, $a_j=\frac12\int_{-1}^1a\,\e^{-\mathrm i\pi ju}\dd u$,
$H(a)=(a_{j+k+1})_{j,k\ge0}$ and $\tilde a(u)=a(-u)$; then $T(ab)=T(a)T(b)+H(a)H(\tilde b)$, and $\Tr H(a)H(\tilde b)=\sum_{j\ge1}ja_jb_{-j}$ when both are
Hilbert--Schmidt. With $A=\Id_{\tilde X}\Pi$, $B=\Id_{\tilde Y}\Pi$: $T_{\tilde X}=AA^*$, $G_X:=A^*A\cong T(\Id_{\tilde X})$, $Z_c=AB^*$ and
$(1+\gamma AA^*)^{-1}A=A(1+\gamma A^*A)^{-1}$. By $\det(1+ST)=\det(1+TS)$ ($G_XG_Y=\Pi\Id_{\tilde X}Z_c\Id_{\tilde Y}\Pi$ is trace class by Lemma~\ref{lem:cg-sv})
the left side of \eqref{eq:cg-cont} is $\det(1-R_XR_Y)$ on $H^2$, $R_X=\gamma G_X(1+\gamma G_X)^{-1}$, and since $\Id_{\tilde X}\Id_{\tilde Y}=0$,
\begin{equation}\label{eq:cg-toep}
 1-R_XR_Y=(1+\gamma G_X)^{-1}(1+\gamma G_X+\gamma G_Y)(1+\gamma G_Y)^{-1}\cong T(\phi)^{-1}T(\phi\psi)T(\psi)^{-1},\qquad\phi=1+\gamma\Id_{\tilde X},\ \psi=1+\gamma\Id_{\tilde Y}.
\end{equation}

\emph{Smooth symbols.} Let $\chi,\chi'\in C^\infty(\Gamma,[0,1])$ have disjoint supports, $\phi=1+\gamma\chi$, $\psi=1+\gamma\chi'$. The segment from $1$ to
$1+\gamma$ avoids $(-\infty,0]$, so $s=\log\phi$, $t=\log\psi$ are smooth with disjoint supports, and $\phi=\phi_-\phi_+$, $\phi_\pm=\e^{s_\pm}$,
$s_+=\sum_{j\ge0}s_j\e^{\mathrm i\pi ju}$, $s_-=s-s_+$ (likewise $\psi$). Since $T(ab)=T(a)T(b)$ if $a$ is anti-analytic or $b$ analytic,
$T(\phi)^{-1}T(\phi\psi)T(\psi)^{-1}=T(\phi_+^{-1})T(\psi_-)T(\phi_+)T(\psi_-^{-1})$, similar to $T(f)T(f^{-1})$ with $f=\psi_-\phi_+=\e^{t_-+s_+}$. By Widom's
theorem~\cite{Widom} $\det T(f)T(f^{-1})=\exp\sum_{j\ge1}j(\log f)_j(\log f)_{-j}=\exp\sum_{j\ge1}js_jt_{-j}$, and since $st=0$,
$\sum_{j\ge1}js_jt_{-j}=\Tr H(s)H(\tilde t)=-\Tr T(s)T(t)=-\iint s(u)t(u')|\Pi(u,u')|^2\dd u\dd u'$. With \eqref{eq:cg-toep} (verbatim for $\chi,\chi'$),
\begin{equation}\label{eq:cg-smooth}
 \det(1-R_\chi R_{\chi'})=\exp\Bigl(-\iint\log(1+\gamma\chi(u))\log(1+\gamma\chi'(u'))\,|\Pi(u,u')|^2\dd u\dd u'\Bigr),\qquad R_\chi=\gamma T(\chi)(1+\gamma T(\chi))^{-1}.
\end{equation}

\emph{Indicators.} Take $\chi_\epsilon\to\Id_{\tilde X}$, $\chi'_\epsilon\to\Id_{\tilde Y}$ a.e., with values in $[0,1]$ and supports in the
$\epsilon$-neighbourhoods ($\epsilon<\delta/3$), and $\varrho\in C^\infty(\Gamma)$ equal to $1$ on the $\frac\delta3$-neighbourhood of $\tilde X$ and $0$ on
that of $\tilde Y$. With $\xi_\epsilon=\chi_\epsilon^{1/2}$, $\xi_\epsilon'=\chi_\epsilon'^{1/2}$, $T(\chi_\epsilon)=A_\epsilon^*A_\epsilon$ with $A_\epsilon=\xi_\epsilon\Pi_+$
(likewise $A'_\epsilon$), and $A_\epsilon A_\epsilon'^*=\xi_\epsilon[\varrho,\Pi_+]\xi_\epsilon'$, where $[\varrho,\Pi_+]$ is trace class (its off-diagonal blocks are
Hankel operators with smooth symbols). By the push-through identity
$R_{\chi_\epsilon}R_{\chi'_\epsilon}=\gamma A_\epsilon^*(1+\gamma A_\epsilon A_\epsilon^*)^{-1}\,\gamma\xi_\epsilon[\varrho,\Pi_+]\xi'_\epsilon\,(1+\gamma A'_\epsilon A_\epsilon'^*)^{-1}A'_\epsilon$.
The factors on either side of $[\varrho,\Pi_+]$ are bounded uniformly in $\epsilon$ (by $\delta_\gamma^{-1}$) and converge strongly, with their adjoints
(the difference of two inverses is $-\gamma(1+\gamma M_\epsilon)^{-1}(M_\epsilon-M)(1+\gamma M)^{-1}$). By Gr\"umm's lemma $R_{\chi_\epsilon}R_{\chi'_\epsilon}\to R_XR_Y$ in
trace norm, and the determinant is continuous there. On the right of \eqref{eq:cg-smooth} dominated convergence gives
$-(\log(1+\gamma))^2\int_{\tilde X}\int_{\tilde Y}|\Pi|^2=-(\log(1+\gamma))^2\|Z_c\|_2^2$.

\emph{Polynomials.} Put $T_0=T_{\tilde X}\oplus T_{\tilde Y}$ and $V_c=T_{\tilde X\cup\tilde Y}-T_0$, trace class by Lemma~\ref{lem:cg-sv}; then
$T_{\tilde X\cup\tilde Y}^n-T_0^n=\sum_{j<n}T_{\tilde X\cup\tilde Y}^jV_cT_0^{n-1-j}$ is trace class. For $|\gamma|<1$ let $R_0=(1+\gamma T_0)^{-1}$,
$R=(1+\gamma T_{\tilde X\cup\tilde Y})^{-1}$ and $\Phi(\gamma)=\det(1+\gamma R_0V_c)$, which is the left side of \eqref{eq:cg-cont} by the block computation of
Lemma~\ref{lem:mkschur}. Its logarithmic derivative is $\Tr[RR_0V_c]$, while
$\frac{\dd}{\dd\gamma}\sum_{n\ge1}\frac{(-1)^{n+1}\gamma^n}nD_c(t^n)=\Tr[T_{\tilde X\cup\tilde Y}R-T_0R_0]=\Tr[R_0V_cR]=\Tr[RR_0V_c]$ by cyclicity. Both vanish at $\gamma=0$, so
$\sum_{n\ge1}\frac{(-1)^{n+1}\gamma^n}nD_c(t^n)=-(\log(1+\gamma))^2\|Z_c\|_2^2$. On the other hand, for $|\gamma|<\frac12$,
$\langle\log(1+\gamma\,\cdot)\rangle=\sum_n\frac{(-1)^{n+1}\gamma^n}n\langle t^n\rangle$ (as $|\nu^n-\nu|\le(n-1)\nu(1-\nu)$), and it equals $\frac12(\log(1+\gamma))^2$: both
sides are analytic and agree at $\gamma=\e^{\mathrm i\theta}-1$ by \eqref{eq:kintegral}. Comparing coefficients, $D_c(t^n)=-2\langle t^n\rangle\|Z_c\|_2^2$.
\end{proof}

\subsubsection{Levels and eigenvectors near the Fermi level}
Let $\Lambda_L=1+L\mathcal V$ and $\nu_L=\Lambda_L/L=h+\mathcal V\le CL^{-\kappa_V}$, at Dirichlet and turning ends alike (at a turning end the mass of the layer is sharp to $O(1)$, Lemma~\ref{lem:turnmass}; under (S$_2$), $\Lambda_L\asymp1$ and $\nu_L\asymp h$). By the proof of Lemma~\ref{lem:ttwkb}, parts
(a)--(c) (Lemma~\ref{lem:turnmass} at a turning end, part (a) up to a Dirichlet end), uniformly in $|E-\mu_F|\le\delta_1$,
\begin{equation}\label{eq:ff-mass}
 \sum_{i\le m}u_i^2=\mathcal N_u\bigl[\mathcal S_m(E)+O(\Lambda_L)\bigr],
\end{equation}
and likewise from the right end for the solution $f$ with $f_{N+1}=0$, $f_N=1$. Below $d_n(E)$ is the distance of $n/L$ from the nearest zero of
$\bar D_E$ at a turning end; $|d_n(E)-d_n|\le C(|E-\mu_F|+h)$.

\begin{lemma}[Phase and amplitude transport]\label{lem:fkt2-tr}\classP
There are $K_0,C$ such that for $|E-\mu_F|\le\delta_1$, every real solution $y$ and allowed sites $i<j$ of the orbit with
$d_i(E),d_j(E)\ge K_0L^{-2/3}$, with $\epsilon=\mathcal V+h(1+d_i(E)^{-3/2}+d_j(E)^{-3/2})$:
(a) $\alpha^y_j=\alpha^y_i-\sum_{i<r\le j}\vartheta_r+O(\epsilon)$; (b) $\mathcal N^y_j=\mathcal N^y_i(1+O(\epsilon))$; (c) for either endpoint $k\in\{i,j\}$,
$\sum_{i<n\le j}y_n^2=\mathcal N^y_k[\sum_{i<n\le j}w_n(E)+O(1+L\mathcal V+d_i(E)^{-1}+d_j(E)^{-1}+d_k(E)^{-3/2})]$.
\end{lemma}
\begin{proof}
On $\mathfrak B$ this is \eqref{eq:ttadiab} and part (a) of the proof of Lemma~\ref{lem:ttwkb}, with $\mathcal V$ kept; it remains to treat a stretch of a
layer with $d=d(E)\ge K_0L^{-2/3}$, say at a band-top turn ($\pi-\theta$ at a band bottom). By (L) and the simple turn,
$\bar\theta_E(t)=|t-t_*|^{1/2}\Theta(t)$ with $\Theta\in C^3$, $\Theta\ge c$, so $s_n=\sin\theta_n\asymp d_n^{1/2}$, $|\Delta\theta_n|\le Chd_n^{-1/2}$,
$|\Delta^2\theta_n|\le Ch^2d_n^{-3/2}$, $r_{n-1}/r_n=1+O(h^2)$, $\epsilon_n\le Chd_n^{-1}$. Lemma~\ref{lem:adtransport}(iii) on the sites $i<r\le j$ has $\mathfrak e\le Ch(d_i^{-3/2}+d_j^{-3/2})$
(as in Lemma~\ref{lem:turnmass}(a)), and $\sum_{i<r\le j}\theta_r-\frac12(\theta_j-\theta_i)=\sum_{i<r\le j}\vartheta_r$; this gives (a) and (b). (c): by
\eqref{eq:fkt2-E1} and (b) applied between $k$ and $n$, $y_n^2=\mathcal N^y_kw_n(1+\cos2\alpha_n)(1+O(\epsilon_n'))$ with $\epsilon_n'=\mathcal V+h(1+d_k^{-3/2}+d_n^{-3/2})$; $\sum_nw_nhd_n^{-3/2}=O(d_i^{-1}+d_j^{-1})$, $\sum_nw_n(\mathcal V+h(1+d_k^{-3/2}))=O(L\mathcal V+1+d_k^{-3/2})$, and $\sum w_n\cos2\alpha_n=O(1+d_i^{-1}+d_j^{-1})$ by Lemma~\ref{lem:adtransport}(ii) with $p_n=w_n$ ($w_n/s_n=O(d_n^{-1})$, $|w_{n+1}-w_n|/s_n$ and $w_n\epsilon_n/s_n$ are $O(hd_n^{-2})$).
\end{proof}

\begin{lemma}[Energy derivative of the Pr\"ufer angle]\label{lem:fkt2-dE}\classP
For every allowed $x$, exactly,
$\partial_E\alpha^u_x=\sum_{i\le x}u_i^2/\mathcal N^u_x+w_x\cos\alpha^u_x\sin(\alpha^u_x-\theta_x)/\sin\theta_x$; and if $d_x(E)\ge K_0L^{-2/3}$,
$\partial_E\alpha^u_x(E)=\mathcal S_x(E)+O(\Lambda_L+d_x(E)^{-3/2})$.
\end{lemma}
\begin{proof}
By \eqref{eq:wronskian} (with $E$ for $x$) the angle of $\Psi^u_x$ has $E$-derivative $-\sum_{i\le x}u_i^2/|\Psi^u_x|^2$, and $S_x^{-1}$ multiplies angular
derivatives by $|\Psi|^2/(\det S_x|Z|^2)$, $\det S_x=-r_x\sin\theta_x$: the first term. The $E$-dependence of $S_x=\operatorname{diag}(1,r_x)M(\theta_x)$ adds
$\partial_E\theta_x\,\partial_\theta\arg(M(\theta)^{-1}v)=(-w_x)(-\cos\alpha\sin(\alpha-\theta)/\sin\theta)$. For the second statement split
$\sum_{i\le x}=\sum_{i\le m}\pm\sum$ over the sites between $x$ and $m$, and use \eqref{eq:ff-mass} and Lemma~\ref{lem:fkt2-tr}(c) with $k=m$ ($d_m(E)\ge c$); on a layer $\sum w_n$ is
a Riemann sum of $L\int\bar D_E^{-1/2}$, which differs from $L\int D_E^{-1/2}$ in $\mathcal S$ by $O(1+d_x^{-1/2})$, and on $\mathfrak B$ $\sum w_n$ and $\sum\varpi_r$
differ by $O(1)$. So $\sum_{i\le x}u_i^2=\mathcal N_u[\mathcal S_x+O(\Lambda_L+d_x^{-1})]$; dividing by $\mathcal N^u_x=\mathcal N_u(1+O(\mathcal V+h(1+d_x^{-3/2})))$
(Lemma~\ref{lem:fkt2-tr}(b)) costs $O(\mathcal S_x(\mathcal V+h(1+d_x^{-3/2})))=O(\Lambda_L+d_x^{-3/2})$, and the last term is $O(w_x/\sin\theta_x)=O(d_x^{-1})$.
\end{proof}

Label the eigenvalues consecutively by $k\in\mathbb Z$ around $\mu_F$, $E_{(k)}<\mu_F$ if and only if $k\ge0$, with normalized real eigenvectors
$\varphi_{(k)}$, and put $k'=k+\frac12$. By Lemma~\ref{lem:ttwkb}(i), $c|k'|/L\le|E_{(k)}-\mu_F|\le C(1+|k|)/L$ for the levels in $[\mu_F-\delta_1,\mu_F+\delta_1]$.

\begin{lemma}[Eigenvectors at the Fermi level]\label{lem:cg-eig}\classP
For $L\ge L_0$ and $|k|\le L^{1/3}$:
\begin{enumerate}
\item[(i)] $\bigl|(E_{(k)}-\mu_F)\mathcal T+k'\pi\bigr|\le C\bigl((1+|k|)\nu_L+(1+k^2)L^{-1}\bigr)$;
\item[(ii)] with a sign $\sigma_k$ ($\sigma_k=1$ if $\varphi_{(k)}=u/\|u\|$, in particular in the gauge $\varphi_{(k)}(1)>0$ at a Dirichlet left end), for every allowed $x$ with $d_x\ge L^{-2/3}\log L$,
$\varphi_{(k)}(x)=\sigma_k\sqrt{2c_x}\bigl[\cos(\hat\alpha_x-\pi k'\tau_x)+O\bigl((1+|k|)\nu_L+(1+k^2)h(1+d_x^{-3/2})\bigr)\bigr]$;
\item[(iii)] for $L^{-2/3}\log L\le\delta\le\delta_0$, every normalized eigenvector $\varphi$ with eigenvalue in $[\mu_F-\delta_1,\mu_F+\delta_1]$ has $\sum_{T_\delta}\varphi^2\le C\sqrt\delta$, and if the eigenvalue is within $c\delta$ of $\mu_F$,
$\sum_{F_\delta}\varphi^2\le CL\e^{-c\delta^{3/2}L}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $\Theta(E)=\alpha^u_m(E)-\alpha^f_m(E)$; as in the proof of Lemma~\ref{lem:ttwkb}(c), $\Theta\in\pi\mathbb Z$ exactly at the eigenvalues,
$\Theta(E_{(k)})=\Theta(E_{(0)})-k\pi$, and by \eqref{eq:wronskian} and \eqref{eq:ff-mass} $\Theta'(E)=\mathcal T(E)+O(\Lambda_L)$, with
$\mathcal T(E)-\mathcal T=O(L|E-\mu_F|)$. From $\Theta(E_{(-1)})-\Theta(E_{(0)})=\pi$ and $\mu_F=\frac12(E_{(0)}+E_{(-1)})$, $\Theta(\mu_F)-\Theta(E_{(0)})=\frac\pi2+O(\nu_L)$, so
$-k'\pi+O(\nu_L)=\Theta(E_{(k)})-\Theta(\mu_F)=(E_{(k)}-\mu_F)[\mathcal T+O(\Lambda_L+1+|k|)]$, which is (i).

(ii) At $E=E_{(k)}$ the eigenvector is $\pm u/\|u\|$, so by \eqref{eq:fkt2-E1} $\varphi_{(k)}(x)=\pm(2\mathcal N^u_xw_x(E))^{1/2}\cos\alpha^u_x(E)/\|u\|$. \emph{Amplitude:}
$\mathcal N^u_x=\mathcal N_u(1+O(\mathcal V+h(1+d_x^{-3/2})))$ (Lemma~\ref{lem:fkt2-tr}(b), \eqref{eq:ttadiab} on $\mathfrak B$); $\|u\|^2=\mathcal N_u[\mathcal T(E)+O(\Lambda_L)]$ by
\eqref{eq:ff-mass} at both ends, since $u=\lambda f$ with $\lambda^2\mathcal N^f_m=\mathcal N_u$; and $w_x(E)/\mathcal T(E)=c_x(1+O((1+|k|)hd_x^{-1}))$, since
$\partial_E\log w_x=O(d_x^{-1})$. \emph{Phase:} $|E-\mu_F|\le C(1+|k|)h\le2CL^{-2/3}$, so $d_x(E)\asymp d_x\ge K_0L^{-2/3}$; integrating Lemma~\ref{lem:fkt2-dE} from
$\mu_F$ to $E$, with $\partial_E\mathcal S_x=O(Ld_x^{-1/2})$ (write $\bar D_E(t_*+s)=s\,e(s,E)$, $e\ge c$ smooth),
$\alpha^u_x(E)-\alpha^u_x(\mu_F)=(E-\mu_F)\mathcal T\tau_x+O((1+|k|)(\nu_L+hd_x^{-3/2})+(1+k^2)hd_x^{-1/2})$, and (i) turns $(E-\mu_F)\mathcal T\tau_x$ into
$-\pi k'\tau_x$. Finally $\alpha^u_x(\mu_F)=\hat\alpha_x+O(\mathcal V+h(1+d_x^{-3/2}))$ by Lemma~\ref{lem:fkt2-tr}(a) between $x$ and $m$ (and $\mathcal V\le\nu_L$). Since
\eqref{eq:fkt2-E1} holds without squares, one sign $\sigma_k$ serves all $x$.

(iii) By Lemma~\ref{lem:ttwkb}(ii), $\varphi(n)^2\le C\rho_n(E)/L$ at the eigenvalue $E$, and $\sum_{d_n<\delta}\rho_n(E)\le CL\sqrt\delta$ uniformly in $E$. At the site $q$
at distance $\delta/2$ from the turning point of $D_{\mu_F}$ on the forbidden side, the distance to the zero of $D_E$ is $\ge\delta/2-C|E-\mu_F|\ge\delta/4\ge C'h$ (when $|E-\mu_F|\le c\delta$), so Lemma~\ref{lem:agmon}(b) with $\varphi_0=0$ gives $|\varphi(i)|\le|\varphi(q)|\e^{-c\sqrt\delta\,(q-i)}\le\e^{-c\sqrt\delta\,(q-i)}$, and $q-i\ge\delta L/2-1$ on
$F_\delta$.
\end{proof}

\begin{lemma}[Oscillatory sums]\label{lem:mkabel}\classP
Let $\alpha_p,\dots,\alpha_{q+1}$ be real with steps $\Delta_x=\alpha_{x+1}-\alpha_x\in(-\pi,0)$ and $s_x=\sin|\Delta_x|$. For
$\sigma=\pm1$ and complex $u_p,\dots,u_q$,
$\bigl|\sum_{x=p}^qu_x\e^{2\mathrm i\sigma\alpha_x}\bigr|\le C\bigl[\max_x\frac{|u_x|}{s_x}+\sum_{x<q}\frac{|u_{x+1}-u_x|}{s_{x+1}}+\sum_{x<q}\frac{|u_x|\,|\Delta_{x+1}-\Delta_x|}{s_xs_{x+1}}\bigr]$, $C$ absolute.
\end{lemma}
\begin{proof}
With $\zeta_x=\e^{2\mathrm i\sigma\Delta_x}$ ($|\zeta_x-1|=2s_x$) and $E_x=\e^{2\mathrm i\sigma\alpha_x}/(\zeta_x-1)$, $E_{x+1}-E_x=\e^{2\mathrm i\sigma\alpha_x}+r_x$,
$|E_x|=(2s_x)^{-1}$, $|r_x|\le|\Delta_{x+1}-\Delta_x|/(2s_xs_{x+1})$ ($x<q$); sum by parts, keeping the last term $u_q\e^{2\mathrm i\sigma\alpha_q}$ apart.
\end{proof}

\begin{lemma}[Riemann sums in travel time]\label{lem:mkriemann}\classP
For $p\le q$ in $\mathfrak B_\delta$ and $f$ Lipschitz on $[\tau_{p-1/2},\tau_{q+1/2}]$ with constant $\Lambda$,
$\sum_{x=p}^qc_xf(\tau_x)=\int_{\tau_{p-1/2}}^{\tau_{q+1/2}}f\dd\tau+O((\Lambda\log\frac2\delta+\delta^{-1/2}\sup|f|)h)$, uniformly in $\delta\in[L^{-2/3}\log L,\delta_0]$.
\end{lemma}
\begin{proof}
By \eqref{eq:ff-cells} the cell $I_x$ has length $c_x+O(h^2d_x^{-3/2})$ and $|\int_{I_x}f-|I_x|f(\tau_x)|\le C\Lambda h^2d_x^{-1}$; sum over the cells, with $\sum_{x\in\mathfrak B_\delta}h\min(d_x,1)^{-s}\le C(1+\int_\delta^1t^{-s}\dd t)$ (here and below $d_x$ stands for $\min(d_x,1)$).
\end{proof}

\begin{lemma}[Matrix elements of profiles between the levels at the Fermi energy]\label{lem:ttmat}\classP
In the global class (Dirichlet and turning ends alike), with the notation of Section~\ref{sec:ff-setting} and $\nu_L=h+\mathcal V$, label the eigenvalues around $\mu_F$ by $j\in\mathbb Z$, $E_{(j)}<\mu_F$ if and only if $j\ge0$, with normalized real eigenvectors $\varphi_{(j)}$ and the signs $\sigma_j=\pm1$ of Lemma~\ref{lem:cg-eig}(ii), which
gives their WKB form on the allowed orbit ($\sigma_j=1$ in the gauge $\varphi_{(j)}(1)>0$ at a Dirichlet left end). Let $G$ be Lipschitz on $[0,1]$ with $\|G\|_\infty+\operatorname{Lip}G\le C_G$ (it may depend on $L$),
$g^G$ the diagonal matrix with $g^G_n=G(\tau_n)$ at the allowed sites and $|g^G_n|\le C_G$ at the others (beyond a turning end), and $\hat G_d=2\int_0^1G(\tau)\cos(\pi d\tau)\dd\tau$. For $|j|,|j'|\le K\le L^{1/3}$,
\[
 \bigl|\sigma_j\sigma_{j'}\langle\varphi_{(j')},g^G\varphi_{(j)}\rangle-\tfrac12\hat G_{j'-j}\bigr|\le CC_G\,\mathfrak r_K,\qquad
 \mathfrak r_K=(1+K)\mathcal V+(1+K^2)\times\begin{cases}L^{-1}&\text{two Dirichlet ends,}\\L^{-1/3}\log L&\text{a turning end.}\end{cases}
\]
In particular, for $G=\cos\pi\tau-c_{\rm cut}$ ($g^G=g$, $c_{\rm cut}=\frac12(\cos\pi\tau_{n_0}+\cos\pi\tau_{n_0+1})$, $\hat G_d=\delta_{|d|,1}-2c_{\rm cut}\delta_{d0}$) the profile $g$ acts on the levels near $\mu_F$ as half the shift,
\begin{equation}
 \bigl|\sigma_j\sigma_{j'}\langle\varphi_{(j')},g\varphi_{(j)}\rangle-\tfrac12\delta_{|j-j'|,1}+c_{\rm cut}\delta_{jj'}\bigr|\le C\mathfrak r_K .                                  \label{eq:ttshift}
\end{equation}
\end{lemma}
\begin{proof}
Let $\delta\in[L^{-2/3}\log L,\delta_0]$ at a turning end ($\mathfrak B_\delta$ of Section~\ref{sec:ff-setting} is the set of allowed sites with $d_n\ge\delta$; with two Dirichlet ends it is all of $\{1,\dots,N\}$ and there are no $T_\delta$, $F_\delta$). For the indicated indices the turning points at $E_{(j)}$ and $E_{(j')}$ move by $O(L^{-2/3})=o(\delta)$, so Lemma~\ref{lem:ttwkb}(ii) and \eqref{eq:ff-cells} give $|\varphi_{(j)}(x)|+|\varphi_{(j')}(x)|\le C\sqrt{c_x}$ on $\mathfrak B_\delta$ (also at Dirichlet ends). Thus product errors are linear in the WKB errors even when the latter are not small. By Lemma~\ref{lem:cg-eig}(ii), on $\mathfrak B_\delta$
$\varphi_{(j)}\varphi_{(j')}=\sigma_j\sigma_{j'}\,2c_x[\cos a_j\cos a_{j'}+O(\epsilon_x)]$ with $a_j=\hat\alpha_x-\pi(j+\frac12)\tau_x$ and $\epsilon_x=(1+K)\nu_L+(1+K^2)h(1+d_x^{-3/2})$, where $\nu_L=\Lambda_L/L$ and $\Lambda_L=1+L\mathcal V$,
and $2\cos a_j\cos a_{j'}=\cos(\pi d\tau_x)+\cos(2\hat\alpha_x-\pi(j+j'+1)\tau_x)$, $d=j'-j$. By $\sum_{\mathfrak B_\delta}c_x\le C$ and $\sum_{\mathfrak B_\delta}c_xd_x^{-3/2}\le C\delta^{-1}$ the errors $\epsilon_x$ contribute $CC_G[(1+K)\nu_L+(1+K^2)h\delta^{-1}]$.
The difference-angle sum $\sum c_xG(\tau_x)\cos(\pi d\tau_x)$ is $\int_0^1G\cos(\pi d\tau)\dd\tau=\frac12\hat G_d$ up to $CC_G\bigl(\sqrt\delta+((1+|d|)\log\frac2\delta+\delta^{-1/2})h\bigr)$, by Lemma~\ref{lem:mkriemann}: the cells of $\mathfrak B_\delta$ cover $[0,1]$ except for $\tau\le C\sqrt\delta$ at a turning end.
The sum-angle sum is $O(CC_G(1+K)h\delta^{-1})$ by Lemma~\ref{lem:mkabel} (the steps of $\hat\alpha$ are $-\vartheta_{x+1}$, $s_x\asymp d_x^{1/2}$, $|\Delta_{x+1}-\Delta_x|\le Chd_x^{-1/2}$, and $|u_{x+1}-u_x|\le CC_G(h^2d_x^{-3/2}+(1+K)h^2d_x^{-1})$ for $u_x=c_xG(\tau_x)\e^{-\mathrm i\pi(j+j'+1)\tau_x}$ by \eqref{eq:ff-cells}, so $\sum(|u_{x+1}-u_x|/s_{x+1}+|u_x||\Delta_{x+1}-\Delta_x|/(s_xs_{x+1}))\le CC_G\sum(h^2d_x^{-2}+(1+K)h^2d_x^{-3/2})\le CC_G(1+K)h\delta^{-1}$).
The sites of $T_\delta$ and $F_\delta$ carry at most $C_G\sqrt\delta$ and $C_GL\e^{-c\delta^{3/2}L}$, by Lemma~\ref{lem:cg-eig}(iii) and the Cauchy--Schwarz inequality ($|E_{(j)}-\mu_F|\le C(1+K)/L\le c\delta$). Take $\delta=L^{-2/3}(\log L)^2$ at a turning end; with two Dirichlet ends there is no $\delta$, $\nu_L=L^{-1}+\mathcal V$, and the sums run over all $x$. This gives the stated $\mathfrak r_K$.
\end{proof}

\begin{proposition}[Rigidity of the profile]\label{prop:rigid}\classP
In the global class (each end of the orbit a Dirichlet end or a simple turning end) let $G$ be a Lipschitz function on $[0,1]$, independent of $L$, and let $g^G$ be the diagonal matrix with $g^G_n=G(\tau_n)$ at the allowed sites and bounded
entries elsewhere (beyond a turning end), $T_G=g^GH+Hg^G$ and $\hat G_d=2\int_0^1G(\tau)\cos(\pi d\tau)\,\dd\tau$. For every fixed $d\ge2$,
\[
 \|[T_G,P]\|\ge\tfrac12(d-1)\,\omega\,|\hat G_d|-o(L^{-1}),\qquad\omega=\pi/\mathcal T\asymp L^{-1}.
\]
Hence $\|[T_G,P]\|=o(L^{-1})$ only if $G=\alpha+\beta\cos\pi\tau$; conversely, for $G=\alpha+\beta\cos\pi\tau$ and $g^G=\beta g+\alpha'$ (the profile $g$ of Definition~\ref{def:tt}, with its continuation beyond the turning ends), $[T_G,P]=\beta[T,P]$. In particular a profile vanishing at
the cut is, up to a factor, the $g$ of Definition~\ref{def:tt}, and no such profile vanishes at two interior points: for an interval
$\{n_0+1,\dots,n_1\}$ with $L(t_-+\kappa)\le n_0<n_1\le L(t_+-\kappa)$ there is no operator $g^GH+Hg^G$ with $G$ changing sign at both
ends and $\|[T_G,P]\|=o(L^{-1})$.
\end{proposition}
\begin{proof}
As in the proof of Proposition~\ref{prop:ttcomm}, $\|[T_G,P]\|=\|X\|\ge|X_{lk}|$ for every cross pair, with $X_{lk}=(y_l-x_k)\langle\varphi_l,g^G\varphi_k\rangle$.
Take $k=n_F$, $l=n_F+d$, that is $j=0$ and $j'=-d$ in the labelling of Lemma~\ref{lem:ttmat}. Then $y_l-x_k=E_l-E_{n_F+1}$, since $y_{n_F+1}=x_{n_F}$, and \eqref{eq:ttgap}
gives $y_l-x_k=(d-1)\omega(1+o(1))$ (at a turning end too, as $\mathcal V\le C_0L^{-\kappa_V}$). By Lemma~\ref{lem:ttmat} with $K=d$,
$|\langle\varphi_l,g^G\varphi_k\rangle|\ge\frac12|\hat G_d|-C\mathfrak r_d=\frac12|\hat G_d|-o(1)$ ($\hat G_{-d}=\hat G_d$). This is the lower bound. If $\hat G_d=0$ for all $d\ge2$, completeness of
$\{\cos\pi d\tau\}_{d\ge0}$ in $L^2(0,1)$ and continuity give $G=\alpha+\beta\cos\pi\tau$; then $g^G=\beta g+\alpha'$ with a constant $\alpha'$ for the continuation of $g$, so
$T_G=\beta T+2\alpha'H$ and $[T_G,P]=\beta[T,P]$, which is $O(L^{-1-\kappa_V})$ by Proposition~\ref{prop:ttcomm}. A nonconstant $\alpha+\beta\cos\pi\tau$ is
strictly monotone, so it vanishes at most once.
\end{proof}
A centred interval in a reflection-symmetric chain reduces, after
folding, to one cut in each parity sector. Each sector has its own
travel-time operator, and their common scale is the $K=2$ image-charge
scale \eqref{eq:mkscaleI}. See the symmetric intervals in
Sec.~\ref{sec:spectrum}.

\subsubsection{The far-field kernel}
For $\beta>0$ let $f_\beta(E)=(1+\e^{\beta(E-\mu_F)})^{-1}$ and $r_\beta=\Id(E\le\mu_F)-f_\beta$, so that exactly
\begin{equation}\label{eq:fkt-split}
 P=f_\beta(Y)+\sum_kr_\beta(E_{(k)})\varphi_{(k)}\varphi_{(k)}^{\mathsf T},\qquad r_\beta(E)=\frac{\operatorname{sgn}(\mu_F-E)}{1+\e^{\beta|E-\mu_F|}},\quad|r_\beta(E)|\le\e^{-\beta|E-\mu_F|}.
\end{equation}

\begin{lemma}[The smooth part is local]\label{lem:fkt-CT}\classP
Let $Y$ be a real Jacobi matrix with $0\le a_n\le a^*$ and $\beta\ge1$. For $x\ne y$,
$|f_\beta(Y)(x,y)|\le C(1+a^*\beta/|x-y|)\e^{-\pi|x-y|/(16a^*\beta)}+C2^{-|x-y|}$, $C$ absolute. For $\beta=L/(A\log L)$ and $|x-y|\ge\kappa L$ this is
$\le C_1L^{-\pi A\kappa/(16a^*)}+C2^{-\kappa L}$ with $C_1=C(1+a^*/(A\kappa\log L))$.
\end{lemma}
\begin{proof}
From $\tanh\frac s2=4s\sum_{j\ge0}(s^2+\pi^2(2j+1)^2)^{-1}$, $f_\beta(E)=\frac12-\frac2\beta\sum_{j\ge0}\frac{E-\mu_F}{(E-\mu_F)^2+\omega_j^2}$, $\omega_j=\pi(2j+1)/\beta$, so for
$x\ne y$, $f_\beta(Y)(x,y)=-\frac2\beta\sum_j\operatorname{Re}G(x,y;\mu_F+\mathrm i\omega_j)$. Combes--Thomas~\cite{CombesThomas}: $\e^{\lambda X}Y\e^{-\lambda X}-Y$ has norm
$\le2a^*(\e^\lambda-1)$; with $\e^{\lambda_j}=1+\omega_j/(8a^*)$ this is $\le\omega_j/4$, so $|G(x,y;\mu_F+\mathrm i\omega_j)|\le\frac2{\omega_j}(1+\frac{\omega_j}{8a^*})^{-|x-y|}$.
With $s_j=\omega_j/(8a^*)$, $d=|x-y|$: $(1+s)^{-d}\le\e^{-ds/2}$ for $s\le1$, giving $(1+\frac{8a^*\beta}{\pi d})\e^{-\pi d/(16a^*\beta)}$, and
$(1+s_j)^{-d}\le2^{1-d}(1+s_j)^{-1}$ for $s_j\ge1$, where $\sum_{s_j\ge1}(2j+1)^{-1}(1+s_j)^{-1}\le C$ is bounded by an absolute constant (setting $M=8a^*\beta/\pi$, the sum is at most $\sum_{2j+1\ge M}M/(2j+1)^2$ if $M>1$, and at most $\sum_{j\ge0}(2j+1)^{-2}$ if $M\le1$).
\end{proof}

\begin{lemma}[Thermal image sum]\label{lem:fkt-img}\classP
For $b>0$ let $\tilde r_{k'}=\operatorname{sgn}(k')/(1+\e^{b|k'|})$ ($k'\in\mathbb Z+\frac12$) and $F_b(u)=\sum_{k'}\tilde r_{k'}\e^{\mathrm i\pi k'u}$. For
$u\notin2\mathbb Z$, $d(u)=\operatorname{dist}(u,2\mathbb Z)$,
\[
 F_b(u)=\frac{\mathrm i}{2\sin\frac{\pi u}2}+\frac{\mathrm i\pi}b\sum_{j\in\mathbb Z}\frac{(-1)^j}{\sinh(\pi^2(2j-u)/b)},\qquad
 \Bigl|F_b(u)-\frac{\mathrm i}{2\sin\frac{\pi u}2}\Bigr|\le\frac Cb\e^{-\pi^2d(u)/b}\quad(b\le\pi^2d(u)).
\]
\end{lemma}
\begin{proof}
$s\mapsto\operatorname{sgn}(s)(1+\e^{b|s|})^{-1}\e^{\mathrm i\pi us}$ is integrable, of bounded variation and continuous on $\mathbb Z+\frac12$, so Poisson summation gives
$F_b(u)=\sum_j(-1)^j\hat r(2\pi j-\pi u)$ with, by Gradshteyn--Ryzhik 3.911.1, $\hat r(\xi)=-2\mathrm i\int_0^\infty\frac{\sin\xi s}{1+\e^{bs}}\dd s=-\frac{\mathrm i}\xi+\frac{\mathrm i\pi}{b\sinh(\pi\xi/b)}$.
The first part sums to $\frac{\mathrm i}\pi\sum_j\frac{(-1)^j}{u-2j}=\frac{\mathrm i}{2\sin(\pi u/2)}$, and $|\sinh x|\ge\frac14\e^{|x|}$ ($|x|\ge1$) bounds the second.
\end{proof}

\begin{theorem}[Far-field kernel]\label{thm:ffK}\classP
For $\kappa>0$ there is $C=C(\kappa)$ such that for $L^{-2/3}\log L\le\delta\le\delta_0$ and $x<y$ in $\mathfrak B_\delta$ with $y-x\ge\kappa L$
\[
 |P(x,y)-\cK(y,x)|\le C\sqrt{c_xc_y}\bigl(\nu_L(\log L)^2+(\log L)^3h(1+d_x^{-3/2}+d_y^{-3/2})\bigr).
\]
At fixed $\delta$ this is $\le C(L^{-1}\mathcal V(\log L)^2+(\log L)^3L^{-2})$, so $\le C(\log L)^3L^{-2}$ under (S$_2$), with Dirichlet and turning ends alike.
\end{theorem}
\begin{proof}
Take $\beta=L/(A\log L)$ in \eqref{eq:fkt-split}, $A=A(\kappa)$ large, and $b=\pi\beta/\mathcal T\asymp(A\log L)^{-1}$. (a) $|f_\beta(Y)(x,y)|\le L^{-5}$
(Lemma~\ref{lem:fkt-CT}). (b) On $\mathfrak B_\delta$, $c_x,c_y\ge cL^{-1}$ by \eqref{eq:ff-cells}, so $|\varphi(x)\varphi(y)|\le1\le CL\sqrt{c_xc_y}$. Levels with $|E-\mu_F|>\delta_1$ have $|r_\beta|\le\e^{-\beta\delta_1}\le L^{-7}$; the others have $|r_\beta(E_{(k)})|\le\e^{-c|k'|/(A\log L)}\le L^{-7}$ for $|k'|>K_L:=C'A(\log L)^2$ (taking $C'$ large), so summing over at most $N\le C_0L$ such levels contributes $O(\sqrt{c_xc_y}L^{-5})$. (c) For
$|k'|\le K_L$ ($\le L^{1/3}$), the turning points at $E_{(k)}$ move by $O(h(\log L)^2)=o(\delta)$, and Lemma~\ref{lem:ttwkb}(ii) gives $|\varphi_{(k)}(x)|\le C\sqrt{c_x}$ and similarly at $y$ by \eqref{eq:ff-cells}. With this bound, Lemma~\ref{lem:cg-eig}(ii) gives (without requiring the pointwise WKB error to be small) $\varphi_{(k)}(x)\varphi_{(k)}(y)=2\sqrt{c_xc_y}[\cos a_k(x)\cos a_k(y)+O(\epsilon_k)]$,
$a_k(x)=\hat\alpha_x-\pi k'\tau_x$, $\epsilon_k=(1+|k|)\nu_L+(1+k^2)h(1+d_x^{-3/2}+d_y^{-3/2})$, with constants independent of $\delta$; with $\sum_{k'}\e^{-c|k'|/(A\log L)}(1+|k|)^j\le C(A\log L)^{j+1}$ this costs
$O(\sqrt{c_xc_y}(\nu_L(\log L)^2+(\log L)^3h(1+d_x^{-3/2}+d_y^{-3/2})))$. (d) By Lemma~\ref{lem:cg-eig}(i), $\beta|E_{(k)}-\mu_F|=b|k'|+O(\beta h\epsilon^0_k)$ with the same sign pattern, $\epsilon^0_k=(1+|k|)\nu_L+(1+k^2)h$, so
$|r_\beta(E_{(k)})-\tilde r_{k'}|\le C\e^{-b|k'|/2}\epsilon^0_k/(A\log L)$; replacing $r_\beta(E_{(k)})$ by $\tilde r_{k'}$ costs $O(\sqrt{c_xc_y}(\nu_L\log L+(\log L)^2h))$, and extending
the sum to all $k'$ costs $O(L^{-5})$. (e) By $2\cos a\cos a'=\cos(a-a')+\cos(a+a')$ and Lemma~\ref{lem:fkt-img},
\[
 \sum_{k'}\tilde r_{k'}2\cos a_k(x)\cos a_k(y)=\operatorname{Re}\bigl[\e^{\mathrm i(\hat\alpha_x-\hat\alpha_y)}F_b(\tau_y-\tau_x)\bigr]+\operatorname{Re}\bigl[\e^{\mathrm i(\hat\alpha_x+\hat\alpha_y)}\overline{F_b(\tau_x+\tau_y)}\bigr]
 =\frac{\cK(y,x)}{\sqrt{c_xc_y}}+O\bigl(\tfrac1b\e^{-\pi^2c/b}\bigr),
\]
since $\tau_y-\tau_x\ge c\kappa$ and $\tau_x+\tau_y\in[c\kappa,2-c\kappa]$; and $\frac1b\e^{-\pi^2c/b}\le L^{-5}$ for $A$ large.
\end{proof}
The proof shows why the images survive: the kernel is the half-integer mode sum on $\Gamma$, the $\cos(a-a')$ term the direct chord, the $\cos(a+a')$
term its image under $u\mapsto-u$; an end of the orbit changes only the phase origin, not the quantization $k+\frac12$ (the mid-gap condition).

\subsubsection{The far-field covariance}
\begin{lemma}[The far-field integral]\label{lem:mkint}\classP
For $0<a<b<1$,
$\displaystyle\int_0^a\!\!\dd\tau'\!\int_b^1\!\!\dd\tau\,\frac18\Bigl[\frac1{\sin^2\frac{\pi(\tau-\tau')}2}+\frac1{\sin^2\frac{\pi(\tau+\tau')}2}\Bigr]=\frac1{2\pi^2}\log\frac{\sin\frac{\pi(a+b)}2}{\sin\frac{\pi(b-a)}2}$.
\end{lemma}
\begin{proof}
$\int_b^1\csc^2\frac{\pi(\tau\mp\tau')}2\dd\tau=\frac2\pi[\cot\frac{\pi(b\mp\tau')}2\mp\tan\frac{\pi\tau'}2]$ (as $\cot\frac{\pi(1\mp\tau')}2=\pm\tan\frac{\pi\tau'}2$); the $\tan$
terms cancel in the sum, and $\int_0^a[\cot\frac{\pi(b-\tau')}2+\cot\frac{\pi(b+\tau')}2]\dd\tau'=\frac2\pi\log\frac{\sin\frac{\pi(a+b)}2}{\sin\frac{\pi(b-a)}2}$.
\end{proof}

\begin{proposition}[Far-field covariance]\label{prop:mkcov}\classP
For cuts $i<j$ of a $K$-cut configuration (Definition~\ref{def:mkconfig}),
\[
 \mathrm{Cov}_{ij}=\sum_{x\le n_i<n_j<y}P(x,y)^2=\frac1{2\pi^2}\log\frac{\sin\frac{\pi(\tau_i+\tau_j)}2}{\sin\frac{\pi(\tau_j-\tau_i)}2}+O\bigl(L^{-1/3}\log L+\mathcal V(\log L)^2\bigr),
\]
uniformly over configurations with separations $\ge\kappa L$ (in particular $O(L^{-1/3}\log L)$ under (S$_2$) or whenever $\kappa_V>\frac13$); with two Dirichlet ends the error is $O(L^{-1}(\log L)^3+\mathcal V(\log L)^2)$ ($O(L^{-1}(\log L)^3)$ under (S$_2$)).
\end{proposition}
\begin{proof}
Let $\delta=L^{-2/3}(\log L)^2$ with a turning end ($\delta=\delta_0$ with two Dirichlet ends); for $L\ge L_0$ the cuts lie in $\mathfrak B_\delta$, and all constants
below depend only on $\kappa$ and the class constants. \emph{Pairs off the bulk.} If $x\in T_\delta$ (or $y\in T_\delta$), Lemma~\ref{lem:kd}
($i=0$) gives $|P(x,y)|\le C\sqrt{\rho_x\rho_y}/(\kappa L)$, and $\sum_{T_\delta}\rho\le CL\sqrt\delta$, $\sum\rho\le CL$: these pairs give $\le C\kappa^{-2}\sqrt\delta$.
If $x\in F_\delta$ (or $y$), split $P$ by \eqref{eq:fkt-split} with $\beta=L/(A\log L)$ and $K_L=C'A(\log L)^2$ as in the proof of Theorem~\ref{thm:ffK}: the entries of $f_\beta(Y)$ are $\le L^{-5}$ (Lemma~\ref{lem:fkt-CT}), and
$\|\Id_{F_\delta}r_\beta(Y)\|_2\le\sum_k|r_\beta(E_{(k)})|\,\|\Id_{F_\delta}\varphi_{(k)}\|\le C(\log L)^2L^{1/2}\e^{-c\delta^{3/2}L}+CL^{-4}$ by Lemma~\ref{lem:cg-eig}(iii) for $|k'|\le K_L$
($|E_{(k)}-\mu_F|\le CK_L/L\le c\delta$) and by step (b) of the proof of Theorem~\ref{thm:ffK} for the others; these pairs give $O(L^{-4})$.
\emph{Bulk pairs.} By Theorem~\ref{thm:ffK}, $|\cK(y,x)|\le C\kappa^{-1}\sqrt{c_xc_y}$, $\sum_{x\in\mathfrak B_\delta}c_x\le C$ and $\sum_{x\in\mathfrak B_\delta}c_xd_x^{-3/2}\le C\sum hd_x^{-2}\le C\delta^{-1}$
(by \eqref{eq:ff-cells}), replacing $P^2$ by $\cK^2$ costs $C(\nu_L(\log L)^2+\delta^{-1}(\log L)^3h)$ in all. With $s_\mp=\sin\frac{\pi(\tau_y\mp\tau_x)}2\ge c\kappa$,
\[
 \cK^2=\frac{c_xc_y}8\Bigl[\frac1{s_-^2}+\frac1{s_+^2}\Bigr]-\frac{c_xc_y}8\Bigl[\frac{\cos2(\hat\alpha_x-\hat\alpha_y)}{s_-^2}+\frac{\cos2(\hat\alpha_x+\hat\alpha_y)}{s_+^2}\Bigr]-\frac{c_xc_y}4\,\frac{\cos2\hat\alpha_y-\cos2\hat\alpha_x}{s_-s_+}.
\]
The oscillatory terms are sums of $u(x,y)\e^{2\mathrm i(\sigma\hat\alpha_x+\sigma'\hat\alpha_y)}$, $(\sigma,\sigma')\ne(0,0)$, with $|u|\le Cc_xc_y$ and, by \eqref{eq:ff-cells},
$|u(x+1,y)-u(x,y)|\le Cc_yh^2d_x^{-3/2}$. The steps of $\hat\alpha$ are $-\vartheta_{x+1}$, so Lemma~\ref{lem:mkabel} applies on $\mathfrak B_\delta$ with $s_x\asymp d_x^{1/2}$ and
$|\Delta_{x+1}-\Delta_x|\le Chd_x^{-1/2}$ (\eqref{eq:ff-cells}). Summing first over a variable with nonzero frequency gives, for each value of the other, $\le Cc_y[h\delta^{-1}+\sum_xh^2d_x^{-2}]\le Cc_yh\delta^{-1}$,
and then $O(\delta^{-1}h)$ in all. By Lemma~\ref{lem:mkriemann} in each variable
the smooth term is the integral of Lemma~\ref{lem:mkint} over $[\tau_{\min},\tau_i]\times[\tau_j,\tau_{\max}]$ up to $O((\log\frac2\delta+\delta^{-1/2})h)$, where
$\tau_{n_i+1/2}=\tau_i$, $\tau_{n_j+1/2}=\tau_j$, and $[\tau_{\min},\tau_{\max}]$ is the $\tau$-range of $\mathfrak B_\delta$: $\tau_{\min}\le C\sqrt\delta$ at a turning end and
$\tau_{\min}=\tau_{1/2}=O(h)$ at a Dirichlet end, likewise $1-\tau_{\max}$. The integrand is $\le C\kappa^{-2}$, so this integral is that of Lemma~\ref{lem:mkint}
($a=\tau_i$, $b=\tau_j$) up to $C\kappa^{-2}\sqrt\delta$. In all the error is $O(\sqrt\delta+\nu_L(\log L)^2+\delta^{-1}(\log L)^3h)$, which is $O(L^{-1/3}\log L+\mathcal V(\log L)^2)$
(the terms $\sqrt\delta$ and $\delta^{-1}(\log L)^3h$ meet at $\delta=L^{-2/3}(\log L)^2$). With two Dirichlet ends there are no pairs off the bulk, $\tau_{\min},1-\tau_{\max}=O(h)$ and $\nu_L=h+\mathcal V$, so it is $O(h(\log L)^3+\mathcal V(\log L)^2)$.
\end{proof}
Only the far field enters: the images through $s_+$, and the phases not at all.

\subsubsection{The separation of cuts}
Fix any cutoff $\delta_L\in[L^{-2/3}(\log L)^2,\delta_0]$ (chosen in Theorem~\ref{thm:cgh}(iii) below) and put $\mathfrak B_L=\mathfrak B_{\delta_L}$. The \emph{dictionary} $\bar J:\mathcal H\to\ell^2(\{1,\dots,N\})$ and the doubled sets are
\[
 (\bar Jf)(x)=c_x^{-1/2}\Bigl[\e^{\mathrm i\hat\alpha_x}\int_{-I_x}f+\e^{-\mathrm i\hat\alpha_x}\int_{I_x}f\Bigr]\ (x\in\mathfrak B_L),\qquad(\bar Jf)(x)=0\ (x\notin\mathfrak B_L),\qquad
 \tilde S=\bigcup_{x\in S\cap\mathfrak B_L}(I_x\cup-I_x):
\]
$(\bar Jf)(x)$ is the cell average of $\sqrt{c_x}[\e^{\mathrm i\hat\alpha_x}f(-\tau_x)+\e^{-\mathrm i\hat\alpha_x}f(\tau_x)]$, the right-moving envelope $f(\tau)$ and the left-moving one
$f(-\tau)$ of a wave at the Fermi level.

\begin{lemma}[Dictionary: boundedness and locality]\label{lem:cg-J}\classP
For $L\ge L_0$, $\|\bar J\|\le2$, and $\Id_S\bar J=\bar J\Id_{\tilde S}$ for every $S\subset\{1,\dots,N\}$.
\end{lemma}
\begin{proof}
$|(\bar Jf)(x)|^2\le\frac{2|I_x|}{c_x}\int_{I_x\cup-I_x}|f|^2$, the sets $\pm I_x\subset\Gamma$ are disjoint up to null sets (all $I_x\subset(0,1)$), and $|I_x|\le2c_x$ for $L\ge L_0$ by
\eqref{eq:ff-cells}. $(\bar Jf)(x)$ depends only on $f|_{\pm I_x}$.
\end{proof}

\begin{lemma}[Strong intertwining, with a rate]\label{lem:cg-strong}\classP
For $|k|\le K_L:=\lfloor L^{1/3}\rfloor$ and $L\ge L_0$,
\[
 \|\bar Je_k-\sigma_k\varphi_{(k)}\|\le C\delta_L^{1/4}+C(1+k^2)\bigl(\nu_L+h\delta_L^{-5/4}\bigr),
\]
and $\le C(1+k^2)\nu_L$ with two Dirichlet ends. In particular $\|\bar Je_k-\sigma_k\varphi_{(k)}\|\to0$ for each $k$ whenever $\delta_L\to0$ and $h\delta_L^{-5/4}\to0$, so $\|(P\bar J-\bar J\Pi)f\|\to0$ and $\langle\bar Jf,\bar Jg\rangle\to\langle f,g\rangle$ for all $f,g\in\mathcal H$.
\end{lemma}
\begin{proof}
By \eqref{eq:ff-cells} and the midpoint rule, $(\bar Je_k)(x)=\sqrt{2c_x}\cos(\hat\alpha_x-\pi k'\tau_x)+O(\sqrt{c_x}(1+k^2)h(1+d_x^{-1}))$ on $\mathfrak B_L$. With
Lemma~\ref{lem:cg-eig}(ii), $c_x\le Chd_x^{-1/2}$ and $\sum_{\mathfrak B_L}c_xd_x^{-3}\le C\delta_L^{-5/2}$,
$\|\Id_{\mathfrak B_L}(\bar Je_k-\sigma_k\varphi_{(k)})\|^2\le C(1+k^2)^2(\nu_L^2+h^2\delta_L^{-5/2})$, and $\|\Id_{\mathfrak B_L^c}\varphi_{(k)}\|^2\le C\delta_L^{1/2}+CL\e^{-c\delta_L^{3/2}L}$ by
Lemma~\ref{lem:cg-eig}(iii), while $\bar Je_k=0$ off $\mathfrak B_L$; this is the bound. With two Dirichlet ends every site is allowed with $d_x=\infty$, the layer terms vanish and
$d_x^{-3/2}$ is replaced by $1$ (giving $C(1+k^2)\nu_L$, with $\nu_L=h+\mathcal V$). Since $P\varphi_{(k)}=\Id_{k\ge0}\varphi_{(k)}$, $(P\bar J-\bar J\Pi)e_k=(P-\Id_{k\ge0})(\bar Je_k-\sigma_k\varphi_{(k)})\to0$, and
$\langle\bar Je_j,\bar Je_k\rangle\to\delta_{jk}$. Both extend to all $f,g$ by density of the span of the $e_k$ and $\|\bar J\|\le2$ (each $f$ in the span involves
finitely many $k$).
\end{proof}

\begin{lemma}[The far-field block]\label{lem:cg-Z}\classP
For a separated pair, with $Z_{c,L}=\Id_{\tilde X}\Pi\Id_{\tilde Y}$ and $L\ge L_0$: $(\tilde X,\tilde Y)$ is a continuum pair with $M=2K$ arcs and $\delta=c\kappa$, and
\[
 \|Z-\bar JZ_{c,L}\bar J^*\|_1\le\varepsilon_L:=C\bigl(\delta_L^{1/4}\log L+\nu_L(\log L)^2+(\log L)^3h\delta_L^{-5/4}\bigr),\qquad\|Z\|_1\le C .
\]
With two Dirichlet ends, $\varepsilon_L:=C(\nu_L(\log L)^2+(\log L)^3L^{-1})$.
\end{lemma}
\begin{proof}
$X\cap\mathfrak B_L$ is a union of at most $K$ segments, each giving two arcs $\pm I$ of $\Gamma$; for $x\in X\cap\mathfrak B_L$, $y\in Y\cap\mathfrak B_L$,
$|\tau_x-\tau_y|\ge c\kappa$ and $\tau_x+\tau_y\in[c\kappa,2-c\kappa]$, so the cells $\pm I_x$, $\pm I_y$ are at distance $\ge c\kappa$ on $\Gamma$. Split $Z$ by
\eqref{eq:fkt-split} with $\beta=L/(A\log L)$ and the thermal cutoff $K_L^{\rm ff}=C'A(\log L)^2$ of Theorem~\ref{thm:ffK}, distinct from the mode cutoff in Lemma~\ref{lem:cg-strong}. (a) $\|\Id_Xf_\beta(Y)\Id_Y\|_1\le\sum_{x,y}|f_\beta(Y)(x,y)|\le N^2L^{-5}$ (Lemma~\ref{lem:fkt-CT}). (b) The levels with
$|E-\mu_F|>\delta_1$ or $|k'|>K_L^{\rm ff}$ give trace norm $\le CL^{-6}$ (each restricted eigenvector outer product has trace norm at most one, and there are $O(L)$ levels with weights at most $L^{-7}$). (c) For $|k'|\le K_L^{\rm ff}$ let $\tilde\varphi_k=\Id_{\mathfrak B_L}\sigma_k\sqrt{2c}\cos(\hat\alpha-\pi k'\tau)$; by
Lemma~\ref{lem:cg-eig}(ii), (iii), $\|\varphi_{(k)}-\tilde\varphi_k\|\le C(\delta_L^{1/4}+(1+|k|)\nu_L+(1+k^2)h\delta_L^{-5/4})$ and $\|\tilde\varphi_k\|\le2$, so with
$\|uv^{\mathsf T}\|_1=\|u\|\|v\|$ replacing $\varphi_{(k)}$ by $\tilde\varphi_k$ costs $C(\delta_L^{1/4}\log L+\nu_L(\log L)^2+(\log L)^3h\delta_L^{-5/4})$ in trace norm. (d)
Replace $r_\beta(E_{(k)})$ by $\tilde r_{k'}$ and extend to all $k'$, as in step (d) of the proof of Theorem~\ref{thm:ffK} (cost $C(\nu_L\log L+(\log L)^2h)$). By
Lemma~\ref{lem:fkt-img} the result is, up to trace norm $N^2L^{-5}$, the matrix $\mathcal K_{XY}$ of $\cK$ on $(X\cap\mathfrak B_L)\times(Y\cap\mathfrak B_L)$ (zero
elsewhere). (e) Expand $Z_{c,L}=\sum_{\alpha,n}|a_{\alpha,n}\rangle\langle b_{\alpha,n}|$ as in the proof of Lemma~\ref{lem:sr-nuc}, starting from a uniform partition of $\Gamma$ into $M_0=\lceil10/\delta\rceil$ arcs $J_\alpha$ (with $\pm1$ as a node) and snapping each partition node that falls in the interior of a cell $\pm I_y$ ($y\in\mathfrak B_L$) to the nearest endpoint of that cell (leaving nodes outside $\bigcup_{y\in\mathfrak B_L}(\pm I_y)^\circ$, including $\pm1$, untouched). Every moved node shifts by at most $\frac12\max_{\mathfrak B_L}|I_y|\le Ch\delta_L^{-1/2}\ll\delta$, so every $J_\alpha$ keeps length in $[\frac16\delta,\frac14\delta]$, and every cell $\pm I_y$, $y\in\mathfrak B_L$, lies inside a single $J_\alpha$ up to endpoints. Retain only the arcs $J_\alpha$ whose intersection with $\tilde Y$ has positive measure: for these, $\operatorname{dist}(\tilde X,J_\alpha)\ge\delta-|J_\alpha|\ge3\delta/4$, giving rescaled distance $\ge6$ as in Lemma~\ref{lem:sr-nuc}. Here $a_{\alpha,n}=\Id_{\tilde X}c_{\alpha,n}$ and $b_{\alpha,n}=\Id_{\tilde Y\cap J_\alpha}p_{\alpha,n}$ with $\|c_{\alpha,n}\|_{C^1(\tilde X)}\le C7^{-n}$ and $\|p_{\alpha,n}\|_{C^1(J_\alpha)}\le C(n+1)^{5/2}$. Define the point-evaluation vectors $\tilde a_{\alpha,n}(x)=\sqrt{c_x}\sum_{\sigma=\pm}\e^{\mathrm i\sigma\hat\alpha_x}c_{\alpha,n}(-\sigma\tau_x)$ on $X\cap\mathfrak B_L$ and $\tilde b_{\alpha,n}(y)=\sqrt{c_y}\sum_{\sigma'=\pm}\e^{\mathrm i\sigma'\hat\alpha_y}\Id_{J_\alpha}(-\sigma'\tau_y)p_{\alpha,n}(-\sigma'\tau_y)$ on $Y\cap\mathfrak B_L$, so that $\sum_{\alpha,n}|\tilde a_{\alpha,n}\rangle\langle\tilde b_{\alpha,n}|=\mathcal K_{XY}$ by \eqref{eq:ff-K}. For any $f\in C^1$ on $\sigma I_x$, \eqref{eq:ff-cells} gives $|c_x^{-1/2}\int_{\sigma I_x}f-\sqrt{c_x}f(\sigma\tau_x)|\le C\sqrt{c_x}h(1+d_x^{-1})\|f\|_{C^1}$; summing squares over $\mathfrak B_L$ ($\sum_{\mathfrak B_L}c_x(1+d_x^{-1})^2\le C\delta_L^{-3/2}$) gives $\|\bar Ja_{\alpha,n}-\tilde a_{\alpha,n}\|\le C\|c_{\alpha,n}\|_{C^1}h\delta_L^{-3/4}$ and similarly for $b_{\alpha,n}$. Since $\||u\rangle\langle v|\|_1=\|u\|\|v\|$ and $\sum_{\alpha,n}7^{-n}(n+1)^{5/2}\le C$, this yields $\|\bar JZ_{c,L}\bar J^*-\mathcal K_{XY}\|_1\le Ch\delta_L^{-3/4}$, which is absorbed into $(\log L)^3h\delta_L^{-5/4}$.
Adding gives the stated error bound. With two Dirichlet ends every site is in $\mathfrak B_L$ with $d_x=\infty$, the layer terms vanish and step (e) gives $O(h)$, so $\varepsilon_L\le C(\nu_L(\log L)^2+(\log L)^3L^{-1})$. To bound $\|Z\|_1$ uniformly, use the error estimate just proved with the particular cutoff $\delta_L=L^{-1/3}$ (in the allowed range for large $L$). For this choice $\varepsilon_L=o(1)$, and $\|Z\|_1\le4\|Z_{c,L}\|_1+\varepsilon_L\le C$ by Lemma~\ref{lem:cg-sv}. Since $Z$ is independent of the dictionary cutoff, this bound holds for every cutoff in the statement.
\end{proof}

\begin{definition}[Chiral dictionary class]\label{def:cg-dict}
Fix $M\ge1$, $\delta>0$. A \emph{chiral continuum} is $(\Gamma,\Pi,\mathcal C)$: $\Gamma$ a finite disjoint union of circles with arc length, $\Pi$ an
orthogonal projection on $\mathcal H=L^2(\Gamma)$, and $\mathcal C$ a family of pairs $(\tilde X,\tilde Y)$ of unions of at most $M$ arcs at distance
$\ge\delta$, closed under limits of the arc endpoints, such that for every pair in $\mathcal C$ the kernel of $\Pi$ is bounded on $\tilde X\times\tilde Y$
by $C(\delta)$ and the conclusions of Lemmas~\ref{lem:cg-sv} (with rank $\le(M+1)r$) and \ref{lem:cg-cont} hold. $\Gamma=\mathbb R/2\mathbb Z$ with \eqref{eq:cg-Pi} and all
continuum pairs is one. A \emph{chiral dictionary class} $\mathfrak D$ over it is a set of tuples $(L,\Lambda,P,\bar J,\mathcal X)$, $L$ unbounded on $\mathfrak D$: $\Lambda$ a finite set, $P$ an orthogonal
projection on $\ell^2(\Lambda)$, $\bar J:\mathcal H\to\ell^2(\Lambda)$, and $\mathcal X$ a set of separated pairs $(X,Y)$ of disjoint subsets of $\Lambda$ with
assigned $\tilde X,\tilde Y\subset\Gamma$, such that, with $C_S=\Id_SP\Id_S$, $Z=\Id_XP\Id_Y$, $Z_{c,L}=\Id_{\tilde X}\Pi\Id_{\tilde Y}$ and constants
$C,a>0,M_p$ fixed on $\mathfrak D$:
\begin{enumerate}
\item[(G1)] $\|\bar J\|\le C$, $\Id_X\bar J=\bar J\Id_{\tilde X}$, $\Id_Y\bar J=\bar J\Id_{\tilde Y}$, and $(\tilde X,\tilde Y)\in\mathcal C$;
\item[(G2)] along every sequence in $\mathfrak D$ with $L\to\infty$, $\|(P\bar J-\bar J\Pi)f\|\to0$ and $\langle\bar Jf,\bar Jg\rangle\to\langle f,g\rangle$ for all $f,g\in\mathcal H$;
\item[(G3)] $\|Z-\bar JZ_{c,L}\bar J^*\|_1\le\varepsilon_L:=CL^{-a}$;
\item[(G4)] $\Tr[C_S(1-C_S)]^p\le M_p\log L$ for $S\in\{X,Y,X\cup Y\}$ and $p\in(0,\frac12]$.
\end{enumerate}
\end{definition}
The weak form (G2) is what the qualitative argument of Remark~\ref{rem:cg-qual} uses; the theorem below needs it with a rate.

\begin{definition}[Quantitative strong intertwining]\label{def:sr-G2q}
A member of a chiral dictionary class over $(\mathbb R/2\mathbb Z,\Pi)$ with $\|\bar J\|\le2$ satisfies \emph{(G2q) with $(\varepsilon_1,\varepsilon_2,K_L)$} if there are orthonormal
$\varphi_{(k)}\in\ell^2(\Lambda)$, $|k|\le K_L$, with $P\varphi_{(k)}=\Id_{k\ge0}\varphi_{(k)}$, and signs $\sigma_k$, such that $\|\bar Je_k-\sigma_k\varphi_{(k)}\|\le\varepsilon_1+(1+k^2)\varepsilon_2$.
For $0<a<\frac12$ put
\[
 \eta_a=\min_{1\le K_*\le K_L}\Bigl[\varepsilon_1(2K_*+1)^{1/2}+\varepsilon_2(2K_*+1)^{1/2}(1+K_*^2)+K_*^{-a}\Bigr],\qquad\tilde\varepsilon_a=\varepsilon_L+\eta_a,
\]
with $\varepsilon_L$ of (G3). If $\varepsilon_1,\varepsilon_2\to0$ and $K_L\to\infty$, (G2q) implies (G2) (proof of Lemma~\ref{lem:cg-strong}).
\end{definition}

\begin{theorem}[Separation of cuts]\label{thm:cgh}\classP
Let a member of a chiral dictionary class over $(\mathbb R/2\mathbb Z,\Pi)$ satisfy (G1) with $\|\bar J\|\le2$, (G2q), (G3) and (G4), and let $(X,Y)$ be one of its separated pairs. With
$D_L$ and $\langle\cdot\rangle$ of \eqref{eq:cg-weight} put $R(f)=D_L(f)+2\langle f\rangle\|Z\|_2^2$, and write $\log_+x=\max(0,\log x)$. Fix any $p\in(2,\infty)$ and put $a_p=\frac12-\frac1p\in(0,\frac12)$. The constants $C$ depend only on $M$, $\delta$, $p$ and the constants of (G1)--(G4) and, in (ii), on $r$, $\alpha$, the bounds on the weight and its jump, and the chosen exponent $\beta$.
\begin{enumerate}
\item[(i)] $\|Z\|_1\le C$ and $\bigl|\|Z\|_2^2-\|Z_{c,L}\|_2^2\bigr|\le C\tilde\varepsilon_{a_p}$.
\item[(ii)] Let $h$ be \emph{slit-analytic}: for some $0<r\le\frac14$ and $0<\alpha\le1$, $h$ is continuous on $[0,1]$, holomorphic and bounded on the $r$-neighbourhood of $[0,1]$ cut along $(-r,0]\cup[1,1+r)$, with boundary values on the two sides of the slits, and its jump across the cuts is at most a constant times $\operatorname{dist}(x,\{0,1\})^\alpha$. Then, with $\tilde\varepsilon=\tilde\varepsilon_{a_p}$, for every $0<\beta<\beta_*(r,\alpha,p)$ of Theorem~\ref{thm:sr-main}(d),
\[
 \Tr h(C_{X\cup Y})=\Tr h(C_X)+\Tr h(C_Y)-2\langle h\rangle\|Z\|_2^2+R(h),\qquad|R(h)|\le C\,\tilde\varepsilon^{\beta}\bigl(1+\log_+\tfrac1{\tilde\varepsilon}\bigr)^5\log L .
\]
This covers the counting statistics $g_\theta$ ($|\theta|\le\pi-\eta$), the R\'enyi weights $H_n$ for every real $n>0$ and the charged-moment and symmetry-resolved weights (Corollary~\ref{cor:sr-gtheta}, Lemmas~\ref{lem:sr-renyi-slit}, \ref{lem:sr-symres-slit}).
\item[(iii)] \emph{The chain.} In the setting of Section~\ref{sec:ff-setting} (the full global class, without (S$_2$)), for each $a\in(0,\frac12)$ the chains of the class and their separated pairs ($M=2K$, $\delta=c\kappa$), with $\delta_L=L^{-(2+4a)/(5+6a)}$, are such members with
$\tilde\varepsilon_a\le CL^{-\gamma_a}$, where
\[
 \gamma_a=\min\Bigl(\frac a{5+6a},\,\frac{a\kappa_V}{\frac52+a}\Bigr)\qquad\Bigl(\gamma_a=\min\Bigl(\frac a3,\,\frac{a\kappa_V}{\frac52+a}\Bigr)\text{ with two Dirichlet ends}\Bigr).
\]
In particular, under (S$_2$) ($\kappa_V=1$), $\gamma_a=\frac a{5+6a}$ ($\frac1{26}$ at $a=\frac14$, approaching $\frac1{16}$ as $a\uparrow\frac12$) at a turning end, and $\gamma_a=\frac a3$ ($\frac1{12}$ at $a=\frac14$, approaching $\frac16$ as $a\uparrow\frac12$) with two Dirichlet ends.
Hence, uniformly over chains, separated pairs and slit-analytic $h$ with given $r$, $\alpha$ and bounds, for every $p\in(2,\infty)$ and every $0<\beta<\beta_*(r,\alpha,p)$,
\[
 \begin{aligned}
 |R(h)|&\le CL^{-b}(\log L)^6,\qquad b=\beta\,\gamma_{a_p},\\
 \bigl|\|Z\|_2^2-\|Z_{c,L}\|_2^2\bigr|&\le CL^{-\gamma_{a_p}}
 \end{aligned}
\]
(so the second error is $O(L^{-\gamma})$ for every $\gamma<\min(\frac1{16},\frac{\kappa_V}6)$, or $\gamma<\min(\frac16,\frac{\kappa_V}6)$ with two Dirichlet ends).
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{(iii).} For the chains, (G1) is Lemmas~\ref{lem:cg-J} and \ref{lem:cg-Z} ($(\tilde X,\tilde Y)$ is a continuum pair with $M=2K$, $\delta=c\kappa$), (G3) is Lemma~\ref{lem:cg-Z}, and (G2q) is Lemma~\ref{lem:cg-strong}
with $\varepsilon_1=C\delta_L^{1/4}$, $\varepsilon_2=C(\nu_L+h\delta_L^{-5/4})$, $K_L=\lfloor L^{1/3}\rfloor$, the $\varphi_{(k)}$ being the eigenvectors at the Fermi level. (G4) is Proposition~\ref{prop:FMjacobi}
with $b\le4K$: $\gamma_F\le CL$, since consecutive levels at $\mu_F$ are $\ge c/L$ apart (Lemma~\ref{lem:ttwkb}(i)) and $\|Y\|\le3C_0$. For $0<a<\frac12$, take $\delta_L=L^{-(2+4a)/(5+6a)}$ and $K_*=\lfloor\min(L^{1/(5+6a)},L^{\kappa_V/(5/2+a)})\rfloor\le K_L$ in $\eta_a$:
$\varepsilon_1K_*^{1/2}\le CL^{-a/(5+6a)}$, $\varepsilon_2K_*^{5/2}\le C(L^{-a\kappa_V/(5/2+a)}+L^{-a/(5+6a)})$ and $K_*^{-a}\le CL^{-\gamma_a}$, while in Lemma~\ref{lem:cg-Z} the three terms of $\varepsilon_L$ have exponents $\frac{1+2a}{10+12a}>\frac a{5+6a}$, $\kappa_V>\frac{a\kappa_V}{5/2+a}$ and $\frac{5+2a}{10+12a}>\frac a{5+6a}$, so $\varepsilon_L\le CL^{-\gamma_a}$ as well. With two Dirichlet ends $\varepsilon_1=0$, $\varepsilon_2=C\nu_L$, $\varepsilon_L\le C(\nu_L(\log L)^2+(\log L)^3L^{-1})$, and $K_*=\lfloor\min(L^{1/3},L^{\kappa_V/(5/2+a)})\rfloor$ gives $\tilde\varepsilon_a\le CL^{-\gamma_a}$.
Insert in (i), (ii): since $x\mapsto x^\beta(1+\log_+\frac1x)^5$ is increasing on $(0,x_0(\beta)]$, bounding $\tilde\varepsilon_{a_p}\le CL^{-\gamma_{a_p}}$ gives $|R(h)|\le CL^{-\beta\gamma_{a_p}}(\log L)^6$ for large $L$.

\emph{(i), (ii).} The doubled pair is a continuum pair at every $L$, so no limit of arc endpoints is taken; the estimates are uniform over continuum pairs of at most $M$ arcs at distance $\ge\delta$, however short the arcs.
\emph{Step 0.} $\|Z\|_1\le C^2\|Z_{c,L}\|_1+\varepsilon_L\le C'$ by (G1), (G3) and Lemma~\ref{lem:cg-sv}, so $C_{X\cup Y}-C_X\oplus C_Y$ has trace norm $\le2C'$ and Lemma~\ref{lem:traceperturb} gives
\begin{equation}\label{eq:cgh-lip}
 |D_L(f)|\le C\sup_{[0,1]}|f'|\qquad(f\in C^1[0,1]);
\end{equation}
with \eqref{eq:cg-weightbound}, $R$ is continuous in the norm $\sup|f'|$.
The remaining argument is chain independent and proved in Section~\ref{sec:sr}: it compares the lattice and continuum traces using the nuclear BV representation, the quantitative intertwining and the second-order Duhamel identities, then applies the continuum gluing identity. Theorem~\ref{thm:sr-main}(a) gives (i) at $n=2$, and (d) gives (ii).
\end{proof}

\begin{remark}[Exponents]\label{rem:cg-exp}
Part (ii) holds for every admissible weight as well, with a smaller exponent (Ref.~\cite{companion}). Weights analytic near $[0,1]$ and the counting statistics, integer R\'enyi weights, von Neumann and general R\'enyi weights have better explicit exponents, with $\tilde\varepsilon_{a_p}\le CL^{-\gamma_{a_p}}$ for the chain: Theorem~\ref{thm:sr-main}(b)--(d) and Corollaries~\ref{cor:sr-gtheta}, \ref{cor:sr-renyi}.
\end{remark}

\begin{remark}[Without a rate]\label{rem:cg-qual}
If only the qualitative (G2) holds, the separation of cuts has the form $o(1)$: for a member with (G1)--(G4), $D_L(f)=-2\langle f\rangle\|Z\|_2^2+o(1)$ uniformly for $f$ in a compact subset of $C^1[0,1]$ (every $f\in C^1[0,1]$, in particular every $g_\theta$, $|\theta|\le\pi-\eta$),
$\|Z\|_2^2=\|Z_{c,L}\|_2^2+o(1)$, and $\Tr h(C_{X\cup Y})=\Tr h(C_X)+\Tr h(C_Y)-2\langle h\rangle\|Z\|_2^2+o(1)$ uniformly over the admissible $h$ with given constants. The proof is a compactness argument: along a subsequence the arcs of the doubled pair converge, the identity $D_L(p)\to D_c(p)$ of Lemma~\ref{lem:cg-cont} is proved
word by word for polynomials $p$ from the strong convergence (G2), $C^1$ functions are approximated by polynomials with \eqref{eq:cgh-lip}, and admissible weights are split dyadically at the edges, where (G3) and (G4) bound the pieces. It is needed for $C^1$ weights that are not admissible and for instances without a rate
(spherical shells).
\end{remark}
For a $K$-cut configuration, (ii) is the separation of cuts \eqref{eq:mkcg}; $\tilde h(t)=h(1-t)$ is slit-analytic with the same constants and $\langle\tilde h\rangle=\langle h\rangle$.

\begin{corollary}[Mutual information of separated unions]\label{cor:cg-mi}\classP
Let $(X,Y)$ be a separated pair, $X=\bigcup_j\{a_j+1,\dots,b_j\}$, $Y=\bigcup_k\{c_k+1,\dots,d_k\}$. Give an interior link $(n,n+1)$ the position $u_n=\tau_{n+1/2}$ on $\Gamma$, and put $u_0=0$, $u_N=1$ for the physical chain boundaries,
a left end of a segment ($n=a_j$ or $c_k$) the sign $\varepsilon=-1$ and a right end the sign $+1$, and let $E_X$, $E_Y$ be the sets of pairs $(u_n,\varepsilon)$ of
the ends of $X$, $Y$ with $u_n\in(0,1)$ (an end with $u_n\in\{0,1\}$ contributes nothing). Put
\[
 \Lambda(X,Y)=\sum_{(u,\varepsilon)\in E_X}\ \sum_{(u',\varepsilon')\in E_Y}\varepsilon\varepsilon'\log\Bigl|\frac{\sin\frac{\pi(u-u')}2}{\sin\frac{\pi(u+u')}2}\Bigr| .
\]
Then, with $Z=\Id_XP\Id_Y$,
\[
 \|Z\|_2^2=\frac1{2\pi^2}\Lambda(X,Y)+O\bigl(L^{-1/3}\log L+\mathcal V(\log L)^2\bigr)\qquad\bigl(O(L^{-1}(\log L)^3+\mathcal V(\log L)^2)\text{ with two Dirichlet ends}\bigr)
\]
if every end of a segment that is a link ($1\le n\le N-1$) satisfies condition (C) of Definition~\ref{def:globalclass}, that is, lies at distance $\ge\kappa L$ from the ends of the orbit (this holds, for instance, for every pair whose
ends are the cut links of a configuration of Definition~\ref{def:mkconfig}); for a general separated pair the error is $O(L^{-\gamma})$ for every $\gamma<\min(\frac1{16},\frac{\kappa_V}6)$ ($\gamma<\min(\frac16,\frac{\kappa_V}6)$ with two Dirichlet ends). For every admissible and slit-analytic $h$ (Theorem~\ref{thm:cgh}(ii)),
$\Tr h(C_X)+\Tr h(C_Y)-\Tr h(C_{X\cup Y})=\frac{\langle h\rangle}{\pi^2}\Lambda(X,Y)+O(L^{-b'})$ for every $b'<b$, $b>0$ as in Theorem~\ref{thm:cgh}(iii). In particular, for every $n>0$ the R\'enyi mutual information is
$I_n(X{:}Y)=S^{(n)}_X+S^{(n)}_Y-S^{(n)}_{X\cup Y}=\frac{1+n^{-1}}6\Lambda(X,Y)+O(L^{-b_n})$, $b_n>0$. For two segments with cut positions $a<b<c<d$,
$\Lambda=\log\frac{\eta(a,b;c,d)}{\eta(a,b;-c,-d)}$, $\eta(p,q;r,t)=\frac{[p,r][q,t]}{[p,t][q,r]}$, $[u,u']=|\sin\frac{\pi(u-u')}2|$: the chord cross ratio on $\Gamma$ divided by the
one with the mirror images.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:cgh}(ii), (iii) the trace identity follows from the statement on $\|Z\|_2^2$ (the error of the latter, $O(L^{-\gamma_{a_p}})$, is smaller than $L^{-b}$), and with $h=H_n$ (using Theorem~\ref{thm:sr-main}(c) for $n=1$ and Lemma~\ref{lem:sr-renyi-slit} for $n\ne1$), $\langle H_n\rangle=\frac{\pi^2}6(1+\frac1n)$ gives $I_n$.

\emph{The rate, for ends satisfying (C).} Here $\|Z\|_2^2=\sum_{x\in X,y\in Y}P(x,y)^2$ is a sum over pairs of segments $I=\{a+1,\dots,b\}\subset X$, $J=\{c+1,\dots,d\}\subset Y$, at most $K^2$ of them. Put $S(p,q)=\sum_{x\le p<q<y}P(x,y)^2$ for $p<q$, and $S(p,q)=0$ if $p=0$ or $q=N$. If $b<c$ (otherwise exchange $I$ and $J$; $\Lambda$ is symmetric),
\[
 \sum_{x\in I,\,y\in J}P(x,y)^2=S(b,c)-S(b,d)-S(a,c)+S(a,d),
\]
since $\sum_{x\le p,\,y\in(c,d]}=S(p,c)-S(p,d)$ for $p=b,a$. Here $q-p\ge c-b\ge\frac12\kappa L$ for all four pairs $(p,q)$ (for large $L$), and $S(p,q)=\mathrm{Cov}_{ij}$ of Proposition~\ref{prop:mkcov} for the two cut links $n_i=p$, $n_j=q$, which satisfy (C) by assumption (an end at $0$ or $N$ is not a link and contributes $0$ on both sides). So Proposition~\ref{prop:mkcov} applies to each pair (with $\kappa/2$) and gives
$S(p,q)=\frac1{2\pi^2}\log\frac{\sin\frac{\pi(u_p+u_q)}2}{\sin\frac{\pi(u_q-u_p)}2}+O(L^{-1/3}\log L+\mathcal V(\log L)^2)$, with $u_p=\tau_{p+1/2}$, which is $-\frac1{2\pi^2}\log|\sin\frac{\pi(u_p-u_q)}2/\sin\frac{\pi(u_p+u_q)}2|$.
The signs of the four terms, $+,-,-,+$ for $(b,c),(b,d),(a,c),(a,d)$, are exactly $-\varepsilon\varepsilon'$ in $\Lambda$ (right end $b$: $\varepsilon=+1$, left end $a$: $-1$, and likewise $c$, $d$ for $\varepsilon'$). Summing over the pairs of segments gives $\|Z\|_2^2=\frac1{2\pi^2}\Lambda(X,Y)+O(L^{-1/3}\log L+\mathcal V(\log L)^2)$, with $O(L^{-1}(\log L)^3+\mathcal V(\log L)^2)$ for two Dirichlet ends by the last statement of Proposition~\ref{prop:mkcov}.

\emph{The general case.} It suffices to show $\|Z_{c,L}\|_2^2=\frac1{2\pi^2}\Lambda+O(\sqrt{\delta_L}+h)$ and to use Theorem~\ref{thm:cgh}(i), (iii) (since $\sqrt{\delta_L}=L^{-(1+2a)/(5+6a)}\ll L^{-a/(5+6a)}$ for every $a\in(0,\frac12)$). The doubled
pieces $\tilde X$, $\tilde Y$ differ from $\bigcup_j([u_{a_j},u_{b_j}]\cup[-u_{b_j},-u_{a_j}])$ and its $Y$-analogue by a set of measure $O(\sqrt{\delta_L}+h)$ (the cells off
$\mathfrak B_L$, and the first and last half-cells), on which the kernel is bounded. By \eqref{eq:cg-Pi}, $|\Pi(u,u')|^2=F''(u-u')$ with
$F(w)=-\frac1{4\pi^2}\log|\sin\frac{\pi w}2|$, so for arcs $[\alpha,\beta]$, $[\gamma,\delta]$ (lifted to $\mathbb R$)
$\int_\alpha^\beta\!\int_\gamma^\delta F''(u-u')\dd u'\dd u=\frac1{4\pi^2}\sum_{p\in\{\alpha,\beta\},q\in\{\gamma,\delta\}}\varepsilon_p\varepsilon_q\log|\sin\frac{\pi(p-q)}2|$, $\varepsilon=-1$ at a left and
$+1$ at a right end. The ends of the doubled pieces are $\pm u$ for each cut, with sign $\varepsilon$ at $+u$ and $-\varepsilon$ at $-u$; for one cut $u$ of $X$ and $u'$ of
$Y$ the four pairs give $2\varepsilon\varepsilon'[\log|\sin\frac{\pi(u-u')}2|-\log|\sin\frac{\pi(u+u')}2|]$, and an end at $u\in\{0,1\}$ gives $0$. For two segments the
terms regroup as stated.
\end{proof}
If the four cuts lie close together compared with their distance to the ends of the orbit, the image factor tends to $1$ and $\Lambda$ is the logarithm of the
Euclidean cross ratio $\frac{(c-a)(d-b)}{(d-a)(c-b)}$ of the free Dirac fermion.

\subsection{Proofs of the separation rates}\label{sec:sr}
We apply the exact continuum identity to the doubled pair
$(\tilde X,\tilde Y)$ for each $L$. The comparison is uniform even
as individual arcs shrink, provided the number of arcs is bounded
and the two sets stay separated. We expand the continuum cross block
in rank-one terms with controlled Fourier tails. Hypothesis (G2q)
then bounds the error when taking the corresponding lattice matrix
elements.

For analytic weights we sum the resulting polynomial bounds. For weights with branch cuts starting at the ends of $[0,1]$ we integrate real resolvents and use fractional transition moments near those endpoints. This covers counting statistics, every positive R\'enyi index and the symmetry-resolved weights (Theorem~\ref{thm:sr-main} and Lemmas~\ref{lem:sr-renyi-slit}, \ref{lem:sr-symres-slit}). The companion gives the rate for all admissible weights using complex resolvents and weighted Riesz bounds~\cite{companion}.
The rates hold on open chains (Theorem~\ref{thm:cgh}(iii)).

\emph{Notation.} $\Gamma=\mathbb R/2\mathbb Z\cong[-1,1)$ with $\dd u$, $\Pi$ and $e_k$ as in \eqref{eq:cg-Pi}, $\|\cdot\|_p$ the norm of $L^p(\Gamma)$,
$Q_{>K}$ the orthogonal projection onto $\overline{\rm span}\{e_k:|k|>K\}$. The $e_k$ and the kernel \eqref{eq:cg-Pi} are antiperiodic ($k'=k+\frac12$), so we extend
$f\in L^2(\Gamma)$ antiperiodically to $\tilde f$ on $\mathbb R$ ($\tilde f(u+2)=-\tilde f(u)$) and translate with the twisted shift $\tau_hf(u)=\tilde f(u-h)$, $u\in[-1,1)$; then
$\tau_he_k=\e^{-\mathrm i\pi k'h}e_k$, $\tau_h$ commutes with $\Pi$, and $\tau_h\Id_S=\Id_{S+h}\tau_h$. Put $\|f\|_{\rm BV}=\|f\|_\infty+\operatorname{Var}_{[-1,1]}\tilde f$, where the variation
counts the jump at $\pm1$ (so it exceeds $\operatorname{Var}_\Gamma f$ by at most $2\|f\|_\infty$).
For $S\subset\Gamma$ a union of at most $m$ arcs, $T_S=\Id_S\Pi\Id_S$ acting on all of $L^2(\Gamma)$. For $z\in\mathbb C\setminus[0,1]$ put $d_z=\operatorname{dist}(z,[0,1])$,
$\omega_z=1+d_z^{-1}$.
$c_p=\csc\frac\pi p$ is the norm of the Riesz projection on $L^p$ for $2\le p<\infty$ (Hollenbeck--Verbitsky~\cite{HollenbeckVerbitsky}), with $c_4=\sqrt2$; since $\Pi=\e^{\mathrm i\pi u/2}\Pi_+\e^{-\mathrm i\pi u/2}$
with $\Pi_+$ the Riesz projection onto the non-negative frequencies of $2$-periodic functions, $\|\Pi g\|_p\le c_p\|g\|_p$. Write $\log_+x=\max(0,\log x)$ and
$R(f)=D_L(f)+2\langle f\rangle\|Z\|_2^2$ with $D_L$, $\langle f\rangle$ of \eqref{eq:cg-weight}; $R$ is linear and kills $t$, and on the lattice also constants.

\subsubsection{Tail constants and the rate for the intertwining}
(G2q) and $\eta_a$, $\tilde\varepsilon_a$ are those of Definition~\ref{def:sr-G2q} for $a\in(0,\frac12)$, with $\eta=\eta_{1/4}$, $\tilde\varepsilon=\tilde\varepsilon_{1/4}$ as the $p=4$ instance. We say $u\in L^2(\Gamma)$ has \emph{tail constant $A$ of exponent $a$} if $\|u\|_2\le A$ and $\|Q_{>K}u\|_2\le AK^{-a}$ for all $K\ge1$; without
mention of the exponent, $a=\frac14$. A tail constant of exponent $a$ is one of every smaller exponent.

\begin{lemma}[Rate for the intertwining]\label{lem:sr-D2}\classP
Under (G2q), if $u,v$ have tail constants $A_u,A_v$ of exponent $a\in(0,\frac12)$, then $\|(P\bar J-\bar J\Pi)u\|\le6\eta_aA_u$ and $|\langle\bar Ju,\bar Jv\rangle-\langle u,v\rangle|\le10\eta_aA_uA_v$.
\end{lemma}
\begin{proof}
Fix $K\le K_L$ attaining $\eta_a$, let $Q=1-Q_{>K}$ and $\Phi:Q\mathcal H\to\ell^2(\Lambda)$, $\Phi e_k=\sigma_k\varphi_{(k)}$. $\Phi$ is an isometry, and $P\Phi=\Phi\Pi$ on
$Q\mathcal H$ because $P\varphi_{(k)}=\Id_{k\ge0}\varphi_{(k)}$ and $\Pi e_k=\Id_{k\ge0}e_k$. By Cauchy--Schwarz,
$\|(\bar J-\Phi)Qu\|\le\sum_{|k|\le K}|\hat u_k|\|\Delta_k\|\le\|u\|_2[\varepsilon_1(2K+1)^{1/2}+\varepsilon_2(\sum_{|k|\le K}(1+k^2)^2)^{1/2}]\le A_u\eta_a$.
Then $(P\bar J-\bar J\Pi)u=P(\bar J-\Phi)Qu-(\bar J-\Phi)Q\Pi u+(P\bar J-\bar J\Pi)Q_{>K}u$ gives the first bound ($\Pi u$ has tail constant $A_u$, $\|\bar J\|\le2$, $K^{-a}\le\eta_a$).
For the second write $\bar Ju=\Phi Qu+r_u$, $r_u=(\bar J-\Phi)Qu+\bar JQ_{>K}u$, $\|r_u\|\le3\eta_aA_u$; since $\langle\Phi Qu,\Phi Qv\rangle=\langle u,v\rangle-\langle Q_{>K}u,Q_{>K}v\rangle$,
the difference is at most $A_uA_vK^{-2a}+\|r_u\|\|\bar Jv\|+\|u\|\|r_v\|\le10\eta_aA_uA_v$ ($K^{-2a}\le K^{-a}\le\eta_a$).
\end{proof}

\subsubsection{Continuum lemmas}
\begin{lemma}[Far block with bounded variation]\label{lem:sr-nuc}\classP
For a continuum pair $(\tilde X,\tilde Y)$ ($\le M$ arcs each, distance $\ge\delta$) there are $a_i\in{\rm BV}$ supported in $\tilde X$ and $b_i\in{\rm BV}$
supported in $\tilde Y$ with $Z_c=\Id_{\tilde X}\Pi\Id_{\tilde Y}=\sum_i|a_i\rangle\langle b_i|$ and $\sum_i\|a_i\|_{\rm BV}\|b_i\|_{\rm BV}\le C(M,\delta)$, independently of the lengths of the arcs.
\end{lemma}
\begin{proof}
Cut $\Gamma$ into $M_0=\lceil8/\delta\rceil$ arcs $J_\alpha$ of length $\ell=2/M_0\in[\delta/5,\delta/4]$ (a fixed partition with $\pm1$ as a node, so that the antiperiodic kernel has no sign jump inside a $J_\alpha$; not the arcs of $\tilde Y$); if $J_\alpha$ meets $\tilde Y$ then
${\rm dist}(\tilde X,J_\alpha)\ge\frac34\delta$. Map $J_\alpha$ affinely onto $[-1,1]$; for $u\in\tilde X$ the singularities of $u'\mapsto\Pi(u,u')$ are the real points $u+2\mathbb Z$,
at rescaled distance $\ge\frac34\delta/(\ell/2)\ge6$ from $[-1,1]$, so $\Pi(u,\cdot)$ and $\partial_u\Pi(u,\cdot)$ are analytic inside the Bernstein ellipse $E_8$ (semi-major axis $\frac12(8+8^{-1})<5$) and bounded there by $C\delta^{-2}$
($|\sin\frac{\pi w}2|\ge c\,{\rm dist}(w,2\mathbb Z)$ for $|{\rm Im}\,w|\le1$). With the orthonormal Legendre polynomials $p_{\alpha,n}$ of $J_\alpha$ and
$c_{\alpha,n}(u)=\int_{J_\alpha}\Pi(u,u')p_{\alpha,n}(u')\dd u'$, Bernstein's estimate gives $|c_{\alpha,n}|+|c_{\alpha,n}'|\le C(\delta)(n+1)^{1/2}8^{-n}\le C'(\delta)7^{-n}$ on $\tilde X$, and
$\Pi(u,u')=\sum_nc_{\alpha,n}(u)p_{\alpha,n}(u')$ uniformly on $\tilde X\times J_\alpha$. Put $a_{\alpha,n}=\Id_{\tilde X}c_{\alpha,n}$ and $b_{\alpha,n}=\Id_{\tilde Y\cap J_\alpha}p_{\alpha,n}$; then
$Z_c=\sum_{\alpha,n}|a_{\alpha,n}\rangle\langle b_{\alpha,n}|$. A function $\Id_Sg$ with $S$ a union of $m$ arcs has $\|\Id_Sg\|_{\rm BV}\le(2m+3)\|g\|_\infty+\int_S|g'|$ (the $2$ for the jump at $\pm1$); $\tilde X$ has
$\le M$ arcs and $\tilde Y\cap J_\alpha$ at most $M$ (an arc of $\tilde Y$ and $J_\alpha$ have total length $<2$, so they meet in at most one arc), so $\|a_{\alpha,n}\|_{\rm BV}\le C7^{-n}$ and, with
$\|p_{\alpha,n}\|_\infty\le C(n+1)^{1/2}$, $\int|p_{\alpha,n}'|\le C(n+1)^{5/2}$ on an arc of length $\ge\delta/5$, $\|b_{\alpha,n}\|_{\rm BV}\le C(n+1)^{5/2}$. Sum over $n$ and the $M_0$ arcs.
\end{proof}

\begin{lemma}[Fourier tails under $T_S$]\label{lem:sr-tail}\classP
Let $S$ be a union of at most $m$ arcs, $f\in{\rm BV}$, $K\ge1$, $p\in[2,\infty)$, $a_p=\frac12-\frac1p\in[0,\frac12)$, and $C_{m,p}=2+\sqrt2\,(1+c_p)m^{a_p}$. Then:
\begin{enumerate}
\item[(a)] $\|Q_{>K}g\|_2\le\sup_{|h|\le1/K}\|\tau_hg-g\|_2$ for $g\in L^2$, and $\|\tau_hf-f\|_2\le(2|h|)^{1/2}\|f\|_{\rm BV}$;
\item[(b)] $\|[\tau_h,T_S]v\|_2\le(1+c_p)(2m|h|)^{a_p}\|v\|_p$;
\item[(c)] $T_S^lf$ has tail constant $C_{m,p}(l+1)c_p^l\|f\|_{\rm BV}$ of exponent $a_p$ ($l\ge0$);
\item[(d)] let $z\in\mathbb R\setminus[0,1]$. Then $\|(z-T_S)^{-1}g\|_p\le C_p d_z^{-1}\|g\|_p$
for $g\in L^2\cap L^p$, and $u_z=(z-T_S)^{-1}f$ has tail constant $C'_{m,p} d_z^{-1}\omega_z\|f\|_{\rm BV}$ of exponent $a_p$, with $C'_{m,p}$ depending only on $m$ and $p$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The shift multiplies $e_k$ by $\e^{-\mathrm i\pi k'h}$. For $|k|>K$, the mean of $|\e^{-\mathrm i\pi k'h}-1|^2$ over $|h|\le1/K$ is $2(1-\frac{\sin x}x)\ge1$, where $x=\pi k'/K$ has $|x|>\pi$. Parseval therefore bounds $\|Q_{>K}g\|_2^2$ by the mean of $\|\tau_hg-g\|_2^2$. The variation bound gives $\|\tau_hf-f\|_2^2\le\|\tau_hf-f\|_\infty\|\tau_hf-f\|_1\le2\|f\|_\infty|h|\operatorname{Var}f$.
(b) $\tau_h$ commutes with $\Pi$, and $\tau_h\Id_S=\Id_{S+h}\tau_h$, so with $w=\tau_hv$,
$[\tau_h,T_S]v=(\Id_{S+h}-\Id_S)\Pi\Id_{S+h}w+\Id_S\Pi(\Id_{S+h}-\Id_S)w$. $|\Id_{S+h}-\Id_S|$ is the indicator of $E_h=S\triangle(S+h)$, $|E_h|\le2m|h|$, and
$\|\Id_{E_h}g\|_2\le|E_h|^{a_p}\|g\|_p$ (H\"older); $\|\Pi\|_{p\to p}=c_p$ and $\|w\|_p=\|v\|_p$.
(c) $\|T_S^jf\|_p\le c_p^j\|f\|_p\le c_p^j2^{1/p}\|f\|_\infty$, $\|T_S\|\le1$ and $\tau_hT_S^l-T_S^l\tau_h=\sum_{j<l}T_S^{l-1-j}[\tau_h,T_S]T_S^j$, so for $|h|\le1/K\le1$
$\|\tau_hT_S^lf-T_S^lf\|_2\le(2|h|)^{1/2}\|f\|_{\rm BV}+l(1+c_p)\sqrt2\,(m|h|)^{a_p}c_p^l\|f\|_\infty$ (using $(2m)^{a_p}2^{1/p}=\sqrt2\,m^{a_p}$); use (a) and $|h|^{1/2}\le|h|^{a_p}$, together with $\|T_S^lf\|_2\le\|f\|_2\le2\|f\|_{\rm BV}$.
(d) \emph{Resolvent through a Toeplitz operator.} Conjugating by $\e^{\mathrm i\pi u/2}$ (an isometry of every $L^p$ commuting with $\Id_S$) we may replace $\Pi$ by $\Pi_+$. With $B=\Id_S\Pi_+$, $T_S=BB^*$ and
$(z-BB^*)^{-1}=z^{-1}+z^{-1}B(z-B^*B)^{-1}B^*$ (multiply out). $B^*$ maps into $H^2=\Pi_+L^2$, on which $z-B^*B=zT(\phi)$, $T(\phi)=\Pi_+\phi|_{H^2}$ the Toeplitz operator with symbol
$\phi=1-z^{-1}\Id_S=\e^{\lambda\Id_S}$, $\lambda=\log\frac{z-1}z\in\mathbb R$; $T(\phi)=1-z^{-1}B^*B$ is invertible on $H^2$ because $B^*B$ is self-adjoint with spectrum in $[0,1]$. So
\begin{equation}\label{eq:sr-resolvent}
 (z-T_S)^{-1}=z^{-1}+z^{-2}B\,T(\phi)^{-1}B^*.
\end{equation}
\emph{The inverse of $T(\phi)$.} Let $\mathcal H_S$ be the conjugate function of $\Id_S$ (real, in every $L^q$, $q<\infty$), $\sigma_\pm=\frac12(\Id_S\pm\mathrm i\mathcal H_S)$ (boundary values of analytic, resp.\ anti-analytic functions), $\phi_\pm=\e^{\lambda\sigma_\pm}$, so $\phi=\phi_-\phi_+$, and
$\phi_+^{-1}=\mu\bar\chi$, $\phi_-^{-1}=\mu\chi$ with $\chi=\e^{\mathrm i\lambda\mathcal H_S/2}$ unimodular and $\mu=\e^{-\lambda\Id_S/2}$ bounded. Put $Sg=\phi_+^{-1}\Pi_+(\phi_-^{-1}g)$; then $\|Sg\|_p\le\|\mu\|_\infty^2c_p\|g\|_p$, $\|\mu\|_\infty^2=\e^{\max(-\lambda,0)}$.
For an analytic polynomial $g$, $k=\Pi_+(\phi_-^{-1}g)=\phi_-^{-1}g-k_-$ with $k_-$ anti-analytic of zero mean, so $\Pi_+(\phi\,Sg)=\Pi_+(\phi_-k)=\Pi_+(g-\phi_-k_-)=g$, since $\phi_-k_-$ has only negative frequencies; and $Sg$ is analytic and in $L^p$, so in $H^p\subset H^2$.
Hence $T(\phi)^{-1}g=Sg$ for polynomials $g$; Fej\'er means converge in $L^2$ and in $L^p$, so $\|T(\phi)^{-1}g\|_p\le\e^{\max(-\lambda,0)}c_p\|g\|_p$ for $g\in H^2\cap H^p$.
\emph{The bound.} For $z>1$, insert $\|T(\phi)^{-1}\|_{p\to p}\le c_pz/(z-1)$ in \eqref{eq:sr-resolvent}:
$\|(z-T_S)^{-1}\|_{p\to p}\le z^{-1}+c_p^3/[z(z-1)]\le C_p/d_z$. For $z<0$ use the particle--hole symmetry on $L^p(S)$: complex conjugation in the antiperiodic convention sends $\Pi$ to $1-\Pi$, hence $T_S|_S$ to $1-T_S|_S$, and $z$ to $1-z>1$ with the same $d_z$. On $S^c$ the resolvent is simply $z^{-1}$. This gives the same bound.
\emph{Tail.} $(z-T_S)(\tau_hu_z-u_z)=\tau_hf-f+[\tau_h,T_S]u_z$. Use (a), (b), the preceding $L^p$ bound and $\|(z-T_S)^{-1}\|_{2\to2}\le d_z^{-1}$, to get $\|\tau_hu_z-u_z\|_2\le C'_{m,p} d_z^{-1}(1+d_z^{-1})K^{-a_p}\|f\|_{\rm BV}$ for $|h|\le1/K$. The same constant bounds $\|u_z\|_2$, so (a) gives (d).
\end{proof}

\begin{lemma}[Second-order Duhamel identities]\label{lem:sr-duh}\classP
Let $A_0=A_X\oplus A_Y$ be bounded, $V=\begin{psmallmatrix}0&W\\W^*&0\end{psmallmatrix}$ with $W$ trace class, $A=A_0+V$. Then for $n\ge2$ and $z\notin{\rm spec}\,A\cup{\rm spec}\,A_0$
\[
 \Tr(A^n-A_0^n)=\sum_{a+b=n-2}(a+1)\Tr\bigl(A_0^aVA^bV\bigr),\qquad\Tr\bigl[(z-A)^{-1}-(z-A_0)^{-1}\bigr]=\Tr\bigl[(z-A_0)^{-2}V(z-A)^{-1}V\bigr].
\]
\end{lemma}
\begin{proof}
$A^n-A_0^n=\sum_{j<n}A^jVA_0^{n-1-j}$ and $A^j=A_0^j+\sum_{b<j}A_0^{j-1-b}VA^b$. The terms $\Tr(A_0^jVA_0^{n-1-j})=\Tr(A_0^{n-1}V)$ vanish ($V$ is off-diagonal), and by
cyclicity $\Tr(A_0^{j-1-b}VA^bVA_0^{n-1-j})=\Tr(A_0^{n-2-b}VA^bV)$, which occurs for the $n-1-b=a+1$ values $j\in(b,n-1]$. For the resolvents,
$(z-A)^{-1}-(z-A_0)^{-1}=(z-A_0)^{-1}V(z-A)^{-1}$ and $(z-A)^{-1}=(z-A_0)^{-1}+(z-A)^{-1}V(z-A_0)^{-1}$; the first part has zero trace and cyclicity gives the second.
\end{proof}

\subsubsection{The rates}
\begin{theorem}[Rates for weights analytic near the spectrum]\label{thm:sr-main}\classP
Under the hypotheses of Theorem~\ref{thm:cgh} (a member with (G1), $\|\bar J\|\le2$, (G2q), (G3), (G4) over $(\mathbb R/2\mathbb Z,\Pi)$ with all continuum pairs), fix $p\in(2,\infty)$ and put $a_p=\frac12-\frac1p\in(0,\frac12)$, $\tilde\varepsilon=\tilde\varepsilon_{a_p}$ (so $p=4$ gives $a_4=\frac14$, $\tilde\varepsilon=\tilde\varepsilon_{1/4}$) and $B_p=2c_p+1+\sqrt{(2c_p+1)^2-1}$. Uniformly over separated pairs, with $C$ depending only on $M,\delta,p$ and the constants of the class:
\begin{enumerate}
\item[(a)] $|D_L(t^n)-D_c(t^n)|\le Cn^4c_p^n\tilde\varepsilon$ for $n\ge1$, with $D_c(t^n)=-2\langle t^n\rangle\|Z_{c,L}\|_2^2$ (for $n=2$ this is Theorem~\ref{thm:cgh}(i)); hence $|R(t^n)|\le Cn^4c_p^n\tilde\varepsilon$;
\item[(b)] if $f$ is holomorphic inside the Bernstein ellipse $E_\varrho=\{\frac12+\frac14(w+w^{-1}):|w|=\varrho\}$ of $[0,1]$ ($\varrho>1$) and $|f|\le1$ there, then
$|R(f)|\le C_{\varrho,p}\tilde\varepsilon^{\beta_{\varrho,p}}(1+\log_+\frac1{\tilde\varepsilon})^5$ with $\beta_{\varrho,p}=\min(1,\frac{\log\varrho}{\log B_p})$;
\item[(c)] for the von Neumann weight $H_1(t)=-t\log t-(1-t)\log(1-t)$ and every $0<\beta<1/4$, $|R(H_1)|\le C_{\beta,p}\tilde\varepsilon^\beta\log L$; equivalently the mutual information is
$I(X{:}Y)=-D_L(H_1)=\frac{2\pi^2}3\|Z\|_2^2+O(\tilde\varepsilon^\beta\log L)$;
\item[(d)] \emph{(slit-analytic weights)} let $0<r\le\frac14$, $0<\alpha\le1$, $U_r=\{w:\operatorname{dist}(w,[0,1])<r\}$ and $\Sigma_r=(-r,0]\cup[1,1+r)$. If $f$ is continuous on $[0,1]$,
holomorphic on $U_r\setminus\Sigma_r$ with $|f|\le1$ there, and has boundary values $f(x\pm\mathrm i0)$ on $\Sigma_r$ whose jump $J(x)=f(x+\mathrm i0)-f(x-\mathrm i0)$ satisfies
$|J(x)|\le\operatorname{dist}(x,\{0,1\})^\alpha$, then for every $0<\beta<\beta_*(r,\alpha,p):=\min(\frac\alpha4,\beta_{\varrho_r,p})$, where $\varrho_r=2r+\sqrt{1+4r^2}$,
$|R(f)|\le C_{r,\alpha,p,\beta}\,\tilde\varepsilon^{\beta}(1+\log_+\frac1{\tilde\varepsilon})^5\log L$. (At $p=4$, $B_4\approx7.524$, and for $r=\frac14$, $\varrho_{1/4}=\frac{1+\sqrt5}2$, $\beta_{\varrho_{1/4},4}\approx0.238$, so $\beta_*(1/4,1,4)\approx0.238$.)
\end{enumerate}
\end{theorem}
Part (d) supplies Theorem~\ref{thm:cgh}(ii). Analytic weights admit
the sharper bound (b) directly. For $H_1$, the representation by real
resolvents alone gives (c) and avoids the loss from the analytic
estimate along the outer contour.
\begin{corollary}[Counting statistics and integer R\'enyi entropies]\label{cor:sr-gtheta}\classP
Fix $p\in(2,\infty)$ and put $\tilde\varepsilon=\tilde\varepsilon_{a_p}$. For $0<\eta<\pi$ and $1<\varrho<\varrho_\eta=\cot\frac{\pi-\eta}4$, uniformly for $|\theta|\le\pi-\eta$, $\gamma=\e^{\mathrm i\theta}-1$, with the branch of the logarithm continuous from $\theta=0$,
\[
 \log\det\nolimits_{\ell^2(X)}\bigl[1-\gamma^2(1+\gamma C_X)^{-1}Z(1+\gamma C_Y)^{-1}Z^*\bigr]=\theta^2\|Z\|_2^2+O\bigl(\tilde\varepsilon^{\beta_{\varrho,p}}(1+\log_+\tfrac1{\tilde\varepsilon})^5\bigr),
\]
and for integer $n\ge2$, $|R(H_n)|\le C\tilde\varepsilon^{\beta_{\varrho,p}}(1+\log_+\frac1{\tilde\varepsilon})^5$ for every $\varrho<\cot\frac{\pi(n-1)}{4n}$ (at $p=4$ and $n=2$: $\varrho<1+\sqrt2$, $\beta_{\varrho,4}\to0.437$).
\end{corollary}
\begin{proof}
The zero of $1+\gamma t$ is $t_\theta=1/(1-\e^{\mathrm i\theta})=\frac12+\frac{\mathrm i}2\cot\frac\theta2$, i.e.\ $2t-1=\mathrm i\cot\frac\theta2$, which lies on $E_{\varrho}$ for
$\varrho-\varrho^{-1}=2\cot\frac{|\theta|}2$, i.e.\ $\varrho=\cot\frac{|\theta|}4\ge\varrho_\eta$; the cut $\{t_\theta(1+r):r\ge0\}$ of the principal logarithm leaves the convex set $E_{\cot(|\theta|/4)}\ni0$ at $t_\theta$, so $g_\theta$
is holomorphic inside $E_\varrho$ and bounded there by $C(\eta,\varrho)$. The determinant is $D_L(g_\theta)$ (Lemma~\ref{lem:mkschur}) and $-2\langle g_\theta\rangle=\theta^2$. For $H_n$,
$t^n+(1-t)^n=\prod_j(1+(\e^{\mathrm i\theta_j}-1)t)$ with $\e^{\mathrm i\theta_j}=-\omega_j$, $\omega_j^n=-1$, so $|\theta_j|\le\pi-\frac\pi n$, and $H_n=\frac1{1-n}\sum_jg_{\theta_j}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sr-main}]
\emph{Set-up.} Write $\eta=\eta_{a_p}$ and $\tilde\varepsilon=\tilde\varepsilon_{a_p}$. By (G1) $(\tilde X,\tilde Y)$ is a continuum pair, so Lemma~\ref{lem:sr-nuc} gives $Z_{c,L}=\sum_i|a_i\rangle\langle b_i|$; the doubled set of $X\cup Y$ is $\tilde X\cup\tilde Y$
($\le2M$ arcs). Put $Z'=\bar JZ_{c,L}\bar J^*=\sum_i|\bar Ja_i\rangle\langle\bar Jb_i|$, an operator $\ell^2(Y)\to\ell^2(X)$ by (G1); by (G3) $\|Z-Z'\|_1\le\varepsilon_L$, and $\|Z\|_1,\|Z'\|_1\le C$
(Lemma~\ref{lem:cg-sv}). A BV function $g$ has tail constant $2\|g\|_{\rm BV}$ of exponent $\frac12$, hence also of exponent $a_p$, by Lemma~\ref{lem:sr-tail}(a). For $S\in\{X,Y,X\cup Y\}$ and $w$ supported in $\tilde S$,
$C_S\bar Jw-\bar JT_{\tilde S}w=\Id_S(P\bar J-\bar J\Pi)w$ (by $\Id_S\bar J=\bar J\Id_{\tilde S}$).

\emph{Matrix elements.} Let $f,g$ be BV and supported in $\tilde S$, with norms $\le1$. (m1) From $C_S^n\bar Jg-\bar JT^ng=\sum_{l<n}C_S^{n-1-l}\Id_S(P\bar J-\bar J\Pi)T^lg$
($T=T_{\tilde S}$), Lemma~\ref{lem:sr-D2} and Lemma~\ref{lem:sr-tail}(c), $\|C_S^n\bar Jg-\bar JT^ng\|\le Cn^2c_p^n\eta$, and with Lemma~\ref{lem:sr-D2} once more
$|\langle\bar Jf,C_S^n\bar Jg\rangle-\langle f,T^ng\rangle|\le C(n+1)^2c_p^n\eta$. (m2) For real $z\notin[0,1]$ and $u_g=(z-T)^{-1}g$, put $v_g=(z-C_S)^{-1}\bar Jg$. Then $v_g-\bar Ju_g=(z-C_S)^{-1}\Id_S(P\bar J-\bar J\Pi)u_g$, of norm $\le C\eta d_z^{-2}\omega_z$ by Lemmas~\ref{lem:sr-D2}, \ref{lem:sr-tail}(d). Both $\|v_g\|$ and $\|\bar Ju_g\|$ are $\le C/d_z$. Comparing $\langle\bar Jf,v_g\rangle$ with $\langle f,u_g\rangle$ by Lemma~\ref{lem:sr-D2} costs $C\eta d_z^{-1}\omega_z^2$. Comparing $\langle v_f,v_g\rangle$ with $\langle u_f,u_g\rangle$ by the same lemma and the error bound costs $C\eta d_z^{-2}\omega_z^2$. These are the matrix element errors for the first and second resolvent powers.

\emph{(a).} By Lemma~\ref{lem:sr-duh} with $A=C_{X\cup Y}$, $A_0=C_X\oplus C_Y$, $W=Z$, each term of $D_L(t^n)$ is $\Tr(C_X^aZ(C^b)_{YY}Z^*)+\Tr(C_Y^aZ^*(C^b)_{XX}Z)$,
$C=C_{X\cup Y}$, $(C^b)_{YY}=\Id_YC^b\Id_Y$. Replacing $Z$ by $Z'$ costs $\le C\varepsilon_L$ per term; then
$\Tr(C_X^aZ'(C^b)_{YY}Z'^*)=\sum_{i,i'}\langle\bar Jb_i,C^b\bar Jb_{i'}\rangle\langle\bar Ja_{i'},C_X^a\bar Ja_i\rangle$, and the continuum term of $D_c(t^n)=\Tr[T_{\tilde X\cup\tilde Y}^n-T_{\tilde X}^n\oplus T_{\tilde Y}^n]$
(the same identity with $V_c$) is the same sum with $\langle b_i,T_{\tilde X\cup\tilde Y}^bb_{i'}\rangle\langle a_{i'},T_{\tilde X}^aa_i\rangle$. By (m1), $|xy-x'y'|\le|x-x'||y|+|x'||y-y'|$ and
$\sum_i\|a_i\|_{\rm BV}\|b_i\|_{\rm BV}\le C$, the two sums differ by $\le Cn^2c_p^n\eta$. Summing over $a+b=n-2$ with weights $a+1$, $|D_L(t^n)-D_c(t^n)|\le Cn^4c_p^n\tilde\varepsilon$.
At $n=2$, $D_L(t^2)=2\|Z\|_2^2$ and $D_c(t^2)=2\|Z_{c,L}\|_2^2$: (this is Theorem~\ref{thm:cgh}(i); with $\|Z\|_1\le C$, its first claim, from (G1), (G3) and Lemma~\ref{lem:cg-sv}). By Lemma~\ref{lem:cg-cont}, $D_c(t^n)=-2\langle t^n\rangle\|Z_{c,L}\|_2^2$ with $|\langle t^n\rangle|\le1+\log n$, so
$R(t^n)=[D_L(t^n)-D_c(t^n)]+2\langle t^n\rangle(\|Z\|_2^2-\|Z_{c,L}\|_2^2)$ is $O(n^4c_p^n\tilde\varepsilon)$.

\emph{(b).} $f(t)=\sum_m\gamma_mT_m(2t-1)$ with $|\gamma_m|\le2\varrho^{-m}$, converging in $C^1[0,1]$; $R$ is continuous in the norm $\sup|f'|$ (by \eqref{eq:cgh-lip}, \eqref{eq:cg-weightbound}, $\|Z\|_2\le C$),
so $R(f)=\sum_m\gamma_mR(T_m(2t-1))$. The roots of $T_m(2t-1)=\sum_{k=0}^mc_{m,k}t^k$ lie in $(0,1)$, so its monomial coefficients alternate in sign and $\sum_{k=0}^m|c_{m,k}|c_p^k=(-1)^mT_m(-2c_p-1)=T_m(2c_p+1)=\frac12(B_p^m+B_p^{-m})\le B_p^m$; by (a)
$|R(T_m(2t-1))|\le Cm^4B_p^m\tilde\varepsilon$, and also $\le C\sup|\frac{\dd}{\dd t}T_m(2t-1)|=2Cm^2$. With $n_0=\lfloor\log_+\frac1{\tilde\varepsilon}/\log B_p\rfloor$, if $\tilde\varepsilon\ge1$ then $n_0=0$ and $|R(f)|\le C\sum_{m>0}m^2\varrho^{-m}\le C_\varrho\tilde\varepsilon^{\beta_{\varrho,p}}$; if $\tilde\varepsilon<1$ then $B_p^{n_0}\tilde\varepsilon\le1$ and $\varrho^{-n_0}\le\varrho\,\tilde\varepsilon^{\log\varrho/\log B_p}$, so
$|R(f)|\le C\sum_{m\le n_0}m^4(B_p/\varrho)^m\tilde\varepsilon+C\sum_{m>n_0}m^2\varrho^{-m}$, which is the claim (if $\varrho\ge B_p$ the first sum is $\le C(1+n_0)^5\tilde\varepsilon$).

\emph{(c).} For real $z\notin[0,1]$ let $r_z(t)=(z-t)^{-1}-z^{-1}$. By Lemma~\ref{lem:sr-duh}, $D_L(r_z)=\Tr(R_X^2Z\,R_{YY}Z^*)+\Tr(R_Y^2Z^*R_{XX}Z)$ with
$R_S=(z-C_S)^{-1}$, $R=(z-C_{X\cup Y})^{-1}$, all of norm $\le d_z^{-1}$. Replace $Z$ by $Z'$ (cost $C d_z^{-3}\varepsilon_L$), expand as in (a) and use (m2), bounding the other factor by its resolvent norm:
$|D_L(r_z)-D_c(r_z)|\le C d_z^{-3}\omega_z^2\tilde\varepsilon$. Lemma~\ref{lem:cg-cont} extends from polynomials to $r_z$ by continuity in $C^1$ ($D_c$ and $\langle\cdot\rangle$ are continuous in $\sup|f'|$ by Lemma~\ref{lem:traceperturb}, \eqref{eq:cg-weightbound} and $\|Z_{c,L}\|_1\le C$). Subtracting the affine interpolant gives
\begin{equation}\label{eq:sr-affinerz}
 \widehat r_z(t)=r_z(t)-t r_z(1)=-\frac{t(1-t)}{z(z-1)(z-t)},\qquad
 |\langle r_z\rangle|=\Big|\int_{\mathbb R}\widehat r_z(\nu(e))\dd e\Big|\le d_z^{-3}.
\end{equation}
Thus by (a) at $n=2$,
\begin{equation}\label{eq:sr-rz}
 |R(r_z)|\le C d_z^{-3}\omega_z^2\tilde\varepsilon\qquad(z\in\mathbb R\setminus[0,1]).
\end{equation}
Now $H_1=\int_0^\infty(k_\lambda(t)+k_\lambda(1-t))\dd\lambda$ with $k_\lambda(t)=\frac{t(1-t)}{(1+\lambda)(\lambda+t)}=-\frac t{1+\lambda}+\lambda r_{-\lambda}(t)$ (from
$-t\log t=\int_0^\infty t[(\lambda+t)^{-1}-(\lambda+1)^{-1}]\dd\lambda$), and $k_\lambda(1-t)$ is affine minus $\lambda r_{1+\lambda}(t)$. For $0<q\le1/2$ and $0<\rho<1$, $k_\lambda(t)\le\min(1,t(1-t)/\lambda)\le[t(1-t)/\lambda]^q$, so the piece $H_<$ with $\lambda<\rho$ satisfies $0\le H_<\le2(1-q)^{-1}\rho^{1-q}[t(1-t)]^q$. By (G4), $|R(H_<)|\le C_q\rho^{1-q}\log L$. For $\lambda\ge\rho$, \eqref{eq:sr-rz} gives $|R|\le C\tilde\varepsilon\int_\rho^\infty\lambda^{-2}(1+\lambda^{-1})^2\dd\lambda\le C\tilde\varepsilon\rho^{-3}$. Here $R$ passes through the integral by (G4) and the bounds on $k_\lambda$ (for $\lambda\ge1$, $k_\lambda\le t(1-t)\lambda^{-2}$). If $\tilde\varepsilon<1$, take $\rho=\tilde\varepsilon^{1/(4-q)}$; $(1-q)/(4-q)\uparrow1/4$ as $q\downarrow0$. If $\tilde\varepsilon\ge1$, $H_1(t)\le C_q[t(1-t)]^q$ directly gives $|R(H_1)|\le C_q\log L\le C_q\tilde\varepsilon^\beta\log L$ by (G4). Finally $\langle H_1\rangle=\frac{\pi^2}3$.

\emph{(d).} For a continuous $f$ with $|f-a-bt|\le c\,[t(1-t)]^q$ for some affine $a+bt$ and $q>0$, $\langle f\rangle=\int[f(\nu(e))-a-b\nu(e)]\dd e$ converges, and $R$ is defined and
linear on these functions and kills affine ones. \emph{Ellipse geometry.} Parameterize $E_\varrho$ by $z(\phi)=\frac12+a_\varrho\cos\phi+\mathrm ib_\varrho\sin\phi$, where $a_\varrho=\frac14(\varrho+\varrho^{-1})>\frac12$, $b_\varrho=\frac14(\varrho-\varrho^{-1})>0$ and $a_\varrho^2-b_\varrho^2=\frac14$ (so $0,1$ are the foci of $E_\varrho$). For $\operatorname{Re}z(\phi)\in[0,1]$, $\operatorname{dist}(z(\phi),[0,1])=b_\varrho|\sin\phi|\le b_\varrho$; for $\operatorname{Re}z(\phi)>1$ (so $\cos\phi>\frac1{2a_\varrho}$), the focal distance is $|z(\phi)-1|=a_\varrho-\frac12\cos\phi<a_\varrho-\frac1{4a_\varrho}=b_\varrho^2/a_\varrho<b_\varrho$, and symmetrically for $\operatorname{Re}z(\phi)<0$. Hence $\max_{z\in E_\varrho}\operatorname{dist}(z,[0,1])=b_\varrho$, so $E_\varrho\subset U_r$ iff $b_\varrho<r$, i.e.\ $\varrho<\varrho_r:=2r+\sqrt{1+4r^2}$.

\emph{Cauchy decomposition.} Given $0<\beta<\beta_*(r,\alpha,p)$, since $\varrho\mapsto\beta_{\varrho,p}$ maps $(1,\varrho_r)$ continuously onto $(0,\beta_{\varrho_r,p})$, choose $\varrho\in(1,\varrho_r)$ with $\beta_{\varrho,p}=\beta$, and set $r'=\frac12(b_\varrho+r)\in(b_\varrho,r)$. $U_{r'}\setminus\Sigma_{r'}$ is simply connected and its positively oriented boundary is the
stadium $\partial U_{r'}$ together with both sides of the slits, the upper sides traversed left to right. So for $0<t<1$ (and by continuity on $[0,1]$)
\[
 f(t)=f_{\rm out}(t)+f_0(t)+f_1(t),\quad f_{\rm out}(t)=\frac1{2\pi\mathrm i}\oint_{\partial U_{r'}}\frac{f(w)\dd w}{w-t},\quad
 f_0(t)=\frac1{2\pi\mathrm i}\int_{-r'}^0\frac{J(x)\dd x}{x-t},\quad f_1(t)=\frac1{2\pi\mathrm i}\int_1^{1+r'}\frac{J(x)\dd x}{x-t}
\]\ \emph{Outer part.} $\partial U_{r'}$ has length $\le2+2\pi r'<4$ and lies at distance $\ge r'-b_\varrho=\frac12(r-b_\varrho)$ from $E_\varrho$, so $f_{\rm out}$ is holomorphic inside $E_\varrho$ and bounded there by $2/(r-b_\varrho)$. Part (b) applies to
$\frac{r-b_\varrho}2f_{\rm out}$: $|R(f_{\rm out})|\le C_{r,\varrho,p}\tilde\varepsilon^{\beta_{\varrho,p}}(1+\log_+\frac1{\tilde\varepsilon})^5$.
\emph{Slits.} Since $R$ kills affine functions, subtract the affine interpolant of the integrand on each slit. At $x=-y<0$ it is $\widehat r_x$ of \eqref{eq:sr-affinerz}, and at $x=1+y$ the same formula applies with $t$ replaced by $1-t$ and the opposite sign. For $0<q<\alpha$, $q\le1/2$,
$|\widehat r_{-y}(t)|\le y^{-1}\min(1,t(1-t)/y)\le y^{-1-q}[t(1-t)]^q$.
Thus the normalized integrals over $0<y<\rho$ ($\rho\le r'$) are bounded by $C_{\alpha,q}\rho^{\alpha-q}[t(1-t)]^q$, and their $R$ by $C_{\alpha,q}\rho^{\alpha-q}\log L$ using (G4). This bound also gives absolute integrability for interchanging the normalized slit integrals with $R$, including its logit integral. The rest, $\rho\le y\le r'$, contributes at most $C\tilde\varepsilon\int_\rho^{r'}y^\alpha y^{-3}(1+y^{-1})^2\dd y\le C\tilde\varepsilon\rho^{\alpha-4}$ by \eqref{eq:sr-rz}.
Choose $q\in(0,\min(\alpha,\frac12))$ small enough that $(\alpha-q)/(4-q)\ge\beta$. If $\tilde\varepsilon<(r')^{4-q}$, take $\rho=\tilde\varepsilon^{1/(4-q)}<r'$ to get $|R(f_0+f_1)|\le C\tilde\varepsilon^\beta\log L$; if $\tilde\varepsilon\ge(r')^{4-q}$, taking $\rho=r'$ in the first bound gives $|R(f_0+f_1)|\le C\log L\le C'\tilde\varepsilon^\beta\log L$.
\end{proof}

\begin{lemma}[R\'enyi weights are slit-analytic]\label{lem:sr-renyi-slit}\classP
Let $n\in(0,\infty)\setminus\{1\}$, $H_n(t)=\frac1{1-n}\log(t^n+(1-t)^n)$, and $r_n=\frac14$ for $n<1$, $r_n=\min(\frac14,\frac14\tan\frac\pi{2n})$ for $n>1$. Then $H_n$ continues holomorphically and boundedly
to $U_{r_n}\setminus\Sigma_{r_n}$, and its jump on $\Sigma_{r_n}$ satisfies $|J(x)|\le\frac{2}{|1-n|(1-r_n^n)}\operatorname{dist}(x,\{0,1\})^n$. So $c_nH_n$ satisfies the hypotheses of
Theorem~\ref{thm:sr-main}(d) with $r=r_n$, $\alpha=\min(n,1)$, for a constant $c_n>0$.
\end{lemma}
\begin{proof}
For $w\in U_{r}\setminus\Sigma_{r}$, $r\le\frac14$, the angle of the triangle $(0,1,w)$ at $w$ is $\pi-|\arg w-\arg(1-w)|>0$ (principal arguments), so $s=w/(1-w)$ has principal
$\arg s=\arg w-\arg(1-w)$ and $w^n+(1-w)^n=(1-w)^n(1+s^n)$ with principal powers. It vanishes iff $s^n=-1$, i.e.\ $|s|=1$ (so ${\rm Re}\,w=\frac12$) and $n\arg s\in\pi(2\mathbb Z+1)$ with
$|\arg s|<\pi$. For $n<1$ there is no such point; for $n>1$, on ${\rm Re}\,w=\frac12$, $w=\frac12+\mathrm iy$, $\arg s=2\arctan2y$, and the zeros have $|y|\ge\frac12\tan\frac\pi{2n}=2r_n$ or more. So $h=w^n+(1-w)^n$ has
no zero on the closure of $U_{r_n}$ (taken two-sided along the slits); $U_{r_n}\setminus\Sigma_{r_n}$ is simply connected, so $\log h$ has a holomorphic branch, real on $(0,1)$, continuous and bounded up to
the two-sided boundary. On ${\rm Re}\,w\le\frac12$ it equals $n\log(1-w)+\log(1+s^n)$ with principal logarithms, because $|s|\le1$ there and $1+s^n\ne0$ (both sides are continuous and agree on
$(0,\frac12]$). For $x\in(-r_n,0)$, $\log(1-w)$ is continuous across the slit and $s^n(x\pm\mathrm i0)=|s|^n\e^{\pm\mathrm i\pi n}$ with $|s|=\frac{|x|}{1+|x|}\le r_n$; the segment between $1+s^n(x\pm\mathrm i0)$ stays in the disc
of radius $|s|^n$ about $1$, where $|1+\zeta|\ge1-r_n^n$, so $|J(x)|\le\frac{2|s|^n}{|1-n|(1-r_n^n)}$. The slit at $1$ follows from $H_n(w)=H_n(1-w)$.
\end{proof}

\begin{corollary}[Every R\'enyi index]\label{cor:sr-renyi}\classP
Fix $p\in(2,\infty)$ and put $\tilde\varepsilon=\tilde\varepsilon_{a_p}$. For every real $n>0$, $|R(H_n)|\le C_{n,p,\beta_n}\tilde\varepsilon^{\beta_n}(1+\log_+\frac1{\tilde\varepsilon})^5\log L$ for every $0<\beta_n<\min\bigl(\frac{\min(n,1)}4,\beta_{\varrho_{r_n},p}\bigr)$ ($n\ne1$), or every $0<\beta_1<1/4$ ($n=1$, without the logarithmic fifth power). Equivalently, the R\'enyi mutual information of a separated pair is
$I_n(X{:}Y)=-D_L(H_n)=\frac{\pi^2}3(1+n^{-1})\|Z\|_2^2+O\bigl(\tilde\varepsilon^{\beta_n}(1+\log_+\frac1{\tilde\varepsilon})^5\log L\bigr)$.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:sr-main}(c) for $n=1$, or (d) with Lemma~\ref{lem:sr-renyi-slit} for $n\ne1$, and $\langle H_n\rangle=\frac{\pi^2}6(1+n^{-1})$.
\end{proof}

\begin{lemma}[Charged-moment and symmetry-resolved weights are slit-analytic]\label{lem:sr-symres-slit}\classP
Let $n>0$, $\eta\in(0,\pi)$, $r'_{n,\eta}=\frac14$ for $n\le\frac\eta\pi$ and $r'_{n,\eta}=\min(\frac14,\frac14\tan\frac\eta{2n})$ for $n>\frac\eta\pi$, and $|\theta|\le\pi-\eta$. The weights $k_{n,\theta}$ of \eqref{eq:Bn}, $u_n=p_0p_1/(p_0+p_1)^2$ ($p_0=(1-t)^n$, $p_1=t^n$) and
$h_\theta=\partial_nk_{n,\theta}|_{n=1}=[(1-t)\log(1-t)+\e^{\mathrm i\theta}t\log t]/[1-t+\e^{\mathrm i\theta}t]$ continue holomorphically to $U_{r}\setminus\Sigma_{r}$, $r=r'_{n,\eta}$ ($r=r'_{1,\eta}$ for $h_\theta$),
bounded uniformly in $\theta$, with jumps $|J(x)|\le C_{n,\eta}\operatorname{dist}(x,\{0,1\})^{\min(n,1)}$ on $\Sigma_r$. So a constant multiple of each satisfies the hypotheses of Theorem~\ref{thm:sr-main}(d) with $\alpha=\min(n,1)$, uniformly in $|\theta|\le\pi-\eta$. (At $\eta=\frac\pi2$, $|\theta|\le\frac\pi2$, $r'_{n,\pi/2}=\frac14$ for $n\le\frac12$ and $\min(\frac14,\frac14\tan\frac\pi{4n})$ for $n>\frac12$, with $r'_{1,\pi/2}=\frac14$.)
\end{lemma}
\begin{proof}
As in the proof of Lemma~\ref{lem:sr-renyi-slit}, with $s=w/(1-w)$ (principal argument in $(-\pi,\pi)$), $(1-w)^n+\e^{\mathrm i\theta}w^n=(1-w)^n(1+\e^{\mathrm i\theta}s^n)$ vanishes only if $|s|=1$, i.e.\ $w=\frac12+\mathrm iy$, and
$\theta+n\arg s\in\pi(2\mathbb Z+1)$ with $\arg s=2\arctan2y$; as $|\theta|\le\pi-\eta$ this needs $n|\arg s|\ge\eta$, impossible for $n\le\frac\eta\pi$ and forcing $|y|\ge\frac12\tan\frac\eta{2n}\ge2r'_{n,\eta}$ for $n>\frac\eta\pi$. So $(1-w)^n+\e^{\mathrm i\theta}w^n$ has no zero on the
closure of $U_{r}$ (two-sided along the slits), and $k_{n,\theta}$ has a holomorphic branch there, continuous and bounded up to the boundary uniformly in $|\theta|\le\pi-\eta$; $\theta=0$ gives the same for $p_0+p_1$, whence $u_n$.
On $\operatorname{Re}w<\frac12$, $|s|<1$, so $\operatorname{Re}(1+\e^{\mathrm i\theta}s^n)>0$ and $k_{n,\theta}(w)=n\log(1-w)+\log(1+\e^{\mathrm i\theta}s^n)-\mathrm i\theta w$ with principal logarithms. On $(-r,0]$, $(1-w)^n$ is continuous and $w^n$ jumps by at most $2|x|^n$; the factor $1+\e^{\mathrm i\theta}s^n$ stays in the disc of radius $|s|^n\le r^n$ about $1$, so the jumps of $k_{n,\theta}$ and $u_n$ are $\le C_{n,\eta}|x|^n$. At $1$ use
$(1-t)^n+\e^{\mathrm i\theta}t^n=\e^{\mathrm i\theta}[t^n+\e^{-\mathrm i\theta}(1-t)^n]$ and the same argument with $-\theta$. For $h_\theta$ the denominator vanishes only at $w=(1-\e^{\mathrm i\theta})^{-1}=\frac12+\frac{\mathrm i}2\cot\frac\theta2$, with $|\operatorname{Im}w|\ge\frac12\tan\frac\eta2\ge2r'_{1,\eta}$, and
$w\log w$, $(1-w)\log(1-w)$ jump by $2\pi|x|$ and $2\pi|1-x|$ on the two slits. Since $\operatorname{dist}(x,\{0,1\})<1$ there, $|x|^n\le\operatorname{dist}^{\min(n,1)}$.
\end{proof}

The extension of Theorem~\ref{thm:cgh}(ii) to every admissible weight, by a lens of resolvents at complex spectral parameter, is in Ref.~\cite{companion}.

\section{The harmonic trap}\label{app:hermite}
For $N$ fermions in the continuum oscillator $H=-\frac12\partial_x^2+\frac12x^2$, the cut at $x_0$ has an exact tridiagonal commutant in the basis of occupied Hermite functions. The phase and calibration still need to be computed. We apply the two recurrence estimates of Appendix~\ref{app:lattice} to this explicit block, then use the common eigenbasis to sum its occupations. This is case (H) of Theorem~\ref{thm:tracecore}.

\paragraph{Setting.} Let $A=(-\infty,x_0)$ and let $\varphi_n$ $(n\ge0)$ be the Hermite functions, $x\varphi_n=a_n\varphi_{n+1}+a_{n-1}\varphi_{n-1}$ with
$a_n=\sqrt{(n+1)/2}$, $a_{-1}=0$, and $\varphi_n''=(x^2-2n-1)\varphi_n$. Let $\mathcal C_{nm}=\int_A\varphi_n\varphi_m$ $(n,m\ge0)$: this is the
orthogonal projection $\Id_{(-\infty,x_0)}(J)$ of the Jacobi matrix $J$ of $x$ on $\ell^2(\mathbb N_0)$. With $W=\Id_{n<N}$ the matrix $C=W\mathcal CW|_{\operatorname{Ran}W}$ acts on the $N$ occupied oscillator modes. Its nonzero spectrum equals that of the spatial correlation operator on $A$: the two compressions have the same nonzero squared singular values of the finite-rank map $\mathcal CW$, as in Proposition~\ref{prop:finite}. Put
$x_0=\xi\sqrt{2N}$, $\cos\varphi=\xi$ with $\varphi\in(0,\pi)$, and fix $\xi_0<1$ with $|\xi|\le\xi_0$; constants $c,C$ depend only on $\xi_0$ (and on $\delta_0$ of Lemma~\ref{lem:Hblock}), not on $\xi$.
Write $y_n=\varphi_n(x_0)$ and $y_n'=\varphi_n'(x_0)=a_{n-1}y_{n-1}-a_ny_{n+1}$. The \emph{block} is the $N\times N$ Jacobi matrix
\begin{equation}
 K_{nn}=x_0(2N-2n-1),\qquad K_{n,n+1}=-2(N-1-n)\,a_n\qquad(0\le n<N),                  \label{eq:Kblock}
\end{equation}
and in the corner coordinate $j=N-1-n$ we put $\hat A=-K/\Omega$, $\Omega=2\sqrt{2N}\sin\varphi$. The block has a turning point at $n_t=\xi^2N$, which reaches the chain end $n=0$
as $\xi\to0$; Lemma~\ref{lem:Hturn} treats the turning point on the scale $n_t$, so that the centre of the trap is included.

\begin{theorem}[The harmonic trap, case (H)]\label{thm:hermite}\classP
For $N\ge N_0$ put $L=N$, $F=8(1-\xi^2)^{3/2}$ and $C=C_N$ as above. For every $c_*\in(0,\frac16)$, $a<\min(\frac14-c_*,2c_*)$ and $\sigma\in(0,1]$ the hypotheses
\eqref{eq:TCop}, \eqref{eq:FMalpha} of Theorem~\ref{thm:tracecore} hold for $C$ on a window $[-X,X]$, $N^{c_*}/4\le X\le N^{c_*}/2$, with a phase $\Theta$ of the
form of Lemma~\ref{lem:latticesum} with $\varkappa=1$, phase error $O(N^{2c_*-1/3})$ and scale $LF=8N(1-\xi^2)^{3/2}$. Moreover, the eigenbasis of $\hat A$ diagonalizes $C$, and
$\operatorname{dist}(\Theta(0)/\pi-\Tr C-\frac12,\mathbb Z)\le CN^{-b'}$ for every $b'<\frac16$. Consequently Theorems~\ref{thm:integral}, \ref{thm:barnes}, \ref{thm:entropy}, \ref{thm:symres}, \ref{thm:fullcircle},
Propositions~\ref{prop:renyiosc}, \ref{prop:singlecopy} (with $b_*=\frac16$), Corollaries~\ref{cor:intoffset}, \ref{cor:towers} and the variance formula
$\Tr C(1-C)=[\log(LF)+1+\gamma_E]/(2\pi^2)+O(N^{-b})$ (for every $b<\frac16$) hold for $C_N$ with $L=N$, $F=8(1-\xi^2)^{3/2}$ and $N_{\rm eff}=\Tr C_N$.
\end{theorem}
The exponents are those of case (G) with $\kappa_V=1$ ($a<\frac14-c_*$ in Proposition~\ref{prop:Hcal}(ii), $c_*<\frac16$ for the phase and $a<\min(\frac14-c_*,2c_*)$ in \eqref{eq:TCop}; every $b<\frac16$ for the variance and offset), because the
commutator term is absent.

\subsection{Exact structure}
\begin{lemma}[Commutant, Christoffel--Darboux kernel, displacement]\label{lem:Hexact}
(a) For $n\ne m$, $\mathcal C_{nm}=(y_ny_m'-y_my_n')/(2(n-m))$, and $(n-m)\mathcal C_{nm}=\frac12(y_ny_m'-y_my_n')$.
The displacement has rank $2$, and every finite submatrix has rank at most $2$.
(b) $K$ commutes with $C$, so the eigenbasis of the irreducible Jacobi matrix $\hat A$ diagonalizes $C$.
(c) For $\sigma\in(0,1]$ and $p=\sigma/2$, $\Tr[C(1-C)]^p\le 2\cdot2^{2p}\bigl(1+\log(16N)/(2p\pi^2)\bigr)$, which is \eqref{eq:FMalpha} with $M=C_\sigma$.
\end{lemma}
\begin{proof}
(a) $\varphi_n\varphi_m''-\varphi_m\varphi_n''=2(n-m)\varphi_n\varphi_m$; integrate over $(-\infty,x_0)$ and use the decay at $-\infty$.
The resulting difference of two outer products has rank at most $2$.
Since $\varphi_1(x)=\sqrt2 x\varphi_0(x)$, its principal block on
$n=0,1$ has nonzero off-diagonal entry $\varphi_0(x_0)^2/\sqrt2$.
(b) Let $D=(x-x_0)(H-N)+(H-N)(x-x_0)$. Since $H[(x-x_0)\psi]=(x-x_0)H\psi-\psi'$, $D\psi=-((x-x_0)\psi')'+(x-x_0)(x^2-2N)\psi$. Integrating by parts on $A=(-\infty,x_0)$ gives $\int_A\varphi_n(-((x-x_0)\varphi_m')')=\int_A(x-x_0)\varphi_n'\varphi_m'$ (the boundary term at $x_0$ vanishes), which is symmetric in $n,m$; hence $\langle\varphi_n,\Id_AD\varphi_m\rangle=\langle D\varphi_n,\Id_A\varphi_m\rangle$ for all Hermite basis vectors.
In the Hermite basis $D$ is the tridiagonal matrix with $D_{nn}=-2x_0(n+\frac12-N)$ and $D_{n,n+1}=a_n(2n+2-2N)$, which vanishes for $n=N-1$: $D=K\oplus K_>$. Hence
the matrix-element identity restricted to $n,m<N$ gives $[K,C]=0$. $K$ is Jacobi with nonzero links, so its spectrum is simple.
(c) Let $P=\Id_{n<N}$ and $\mathsf W=\Id_A$ in $L^2(\mathbb R)$, and $B=(1-P)\mathsf WP$; $B^*B=P\mathsf W(1-P)\mathsf WP$ has the nonzero spectrum of $C(1-C)$, so $B$ is
Hilbert--Schmidt and the left side is $\sum_js_j(B)^{2p}$. For $M>N$ let $B_M$ be $B$ with $1-P$ replaced by $\Id_{N\le n<M}$; $B_M=\Id_{N\le n<M}B$, so $B_M^*B_M\uparrow B^*B$ and $s_j(B_M)\uparrow s_j(B)$. $H$ commutes with $P$, so
$HB_M-B_MH=\Id_{N\le n<M}[H,\mathsf W]P$, which by (a) has entries $(E_n-E_m)\mathcal C_{nm}$ and rank at most $2$. The spectra of $H$ on $\operatorname{Ran}P$ and on
$\operatorname{Ran}\Id_{N\le n<M}$ lie in $[\frac12,N-\frac12]$ and $[N+\frac12,M-\frac12]$, of cross-ratio $\gamma\le N$, and $\|B_M\|\le\frac12$. Lemma~\ref{lem:displacement} with $r=2$ gives the bound
uniformly in $M$; let $M\to\infty$. (With $p=\sigma/2$ and $\log(16N)\le C\log N$ this is \eqref{eq:FMalpha}.)
\end{proof}

\subsection{Hermite functions at \texorpdfstring{$x_0$}{the cut}}
Put $d_n=|2n+1-x_0^2|/N$, $\rho_n=\min(d_n^{-1/2},N^{1/2}(2n+1)^{-1/6})$ for $n<2N$ and $\rho_n=(n/N)^{1/2}$ for $n\ge2N$, $\zeta_n=x_0/\sqrt{2n+1}$ and $t_n=\arccos\zeta_n$ when $|\zeta_n|<1$.
\begin{lemma}[Plancherel--Rotach]\label{lem:PR}
(a) For $n\ge(1+\epsilon)\xi^2N$, $|\zeta_n|\le1-\epsilon'$, with $\epsilon'$ depending on $\epsilon$, uniformly,
\[
 y_n=\sqrt{\tfrac2\pi}\,(2n+1)^{-1/4}(\sin t_n)^{-1/2}\bigl[\cos\Phi_n+O((n+1)^{-1})\bigr],\qquad
 \Phi_n=\tfrac{2n+1}4(2t_n-\sin2t_n)-\tfrac\pi4,
\]
and $\Phi_m-\Phi_n=\int_n^mt_r\dd r$ (the derivative of $\Phi_r$ in $r$ at fixed $x_0$ is $t_r$).
(b) For all $n\ge0$, $|y_n|\le CN^{-1/4}\rho_n^{1/2}$ and $|y_n'|\le CN^{1/4}\rho_n^{1/2}$; moreover $\sum_{n<2N}\rho_n\le CN$, and $|y_n|\le Cn^{-1/4}$ for $n\ge2N$.
\end{lemma}
\begin{proof}
Part (a) is the bulk Plancherel--Rotach formula (Szeg\H{o}~\cite[Theorem 8.22.8]{Szego} and \cite[\S12.10(iv)]{DLMF}, with the Hermite conversion \cite[Eq.~18.15.28]{DLMF}). Its error is measured in units of the
oscillatory envelope. For part (b), the uniform turning-point expansion
\cite[\S12.10(vii)]{DLMF} (using parity for $x_0<0$) and the real-axis bound
$|\Ai(z)|\le C(1+|z|)^{-1/4}$ give
$y_n^2\le C\min(|2n+1-x_0^2|^{-1/2},(2n+1)^{-1/6})=CN^{-1/2}\rho_n$ for $n<2N$.
This bound also covers the forbidden side, where the Airy envelope decays exponentially. The finitely many small $n$ follow from the explicit Hermite functions.
For the sum,
$\sum_{n<2N}\rho_n\le\sum_{|2n+1-x_0^2|\ge1}d_n^{-1/2}+N^{1/2}\le CN$ (at most one $n$ has $|2n+1-x_0^2|<1$, and there $\rho_n\le N^{1/2}$); neighbouring $\rho_n$ are comparable, $\rho_{n\pm1}\le C\rho_n$. The
derivative of the phase is a direct computation: with $\cos t_r=x_0(2r+1)^{-1/2}$, $\partial_rt_r=\cot t_r/(2r+1)$ and $\partial_r\Phi_r=t_r-\frac12\sin2t_r+\frac12\sin2t_r=t_r$.
The bound on $y_n'$ follows from $y_n'=a_{n-1}y_{n-1}-a_ny_{n+1}$ (for $n\ge2N$ it uses $|y_n|\le Cn^{-1/4}$, which is the case $|\zeta_n|\le\xi_0$ of (a)).
\end{proof}

\begin{lemma}[The kernel $\mathcal C$]\label{lem:Hkernel}
(a) For $n\ne m$, $|\mathcal C_{nm}|\le C(\rho_n\rho_m)^{1/2}/|n-m|$.
(b) Let $R\le N^{3/4}$ and $|n-N|,|m-N|\le R$, $n\ne m$. With $P_{\rm arc}$ of \eqref{eq:arc} (angle $\varphi$),
$|\mathcal C_{nm}-P_{\rm arc}(n,m)|\le C\bigl[R/N+1/(N|n-m|)\bigr]$.
(c) For $R\le N^{3/4}$ and $|n-N|\le R$, $|\mathcal C_{nn}-(1-t_n/\pi)|\le C/N$; hence $|\mathcal C_{nn}-(1-\varphi/\pi)|\le C(|n-N|+1)/N$.
(d) Consequently, with $\chi_K$ the projection on the corner sites $j=N-1-n\le K$ and $1\le N_0\le N_1\le N^{1/2}$,
\[
 \|\chi_{N_0}(C-P_{\rm arc})\chi_{N_1}\|\le\kappa_K:=C(N_0N_1)^{1/2}(N_1+\log N)/N.
\]
\end{lemma}
\begin{proof}
(a) is Lemma~\ref{lem:Hexact}(a) with Lemma~\ref{lem:PR}(b): $|y_ny_m'|\le C(\rho_n\rho_m)^{1/2}$.
(b) Write $y_r=A_r[\cos\Phi_r+\epsilon_r]$, $|\epsilon_r|\le C/N$, $A_r=\sqrt{2/\pi}(2r+1)^{-1/4}(\sin t_r)^{-1/2}$, in the window (Lemma~\ref{lem:PR}(a), $\zeta_r$ bounded away from $\pm1$). Since $\Phi_{r\pm1}=\Phi_r\pm t_r+O(1/N)$,
the numerator of (a) is
\[
 \begin{aligned}
 y_ny_m'-y_my_n'&=a_{m-1}y_ny_{m-1}-a_my_ny_{m+1}-a_{n-1}y_my_{n-1}+a_ny_my_{n+1}\\
 &=2a\,A_nA_m\sin t\,\sin(\Phi_m-\Phi_n)\,(1+O(R/N))+O(|m-n|/N+N^{-1}),
 \end{aligned}
\]
where $a\sin t$ is the common value $a_n\sin t_n$: since $y_r'=2a_rA_r\sin t_r\sin\Phi_r+O(N^{-3/4})$ and $|a_m\sin t_m-a_n\sin t_n|\le C|m-n|N^{-1/2}$ (similarly for $A_m$ against $A_n$), replacing the $m$-values by the $n$-values costs $O(|m-n|/N)$ in the numerator, that is $O(1/N)$ after division by $n-m$, and $a_n\sin t_n=a\sin\varphi\,(1+O(R/N))$ multiplies $\sin(\Phi_m-\Phi_n)$; here $\cos\Phi_n[\cos(\Phi_m-t)-\cos(\Phi_m+t)]-(n\leftrightarrow m)=2\sin t\sin(\Phi_m-\Phi_n)$. As
$2aA^2\sin t=(2/\pi)(1+O(R/N))$ and
$|\Phi_m-\Phi_n-\varphi(m-n)|\le|m-n|\sup|t_r-\varphi|\le C|m-n|R/N$ (Lemma~\ref{lem:PR}(a); $t_r-\varphi=O(|r-N|/N)$), we get
$\mathcal C_{nm}=\sin(\varphi(m-n))/(\pi(n-m))+O(R/N+1/(N|n-m|))$, which is $P_{\rm arc}(n,m)$.
(c) By parity and normalization, $\mathcal C_{nn}=\frac12+\int_0^{x_0}\varphi_n(x)^2\dd x$, with an oriented integral for $x_0<0$. Put $\nu=2n+1$ and $\zeta_n=x_0/\sqrt{\nu}$. On the entire segment between $0$ and $\zeta_n$, $1-t^2$ is bounded below uniformly, since $|n-N|\le N^{3/4}$ and $|\xi|\le\xi_0<1$. The bulk Plancherel--Rotach formula behind Lemma~\ref{lem:PR}(a), used as a function of $x=\sqrt{\nu}\,t$ at fixed $n$ (same references, uniform for $1-t^2\ge c$), gives
\begin{equation}\label{eq:Hdiagbulk}
 \sqrt{\nu}\,\varphi_n(\sqrt{\nu}\,t)^2
 =\frac{1+\cos 2\Phi(t)}{\pi\sqrt{1-t^2}}+O(\nu^{-1}),
 \qquad \Phi'(t)=-\nu\sqrt{1-t^2}.
\end{equation}
The oscillatory term integrates to $O(\nu^{-1})$ because
$\cos(2\Phi)/\sqrt{1-t^2}=-[2\nu(1-t^2)]^{-1}\frac{\dd}{\dd t}\sin(2\Phi)$
and the multiplier and its derivative are bounded after extracting $\nu^{-1}$.
The nonoscillatory integral is $\arcsin(\zeta_n)/\pi$. Thus
$\mathcal C_{nn}=1-t_n/\pi+O(N^{-1})$.
Finally $\zeta_n=\xi\sqrt{2N/(2n+1)}$ gives
$|t_n-\varphi|\le C(|n-N|+1)/N$ on the same bulk margin.
(d) By (b), (c) the matrix has diagonal error $O(N_1/N)$ and off-diagonal entries with error $\le C[N_1/N+1/(N|n-m|)]$, so the off-diagonal part of the $N_0\times N_1$ block has norm at most $C(N_0N_1)^{1/2}N_1/N+C\log N_1/N$ (largest entry times $(N_0N_1)^{1/2}$, and Schur's test for the $1/(N|n-m|)$ part); the diagonal part has norm at most its largest entry, $\le CN_1/N$.
\end{proof}

\subsection{The block}
\begin{lemma}[Coefficients]\label{lem:Hblock}
In the corner coordinate $j$, $\hat A$ is the Jacobi matrix on $j=0,\dots,N-1$ with
\[
 a_j=\frac{(j+1)}{2\sin\varphi}\sqrt{\frac{N-1-j}N},\qquad b_j=-(j+\tfrac12)\cot\varphi
\]
(exactly) for $0\le j\le N-2$, with the cut link $a_{-1}=0$, and $a_{N-1}:=a_{N-2}$ a fictitious link ($J=N-1$ in Proposition~\ref{prop:phasecore}). With the Meixner--Pollaczek coefficients \eqref{eq:MP} of angle $\varphi$,
$|a_j-a^{\rm MP}_j|+|b_j-b^{\rm MP}_j|\le(j+1)^2/(2N\sin\varphi)$: the corner form \eqref{eq:cornerform} holds with $K_0=1/(2\sin\varphi)$. Let $J_t=N(1-\xi^2)$, $\delta_0\in(0,\frac14(1-\xi_0^2))$,
$m_-=\lceil N(\xi^2+\delta_0)\rceil$, $J'=N-m_-$ and $q'=\sqrt{\delta_0/(1-\xi^2)}$, so that $J'\approx J_t(1-q'^2)$. Then for $C_1(1+M)\le j\le J'$ and $|x|\le M$: $c(j+1)\le a_j\le C(j+1)$, $\theta_j(x)\in[\eta,\pi-\eta]$ and $r_j\in[r_-,r_+]$, with
\[
 e_j\le C\bigl[(1+|x|)j^{-2}+N^{-1}\bigr],\quad |r_j-r_{j-1}|\le C(j^{-2}+N^{-2}),\quad d_j\le C\bigl[(1+|x|)j^{-3}+|x|N^{-1}j^{-2}+N^{-2}\bigr],
\]
so the right side of \eqref{eq:adiabatic} from $n_*$ to $J'$ is $\varepsilon_R\le C(n_*^{-1}+N^{-1})$ and $\sum_je_j\le C$. The slope sum is
\begin{align*}
 -\sum_{n_*<j\le J'}\partial_x\theta_j(0)&=\sum_{n_*<j\le J'}\frac1{\sqrt{4a_ja_{j-1}-b_j^2}}
 =\int_{n_*+1/2}^{J'+1/2}\frac{\dd y}{y\sqrt{1-y/J_t}}+O(n_*^{-1}+N^{-1})\\
 &=\log\frac{4J_t}{n_*}-\log\frac{1+q'}{1-q'}+O(n_*^{-1}+n_*/N).
\end{align*}
\end{lemma}
\begin{proof}
$K_{n-1,n}=-2(N-n)a_{n-1}=-\sqrt2(j+1)\sqrt{N-1-j}$ and $K_{nn}=x_0(2j+1)$; divide by $\Omega$ and use $x_0=\xi\sqrt{2N}$, $\xi=\cos\varphi$. Then $b_j$ is exactly as stated, and
$|a_j-a^{\rm MP}_j|=a^{\rm MP}_j(1-\sqrt{1-(j+1)/N})\le(j+1)^2/(2N\sin\varphi)$. With $y=j+\frac12$,
$\cos\theta_j(x)=(x-b_j)/(2\sqrt{a_ja_{j-1}})$ equals $\xi(1-y/N)^{-1/2}(1+O(y^{-2}))+O(|x|/y)$, so ellipticity holds for $y\le J'$, because $1-y/N-\xi^2\ge\delta_0/2$ there; $a_j/(j+1)\ge\sqrt{(m_--1)/N}/2\ge c$.
All coefficients are products of $(j+1)^{\pm1}$, powers of $(1-(j+1)/N)$ and smooth functions of $j/N$, which gives the stated differences (Appendix~\ref{app:coeffdiff}).
Finally $4a_ja_{j-1}-b_j^2=y^2(1-\xi^2-y/N)\sin^{-2}\varphi\,[1+O(y^{-2}\delta_0^{-1})]$, so the summand is $y^{-1}(1-y/J_t)^{-1/2}(1+O(y^{-2}))$; the sum is the integral over $[n_*+1,J'+1]$ up to $O(n_*^{-1}+N^{-1})$ (a shift of the end points by at most one), and with $s=y/J_t$,
$\int\dd s/(s\sqrt{1-s})=\log\frac{1-\sqrt{1-s}}{1+\sqrt{1-s}}$ evaluates it between $s_1=y_1/J_t$ (where $\frac{1-\sqrt{1-s_1}}{1+\sqrt{1-s_1}}=\frac{s_1}4(1+O(s_1))$) and $1-q'^2$.
\end{proof}

\begin{lemma}[The turning end of the block]\label{lem:Hturn}
Let $f$ solve $(\hat A-x)f=0$ with $f_{N}=0$ (through the fictitious link $a_{N-1}$), $f_{N-1}=1$ (the chain end $n=0$), $\beta$ a continuous lift of the angle of $Z^f_{J'}$ and
$\lambda_D(x)=\sum_{j>J'}f_j^2/(|\det S_{J'}||Z^f_{J'}|^2)$. For $|x|\le N^{1/4}$,
\[
 \partial_x\beta=-\lambda_D+O(N^{-1}),\qquad \lambda_D(x)=\int_{J'+1/2}^{J_t}\frac{\dd y}{y\sqrt{1-y/J_t}}+O(N^{-1/2})=\log\frac{1+q'}{1-q'}+O(N^{-1/2}).
\]
Hence (D$'$) of Proposition~\ref{prop:phasecore} holds for every $1\le M\le N^{1/4}$ with $\lambda_*=\lambda_D(0)$ and $\varepsilon_D=MN^{-1/2}$, and every eigenvector $u$ of $\hat A$ with $|x|\le M$ satisfies $\sum_{j>J'}u_j^2\le C|Z^u_{J'}|^2$,
$u_{J'}^2\le C|Z^u_{J'}|^2/N$, $|Z^u_{J'}|\asymp|\Psi^u_j|$ for $n_1\le j\le J'$, where $n_1=\lceil C_1(1+M)\rceil$.
\end{lemma}
\begin{proof}
The slope identity is \eqref{eq:betaslope}. Write $n=N-1-j$ for the Hermite index, $n_t=\xi^2N$, $m_-=N-J'$, $y=j+\frac12=N-n-\frac12$,
$I(y_1)=\int_{y_1}^{J_t}\dd y/(y\sqrt{1-y/J_t})$, and denote the flux in the Hermite coordinate by $\mathcal N_n=|\det S_{N-1-n}||Z^f_{N-1-n}|^2$, with reference value $\mathcal N_*=\mathcal N_{m_--1}=|\det S_{J'}||Z^f_{J'}|^2$. The claim is $\lambda_D(x)=I(J'+\frac12)+O(N^{-1/2})$.
The turning point is at $n\approx n_t$, and $|x|\le N^{1/4}$ moves it by $O(|x|)$ sites; near it the mass is compared with $I$ directly by Lemma~\ref{lem:turnmass}, whose
integral depends smoothly on the energy at a simple zero, so $x$ costs only $O(|x|/N)$ there. Three regimes cover $|\xi|\le\xi_0$ uniformly; $K_0$ below is a large constant.

\emph{(I) $\xi^2\ge\delta_0/4$.} Apply Lemma~\ref{lem:turnmass} to $K/N^{3/2}$ in the coordinate $i=n+1$ with $h=1/N$, $t=ih$, $m=m_-$: after the gauge $u_i\mapsto(-1)^iu_i$ its links and
diagonal are $\alpha(t)=\sqrt2(1-t)\sqrt t$ and $\beta(t,h)=\sqrt2\,\xi\,(2(1-t)+h)$, in $C^\infty$ on $[t_1,t_0]$, $t_0=\xi^2+2\delta_0$, $t_1=\xi^2-\delta_0/8$ (with $\beta(\cdot,h)-\beta(\cdot,0)$ constant in $t$, so $O(h)$ in $C^1$), and the energy is
$E=-x\Omega N^{-3/2}=O(N^{-3/4})$. Then $D_E=4\alpha^2-(E-\beta(t,0))^2=8(1-t)^2(t-\xi^2)+O(E)$ has a simple zero $t_*=\xi^2+O(E)$ with $\partial_tD=8(1-\xi^2)^2+O(E)$, and on
$t\le t_1+h$ (so also at the first site $ih\ge t_1$) the margin $\operatorname{sign}\xi\,(\beta-E)-\alpha_i-\alpha_{i-1}\ge2\sqrt2(1-t)(|\xi|-\sqrt t)-C(h+|E|)\ge c$ holds. Lemma~\ref{lem:turnmass} gives the mass
per unit flux, $h^{-1}\int_{t_*}^{m_-h}D_E^{-1/2}\dd t+O(1)$. The matching site $i=m_-$ is $j=J'$; the extra summand $f_{J'}^2$ is $O(\mathcal N_*/N)$ by regular ellipticity there. Reversing the orientation changes the local flux by a factor $1+O(N^{-1})$ (the flux formula in the setting of Lemma~\ref{lem:turnmass}). The mass per unit flux scales like the inverse of the matrix, so in the units of $\hat A$
$\lambda_D=\Omega N^{-1/2}\int_{t_*}^{m_-h}D_E^{-1/2}\dd t+O(N^{-1})$. Replacing $E$ by $0$ costs $O(|E|)=O(N^{-3/4})$, and with $y=N(1-t)$, $\sin\varphi=\sqrt{1-\xi^2}$,
$\Omega N^{-1/2}D_0^{-1/2}\dd t=\dd y/(y\sqrt{1-y/J_t})$ exactly; $m_-h$ corresponds to $y=J'$, a regular point. So $\lambda_D=I(J'+\frac12)+O(N^{-3/4})$.

\emph{The elliptic stretch} $\nu\le n\le m_-$, used in (II) and (III), with $\nu=\lceil3n_t\rceil$ in (II) and $\nu=n_0$ (a constant depending on $K_0$) in (III); here $\xi^2<\delta_0/4$, so
$3n_t<m_-$. Since $4a_ja_{j-1}=(N-n)(N-n-1)\sqrt{n(n+1)}/(N\sin^2\varphi)$ and $|b_j|\le N|\xi|/\sin\varphi$, for $n\ge\nu$ and $|x|\le N^{1/4}$ the ratio
$(x-b_j)^2/(4a_ja_{j-1})\le n_t/n+o(1)\le\frac25$, so $\theta_j\in[\eta,\pi-\eta]$, $\sigma_j\le C(Nn)^{-1/2}$, and the coefficients vary on the scale $n$: $e_j\le C/n$,
$|r_j-r_{j-1}|+d_j\le C/n^2$. Lemma~\ref{lem:adtransport}(iii) ($s_j\ge\sin\eta$) gives
$\mathcal N_n=\mathcal N_*(1+O(1/n))$ and $f_j^2=\mathcal N_*\sigma_j(1+\cos2\alpha_j)(1+O(1/n))$, and Lemma~\ref{lem:adtransport}(ii) with $p_j=\sigma_j$ bounds the oscillating part:
$|\sum_{\nu\le n\le m_-}\sigma_j\cos2\alpha_j|\le C[\sigma_\nu+\sum|\Delta\sigma_j|+\sum\sigma_j(e_j+d_j)]\le C(N\nu)^{-1/2}$. So the stretch carries
$\mathcal N_*[\sum_{\nu\le n\le m_-}\sigma_j+O(N^{-1/2})]$, the relative errors $O(1/n)$ costing $\sum_n\sigma_j/n\le CN^{-1/2}$. On the stretch $\sigma_j$ is bounded away from
the turning point: it is $(y\sqrt{1-y/J_t})^{-1}$ up to the relative errors $O(1/n)$, $O(N^{1/4}|\xi|/n)$ and $O(x^2/(Nn))$ (from $x$, the last $O(N^{-1/2}/n)$ even at $\xi=0$), which cost $O(N^{-1/2})$, and it has
variation $\le C(N\nu)^{-1/2}$, so $\sum_{\nu\le n\le m_-}\sigma_j=I(J'+\frac12)-I(N-\nu)+O(N^{-1/2})$.

\emph{(II) $\xi^2<\delta_0/4$, $n_t\ge K_0$.} Multiply the recurrence by $s=\Omega/(\sqrt2N\sqrt{n_t})$ and use the coordinate $i=n+1$, $h=1/n_t$, $t=ih$: by \eqref{eq:Kblock} the links and the diagonal are exactly
$\alpha(t)=\sqrt t\,(1-\xi^2t)$ and $\beta(t,h)=-2\operatorname{sign}(\xi)(1-\xi^2t+\frac12\xi^2h)$, smooth on $t\in[\frac12,4]$ uniformly in $\xi^2\in(0,\delta_0/4)$ (the extension past $3$ accommodates the rounded matching site $m=\lceil3n_t\rceil$) (again with $\beta(\cdot,h)-\beta(\cdot,0)$ constant in $t$), and the energy is
$E=sx=O(N^{-1/4}n_t^{-1/2})$. Then $D_E=4(1-\xi^2t)^2(t-1)+O(E)$ has a simple zero near $t=1$ with $\partial_tD\ge c$, and for $t\le\frac12+h$ the margin
$2(1-\xi^2t)(1-\sqrt t)-C(h+|E|)\ge c$ holds. For $h\le h_0$, i.e.\ $n_t\ge K_0=1/h_0$, Lemma~\ref{lem:turnmass} applies uniformly with $m=\lceil3n_t\rceil$ (its upper endpoint $mh=3+O(h)$ is a regular allowed point). As in (I), in the units of $\hat A$ the mass of the sites $n<m$ is
$\mathcal N_{m-1}[sn_t\int_{t_*}^{mh}D_E^{-1/2}\dd t+O(s)]=\mathcal N_{m-1}[I(N-m)+O((Nn_t)^{-1/2}+|x|/N)]$: $sn_tD_0^{-1/2}\dd t=\dd y/(y\sqrt{1-y/J_t})$ with $y=N(1-\xi^2t)$,
$E\to0$ costs $O(sn_t|E|)=O(|x|/N)$, and $s\le C(Nn_t)^{-1/2}\le CN^{-1/2}$. With the elliptic stretch
($\nu=m$, $mh=3+O(h)$; the flux at the matching site $i=m$, i.e.\ $n=m-1$, differs from that at $n=m$ by a relative $O(n_t^{-1})$ by the one-step transport estimate; thus $\mathcal N_{m-1}=\mathcal N_*(1+O(n_t^{-1}))$, and $I(N-m)=O(\sqrt{n_t/N})$) this gives the claim with error $O(N^{-1/2})$.

\emph{(III) $n_t<K_0$.} The sites $n<n_0$ are boundedly many. Divide the eigenvalue equation $Kf=-\Omega xf$ by $N$: by \eqref{eq:Kblock} the links are
$-(1-\frac{n+1}N)\sqrt{2(n+1)}$, the diagonal is $2\sqrt2\,p\,(1-\frac{2n+1}{2N})$ and the energy is $-2\sqrt2\sin\varphi\,e$, with $p=\xi\sqrt N$, $e=x/\sqrt N$ and
$\sin\varphi=\sqrt{1-p^2/N}$. These are continuous functions of $(p,e,N^{-1})$ on the compact set $|p|\le\sqrt{K_0}$, $|e|\le1$, $0\le N^{-1}\le(2n_0)^{-1}$, $p^2/N\le\xi_0^2$ (here $|x|\le N^{1/4}$), and the
link magnitudes (positive after the alternating sign gauge) stay in $[\frac12,\sqrt{2n_0}]$ there. The one-step transfer matrices for $1\le n\le n_0$, in the unit-flux variables of the rescaled chain (which only rescale the two-component site vectors by square roots of link magnitudes), are continuous on that compact set with determinant one, hence bounded together with their inverses uniformly in $N$. Thus the squared norm of any such two-component vector for $n<n_0$ is bounded by a constant times its squared norm at $n_0$. At $n_0$ ellipticity makes this norm comparable to the local flux of the rescaled chain, which is $O((\Omega/N)\mathcal N_*)$ by the transport estimate on the elliptic stretch (reversal costs only a bounded factor here). Since the rescaled link magnitudes are bounded above and below, $f_{N-1-n}^2\le C(\Omega/N)\mathcal N_*\le CN^{-1/2}\mathcal N_*$ for all $n<n_0$. This uses the two-component norm, not a lower bound on a single site value, which could vanish. The finitely many sites therefore carry $O(N^{-1/2})$ mass per unit reference flux, and $I(N-n_0)\le CN^{-1/2}n_0^{1/2}$. With the elliptic stretch ($\nu=n_0$) this gives the claim, with error $O(N^{-1/2})$.

In (II) and (III), the stretch sum through $n=m_-$ includes the two sites $j=J',J'-1$ not in the defining sum for $\lambda_D$; both are in the regular elliptic region, so omitting them changes the mass per unit reference flux by $O(N^{-1})$. In all three regimes $\lambda_D(x)=I(J'+\frac12)+O(N^{-1/2})$, uniformly in $|\xi|\le\xi_0$ and $|x|\le N^{1/4}$, and integrating $\partial_x\beta=-\lambda_D(x)+O(N^{-1})$ with
$\lambda_D(x)=\lambda_D(0)+O(N^{-1/2})$ gives (D$'$). The consequences for $u$ follow as in the proof of Theorem~\ref{thm:ttcal} (the case $J'<J$ of (E) in Proposition~\ref{prop:calcore}): at an eigenvalue $u\propto f$, the elliptic
transfer between $n_1$ and $J'$ is bounded by the variation bounds of Lemma~\ref{lem:Hblock}, and $|u_{J'}|\le|\Psi^u_{J'}|/\sqrt{a_{J'}}$ with $a_{J'}\asymp N$ gives $u_{J'}^2\le C|Z^u_{J'}|^2/N$.
\end{proof}

\subsection{Phase, calibration and far spectrum}
\begin{proposition}[Sturm phase and calibration of the block]\label{prop:Hcal}
Let $c_*\in(0,\frac16)$, $X_L=N^{c_*}$. (i) Proposition~\ref{prop:phasecore} (with (D$'$)) applies to $\hat A$ with $M=2X_L$, $n_*=\lceil N^{1/3}\rceil$, and gives a continuous increasing $\Theta$ on $[-2X_L,2X_L]$ whose
integer-$\pi$ levels are the eigenvalues $x_r$ of $\hat A$ there, with
$\Theta(x)-\Theta(x')=x\log(LF)-\arg\Gamma(\frac12+\mathrm ix)-[\cdots]_{x'}+O(N^{-b})$, $LF=8N(1-\xi^2)^{3/2}$, $b=1/3-2c_*$.
(ii) Every eigenvector $u$ of $\hat A$ with $|x|\le X_L$ is an eigenvector of $C$ with eigenvalue $\lambda$, and $|\lambda-\nu(2\pi x)|\le N^{-a}$ for every $a<\frac14-c_*$.
\end{proposition}
\begin{proof}
(i) Hypotheses (C), (R) are Lemma~\ref{lem:Hblock} with $\varepsilon_C\le CN^{2c_*-1/3}$, $\varepsilon_R\le C/n_*$, $\varepsilon_S\le C(n_*^{-1}+n_*/N)$, and (D$'$) is Lemma~\ref{lem:Hturn}. By Lemma~\ref{lem:Hblock} and Lemma~\ref{lem:Hturn} the scale is
$LF_1=2\Lambda\e^{\lambda_*}\sin\varphi$ with $\Lambda=n_*\exp[\text{slope sum}]=4J_t\frac{1-q'}{1+q'}(1+O(\varepsilon_S))$ and $\lambda_*=\lambda_D(0)=\log\frac{1+q'}{1-q'}+O(N^{-1/2})$: the regular-side sum and the turning end add up to
$\int_{n_*+1/2}^{J_t}\dd y/(y\sqrt{1-y/J_t})=\log(4J_t/n_*)+O(n_*/N)$, so $LF_1=8J_t\sin\varphi\,(1+O(\varepsilon_S+N^{-1/2}))$, that is $\log LF_1=\log[8N(1-\xi^2)^{3/2}]+O(\varepsilon_S+N^{-1/2})$, which changes $x\log LF_1$ by at most $\varepsilon_\Theta$ for $|x|\le M$.
The error $\varepsilon_\Theta$ of \eqref{eq:phaseerror} is $\le CN^{-b}$.
(ii) $\hat A$ has a simple spectrum and commutes with $C$ (Lemma~\ref{lem:Hexact}), so $Cu=\lambda u$ and $q=(C-\lambda)u=0$. Apply Proposition~\ref{prop:calcore} as in the proof of Theorem~\ref{thm:ttcal} (turning left end, with $J'<J$ in Proposition~\ref{prop:calcore}: $a_j\asymp j+1$ for $j<J'$ and $a_j\le C(j+1)$ everywhere): with $N_1=\lfloor\delta_1N^{\rho_1}\rfloor$, $\rho_1=\frac12-c_*$, $\delta_1$ small,
$N_0=\lceil5C_1N^{c_*}\rceil$, (E) and the extra mass bound are Lemma~\ref{lem:Hturn}; (K) is Lemma~\ref{lem:Hkernel}(d), $\kappa_K\le CN^{-1/4-c_*}$; and (T) follows from Lemma~\ref{lem:Hkernel}(a)
and $|u_m|\le C\mathfrak a/\sqrt{m+1}$ on $N_1<m<J'$, exactly as in the proof of Theorem~\ref{thm:ttcal}, the corner sites $m\ge J'$ (Hermite indices $n'=N-1-m<m_-$) having $|\mathcal C_{n,n'}|\le C\rho_{n'}^{1/2}/N$, $\sum\rho_{n'}\le CN$ and mass $\le C\mathfrak a^2$. Then \eqref{eq:corebound} with $\|q\|=0$ gives
$|\lambda-\nu(2\pi x)|\le CN^{\frac12c_*}(\log N)^{1/2}[N^{-\frac14-c_*}+N^{4c_*-1}]+CN^{c_*-\frac14}\le N^{-a}$.
\end{proof}

\begin{lemma}[The far spectrum]\label{lem:Hfar}
Let $\tilde B=(1-W)\mathcal CW|_{\operatorname{Ran}W}$, so $\tilde B^*\tilde B=C(1-C)$. Then $\|\tilde B\hat A\|\le C_1$ and $\|\tilde B\hat A\|_{\rm HS}^2\le C\log N$. Hence for every eigenvector $u_s$ of $\hat A$ with $|x_s|\ge X$,
$\lambda_s(1-\lambda_s)\le C_1^2X^{-2}$, and $\sum_{|x_s|\ge X}\lambda_s(1-\lambda_s)\le CX^{-2}\log N$.
\end{lemma}
\begin{proof}
Let $\hat H=J-x_0$, $G=\operatorname{diag}(n+\frac12-N)$, so the matrix of $D$ is $K_{\rm full}=\hat HG+G\hat H$ and $K_{\rm full}W=KW$; $\mathcal C$ commutes with $\hat H$, and $F:=\hat H\mathcal C=\mathcal C\hat H$. Then
$\Omega\tilde B\hat A=-(1-W)\mathcal CKW=-(1-W)\bigl[2FG+\mathcal C[G,\hat H]\bigr]W$.
\emph{The commutator term.} $[G,\hat H]$ is tridiagonal with entries $\mp a_n$, and $(1-W)\mathcal C[G,\hat H]W=\tilde B\,W[G,\hat H]W\pm a_{N-1}(1-W)\mathcal C|N\rangle\langle N-1|$ has norm $\le\frac12\cdot2\max_na_n+a_{N-1}\le C\sqrt N\le C\Omega$ (and Hilbert--Schmidt norm $\le\|\tilde B\|_{\rm HS}\sqrt{2N}+C\sqrt N\le C\sqrt{N\log N}$, since $\|\tilde B\|_{\rm HS}^2=\Tr C(1-C)\le C\log N$ by Lemma~\ref{lem:Hexact}(c)).
\emph{The main term.} For $n=N-1-j<N\le n'=N+j'$, $d=n'-n=1+j+j'\ge2$ (except $(j,j')=(0,0)$, treated below), put $F_{n'n}=a_{n'}\mathcal C_{n'+1,n}+a_{n'-1}\mathcal C_{n'-1,n}-x_0\mathcal C_{n'n}$. Lemma~\ref{lem:Hexact}(a) and the recurrences $x_0y_{n'}=a_{n'}y_{n'+1}+a_{n'-1}y_{n'-1}$,
$x_0y_{n'}'=a_{n'}y_{n'+1}'+a_{n'-1}y_{n'-1}'-y_{n'}$ (the derivative of the first) give
\[
 2F_{n'n}=y_n'\Bigl[\frac{a_{n'-1}y_{n'-1}}{d(d-1)}-\frac{a_{n'}y_{n'+1}}{d(d+1)}\Bigr]-y_n\Bigl[\frac{a_{n'-1}y_{n'-1}'}{d(d-1)}-\frac{a_{n'}y_{n'+1}'}{d(d+1)}+\frac{y_{n'}}d\Bigr]
\]
(for $d=1$ the single entry $F_{N,N-1}$ is $O(\sqrt N)$ and is a rank-one term of norm $\le C\sqrt N$). By Lemma~\ref{lem:PR}, $|y_n'|\le CN^{1/4}\rho_n^{1/2}$, $a_{n'}|y_{n'\pm1}|\le CN^{1/4}\rho_{n'}^{1/2}$, $a_{n'}|y_{n'\pm1}'|\le CN^{3/4}\rho_{n'}^{1/2}\varrho_{n'}$ with $\varrho_{n'}=1$ for $n'<2N$ and $(n'/N)^{1/2}$ for $n'\ge2N$ (as $a_{n'}\asymp\sqrt{n'}$), and $|y_{n'}|\le CN^{-1/4}$ for $n'\ge N$; so $|F_{n'n}|\le C\sqrt N(\rho_n\rho_{n'})^{1/2}\varrho_{n'}d^{-2}+CN^{-1/2}\rho_n^{1/2}d^{-1}$, and $|G_n|=j+\frac12\le\min(d,N)$. Put $k(n',n)=F_{n'n}G_n/\Omega$, $\Omega\asymp\sqrt N$, and call $n$ \emph{bulk} if $d_n\ge\delta_1$ (so $\rho_n\le C$).
(i) $n$ bulk, $n'<2N$: $|k|\le C(1+j+j')^{-1}+CN^{-1}\rho_n^{1/2}$-term; the first is a Hilbert kernel, of norm $\le C\pi$ and squared Hilbert--Schmidt norm $\le C\sum_j(1+j)^2\sum_{j'}(1+j+j')^{-4}\le C\log N$.
(ii) $n$ bulk, $n'\ge2N$: $d\ge n'/2$, $\rho_{n'}\varrho_{n'}^2=(n'/N)^{3/2}$, and with $j+\frac12\le N$ the squared Hilbert--Schmidt norm is at most $C\sum_{n'\ge2N}(n'/N)^{3/2}N^3n'^{-4}\le CN^{3/2}\sum_{n'\ge2N}n'^{-5/2}\le C$.
(iii) $n$ not bulk: then $j\ge cN$ (the turning point is at $n=\xi^2N$). For $n'<2N$ the first term is $\le C(\rho_n\rho_{n'})^{1/2}/N$, and for $n'\ge2N$ (using $j+\frac12\le N$, $d\ge n'/2$) it is $\le C\rho_n^{1/2}N(n'/N)^{3/4}n'^{-2}$; since $\sum_n\rho_n\le CN$, the squared Hilbert--Schmidt norm is at most $CN\bigl[N\cdot N^{-2}+N^{2}\sum_{n'\ge2N}(n'/N)^{3/2}n'^{-4}\bigr]\le C$.
(iv) The second term of the bound is $\le CN^{-1}(j+\frac12)\rho_n^{1/2}/(1+j+j')$, of squared Hilbert--Schmidt norm $\le CN^{-2}\sum_n(j+1)\rho_n\le C$.
So $\|\tilde B\hat A\|\le C_1$ and $\|\tilde B\hat A\|_{\rm HS}^2\le C\log N$. For the consequence, $\lambda_s(1-\lambda_s)=\|\tilde Bu_s\|^2=\|\tilde B\hat Au_s\|^2/x_s^2$, and $\sum_s\|\tilde B\hat Au_s\|^2\le\|\tilde B\hat A\|^2_{\rm HS}$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:hermite}}
Take $c_*\in(0,\frac16)$, $X_L=N^{c_*}$ and $X\in[X_L/4,X_L/2]$, and form the central and far blocks $D,C'$ as in case (G). Exact commutation gives $C=D\oplus C'$. By Proposition~\ref{prop:Hcal} and Lemma~\ref{lem:Hfar}, \eqref{eq:TCop} holds for every $a<\min(\frac14-c_*,2c_*)$ (and \eqref{eq:TC} for $a<\min(\frac14-2c_*,2c_*)$), with the phase of Lemma~\ref{lem:latticesum} and all fractional moments by Lemma~\ref{lem:Hexact}(c). At $c_*=1/12$, \eqref{eq:roundedblock}--\eqref{eq:pairedoffset} give the offset and occupation pairing with every exponent $b<1/6$. As in Corollary~\ref{cor:ttvar} the latter and Lemma~\ref{lem:varcore} give the variance with every $b<1/6$. The remaining consequences are the general phase-lattice statements of Appendix~\ref{app:lattice}. \hfill$\square$

\section{Exact commutants and the Airy edge}\label{sec:model}
The Heun construction gives a common eigenbasis whenever the position and
energy operators form a Leonard pair. Proposition~\ref{prop:bisp} gives a
condition under which the continuum travel-time cosine is affine in
position and calibrates the exact Krawtchouk and Hahn Heun blocks. The Airy analysis in
Section~\ref{sec:edge} applies to the full one-orbit class with a precompact
$C^4$ turning layer. There the two Fermi momenta merge, and the proof
compares the correlation operator directly with the Airy projector.

\subsection{Leonard pairs and bispectral chains}
Write $\{A,B\}=AB+BA$.

\begin{theorem}[Heun commutant]\label{thm:heun}
Let $X,Y$ be self-adjoint on a finite-dimensional space ($N\ge1$), each with simple spectrum, eigenvalues $x_0<\dots<x_N$, $y_0<\dots<y_N$, with eigenbases $e$ of $X$ and $f$ of $Y$ ordered by increasing eigenvalue.
Suppose that $Y$ is an irreducible tridiagonal matrix in $e$ and that $X$ is tridiagonal in $f$ (irreducibility of $X$ in $f$ is then automatic, see the proof): a self-adjoint Leonard
pair. For $0\le K,M<N$, let $W$ and $P$ be the spectral projections of $X$ on $\{x_0,\dots,x_K\}$ and of $Y$ on $\{y_0,\dots,y_M\}$, and
$\mathsf H=\{X-\mu_X,Y-\mu_Y\}$ with the midgaps $\mu_X=\frac12(x_K+x_{K+1})$, $\mu_Y=\frac12(y_M+y_{M+1})$. Then
$[\mathsf H,W]=[\mathsf H,P]=0$, and the restrictions of $\mathsf H$ to $\operatorname{Ran}W$, $\operatorname{Ran}(1-W)$ (in the eigenbasis of $X$)
and to $\operatorname{Ran}P$, $\operatorname{Ran}(1-P)$ (in that of $Y$) are irreducible self-adjoint tridiagonal matrices (real Jacobi after a diagonal unitary phasing), hence have simple spectrum.
\end{theorem}
\begin{proof}
For a diagonal matrix $D$, the anticommutator has entries
\begin{equation}
 \{D,B\}_{nn'}=(D_{nn}+D_{n'n'})B_{nn'} .                     \label{eq:anticomm}
\end{equation}
Thus $\mathsf H$ is tridiagonal in the $X$ basis, with upper links
\begin{equation}
 \mathsf H_{n,n+1}=(x_n+x_{n+1}-2\mu_X)Y_{n,n+1}.             \label{eq:Hlinks}
\end{equation}
The lower links are their complex conjugates. The strictly increasing
sequence $x_n+x_{n+1}$ meets $2\mu_X$ only at $n=K$. This removes the link
across the cut, so $[\mathsf H,W]=0$, and leaves every link inside each
block nonzero. The three-term recurrence determines an eigenvector from
its first coordinate. Self-adjointness then gives a simple spectrum in
each block.

To treat the $Y$ basis, first suppose that $X_{k,k+1}=0$ in that basis.
The span of $f_0,\dots,f_k$ would be invariant under both $X$ and $Y$.
Because $X$ has simple spectrum, this subspace would be spanned by a
subset of the $e_n$. Invariance under the irreducible tridiagonal matrix
$Y$ forces this subset to contain the neighbour of each of its sites,
hence the whole chain. This contradicts $k<N$. Exchanging $X$ and $Y$
in the link argument now gives $[\mathsf H,P]=0$ and simplicity of its
two blocks.
\end{proof}
The Krawtchouk and Hahn chains are examples; their exact Heun blocks also have the calibrated travel-time spectrum (Proposition~\ref{prop:bisp}).
The mechanism, a Leonard pair~\cite{Terwilliger} with midgap shifts, is classical~\cite{GVZ,CNV}.

\begin{proposition}[Bispectral chains]\label{prop:bisp}\classP
Let $x=X(t)$ be smooth on the orbit $[t_-,t_+]$ of a chain in the global class with smooth profiles $A,B$ covering $[t_-,t_+]$ (for instance a single layer) and $D_\mu=4A^2-(\mu-B)^2$, with $X'>0$ on $(t_-,t_+)$ ($X'=0$ is allowed, and forced by \eqref{eq:bispD}, at a Dirichlet end), $x_\pm=X(t_\pm)$, and suppose
\begin{equation}
 D_\mu(t)\,X'(t)^2=\kappa\,(x-x_-)(x_+-x)\qquad(t_-<t<t_+)                                   \label{eq:bispD}
\end{equation}
for a constant $\kappa>0$. In continuum travel time,
$\cos\pi\tau=(x_++x_--2x)/(x_+-x_-)$ on the orbit. On orbit sites,
the discrete travel-time profile of Definition~\ref{def:tt} differs from
this affine position profile by $O(L^{-1})$. After subtracting the
cut-bond average, the resulting travel-time matrix on those sites is a
multiple, with factor $-2/(x_+-x_-)$, of the Heun matrix
$\{X-\mu_X,Y-\mu_F\}$ up to $O(L^{-1})$ in
operator norm, with $X=\operatorname{diag}(X(n/L))$ and
$\mu_X=(x_{n_0}+x_{n_0+1})/2$. With $x_c=X(t_c)$,
$t_c=(n_0+\frac12)/L$ and $\Delta x=x_{n_0+1}-x_{n_0}$, the scale is
\begin{equation}
 LF=\frac{8\sin\varphi\,(x_c-x_-)(x_+-x_c)}{(x_+-x_-)\,\Delta x}\bigl(1+O(L^{-1})\bigr).                                \label{eq:bispF}
\end{equation}
\begin{enumerate}
\item[(i)] \emph{Krawtchouk chain} ($p\in(0,1)$ fixed): $a_n=\sqrt{pq(n+1)(N-n)}/N$, $b_n=(p(N-n)+qn)/N$ on $0\le n\le N$, $q=1-p$, $L=N$ (spectrum $\{k/N\}$): $x=t$ and
$D_\mu=(t-t_-)(t_+-t)$. Indeed $D_\mu(t)=4A(t)^2-(\mu-B(t))^2$ is symmetric under $t\leftrightarrow\mu$, so $D_\mu(t)=4A(\mu)^2-(t-B(\mu))^2$ and $t_\pm=B(\mu)\pm2A(\mu)$, where $B(\mu)^2-4A(\mu)^2=(\mu-p)^2$ and $(1-B(\mu))^2-4A(\mu)^2=(\mu-q)^2$; hence $0\le t_-\le t_+\le1$, and $0<t_-<t_+<1$ exactly when $0<\mu<1$ and $\mu\ne p,q$. By $\sqrt{u+v}\le\sqrt u+\sqrt v$, $a_n+a_{n-1}\le2A(n/N)+O(N^{-1/2})$, so $D_\mu\le-c$ gives the margin of (O), at the junction sites too: a Fermi level with $0<t_-<t_+<1$ is in
the global class with two turning ends. By self-duality ($Y$ has the eigenvectors whose component on site $n$ is the coefficient of $t^n$ in $(\sqrt q\,t+\sqrt p)^k(\sqrt p\,t-\sqrt q)^{N-k}$ divided by $\sqrt{\binom Nn}$, and in this eigenbasis $X$ is tridiagonal, which follows from the relation $[Y,[Y,X]]-N^{-2}X=N^{-2}\bigl((p-q)Y-p\bigr)$, a direct check on the tridiagonal $Y$ and diagonal $X=\operatorname{diag}(n/N)$: its right-hand side is diagonal in $f$ and the eigenvalues $k/N$ of $Y$ give $\langle f_i,[Y,[Y,X]]-N^{-2}X\,f_j\rangle=N^{-2}((i-j)^2-1)X_{ij}$, so $X_{ij}=0$ for $|i-j|\ge2$) $(X,Y)$ is a Leonard pair, so the Heun operator commutes with $P$ exactly (Theorem~\ref{thm:heun}); the $T$ of
Definition~\ref{def:tt} with the continuum travel time on the whole orbit (an affine profile, constant on the far zones) differs from it only on the far zones, and $\|[T,P]\|=O(\e^{-cN})$, as in the proof of Proposition~\ref{prop:ttcomm}. Cf.~\cite{CNV}.
\item[(ii)] \emph{Hahn chain}, $\alpha,\beta>-1$ fixed: $B(x)=(x+\alpha+1)(N-x)$, $D(x)=x(N+\beta+1-x)$, $a_n=\sqrt{B(n)D(n+1)}/N^2$, $b_n=(B(n)+D(n))/N^2$ on $0\le n\le N$,
$L=N$ (this $Y$ is the Jacobi matrix of the dual Hahn polynomials, equivalently the Hahn difference operator, with parameters $\alpha$, $\beta$). With $\theta_k=k(k+\alpha+\beta+1)/N^2$, the eigenvalues of $Y$, and $X=\operatorname{diag}(n/N)$,
the tridiagonal relation
\begin{equation}
 Y^2X-2YXY+XY^2-\tfrac2{N^2}(YX+XY)-\tfrac{(\alpha+\beta)^2+2(\alpha+\beta)}{N^4}X=c_1Y+c_0
 \label{eq:hahnrelation}
\end{equation}
holds, with $c_1=-(2N+\beta-\alpha)/N^3$, $c_0=-(\alpha+1)(\alpha+\beta)/N^4$, as a direct entrywise check of tridiagonal matrices. Its right-hand side is diagonal in the eigenbasis $f$ of $Y$, and
between $f_i$ and $f_j$ the left-hand side equals $N^{-4}\bigl((i-j)^2-1\bigr)\bigl((i+j+s)^2-1\bigr)X_{ij}$ with $s=\alpha+\beta+1>-1$; since $i+j+s>1$ for $|i-j|\ge2$, the second factor does not vanish, so $X_{ij}=0$ for $|i-j|\ge2$. Hence $X$ is tridiagonal in $f$ and $(X,Y)$ is a Leonard pair (Theorem~\ref{thm:heun}). Then $A_N=t(1-t)+O(N^{-1})$, $B_N=2t(1-t)+O(N^{-1})$, smooth on $[\delta,1-\delta]$, and $D_\mu=4\mu(t-t_-)(t_+-t)+O(N^{-1})$, $t_\pm=\frac12(1\pm\sqrt{1-\mu})$, so $x=t$
for $0<\mu<1$. On the far zones $a_n+a_{n-1}\le b_n+O(N^{-1})$ by $\sqrt{xy}\le\frac12(x+y)$, so $\mu-b_n-a_n-a_{n-1}\ge\mu-4t(1-t)-O(N^{-1})\ge c$ on the far zones and at their junction sites, which is (O): the chain is in
the global class with two turning ends.
\end{enumerate}
For (i) and (ii), with parameters and Fermi energy in the fixed two-turning-end regime away from its boundaries and a bulk cut, use a single continuum layer covering the orbit. Write $\hat A_{\rm e}$ for the exact block of $\{\mu_X-X,Y-\mu_F\}$ normalized by the link next to the cut as in Definition~\ref{def:tt}. For $X_L=L^{c_*}$ as in Theorem~\ref{thm:ttcal}, the eigenvalues $y$ of $\hat A_{\rm e}$ and $x$ of $\hat A$ in $[-X_L+1,X_L-1]$ pair uniquely (allowing a margin of one at the ends), with
\[
 |y-x|\le CL^{-1}(1+|x|),\qquad
 \|v-u\|\le CL^{-1}(1+|x|)\log L
\]
for phased unit eigenvectors. In particular the exact common eigenmode $v$ has occupation $\lambda_v=\nu(2\pi y)+O(L^{-a})$ for every $0<a<\frac14-c_*$, and the central logit lattice and completeness of Theorem~\ref{thm:cbglobal} hold for $\hat A_{\rm e}$ with the same exponents, with the matched eigenvectors of $C$ coinciding identically (up to phase) with the exact Heun eigenvectors $v$.
\end{proposition}
\begin{proof}
With $\dd\tau=\dd t/(\mathcal T_{\rm orb}\sqrt{D_\mu})$, \eqref{eq:bispD} gives $\dd x/\dd\tau=\mathcal T_{\rm orb}\sqrt{\kappa(x-x_-)(x_+-x)}$, whose solution with $x(0)=x_-$ is
$x=\frac12(x_++x_-)-\frac12(x_+-x_-)\cos(\mathcal T_{\rm orb}\sqrt\kappa\,\tau)$, and $x(1)=x_+$ forces $\mathcal T_{\rm orb}\sqrt\kappa=\pi$.
Replacing $\mu$ by $\mu_F=\mu+O(L^{-1})$ moves each simple turn by $O(L^{-1})$.
In a turning layer, factor the discriminant by its moving simple zero
and use the square-root integral of Lemma~\ref{lem:trapprofile}.
The smooth factor varies by $O(L^{-1})$, and the cosine removes the
square root at the turn. On the common allowed part of the orbit the
cosine changes by $O(L^{-1})$. In the interior where $D_\mu\ge c$,
each link time divided by $L$ equals the integral of $1/\sqrt{D_\mu}$
across that link up to $O(L^{-2})$. The total time divided by $L$ thus
changes by $O(L^{-1})$. This proves the profile estimate, and the matrix
estimate follows by taking the symmetrized product with the bounded
Jacobi matrix $Y-\mu_F$.

At the bulk cut, the link increment has relative error $O(L^{-1})$ and
the averaged travel time has error $O(L^{-1})$. Thus
$\pi\sin(\pi\tau_c)\delta_c=2\Delta x/(x_+-x_-)+O(L^{-2})$ and
$\sin^2\pi\tau_c=4(x_c-x_-)(x_+-x_c)/(x_+-x_-)^2+O(L^{-1})$.
Inserting these estimates in \eqref{eq:ttphase} gives \eqref{eq:bispF}.
The instances are the stated factorizations of the leading discriminant.

For the exact comparison put $h=L^{-1}$ and use the actual smooth coefficients of (i) or (ii) in a single layer. The actual $D_{\mu_F}=4A_L^2-(\mu_F-B_L)^2$ is quadratic in (i) and a polynomial differing in coefficients by $O(h)$ from the leading quadratic in (ii); hence it factors as $(t-t_-)(t_+-t)k_L(t)$ at its actual turning points, with $k_L=\kappa+O(h)$ ($\kappa=1$ or $4\mu_F$) in every fixed derivative norm near the orbit. Put $t=m-r\cos u$, $m=(t_++t_-)/2$, $r=(t_+-t_-)/2$. The continued profile is
\[
 \mathcal G(t)=\cos\left(\frac{\pi\int_0^u k_L(m-r\cos z)^{-1/2}\dd z}
 {\int_0^\pi k_L(m-r\cos z)^{-1/2}\dd z}\right),
\]
continued to imaginary $u$ at the left turn and to $\pi+\mathrm i v$ at the right. It differs from $G_{\rm e}(t)=(m-t)/r$ by $O(h)$ in $C^2$ throughout the layer: the difference is analytic and $O(h)$ on a fixed complex neighbourhood in $u$, even about $0$ and $\pi$. At each turn its even series is analytic in $u^2$ or $(u-\pi)^2$, hence in $t$, with the same bounds by Cauchy's estimate. Away from the turns the coordinate change is regular.

Clip $G_{\rm e}$ on the same far zones as $\mathcal G$, subtract the bond-centred values, and denote its weight by $g_{\rm e}^{\rm cl}$, its normalization by $\Omega_{\rm e}$ (unchanged by clipping). On the block let $R$ be multiplication by $r_n=(\Omega_T/\Omega_{\rm e})g_{\rm e}^{\rm cl}(n)/g_n$. Then $\Omega_{\rm e}/\Omega_T=1+O(h)$, $\|R-1\|\le Ch$ and $|\Delta r_n|\le Ch^2$: the bond-centred profile error is $f(t)-f(t_c)+O(h^3)$ with $\|f\|_{C^2}\le Ch$, $t_c=(n_0+\frac12)h$. Division by the affine weight proportional to $t_c-t\ge h/2$ gives $O(h)$ with derivative $O(h)$ (use the divided difference of $f$, and differentiate the constant $O(h^3)$ remainder). Away from the cut the denominator is bounded below, and on the clipped zones the ratio is constant. The identity
\[
 \hat A_{\rm e}^{\rm cl}=R\hat A+\Omega_T^{-1}[H,R]g\big|_A=R\hat A+O(h)
\]
holds in operator norm since $H=Y-\mu_F$ is tridiagonal, $\Omega_T\asymp h$ and $g$ is bounded.

Both the travel-time and the unclipped Heun weights are positive and bounded below on the forbidden side away from the turn, with link differences $O(h)$. The unnormalized blocks inherit the margin of (O) there, since the margin after multiplication is at least $2g_n(\sigma(b_n-\mu_F)-a_n-a_{n-1})-O(h)$, and this remains positive on a fixed stretch of the layer past the clipping point. For $|x|,|y|\le X_L$, the unnormalized energies are $O(hX_L)$; Lemma~\ref{lem:margin}(a), starting at the Dirichlet node, bounds the unit eigenvectors exponentially on the clipped zone and its adjacent sites. Thus clipping costs $O(\e^{-cL})$ on these vectors even after normalization. The identity and its inverse give $\|(\hat A_{\rm e}-x)u\|\le Ch(1+|x|)$ and $\|(\hat A-y)v\|\le Ch(1+|y|)$. Theorem~\ref{thm:ttphase} supplies gaps $\gtrsim1/\log L$ for $\hat A$ in the doubled window. Each interior level has a nearby level of the other block by the residual bound; any exact Heun eigenvector near $x$ has distance at most $Ch(1+|x|)\log L$ from $u$ after phasing, by expansion in the travel-time eigenbasis. Two orthogonal Heun eigenvectors cannot both satisfy this bound, proving unique pairing. Theorem~\ref{thm:heun} gives exact commutation and Theorem~\ref{thm:ttcal} transfers the calibration (outside the far zones, both Krawtchouk and Hahn are $C^\infty$ in $n/N$, so (V) holds with $\kappa_V=1$). In the central logit window the simple matched eigenvector of $C$ from Theorem~\ref{thm:cbglobal} is not orthogonal to $v$, since both are close to $u$; hence it is $v$ up to phase. The pairing error is smaller than the logit errors there, so the complete central lattice transfers as well.
\end{proof}

\subsection{The Airy defect crossover}\label{sec:edge}
At a simple turning point, the band edge and the local kinetic energy set the same scale on a window of order $L^{1/3}$ sites.
We use the particle or hole correlation operator on the outward side of the cut. Appendix~\ref{app:airy} approximates its eigenfunction columns by Airy functions and controls the sum of their tails. Trace-norm convergence then gives counting statistics, while a separate bound on small occupations gives entropy convergence for every positive R\'enyi index.

\subsubsection{Edge scales and the defect operator}
Assume the one-orbit hypotheses (S$_1$), (V), (L), (O) and (F$_g$) of
Definition~\ref{def:globalclass}. The cut may approach the turning
point. Lemma~\ref{lem:ttwkb} still applies, with its matching site in the
orbit bulk. The profiles $A,B$ in the turning layer are precompact in
$C^4$ as $L$ varies, as for fixed profiles or profiles bounded in $C^5$.
The same setting includes a parity sector of a reflection-symmetric
chain satisfying these assumptions.

Consider a right turning end. For a left turning end reflect
$n\mapsto N+1-n$. Let $\mu_F$ be the midgap and $\sigma$ the sign of
$B-\mu$ beyond the turn. The crossed edge is the lower one for $\sigma=1$
and the upper one for $\sigma=-1$. With the site-centred hopping
$\bar A(t)=\sqrt{A(t)A(t-1/L)}$, the crossed edge is
$B_\sigma=B-2\sigma\bar A$. The simple-turn condition gives a unique
crossing $B_\sigma(t_*)=\mu_F$ near the original turn and a slope bounded
away from zero. Define
\begin{equation}
 n_*=Lt_*,\qquad
 \ell_{\rm e}=\Bigl(\frac{L\,A(t_*)}{|B_\sigma'(t_*)|}\Bigr)^{1/3},\qquad
 E_A=\frac{A(t_*)}{\ell_{\rm e}^2},\qquad
 s=\frac{n-n_*}{\ell_{\rm e}} .                                  \label{eq:edgescales}
\end{equation}
The linearized band edge moves by $E_A$ over $\ell_{\rm e}\asymp L^{1/3}$
sites, matching the kinetic energy on that length. Let $W$ project onto
$n\le n_0$ and write $u_L=(n_0+\frac12-n_*)/\ell_{\rm e}$. Use $P_\sigma=P$
for particles ($\sigma=1$) and $P_\sigma=1-P$ for holes ($\sigma=-1$).
On the outward side of the cut the corresponding correlation operator is
\[
 K_{\rm d}=(1-W)P_\sigma(1-W)\quad\text{on }\ell^2\{n>n_0\}.
\]
Its trace is the mean of the defect count $N_{\rm def}$ and
$\langle\e^{\mathrm i\theta N_{\rm def}}\rangle=\det[1+(\e^{\mathrm i\theta}-1)K_{\rm d}]$.
For a lower edge $N_A=n_F-N_{\rm def}$. For an upper edge the outward
particle count is $N-n_0-N_{\rm def}$, so
$N_A=n_F-(N-n_0)+N_{\rm def}$. The
eigenvalues in $(0,1)$ of $K_{\rm d}$ are the corresponding eigenvalues of $C=WPW$ if $\sigma=-1$ and their complements if $\sigma=1$ (Proposition~\ref{prop:finite}, applied to $P$ and $1-P$, respectively), and
$S^{(\alpha)}=\Tr H_\alpha(K_{\rm d})$. Give site $n$ the cell $[(n-\frac12-n_*)/\ell_{\rm e},(n+\frac12-n_*)/\ell_{\rm e})$ and embed by
$(Jv)(s)=(-\sigma)^n\ell_{\rm e}^{1/2}v_n$ on it; $J$ is an isometry into $L^2(u_L,\infty)$, and the sign removes the alternation of a
band-bottom turn. Let $K_{L,u}$ be $JK_{\rm d}J^*$ translated by $u-u_L$, an operator on $L^2(u,\infty)$.

\begin{theorem}[Simple-turn Airy limit]\label{thm:edge}
In this setting, uniformly for $u_L$ in compact sets,
\begin{equation}
 \norm{K_{L,u_L}-K_{u_L}}_1\le\delta_L:=C\bigl(L^{-1/3}+\mathcal V\bigr),\qquad
 K_u(s,t)=\int_0^\infty\Ai(s+\zeta)\Ai(t+\zeta)\dd\zeta\quad(s,t>u).          \label{eq:edgelimit}
\end{equation}
After translation to a common half-line, $\norm{K_{L,u}-K_u}_1\le C(\delta_L+|u_L-u|)$ for $u_L,u$ in a compact set. Order the intermediate eigenvalues of $C$ decreasingly if $\sigma=-1$ and increasingly if $\sigma=1$. If $u_L\to u$, the resulting occupations (complemented for $\sigma=1$ and padded with zeros) converge in $\ell^1$ to the decreasing eigenvalues of $K_u$. Also,
\begin{equation}
 \Tr K_{\rm d}\longrightarrow\mathsf N_{\Ai}(u)
 =\frac{2u^2\Ai(u)^2-2u\Ai'(u)^2-\Ai(u)\Ai'(u)}3,      \label{eq:Aimean}
\end{equation}
\begin{equation}
 \langle\e^{\mathrm i\theta N_{\rm def}}\rangle\longrightarrow\det[1+(\e^{\mathrm i\theta}-1)K_u],                         \label{eq:AiFCS}
\end{equation}
$\Tr K_{\rm d}(1-K_{\rm d})\to\Tr K_u(1-K_u)$, $S^{(\alpha)}\to\Tr H_\alpha(K_u)$ for every $\alpha>0$, the eigenvalues of $K_{\rm d}$ decay geometrically uniformly in $L$ (Proposition~\ref{prop:Kdecay}), and
\begin{equation}
 |S^{(\alpha)}-\Tr H_\alpha(K_{u_L})|\le C_\alpha
 \begin{cases}
 \delta_L^\alpha(1+|\log\delta_L|)^{1-\alpha},&0<\alpha<1,\\
 \delta_L(1+|\log\delta_L|),&\alpha=1,\\
 \delta_L,&\alpha>1.
 \end{cases}                    \label{eq:Aientropy}
\end{equation}
\end{theorem}

\begin{lemma}[Spectrum of the Airy kernel]\label{lem:airydecay}
For every $u_*\in\mathbb R$ there are $C,c>0$ such that $s_{m+1}(\mathcal A_u)\le C\e^{-cm}$, hence $\lambda_{m+1}(K_u)\le C\e^{-2cm}$, for all $u\ge u_*$ and $m\ge0$,
where $\mathcal A_u:L^2(0,\infty)\to L^2(u,\infty)$ has kernel $\Ai(s+\zeta)$ and $K_u=\mathcal A_u\mathcal A_u^*$.
\end{lemma}
\begin{proof}
$\mathcal A_u$ is a compression of $\mathcal A_{u_*}$, so take $u=u_*$; small $m$ is trivial from $s_{m+1}\le1$, so assume $m$ is large. Let $R\ge\max(1,2|u_*|+1)$ and let $\mathcal B$ have kernel $\sum_k\Ai(s+\zeta_k)\ell_k(\zeta)\Id_{\zeta\le R}$, the
Chebyshev interpolant of degree $m-1$ in $\zeta\in[0,R]$; its rank is at most $m$. $\Ai$ is entire, and the Bernstein ellipse of $[0,R]$ with parameter $\e$
lies in $|z|\le\frac43R$, so the interpolation error is at most $C\e^{-m}\max_{|z|\le4R/3}|\Ai(s+z)|$ \cite[Thm.~8.2]{Trefethen}. For $s\in[u_*,3R]$ we have $|s+z|\le\frac{13}3R$ (as $R\ge2|u_*|+1$), so this maximum is
$\le C\e^{C_1R^{3/2}}$ ($|\Ai(w)|\le C\e^{\frac23|w|^{3/2}}$), and for $s>3R$ it is $\le C\e^{-cs^{3/2}}$, since then $|\arg(s+z)|\le\frac\pi4$
and $|\Ai(w)|\le C\e^{-\frac23\operatorname{Re}w^{3/2}}$ there \cite[9.7.5]{DLMF}. With $\int_{\zeta>R}\int_{s>u_*}\Ai(s+\zeta)^2\le C\e^{-cR^{3/2}}$,
$\norm{\mathcal A_{u_*}-\mathcal B}_2^2\le CR^2\e^{2C_1R^{3/2}-2m}+C\e^{-cR^{3/2}}$; take $R^{3/2}=m/(2C_1)$, and $s_{m+1}\le\norm{\mathcal A_{u_*}-\mathcal B}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:edge}]
\emph{Trace norm.} Appendix~\ref{app:airy} gives Hilbert--Schmidt factors with $K_{L,u_L}=\mathcal A_L\mathcal A_L^*+T_L$, $T_L\ge0$, $\Tr T_L\le L^{-2}$,
$K_{u}=\mathcal A_{u}\mathcal A_{u}^*$ with $\mathcal A_u(s,\zeta)=\Ai(s+\zeta)$ on $s>u$, $\zeta>0$, and
$\norm{\mathcal A_L-\mathcal A_{u_L}}_2\le C\delta_L$. Since $AA^*-BB^*=(A-B)A^*+B(A-B)^*$,
$\norm{AA^*-BB^*}_1\le\norm{A-B}_2(\norm A_2+\norm B_2)$, which is \eqref{eq:edgelimit}. On the common half-line $x>0$, the factor has kernel $\Ai(u+x+\zeta)$. Its $u$-derivative has squared Hilbert--Schmidt norm $\int_0^\infty r|\Ai'(u+r)|^2\dd r$, bounded for $u$ in compact sets. The same product inequality gives the translation bound.

\emph{Occupations and counting statistics.} The full-line Airy transform with kernel $\Ai(s+\zeta)$ is unitary by Plancherel, since it is reflection followed by a Fourier multiplier of modulus one. Thus $K_u$ is the compression to $s>u$ of the projection onto the Airy transforms of functions supported on $\zeta>0$. Such transforms are real analytic in $s$: the Airy decay at positive argument makes the integral converge locally uniformly for complex $s$. If the compact operator $K_u$ had an eigenvalue one, its eigenfunction extended by zero would belong to the range of that projection and vanish on $(-\infty,u)$, a contradiction. Therefore $\|K_u\|<1$. For $u_L$ in a compact set the bound is uniform by compression from its lowest endpoint, so $K_{\rm d}$ has no unit eigenvalues for large $L$. The trace-norm eigenvalue bound then gives the occupation statement with the indicated ordering. Integrating $K_u(s,s)=\Ai'(s)^2-s\Ai(s)^2$ gives \eqref{eq:Aimean}, and Fredholm determinant continuity gives \eqref{eq:AiFCS}.

\emph{Entropy and variance.} The eigenvalue lists of both operators obey $\lambda_j\le C\e^{-cj}$ by Lemma~\ref{lem:airydecay} and Proposition~\ref{prop:Kdecay}. If their trace-norm distance is at most $\eta<1/2$ (for $\eta\ge1/2$, both entropies are uniformly bounded), take $J=\lceil C_\alpha(1+|\log\eta|)\rceil$. For large enough $C_\alpha$ the sum of both entropy tails is $O(\eta)$, since $H_\alpha(t)\le C_{\alpha,p}t^p$ (with $p=\alpha$ for $\alpha<1$, and any $p<1$ for $\alpha=1$). On the first $J$ terms, H\"older continuity gives $C_\alpha J^{1-\alpha}\eta^\alpha$ for $\alpha<1$, and \eqref{eq:entropycont} gives $\eta[1+\log(J/\eta)]$ for $\alpha=1$. The variance and $H_\alpha$ for $\alpha>1$ are Lipschitz, so the full eigenvalue lists give an $O(\eta)$ bound directly. These bounds apply with the distance in \eqref{eq:edgelimit} and with the translated distance.
\end{proof}

\subsubsection{Instances}
\emph{Traps and polynomial chains.} Single-well traps, half traps (Sec.~\ref{sec:trap}) and the Krawtchouk and Hahn chains
(Proposition~\ref{prop:bisp}(i),(ii)) satisfy the hypotheses at each turning end, the Krawtchouk chain with hopping vanishing at the chain
end. For the lattice trap $a_n=1$, $b_n=4(2n/N-1)^2$ the turn is a band-bottom one and $\ell_{\rm e}=(a/b'(n_t))^{1/3}$, with $b'$ the slope per site
(Fig.~\ref{fig:trap}); the Hahn chain has band-top turns. The site-centred $\bar A$ in $t_*$ moves $u_L$ only by $O(L^{-1/3})$, within
$\delta_L$; numerically it removes the leading finite-size offset when $A'(t_*)\ne0$.

\subsubsection{Matching regimes}
The two limits of the same continuum expression are
\begin{equation}
 \mathsf N_{\Ai}(u)=\frac2{3\pi}(-u)^{3/2}+O(1)
 \quad(u\to-\infty),\qquad
 \mathsf N_{\Ai}(u)\sim\frac{\e^{-4u^{3/2}/3}}{16\pi u^{3/2}}
 \quad(u\to+\infty),
\end{equation}
the active-side phase volume and the forbidden tunnelling tail of one defect crossover.
Both follow from $\mathsf N_{\Ai}(u)=\int_u^\infty(r-u)\Ai(r)^2\dd r$, which holds because $\mathsf N_{\Ai}''=\Ai^2$ from the closed form and $\mathsf N_{\Ai},\mathsf N_{\Ai}'\to0$ at $+\infty$.
For $u\to+\infty$, $\Ai(r)^2\sim\e^{-4r^{3/2}/3}/(4\pi\sqrt r)$ and Laplace's method (the phase has slope $2\sqrt u$) gives
\begin{equation}
 \frac{\e^{-4u^{3/2}/3}}{4\pi\sqrt u}\int_0^\infty x\,\e^{-2\sqrt u\,x}\dd x=\frac{\e^{-4u^{3/2}/3}}{16\pi u^{3/2}}.
\end{equation}
For $u=-U\to-\infty$, the negative-axis Airy asymptotics give $\Ai(-U)=\pi^{-1/2}U^{-1/4}(\sin\vartheta+O(U^{-3/2}))$ and $\Ai'(-U)=-\pi^{-1/2}U^{1/4}(\cos\vartheta+O(U^{-3/2}))$, $\vartheta=\frac23 U^{3/2}+\frac\pi4$. In \eqref{eq:Aimean} the squared terms add to $2U^{3/2}/(3\pi)+O(1)$, and the mixed term is $O(1)$.
The no-defect probability is
$\det(1-K_u)$, the Tracy--Widom distribution~\cite{TW}, and Eisler~\cite{Eisler2013} obtained the continuum
trapped-fermion Airy crossover for counting statistics and entropy. The discrete-OPE asymptotics of
Baik--Kriecherbauer--McLaughlin--Miller~\cite{BKMM} offer another route for polynomial chains; the argument above uses only the recurrence.

\section{Local logarithms and remote levels}\label{sec:critical}
The single bond across the cut gives a divided-difference kernel in
the energy basis. Its numerator depends only on the eigenfunctions
at the two cut sites, where the resolvent is close to that of a
constant-coefficient chain. This gives the leading variance. A
low-rank displacement bound controls small singular values and
extends the result to the entropy weights.

The trace asymptotics also use a global bound on the number of levels
in a very narrow Fermi window.
Section~\ref{sec:cbcrit} shows that the bound allows a remote doublet
to insert a level in the central spectrum. The spectral matching of
Appendix~\ref{sec:cbglobal} uses additional information along the
whole orbit.

\subsection{Setting}
Let $Y=Y_L$ be a real Jacobi matrix on $\ell^2\{1,\ldots,N\}$, $N=N_L$,
with diagonal $b_n$ and off-diagonal $a_n\neq0$; a diagonal sign gauge
makes $a_n>0$ without changing $W$ or $C$. Let $\mu=\mu_L\in\mathbb R$,
$P=\Id(Y\le\mu)$, let $W$ project onto the sites $n\le n_0=n_0(L)$, and
$C=WPW|_{\operatorname{Ran}W}$. Write $Y\varphi_k=E_k\varphi_k$ for an
orthonormal eigenbasis, $v_k=(\varphi_k(n_0),\varphi_k(n_0+1))^{\mathsf T}$,
$a=a_{n_0}$ and $J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
The \emph{cut spectral measure} is the $2\times2$ matrix measure
$M=\sum_kv_kv_k^{\mathsf T}\delta_{E_k}$; its Stieltjes transform
$G_c(z)=\sum_kv_kv_k^{\mathsf T}(E_k-z)^{-1}$ is the
$\{n_0,n_0+1\}$ block of $(Y-z)^{-1}$, and $\operatorname{tr}M(\mathbb R)=2$.

\begin{definition}\label{def:smoothcut}
A family $(Y_L,\mu_L,n_0(L))$ is a \emph{smooth critical cut} (``locally critical'' in Sec.~\ref{sec:hierarchy}) if there are
constants $c_0,C_0,\kappa,\eta_0>0$ such that for all large $L$:
\begin{enumerate}
\item[(S)] for $|n-n_0|\le\kappa L$ the sites $n,n+1,n+2$ lie in the chain,
$c_0\le a_n\le C_0$, $|b_n|\le C_0$ and
$|a_{n+1}-a_n|+|b_{n+1}-b_n|\le C_0/L$;
\item[(F)] $|\mu-b_{n_0}|\le2(1-\eta_0)a_{n_0}$;
\item[(N)] for every fixed $\varepsilon>0$,
$\#\{k:|E_k-\mu|\le L^{-1-\varepsilon}\}=o(\log L)$.
\end{enumerate}
\end{definition}
Here (S) is slow variation on the scale $L$ in a window of fixed relative
size, and (F) says that the Fermi level lies in the bulk of the local band
$[b_{n_0}-2a_{n_0},b_{n_0}+2a_{n_0}]$, i.e.\ the local Fermi velocity
is nonzero. Nothing is assumed away from the window:
turning points, other Fermi points, ends and defects are allowed. The only
global input is (N), a statement about the spectrum alone; it holds when
the chain has no turning point at the Fermi level
(Lemma~\ref{lem:noturn}) and in the global class (Lemma~\ref{lem:ttwkb}(i)).

\begin{lemma}[Cut Loewner identity]\label{lem:loewner}
If $E_k\le\mu<E_l$ then
$\langle\varphi_l,W\varphi_k\rangle=a\,v_l^{\mathsf T}Jv_k/(E_k-E_l)$.
The nonzero eigenvalues of $C(1-C)$ are the squared singular values of
the matrix $B_{lk}=\langle\varphi_l,W\varphi_k\rangle$, $E_k\le\mu<E_l$,
and $\|B\|\le\frac12$.
\end{lemma}
\begin{proof}
$[Y,W]$ is supported on the crossing link:
$[Y,W]_{n_0+1,n_0}=a=-[Y,W]_{n_0,n_0+1}$. Hence
$(E_k-E_l)\langle\varphi_l,W\varphi_k\rangle
=-\langle\varphi_l,[Y,W]\varphi_k\rangle=a\,v_l^{\mathsf T}Jv_k$.
The second statement is the identity $B^*B=K'(1-K')$, $K'=PWP$, used in
Proposition~\ref{prop:FMjacobi}, and $\|B\|=\|(1-P)(W-\frac12)P\|\le\frac12$.
\end{proof}
Thus $V_L:=\Tr C(1-C)=\sum_{E_k\le\mu<E_l}a^2(v_l^{\mathsf T}Jv_k)^2/(E_l-E_k)^2$.
We write $x_k=\mu-E_k\ge0$ and $y_l=E_l-\mu>0$, so that the denominator is
$(x_k+y_l)^2$.

\subsection{The local law at the cut}
Let $G^0$ be the $\{0,1\}$ block of the resolvent of the infinite chain
with constant coefficients $a=a_{n_0}$, $b=b_{n_0}$. For real $E$ in the
interior of its band put $2a\cos q=b-E$, $q\in(0,\pi)$ (so $q=\pi-q_F$ at $E=\mu$). Then
\begin{equation}
 m(E):=\frac1\pi\operatorname{Im}G^0(E+i0)
 =\frac1{2\pi a\sin q}\begin{pmatrix}1&-\cos q\\-\cos q&1\end{pmatrix},
 \qquad \det m(E)=\frac1{4\pi^2a^2}.                     \label{eq:frozendensity}
\end{equation}
Indeed the half-line Weyl function solves $a^2m_*^2-(b-z)m_*+1=0$; with
$w=am_*$, $|w|<1$, one has $w+w^{-1}=(b-z)/a$, and
$G^0=(a(1-w^2))^{-1}\left(\begin{smallmatrix}w&-w^2\\-w^2&w\end{smallmatrix}\right)$;
at $w=\e^{iq}$ this gives \eqref{eq:frozendensity}. Its eigenvalues
$(1\pm\cos q)/(2\pi a\sin q)$ are bounded below under (F).

\begin{lemma}[Cut local law]\label{lem:locallaw}
Let the family satisfy (S) and (F). There are $\delta_0,\eta_*,\kappa',C,C_1>0$ with $\eta_*\le\min(1,\delta_0)$ and $\kappa'\in(0,\kappa/2]$
such that for all large $L$, $|E-\mu|\le2\delta_0$ and $C_1L^{-1}\log L\le\eta\le\eta_*$,
\begin{equation}
 \|G_c(E+i\eta)-G^0(E+i\eta)\|\le\frac C{L\eta},\qquad
 \Bigl\|\frac1\pi\operatorname{Im}G_c(E+i\eta)-m(\mu)\Bigr\|
 \le C\Bigl(|E-\mu|+\eta+\frac1{L\eta}\Bigr).          \label{eq:locallaw}
\end{equation}
The proof also gives the Weyl-function bounds \eqref{eq:sitelocal} below at every site $|r-n_0|\le\kappa'L$ (and not only at $n_0$).
\end{lemma}
\begin{proof}
Put $z=E+i\eta$. Let $m_n=(Y_{[n,N]}-z)^{-1}(n,n)$ be the Weyl function of
the right part of the chain starting at $n$. Then $m_N=(b_N-z)^{-1}$ and
$m_n=f_n(m_{n+1})$, $f_n(m)=(b_n-z-a_n^2m)^{-1}$; every $m_n$ lies in the
upper half plane $\mathbb H$. The left Weyl function $\tilde m_n=(Y_{[1,n]}-z)^{-1}(n,n)$ satisfies
$\tilde m_n=\tilde f_n(\tilde m_{n-1})$, $\tilde f_n(m)=(b_n-z-a_{n-1}^2m)^{-1}$, and everything below holds for it with
$a_n$ replaced by $a_{n-1}$ (written with tildes). Choose $\delta_0>0$ small and $\kappa'\in(0,\kappa/2)$ so small that with $\kappa_1:=2\kappa'<\kappa$,
(S) and (F) give $|E-b_n|\le2(1-\eta_0/2)a_n$ for $|n-n_0|\le\kappa_1L$ (and, for large $L$, the same with $a_{n-1}$ and $\eta_0/4$, with $n-1$ still inside the (S) window). The frozen map $f_n$ has the
fixed points $m_n^\pm=w_n^{\pm1}/a_n$, where $w_n+w_n^{-1}=(b_n-z)/a_n$ and
$w_n=\e^{iq_n}$ with $\operatorname{Im}q_n\ge c\eta$ and
$\sin\operatorname{Re}q_n\ge c$. In the coordinate
$\omega_n(m)=(m-m_n^+)/(m-m_n^-)$ the map is linear:
$\omega_n(f_n(m))=w_n^2\,\omega_n(m)$, and $|w_n|^2\le1-c\eta$.
Since $\operatorname{Im}m_n^-\le-c$, we have $|m-m_n^-|\ge c$ on $\mathbb H$;
on $\mathbb R$, $|m-m_n^+|=|m-\overline{m_n^+}|$ and
$|m_n^--\overline{m_n^+}|\le C\eta$, so $|\omega_n|\le1+C\eta\le2$ on
$\mathbb H$ by the maximum principle ($\omega_n(\infty)=1$). The fixed
points are Lipschitz in $(a_n,b_n)$, so
\begin{equation}
 |\omega_r(m)-\omega_{r+1}(m)|+|\tilde\omega_{r+1}(m)-\tilde\omega_r(m)|\le\frac CL\qquad(m\in\mathbb H,\ |r-n_0|\le\kappa_1L).          \label{eq:drift}
\end{equation}
With $e_r=|\omega_r(m_r)|$,
\[
 e_r\le|w_r|^2\bigl(e_{r+1}+|\omega_r(m_{r+1})-\omega_{r+1}(m_{r+1})|\bigr)
 \le(1-c\eta)(e_{r+1}+C/L).
\]
Iterate from $r+K$ down to $r$, with $K=\lceil2\log L/(c\eta)\rceil\le\kappa'L$
(this fixes $C_1$), starting from $e_{r+K}\le2$, for any $|r-n_0|\le\kappa'L$:
$e_r\le2L^{-2}+C/(L\eta)$, and the same for $\tilde e_r=|\tilde\omega_r(\tilde m_r)|$. As $m=(m^+-\omega m^-)/(1-\omega)$
and $|m^\pm|\le C$, enlarging $C_1$ so that $C/(L\eta)\le\frac14$ gives, uniformly in $|r-n_0|\le\kappa'L$,
\begin{equation}
 |\omega_r|+|\tilde\omega_r|\le\frac C{L\eta},\quad |m_r-m_r^+|+|\tilde m_r-\tilde m_r^+|\le\frac C{L\eta},\quad |m_r|+|\tilde m_r|\le C,\quad|1-\omega_r|,|1-\tilde\omega_r|\ge\tfrac12
 \label{eq:sitelocal}
\end{equation}
(the $\omega$'s evaluated at the Weyl functions). At $r=n_0+2$ this gives
$|m_{n_0+2}-m^+_{n_0+2}|\le C/(L\eta)$, and $m^+_{n_0+2}$ differs from the
fixed point at $(a_{n_0},b_{n_0})$ by $O(1/L)$; the same holds for $\tilde m_{n_0-1}$. By the Schur complement,
\[
 G_c(z)^{-1}=\begin{pmatrix}b_{n_0}-z-a_{n_0-1}^2\tilde m_{n_0-1}&a\\
 a&b_{n_0+1}-z-a_{n_0+1}^2m_{n_0+2}\end{pmatrix},
\]
and the same formula with the frozen Weyl function gives
$G^0(z)^{-1}=\left(\begin{smallmatrix}a/w&a\\a&a/w\end{smallmatrix}\right)$,
whose determinant $a^2(w^{-2}-1)$ is bounded away from zero. This gives the
first bound in \eqref{eq:locallaw}. The second follows because $G^0$ is
analytic in $z$ near $[\mu-2\delta_0,\mu+2\delta_0]$.
\end{proof}
In the coordinates $\omega_r$, each Riccati step contracts by a factor
at most $1-c\eta$. The coordinate change between sites contributes
$O(L^{-1})$ per step. Summing the discounted errors gives $O((L\eta)^{-1})$.

\begin{lemma}[Interval masses]\label{lem:masses}
Under (S) and (F), with $\delta\le\delta_0$ and $\eta$ as in
Lemma~\ref{lem:locallaw}: for every interval $I\subset[\mu-2\delta_0,\mu+2\delta_0]$
with $|I|\ge\eta$, $\operatorname{tr}M(I)\le C|I|$; and for every interval
$I\subset[\mu-\delta,\mu+\delta]$,
\[
 \|M(I)-|I|\,m(\mu)\|\le C\Bigl(\delta+\eta+\frac1{L\eta}\Bigr)|I|
 +C\eta\log\frac{\e}{\eta}.
\]
\end{lemma}
\begin{proof}
Let $h_t(E)=\pi^{-1}\operatorname{Im}G_c(E+it)=\int P_t(E-E')\dd M(E')$ with
the Poisson kernel $P_t$. Since $P_t\ge(2\pi t)^{-1}$ on $[-t,t]$,
$M([E-t,E+t])\le2\pi t\,h_t(E)$, which is $O(t)$ for $\eta\le t\le\eta_*$ by
\eqref{eq:locallaw} (for $|I|\in[\eta,2\eta)$ cover $I$ by an interval of half-width $\eta$ around its midpoint, giving $M(I)\le C\eta\le C|I|$); for $t\ge\eta_*$ use $\operatorname{tr}M\le2$. Next
$\int_Ih_\eta=\int(P_\eta*\Id_I)\dd M$ and
$|P_\eta*\Id_I-\Id_I|(E')\le C\min(1,\eta/d(E'))$, $d$ the distance to
$\partial I$. Summing the upper bound over the shells
$2^j\eta\le d<2^{j+1}\eta$ gives
$\|\int_Ih_\eta-M(I)\|\le C\eta\log(\e/\eta)$, and \eqref{eq:locallaw}
evaluates $\int_Ih_\eta$.
\end{proof}

\subsection{Blocks with subleading variance}
\begin{lemma}\label{lem:blocks}
Assume (S) and (F) and let $0<\tau\le\eta_1\le\delta\le\delta_0$, with
$\eta_1\ge\eta$ for an $\eta$ as in Lemma~\ref{lem:locallaw}. Then
\begin{align*}
 &\textstyle\sum_{\max(x_k,y_l)>\delta}|B_{lk}|^2\le4a^2\delta^{-2},\\
 &\textstyle\sum_{x_k,y_l\le\eta_1}|B_{lk}|^2\le8+\frac4{\pi^2}
  \log\frac{16\eta_1}\tau+\#\{k:|E_k-\mu|<\tau\},\\
 &\textstyle\sum_{x_k\le\eta_1<y_l\le\delta}|B_{lk}|^2
  +\sum_{y_l\le\eta_1<x_k\le\delta}|B_{lk}|^2\le C .
\end{align*}
\end{lemma}
\begin{proof}
If $\max(x,y)>\delta$ then $x+y>\delta$; bound
$(v_l^{\mathsf T}Jv_k)^2\le|v_l|^2|v_k|^2$ and use $\sum_k|v_k|^2=2$.
For the second line, rows and columns with $|E-\mu|<\tau$ contribute at
most their number, since $\sum_l|B_{lk}|^2\le\|W\varphi_k\|^2\le1$ and
likewise for columns. The rest is the block $B'=\Pi_+W\Pi_-$ with
$\Pi_-=\Id_{[\mu-\eta_1,\mu-\tau]}(Y)$, $\Pi_+=\Id_{[\mu+\tau,\mu+\eta_1]}(Y)$.
It satisfies the displacement equation
$Y\Pi_+B'-B'Y\Pi_-=\Pi_+[Y,W]\Pi_-$ of rank at most two, its norm is at
most $\frac12$, and the two spectral intervals have cross-ratio
$\gamma=(\eta_1+\tau)^2/(4\eta_1\tau)\le\eta_1/\tau$, so Lemma~\ref{lem:displacement}
with $p=1$ gives $\sum_js_j(B')^2\le8(1+\log(16\gamma)/(2\pi^2))$.
For the third line split $y$ into dyadic shells $(2^j\eta_1,2^{j+1}\eta_1]$:
by Lemma~\ref{lem:masses} (the mass of an interval is at most $C$ times its length) the shell contributes at most
$a^2\operatorname{tr}M([\mu-\eta_1,\mu])\operatorname{tr}M(\text{shell})
/(2^j\eta_1)^2\le C2^{-j}$.
\end{proof}

\subsection{Level separation and remote levels}
\begin{lemma}[No turning point at the Fermi level]\label{lem:noturn}
Suppose the bounds of (S) hold at every $1\le n<N$ with $N\le C_0L$, and
$|\mu-b_n|\le2(1-\eta_0)a_n$ for every $n$ (with $a_0:=a_1$,
$a_N:=a_{N-1}$). Then there are $c_N,\delta_1>0$ such that consecutive
eigenvalues of $Y_L$ in $[\mu-\delta_1,\mu+\delta_1]$ are at least $c_N/L$
apart; we call this \emph{level separation}, (N$^+$). In particular (N) holds, and Theorem~\ref{thm:lwsmooth}
applies to every cut with $\kappa L\le n_0\le N-\kappa L$. If moreover $N\ge L/C_0$, these consecutive eigenvalues are at most
$C/L$ apart, and the normalized eigenvectors with $|E_k-\mu|\le\delta_1$ satisfy $\varphi_k(n)^2\le C/L$ for every $n$.
\end{lemma}
\begin{proof}
For real $E$ with $|E-\mu|\le\delta_1$ let $u_0=0$, $u_1=1$ and
$a_nu_{n+1}=(E-b_n)u_n-a_{n-1}u_{n-1}$ for $1\le n\le N$; the eigenvalues
are the zeros of $u_{N+1}$. With $c_n=(E-b_n)/(2a_n)$, $|c_n|\le1-\eta_0/2$,
the form $Q_n(x,y)=x^2+y^2-2c_nxy\ge\frac{\eta_0}2(x^2+y^2)$ is conserved by a
constant-coefficient step. In general a direct computation gives
\[
 Q_n(u_n,u_{n+1})-Q_n(u_{n-1},u_n)=(1-a_{n-1}/a_n)(u_{n-1}u_{n+1}-u_{n-1}^2),
\]
and $|Q_{n+1}-Q_n|\le2|c_{n+1}-c_n||xy|$. By (S) both are
$O(L^{-1})$ relative to $Q_n$, so the quantities $u_n^2+u_{n+1}^2$ are
comparable along the chain within a factor $\e^{CN/L}$. For any Jacobi recurrence
$a_ju_{j+1}+a_{j-1}u_{j-1}+b_ju_j=xu_j$, a solution $u$ with $x$-independent data vanishing at the site before the first and a solution
$f$ with $f_{J+1}=0$, $f_J=1$ satisfy the telescoped Christoffel--Darboux (discrete Wronskian) identities
\begin{equation}
 a_j(u_j\partial_xu_{j+1}-u_{j+1}\partial_xu_j)=\sum_{i\le j}u_i^2,\qquad
 a_j(f_j\partial_xf_{j+1}-f_{j+1}\partial_xf_j)=-\sum_{i>j}f_i^2,                                   \label{eq:wronskian}
\end{equation}
by summing the recurrence against $\partial_xu$ (resp.\ $\partial_xf$) from that end. So the angle of $\Psi^u_j=\sqrt{a_j}(u_{j+1},u_j)^{\mathsf T}$
has derivative $-\sum_{i\le j}u_i^2/|\Psi^u_j|^2$, that of $\Psi^f_j$ has derivative $\sum_{i>j}f_i^2/|\Psi^f_j|^2$, and a linear map $S$
multiplies angular derivatives by $\det S\,|v|^2/|Sv|^2$. Here, with $E$ for $x$ at $j=N$, \eqref{eq:wronskian} shows
that the Pr\"ufer angle $\theta=\arg(u_N+iu_{N+1})$ satisfies
$0<\theta'(E)=\sum_nu_n^2/[a_N(u_N^2+u_{N+1}^2)]\le CL$. Eigenvalues are the
points $\theta\in\pi\mathbb Z$, so consecutive ones are at least
$\pi/(CL)$ apart. If $N\ge L/C_0$, comparability also gives
$\sum_nu_n^2\ge cN(u_m^2+u_{m+1}^2)$ for every $m$. At $m=N$ this gives $\theta'\ge cL$, so consecutive eigenvalues are at most
$\pi/(cL)$ apart; at an eigenvalue it gives $\varphi_k(n)^2=u_n^2/\sum_mu_m^2\le C/N$.
\end{proof}

\begin{remark}[Why the nearest-neighbour hypothesis is needed: remote pairs]\label{rem:remote}
Remove the $K$ end sites at each end of a smooth chain and let
$P'=P_0\oplus\sum_{r=1}^K|\psi_r\rangle\langle\psi_r|$, with $P_0$ the Fermi projection of the shortened chain and
$\psi_r=(e_r+e_{N+1-r})/\sqrt2$. The kernel of $P'$ near the cut equals
that of $P_0$, so the local sine limit is
unchanged, but $C'=C_0\oplus\frac12\Id_K$ and
$\Tr C'(1-C')=\Tr C_0(1-C_0)+K/4$, which changes the logarithmic
coefficient for $K\asymp\log L$. This $P'$ is not the Fermi projection of any
nearest-neighbour chain with a gap at the Fermi level for $K\ge3$: there
the cross block has displacement rank two, so by the
Beckermann--Townsend bound $s_{j+2}(B)\le Z_1s_j(B)$ with $Z_1<1$, every
eigenvalue of $C$ in $(0,1)$ has multiplicity at most two, whereas $C'$
has the eigenvalue $\frac12$ with multiplicity at least $K$. For $K\gg\log L$ it
also violates \eqref{eq:FMjacobi}.
\end{remark}

\subsection{All symmetric trace functionals}
\begin{theorem}[Landau--Widom law for smooth critical cuts]\label{thm:lwsmooth}
(i) For every smooth critical cut,
\begin{equation}
 \Tr C_L(1-C_L)=\frac{\log L}{2\pi^2}+o(\log L).                  \label{eq:nvsmooth}
\end{equation}
(ii) Let the family be a smooth critical cut. Let
$h:[0,1]\to\mathbb R$ be continuous, $h(t)=h(1-t)$, and
$|h(t)|\le C(t(1-t))^{\alpha_0}$ for some $\alpha_0>0$. Then
\begin{equation}
 \Tr h(C_L)=\frac{\log L}{2\pi^2}\int_0^1\frac{h(t)}{t(1-t)}\dd t+o(\log L).
                                                               \label{eq:lwsmooth}
\end{equation}
In particular the R\'enyi entropies satisfy
$S_L^{(n)}=\frac1{12}(1+n^{-1})\log L+o(\log L)$ for every $0<n\le\infty$.
\end{theorem}
\begin{proof}
\emph{Proof of (i).} Fix $\varepsilon'\in(0,\frac14)$, $\rho\in(0,\frac12)$, $\delta\le\delta_0$ and put
$\eta=L^{-1+\varepsilon'}$, $\eta_1=L^{-1+2\varepsilon'}$,
$\tau=L^{-1-\varepsilon'}$. By Lemma~\ref{lem:blocks} and (N), all pairs
outside $Q=\{\eta_1<x,y\le\delta\}$ contribute
$O(1+\varepsilon'\log L)+O_{\delta}(1)+o(\log L)$.
Let $t_i=\eta_1(1+\rho)^i$, replace $\delta$ by the largest $t_n\le\delta$, and cover $Q$ by the cells
$I_i\times I_j$, $I_i=(t_{i-1},t_i]\cap(\eta_1,\delta]$. On a cell,
$(x+y)^{-2}$ varies by a factor at most $(1+\rho)^2$, and
$\sum_{\rm cell}(v_l^{\mathsf T}Jv_k)^2=\operatorname{tr}(M_+(I_j)JM_-(I_i)J^{\mathsf T})$,
where $M_-(I)=M(\mu-I)$, $M_+(I)=M(\mu+I)$. Every cell side is at least
$\rho\eta_1/2$, so by Lemma~\ref{lem:masses}
$M_\pm(I)=|I|(m(\mu)+R_\pm)$ with
$\|R_\pm\|\le\epsilon_L:=C(\delta+L^{-\varepsilon'}\rho^{-1}\log L)$. Since
$\operatorname{tr}(mJmJ^{\mathsf T})=2\det m=(2\pi^2a^2)^{-1}$ by
\eqref{eq:frozendensity},
\[
 a^2\operatorname{tr}(M_+(I_j)JM_-(I_i)J^{\mathsf T})
 =\frac{|I_i||I_j|}{2\pi^2}\bigl(1+O(\epsilon_L)\bigr).
\]
Summing over cells,
$\sum_Q|B_{lk}|^2=(2\pi^2)^{-1}(1+O(\rho+\epsilon_L))\iint_Q(x+y)^{-2}\dd x\dd y$,
and $\iint_Q(x+y)^{-2}=\log[(\eta_1+\delta)^2/(4\eta_1\delta)]
=(1-2\varepsilon')\log L+O_\delta(1)$. Hence
$\limsup_L|V_L/\log L-(2\pi^2)^{-1}|\le C(\rho+\delta+\varepsilon')$; let
$\rho,\delta,\varepsilon'\downarrow0$.

\emph{Proof of (ii).} Write $h(t)=H(t(1-t))$ with $H$ continuous on $[0,\frac14]$; by
Lemma~\ref{lem:loewner}, $\Tr h(C)=\sum_jH(s_j^2)$ over the singular values
$s_j$ of $B$.

\emph{Tail.} Fix $0<\alpha\le\frac12$, $\tau=L^{-2}$ and a constant $\delta\in(0,\delta_0]$. In the block $x,y\le\delta$, delete the rows and columns with distance less than $\tau$ from $\mu$. The deleted row block and the remaining deleted column block each have norm at most $1/2$ and combined rank at most $n_\tau$, with $n_\tau=\#\{|E_k-\mu|\le\tau\}=o(\log L)$ by (N). The remaining block has displacement rank two and cross-ratio at most $\delta/\tau$. Lemma~\ref{lem:displacement} and Rotfel'd's inequality $\sum s_j(X+X')^q\le\sum s_j(X)^q+\sum s_j(X')^q$ for $0<q\le1$~\cite{Rotfeld}, with $q=2\alpha$, give an $O_\alpha(\log L)$ moment bound for this block.

For the part $x\ge\delta$, split $x$ into dyadic bands $R\le x<2R$, $R=2^j\delta$, $j\ge0$. On each band expand
\[
 (x+y)^{-1}=\sum_{k\ge0}\frac{(-1)^k(x-3R/2)^k}{(y+3R/2)^{k+1}}.
\]
By the cut Loewner identity and $\sum_k|v_k|^2=2$, each term of the corresponding matrix has rank at most two and norm at most $CR^{-1}3^{-k}$. The sum of its $2\alpha$ singular-value moments over $j,k$ is finite, bounded by $C_{\alpha,\delta}$ independently of the bandwidth. The remaining part $y\ge\delta,\ x<\delta$ is identical with $x,y$ exchanged (assign boundary points to just one block). Another application of Rotfel'd's inequality proves $\Tr[C(1-C)]^\alpha=O_\alpha(\log L)$.

\emph{Moments.} Fix an integer $p\ge1$ and $\varepsilon',\rho,\delta$ as
in the proof of (i). Let $X$ be the restriction of
$B$ to $Q$, and $X_{\rm c}$ the matrix obtained by replacing
$(x+y)^{-1}$ in each cell by its value at
$(\hat x_i,\hat x_j)$, $\hat x_i=t_{i-1}\rho/\rho'$, $\rho'=\log(1+\rho)$.
By Lemma~\ref{lem:blocks} and the cell estimate,
$\|B-X_{\rm c}\|_2^2\le C(\rho^2+\varepsilon')\log L+O_{\rho,\delta}(1)+o(\log L)$.
Let $\mathcal U_\pm$ map a vector on the levels to
$\bigoplus_i\mathbb R^2$ by summing $v_kf_k$ over each cell interval.
Then $X_{\rm c}=-a\mathcal U_+^*(\mathcal K\otimes J)\mathcal U_-$ (the sign is immaterial below),
$\mathcal K_{ji}=(\hat x_i+\hat x_j)^{-1}$, and the nonzero spectrum of
$X_{\rm c}^*X_{\rm c}$ is that of
$a^2(\mathcal K\otimes J)^{\mathsf T}G_+(\mathcal K\otimes J)G_-$ with the
Gram matrices $G_\pm=\bigoplus_iM_\pm(I_i)=\bigoplus_i|I_i|m^{1/2}(1+E_{i}^\pm)m^{1/2}$,
$\|E_i^\pm\|\le C\epsilon_L$. By Ostrowski's theorem its eigenvalues lie
within factors $(1\pm C\epsilon_L)$ of those of
$Z^*Z$, $Z=a(D^{1/2}\mathcal KD^{1/2})\otimes(m^{1/2}Jm^{1/2})$,
$D=\operatorname{diag}|I_i|$. Since $J^{\mathsf T}mJ=\operatorname{adj}m$,
\[
 Z^*Z=a^2\det m\,(k^2\otimes\Id_2)=\frac1{4\pi^2}\,k^2\otimes\Id_2,\qquad
 k_{ij}=\frac{\sqrt{|I_i||I_j|}}{\hat x_i+\hat x_j}
 =\frac{\rho'}{2\cosh(\rho'(i-j)/2)}.
\]
So $k=T_n(f)$ is a Toeplitz matrix of size
$n=\log(\delta/\eta_1)/\rho'+O(1)$, with symbol
$f(\theta)=\sum_{d}\rho'\e^{id\theta}/(2\cosh(\rho'd/2))
=\sum_{r\in\mathbb Z}\pi\operatorname{sech}(\pi(\theta+2\pi r)/\rho')$ by
Poisson summation. Expanding the trace of the fixed integer power $2p$ gives a sum over zero-sum tuples of shifts: for each tuple the fraction of allowed starting indices tends to one. The Fourier coefficients of $f$ are absolutely summable, so dominated convergence gives
\[
 n^{-1}\Tr T_n(f)^{2p}\to(2\pi)^{-1}\int_{-\pi}^\pi f^{2p},
\]
which is
$(\rho'/2\pi)\int_{\mathbb R}(\pi\operatorname{sech}\pi\omega)^{2p}\dd\omega
\,(1+O(\e^{-c/\rho}))$. Finally
$|\Tr|B|^{2p}-\Tr|X_{\rm c}|^{2p}|\le2p\|B-X_{\rm c}\|_{2p}
(\|B\|_{2p}+\|X_{\rm c}\|_{2p})^{2p-1}$ and
$\|Y\|_{2p}^{2p}\le\|Y\|_2^2\|Y\|^{2p-2}$, with all operator norms bounded.
Letting
 $L\to\infty$ and then $\rho,\delta,\varepsilon'\downarrow0$,
\begin{equation}
 \frac1{\log L}\Tr[C(1-C)]^p\to
 \frac1\pi\int_{\mathbb R}\frac{\dd\omega}{(2\cosh\pi\omega)^{2p}}.
                                                               \label{eq:lwmoments}
\end{equation}

\emph{Conclusion.} The measures $\nu_L=(\log L)^{-1}\sum_js_j^2\delta_{s_j^2}$
on $[0,\frac14]$ have bounded mass, and \eqref{eq:lwmoments} gives all their
moments, so they converge weakly. The tail bound with
$\alpha<\min(\alpha_0,\frac12)$ makes the contribution of $s_j^2<u_0$ to
$\sum H(s_j^2)$ at most $Cu_0^{\alpha_0-\alpha}\log L$. Hence
$(\log L)^{-1}\Tr h(C)\to\pi^{-1}\int H((2\cosh\pi\omega)^{-2})\dd\omega$,
and the substitution $t=(1+\e^{2\pi\omega})^{-1}$ gives \eqref{eq:lwsmooth}.
For $h=H_n$ the integral is $\frac{\pi^2}6(1+n^{-1})$.
\end{proof}
At leading order the cross
block is two copies, one per Fermi direction, of the Carleman operator
with kernel $(2\pi)^{-1}(x+y)^{-1}$ on $[\eta_1,\delta]$, or its convolution form on the logarithmic interval $[\log\eta_1,\log\delta]$, whose Mellin symbol $\frac12\operatorname{sech}\pi\omega$
is the logistic occupation in disguise. For $h(t)=t(1-t)$ the theorem is (i).
The coefficient is universal because of the Wronskian identity
$\det m=(2\pi a)^{-2}$: the factor $a^2$ of the crossing link cancels the
local Fermi velocity and density of states at the cut. The
proof uses no eigenfunction asymptotics away from the cut, no
commuting operator and no counting phase. Dually, $V_L$ is the variance
of the number of points below $\mu$ in the discrete orthogonal-polynomial
ensemble with $n_0$ particles and Jacobi matrix $Y_L$; for smooth
mesoscopic statistics of such ensembles see Breuer--Duits~\cite{BreuerDuits}.

\subsection{Individual spacings: which hypotheses suffice}\label{sec:cbcrit}
Write $a_L=\log L/(2\pi^2)$ and let $e_j$ be the logits of the eigenvalues
of $C_L$ in $(0,1)$, with multiplicity. For a chain without commutant the
natural target is the complete statement that Theorem~\ref{thm:cbglobal} proves for chains on one classical orbit.
\begin{definition}[CB$_{\rm c}$]\label{def:cbc}
The family satisfies CB$_{\rm c}$ if for every fixed $K>0$ and $\delta\in(0,\frac13)$ and all
large $L$, (i) every subinterval of $[-K\log a_L,K\log a_L]$ of length $(1+\delta)/a_L$ contains
a logit $e_j$, and (ii) none of length $(1-\delta)/a_L$ contains two (multiplicity counted).
\end{definition}
Theorem~\ref{thm:cbglobal} is stated in this sense. Condition (N) allows $o(\log L)$ levels of $Y_L$ in $|E-\mu|\le L^{-1-\varepsilon}$, which is too weak for CB$_{\rm c}$; Appendix~\ref{sec:cbglobal} uses the level
separation of Lemmas~\ref{lem:noturn} and \ref{lem:ttwkb}.

\begin{proposition}[(N) does not suffice for CB$_{\rm c}$]\label{prop:cbtrap}
There are two explicit smooth critical cut families (Definition~\ref{def:smoothcut}), the first with (N$^+$) and the second
with at most two levels of $Y_L$ within $L^{-1-\varepsilon}$ of $\mu$, such that the spectrum of $C_L$ of the second is,
up to $O(L^{-9})$, that of the first together with the eigenvalue $\frac12$. The second has two logits within $O(L^{-9})$ of zero, so CB$_{\rm c}$ fails for it.
\end{proposition}
\begin{proof}
Let $Y^0$ be the free chain on $N=4\lfloor L/4\rfloor+2$ sites ($a\equiv1$, $b\equiv0$),
$\mu=0$, $n_0=N/2$, so that (S), (F) and (N$^+$) hold, with
$g:=\operatorname{dist}(\mu,\operatorname{spec}Y^0)=2\sin\frac{\pi}{2(N+1)}\ge1/N$. Eigenvectors
satisfy $\varphi_k(N+1-n)=p_k\varphi_k(n)$, $p_k=\pm1$, and solving $Y^0u=e_N$ directly gives
$G^0_{1N}(0)=(Y^{0})^{-1}_{1N}=+1$.
For $\epsilon>0$ let $Y^\epsilon$ be the chain on sites $0,\dots,N+1$ obtained by adding
sites $0$, $N+1$ with on-site energy $\mu=0$ and bonds $\epsilon$ to the sites $1$, $N$; let $W$ project on the sites
$0,\dots,N/2$. $Y^\epsilon$ commutes with the reflection $R$ ($n\mapsto N+1-n$), and the staggering unitary $D=\operatorname{diag}((-1)^n)_{n=0}^{N+1}$ satisfies $DY^\epsilon D=-Y^\epsilon$ and anticommutes with $R$ because $N+1$ is odd.
In each parity sector $p$ the satellite $e_p=(e_0+pe_{N+1})/\sqrt2$ is coupled to the
eigenvectors of that sector with amplitudes $\sqrt2\,\epsilon\varphi_k(1)$, so by second-order perturbation
theory (gap $g$) the two eigenvalues near $0$ are
$E_p=-2\epsilon^2\Sigma_p+O(\epsilon^4g^{-3})$, $\Sigma_p=\sum_{p_k=p}\varphi_k(1)^2/E_k$, and
$E_+-E_-=-2\epsilon^2G^0_{1N}(0)+O(\epsilon^4g^{-3})=-2\epsilon^2+O(\epsilon^4g^{-3})<0$.
Because $D$ maps the even sector of $Y^\epsilon$ to the odd sector of $-Y^\epsilon$, we have $E_-=-E_+$ exactly, so $E_+<0<E_-$ and the common Fermi level $\mu=0$ is the exact midgap of both chains. By Davis--Kahan for $A=Y^0\oplus0$ and a
perturbation of norm $\epsilon$ (two decoupled $2\times2$ bond blocks), the spectral projector of $Y^\epsilon$ on $(-\infty,-g/2)$ differs from that of
$Y^0$ by $O(\epsilon/g)$, and the lower eigenvector $\psi_+$ differs from $e_+$ by $O(\epsilon/g)$. The small splitting
$E_--E_+\asymp\epsilon^2$ never enters: $Y^\epsilon$ commutes with $R$, so Davis--Kahan applies in the even parity sector alone, where $e_+$ is the only eigenvector of $A$ at $0$ and the rest of that sector's spectrum is at distance $\ge g$. Hence
$P^\epsilon=P^0\oplus|e_+\rangle\langle e_+|+O(\epsilon/g)$ and, as $We_+=e_0/\sqrt2$,
\[
 \bigl\|C^\epsilon-(C^0\oplus\tfrac12|e_0\rangle\langle e_0|)\bigr\|\le C\epsilon/g .
\]
By Weyl's inequality the spectrum of $C^\epsilon$ is that of $C^0$ together with $\frac12$ up to $C\epsilon N$; for
$\epsilon=L^{-10}$ the shift is $O(L^{-9})$, and the logit shifts are at most $L^{-8}$ in $|e|\le K\log a_L$, which is $o(a_L^{-1})$.
The chain $Y^\epsilon$ is unchanged near the cut, has the exact same Fermi level $\mu=0$, and the only
levels within $g/2$ of $0$ are $E_\pm$, so (S), (F) and (N) hold.
On $Y^0$, the staggering unitary satisfies $DY^0D=-Y^0$ and $DP^0D=1-P^0$ since $0$ is not an eigenvalue. It commutes with the cut, so the occupations of $C^0$ pair as $\lambda,1-\lambda$. The block dimension $N/2$ is odd, forcing an occupation $\frac12$. Thus $C^\epsilon$ has two occupations within $O(L^{-9})$ of $\frac12$, contradicting CB$_{\rm c}$(ii) directly.
\end{proof}

\begin{proposition}[The cross block does not see the sign of the logit]\label{prop:fold}
The nonzero singular values of $B$ are $s_j=(2\cosh(e_j/2))^{-1}=\frac12-\frac{e_j^2}{16}+O(e_j^4)$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:loewner}, $B^*B=K'(1-K')$ has the nonzero spectrum of $C(1-C)$; if
$\lambda=(1+\e^e)^{-1}$ then $\lambda(1-\lambda)=(2\cosh(e/2))^{-2}$.
\end{proof}
Consequently every estimate for $B$ (Schatten sums, norms, a Carleman model of the cross block as in
Theorem~\ref{thm:lwsmooth}) determines at best the multiset $\{|e_j|\}$: $\{\pm(j+\frac12)/a:j\ge0\}$
and $\{(j+\frac12)/a\ (\text{twice}):j\ge0\}$ have the same $B$-spectrum, the second with coincident logits.
Near $e=0$ the map $e\mapsto s$ is flat, $|\dd s/\dd e|\approx|e|/8$, so a logit gap $a_L^{-1}$ at $e\approx0$ is a
difference $O(a_L^{-2})$ of singular values. Both losses are absent from $K'-\frac12$ ($K'=PWP$), whose
off-diagonal part is the Loewner matrix $a\,v_k^{\mathsf T}Jv_{k'}/(E_{k'}-E_k)$ by the proof of Lemma~\ref{lem:loewner}.

Theorem~\ref{thm:lwsmooth} fixes only the folded logit density: for fixed $0\le a<b$, the number with $a\le |e_j|\le b$ is $(b-a)\log L/\pi^2+o(\log L)$, by continuous symmetric upper and lower approximations of the indicator. Proposition~\ref{prop:cbtrap} rules out individual spacings under (N), and Proposition~\ref{prop:fold} explains why singular values alone cannot settle signed spacings even under (N$^+$). Appendix~\ref{sec:cbglobal} uses a global approximate commutant instead. A local route would need a $C^1$ oscillatory asymptotic of $\det(C_L-\lambda)$ on the central window,
that is, Fisher--Hartwig asymptotics of $Z(z)=\det[1+(\e^z-1)C_L]$ on the critical line $\operatorname{Im}z=\pi$, where
$|Z(e+\mathrm i\pi)/Z(e)|=\prod_j|1-2q_j|\le\e^{-2V_e}$ ($q_j=\lambda_j\e^e/(1+(\e^e-1)\lambda_j)$, $V_e=\sum_jq_j(1-q_j)$); this is open.

\begin{remark}[A linear profile fails]\label{rem:centrallaw}
\classN{}Numerically, the naive
candidate $T=\frac12\{X-n_0-\frac12,Y-\mu\}$ (the linear profile in place of $\cos\pi\tau$) has, on the homogeneous chain at half filling, Ritz values proportional to the
$e_j$ to $0.6\%$, but residuals $\|(T-\langle T\rangle)u_j\|$ of $0.21$ to $0.25$ Ritz spacings for
$N=300$ to $2400$: numerically, it is not an approximate commutant at the level scale.

By Proposition~\ref{prop:rigid}, any smooth profile other than $\alpha+\beta\cos\pi\tau$ in the travel time leaves a commutator of the
order of the level spacing.
\end{remark}

\section{Technical estimates}\label{app:estimates}
The recurrence at an interior cut and the recurrence at a turning point require different estimates.
Sections~\ref{app:transfer} and \ref{app:phase} compare the interior block with the Meixner--Pollaczek recurrence and transport its phase to the far end.
Section~\ref{app:airy} normalizes the Airy columns at a turning point and controls the spectral tails needed for entropy convergence.
Section~\ref{app:arc} derives the logistic occupation of the Meixner--Pollaczek model from Castrigiano's arc theorem.

\subsection{Transfer and comparison at the cut}\label{app:transfer}

\subsubsection{Proof of Lemma \ref{lem:transfer}}
For a Jacobi recurrence $a_nu_{n+1}+a_{n-1}u_{n-1}+b_nu_n=xu_n$ the unit-flux vectors $\Psi_n=\sqrt{a_n}(u_{n+1},u_n)^{\mathsf T}$ obey
$\Psi_n=B_n\Psi_{n-1}$ with
\begin{equation}
 B_n=\begin{pmatrix}t_n&-r_n^{-1}\\r_n&0\end{pmatrix},\quad\det B_n=1,\quad
 t_n=\frac{x-b_n}{\sqrt{a_na_{n-1}}}=2\cos\theta_n,\quad r_n=\sqrt{a_n/a_{n-1}},
                                                               \label{eq:phaseB}
\end{equation}
with $\theta_n\in(0,\pi)$ where $|t_n|<2$; there $S_n=\operatorname{diag}(1,r_n)M(\theta_n)$, $M(\theta)=\bigl(\begin{smallmatrix}\cos\theta&\sin\theta\\1&0\end{smallmatrix}\bigr)$,
conjugates $B_n$ to rotation by $-\theta_n$. For the coefficients \eqref{eq:MP}, $t_n=(2x\sin\varphi+(2n+1)\cos\varphi)/\sqrt{n(n+1)}$ and
$r_n=\sqrt{(n+1)/n}$. Fix $\eta=\eta(\varphi)>0$ with $|\cos\varphi|\le1-2\eta$, and choose $n_0=C_0(1+|x|)$ so that $|t_n/2|\le1-\eta$
for $n\ge n_0$. Before $n_0$,
$\norm{B_n}\le C(1+|x|/n)$, hence
\begin{equation}
 \prod_{n\le n_0}\norm{B_n}
 \le\exp\{C(1+|x|)\log(2+|x|)\}.                    \label{eq:initialproduct}
\end{equation}

Beyond $n_0$, $S_n$ and its inverse
are uniformly bounded, and
\begin{equation}
 \norm{S_n^{-1}S_{n-1}-1}\le C(1+|x|)n^{-2}.
\end{equation}
The sum beyond $n_0$ is bounded uniformly, so multiplying the rotations and
near-identity factors bounds the elliptic transfer uniformly. With \eqref{eq:initialproduct},
and $\norm{T^{-1}}=\norm T$ for real $\det T=1$, this gives \eqref{eq:transfer}.

To get the uniform Darboux error, take $u_n=\sqrt{w_\varphi(x)}\,v_n$, put $Z_n=S_n^{-1}\Psi_n=\rho_n(\cos\alpha_n,\sin\alpha_n)^{\mathsf T}$ and
$E_n=S_n^{-1}S_{n-1}-1$, so that $Z_n=R(-\theta_n)(1+E_n)Z_{n-1}$ with $R$ a rotation, and $\tau_n:=\sum_{k>n}\|E_k\|\le C(1+|x|)/n\le\frac12$ for
$n\ge K(1+|x|)$. Then $|\rho_n/\rho_{n-1}-1|\le\|E_n\|$ and, for a continuous lift, $|\alpha_n-\alpha_{n-1}+\theta_n|\le\pi\|E_n\|$; hence
$\rho_\infty=\lim\rho_n$ exists with $|\rho_n/\rho_\infty-1|\le4\tau_n$, and $\alpha_n+\sum_{n_0<k\le n}\theta_k$ converges with error $\le\pi\tau_n$.
The second row of $S_n$ is $(r_n,0)$, so exactly $\sqrt{a_n}\,u_n=r_n\rho_n\cos\alpha_n$, i.e.\ $\sqrt{w_\varphi n}\,v_n=\sqrt{2\sin\varphi}\,\rho_n\cos\alpha_n$. From
$t_k/2=\cos\varphi+x\sin\varphi/\sqrt{k(k+1)}+O(k^{-2})$ and the bound on $\arccos''$ on $[-1+\eta,1-\eta]$,
\begin{equation}
 \theta_n=\varphi-\frac{x}{\sqrt{n(n+1)}}
              +O((1+x^2)n^{-2}),                     \label{eq:angletaylor}
\end{equation}
and $|\log\frac k{k-1}-(k(k+1))^{-1/2}|\le2k^{-2}$, so $\theta_k-(\Phi_k-\Phi_{k-1})=O((1+x^2)k^{-2})$. Summing,
$\sqrt{w_\varphi n}\,v_n=\sqrt{2\sin\varphi}\,\rho_n\cos(\Phi_n+\gamma(x)+\epsilon_n)$ with a constant $\gamma(x)$ and $|\epsilon_n|\le C(1+x^2)/n$, and
$|\rho_n/\rho_\infty-1|\le C(1+|x|)/n$. It remains to show $\sqrt{2\sin\varphi}\,\rho_\infty\e^{\mathrm i\gamma}=\sqrt{2/\pi}$; the error is then $C(1+x^2)/n$.
The amplitude and constant phase of the limiting product are identified
at each fixed real $x$ from the generating function
\begin{equation}
 \sum_{n\ge0}P_n^{(1/2)}(x;\varphi)z^n
 =(1-\e^{i\varphi}z)^{-1/2+ix}
  (1-\e^{-i\varphi}z)^{-1/2-ix}.                     \label{eq:MPgen}
\end{equation}
This is DLMF 18.23.7~\cite{DLMF}. Darboux extraction at its two separated
singularities, followed by multiplication by $\sqrt{w_\varphi}$,
gives $\sqrt{w_\varphi n}\,v_n=\sqrt{2/\pi}\cos\Phi_n+o(1)$ at fixed $x$, for the polynomial solution $v_n=P_n^{(1/2)}(x;\varphi)$.
The fixed-$x$ limit only identifies the constant: with $z=\sqrt{2\sin\varphi}\,\rho_\infty\e^{\mathrm i\gamma}-\sqrt{2/\pi}$ it gives
$\operatorname{Re}(z\e^{i\Phi_n})\to0$; since $\e^{i\Phi_{n+1}}=\e^{i\varphi}\e^{i\Phi_n}(1+o(1))$ and $\sin\varphi\ne0$, also
$\operatorname{Re}(z\e^{i\varphi}\e^{i\Phi_n})\to0$, hence $z=0$. This proves \eqref{eq:Darboux}, uniformly for $n\ge K(1+|x|)$, with $\arg\Gamma(\frac12+ix)$ continued from $x=0$: the lifts can be chosen continuously in $x$ on each compact interval using a common sufficiently large integer $n$, so the integer in $\gamma(x)\in2\pi\mathbb Z$ is locally constant, and it is $0$ at $x=0$.

\subsubsection{Proof of Lemma \ref{lem:polycorner}}\label{app:polycorner}
Write $(a_n,b_n)$ for the Meixner--Pollaczek coefficients \eqref{eq:MP}, $(a^L_n,b^L_n)$ for those of the exact chain (satisfying
\eqref{eq:cornerform}), and $u,v$ for the exact and Meixner--Pollaczek solutions with $u_{-1}=v_{-1}=0$, $u_0=v_0=1$. In
unit-flux variables $\Psi_n=B_n\Psi_{n-1}$ with $B_n$ of \eqref{eq:phaseB}; write $q_n=t_n$ and $s_n=r_n^{-1}$ $(n\ge1)$,
so that $q_n=2\sin\varphi\,(x+(n+\frac12)\cot\varphi)/\sqrt{n(n+1)}$, $s_n=\sqrt{n/(n+1)}$ for the Meixner--Pollaczek chain.
By \eqref{eq:cornerform} the entries of $B^u_n-B^v_n$ are at most $C(n+1+|x|)/L$,
and $a^L_n\ge c(n+1)$ for $n\le N+1$ (shrinking $\delta$).

\emph{Reductions.} The substitution
$(u_j,v_j,x,b_j,\varphi)\mapsto((-1)^ju_j,(-1)^jv_j,-x,-b_j,\pi-\varphi)$ preserves the
recurrences, the links, \eqref{eq:MP} and \eqref{eq:cornerform}, and
$\sin\varphi\ge\sin\eta$, so we may take $x\ge0$. The hypothesis
$\varepsilon\le\delta$ gives $(1+x)^2\le\delta L$.

\emph{Step 0: bounded $x$.} Put $\varepsilon^\Psi_n:=|\Psi^u_n-\Psi^v_n|/|\Psi^v_n|$. The boundary vectors are $\Psi^w_0=\sqrt{a^w_0}\,((x-b^w_0)/a^w_0,1)^{\mathsf T}$, so
$\varepsilon^\Psi_0\le C(1+x)/L$ by \eqref{eq:cornerform}. Let $x\le x_0$, a constant, and put $m_a:=0$. Then $\|T^v_{n\leftarrow m}\|\le C$ by
\eqref{eq:transfer}, which is the claim of Step 2 and gives \eqref{eq:polymono}; Step 3 (with $N\ge1$) then gives
\eqref{eq:polycompare}. Let now $x>x_0$, with $x_0$ large, and put $\tau=\tan\frac\varphi2\in[\tau_-,\tau_+]\subset(0,\infty)$.

\emph{Step 1: the forbidden indices.} For the Meixner--Pollaczek coefficients
$x-b_j-a_j-a_{j-1}=x-(j+\frac12)\tau$. Let $m_a$ be the largest
$j\ge0$ with $(j+\frac12)\tau\le x-\tau$, and $\mathcal J=\{0,\dots,\min(m_a,N)\}$. By \eqref{eq:cornerform}, if $(1+x)^2\le\delta L$, then
$x-b^w_j-a^w_j-a^w_{j-1}\ge\tau/2$ for $j\in\mathcal J$ for both chains ($w=u,v$), since $m_a+1\le C(1+x)$. With
$\rho_j=w_{j+1}/w_j$ we have $\rho_0=(x-b_0)/a_0$ and
$\rho_j=f_j(\rho_{j-1})$, $f_j(\rho)=(x-b_j)/a_j-a_{j-1}/(a_j\rho)$. If $\rho_{j-1}\ge1$ then
$\rho_j\ge(x-b_j-a_{j-1})/a_j\ge1$, so by induction $u$ and $v$ are positive and increasing on
$\mathcal J\cup\{\min(m_a,N)+1\}$. For the Meixner--Pollaczek chain $a_{j-1}/a_j<1$, so $f^v_j$ is $1$-Lipschitz
on $[1,\infty)$ and $|\rho^u_j-\rho^v_j|\le|\rho^u_{j-1}-\rho^v_{j-1}|+\epsilon_j$, where
$\epsilon_j=\sup_{\rho\ge1}|f^u_j-f^v_j|\le C(x+j+1)/L$ by \eqref{eq:cornerform} and
$a_j\ge c(j+1)$. Hence $|\rho^u_j-\rho^v_j|\le C(j+1)(x+j+1)/L$, and since
$u_n/v_n=\prod_{j<n}\rho^u_j/\rho^v_j$ with all $\rho^v_j\ge1$,
$|u_n/v_n-1|\le Cn(n+1)(n+1+x)/L$. Writing $\Psi_n=\sqrt{a_n}w_n(\rho_n,1)^{\mathsf T}$ gives
$\varepsilon^\Psi_n\le C(n+1)^2(n+1+x)/L$ for $n\le\min(m_a,N)$. Finally
$|\Psi^v_n|^2=a_n(v_{n+1}^2+v_n^2)$ is nondecreasing on $\mathcal J$, because $a_n$, $v_n$ are.
If $N\le m_a$ this already gives \eqref{eq:polycompare}, as $N+1\le C(1+x)$.

\emph{Step 2: the Meixner--Pollaczek transfer beyond $\mathcal J$.} We show
$\|T^v_{n\leftarrow m}\|\le C(1+x)^{1/2}$ for $m_a\le m\le n$ (all $n$). In the variable
$\bar n=n+\frac12$, $q'(\bar n)=-2\sin\varphi\,(x\bar n+\frac14\cot\varphi)/(\bar n^2-\frac14)^{3/2}$, so for $x>x_0$ the sequence
$q_n$ decreases strictly to $2\cos\varphi\ge-2+\eta_1$, with $c\,x/n^2\le q_n-q_{n+1}\le Cx/n^2$. Moreover $q_n=2$ near $\bar n=x/\tau$ (the
solution of $q=2$ lies within $O(1/x)$ of $x/\tau$), so $m_a+\frac12\ge x/\tau-2$ and the decrement there is $\asymp1/x$. For
a constant $c_F$ fixed below let $m_F=\min\{k:q_k\le2-c_F/(1+x)\}$; then $m_F\ge cx$ and $m_F-m_a\le C(c_F)$, and $\|B_k\|\le C$ for
$m_a\le k\le m_F$. For $k\ge m_F$ put $r_k=2-|q_k|\ge c_F/(C(1+x))$ and, with $u=\psi_1$, $v=s_k\psi_2$ (so $s_k^2\ge\frac12$),
$\Phi_k(\psi)=\psi_1^2-q_ks_k\psi_1\psi_2+s_k^2\psi_2^2=u^2-q_kuv+v^2$. Then $\frac12r_k(u^2+v^2)\le\Phi_k(\psi)\le2(u^2+v^2)$, hence
$\frac14r_k|\psi|^2\le\Phi_k(\psi)\le2|\psi|^2$, and moreover $|uv|\le\Phi_k/r_k$, $v^2\le2\Phi_k/r_k$. By direct substitution $\Phi_k(B_k\psi)=\Phi_k(\psi)$. Put
$\Lambda_n=\Phi_{n+1}(\Psi_n)$. Then $\Lambda_n=\Phi_{n+1}(B_{n+1}\Psi_n)=\Phi_{n+1}(\Psi_{n+1})$, so $\Lambda_{n+1}-\Lambda_n=(\Phi_{n+2}-\Phi_{n+1})(\Psi_{n+1})$, with
\[
 (\Phi_{n+2}-\Phi_{n+1})(\psi)=-(q_{n+2}s_{n+2}-q_{n+1}s_{n+1})\psi_1\psi_2+(s_{n+2}^2-s_{n+1}^2)\psi_2^2 .
\]
Since $|\Delta s|,|\Delta s^2|\le n^{-2}$, $|q|\le2$, $s^{-1}\le1+n^{-1}$ and $|q_{n+2}s_{n+2}-q_{n+1}s_{n+1}|\le|\Delta q_n|+2n^{-2}$ ($\Delta q_n=q_{n+1}-q_{n+2}$), this is at most
$\kappa_n\Phi_{n+2}(\psi)$ with
\[
 \kappa_n=\frac{(1+n^{-1})|\Delta q_n|+8n^{-2}}{r_{n+2}},\qquad \Lambda_{n+1}-\Lambda_n\le\kappa_n\Lambda_{n+1}.
\]
Choose $c_F$ so large that $\kappa_n\le\frac12$ for $n\ge m_F-1$. On the range $q_{n+1},q_{n+2}\ge0$ write $\kappa_n=1-r_{n+1}/r_{n+2}+e_n$ with
$e_n=(n^{-1}|\Delta q_n|+8n^{-2})/r_{n+2}\ge0$. Here $\sum e_n\le C$: the first sum is bounded by $(C/x)\log(C(1+x))$ by monotonicity of $q_n$, and the second by $C(1+x)/m_F$. Retaining the exact inverse factor gives
\[
 \Lambda_{n+1}\le\frac{\Lambda_n}{1-\kappa_n}
 \le\Lambda_n\,\frac{r_{n+2}}{r_{n+1}}\e^{2e_n}.
\]
Indeed $\log[(r_{n+1}/r_{n+2})/(1-\kappa_n)]\le2e_n$ since $1-\kappa_n\ge1/2$. On the remaining range $r\ge c(\eta)$ and $\sum\kappa_n\le C$ by monotonicity (the one crossing step is bounded). Thus $\Lambda_n\le C(r_{n+1}/r_{m+1})\Lambda_m$ for $m_F-1\le m\le n$, giving
$|\Psi_n|^2\le C|\Psi_m|^2/r_{m+1}\le C(1+x)|\Psi_m|^2$. The bounded number of factors from $m_a$ to $m_F$ preserves the bound; determinant one gives the same inverse bound. Together with Step 1 this gives \eqref{eq:polymono}: $|\Psi^v_m|\le|\Psi^v_{m_a}|\le\|T^v_{n\leftarrow m_a}\||\Psi^v_n|$ for $m\le m_a<n$.

\emph{Step 3: comparison beyond $\mathcal J$.} Let $N>m_a$ and $D_*=\max_{m_a\le k\le N}\varepsilon^\Psi_k$. For $m_a<n\le N$, with $D_n=\Psi^u_n-\Psi^v_n$,
$D_n=T^v_{n\leftarrow m_a}D_{m_a}+\sum_{m_a<k\le n}T^v_{n\leftarrow k}(B^u_k-B^v_k)\Psi^u_{k-1}$. By Step 2 and
\eqref{eq:polymono}, $|\Psi^u_{k-1}|\le(1+D_*)|\Psi^v_{k-1}|\le(1+D_*)C(1+x)^{1/2}|\Psi^v_n|$ and
$|D_{m_a}|\le \varepsilon^\Psi_{m_a}C(1+x)^{1/2}|\Psi^v_n|$. Hence $\varepsilon^\Psi_n\le K[\varepsilon^\Psi_{m_a}+\epsilon_N(1+D_*)]$ for all $m_a\le n\le N$, with $K=C(1+x)\ge1$ and
$\epsilon_N=C(N+1)(N+1+x)/L$. Taking the maximum over $n$ gives $D_*\le2K(\varepsilon^\Psi_{m_a}+\epsilon_N)$ when $K\epsilon_N\le\frac12$, and $\varepsilon^\Psi_{m_a}\le C(1+x)^3/L\le C(1+x)\epsilon_N$ by Step 1 (by Step 0 if $x\le x_0$), since $N>m_a\ge cx$ when $x>x_0$.
So $D_*\le C(1+x)^2\epsilon_N$, which is \eqref{eq:polycompare}. The last claim of the lemma is \eqref{eq:polymono} for $v$, \eqref{eq:polycompare} and
$|\Psi^u_m|\le(1+\varepsilon^\Psi_m)|\Psi^v_m|$. \qed

\subsection{The Sturm phase estimate}\label{app:phase}
\subsubsection{A discrete adiabatic transport lemma}\label{app:adtransport}
For a Jacobi recurrence with coefficients $a^L_n,b^L_n$ (written $a_j,b_j$ in Proposition~\ref{prop:phasecore}) let $B_n$, $\theta_n$, $r_n$
and $S_n$ be as in \eqref{eq:phaseB}, and on a stretch where $\theta_n\in(0,\pi)$ put $Z_n=S_n^{-1}\Psi_n$, $\alpha_n$ a continuous lift of the angle of $Z_n$, $s_n=\sin\theta_n$ and
$\mathcal N_n=r_ns_n|Z_n|^2$ (the flux). Since $u_n=|Z_n|\cos\alpha_n/\sqrt{a_{n-1}}$ and $r_na_{n-1}=\bar a_n=\sqrt{a_na_{n-1}}$, exactly
$u_n^2=\mathcal N_n\,(2\bar a_ns_n)^{-1}(1+\cos2\alpha_n)$. All sums of this paper that follow a solution through an elliptic stretch
(Lemmas~\ref{lem:ttwkb}, \ref{lem:turnmass}, \ref{lem:Hturn} and the proof of Theorem~\ref{thm:ttphase}) are cases of the following lemma, which
makes the dependence on the local sine $s_n$ explicit.

\begin{lemma}[Discrete adiabatic transport]\label{lem:adtransport}
Let $m<N$, $\theta_n\in(0,\pi)$ and $r_n\ge r_->0$ for $m\le n\le N$, and put
\[
 \epsilon_n=\frac{|\theta_n-\theta_{n-1}|+|r_n-r_{n-1}|}{s_n}\qquad(m<n\le N).
\]
Assume $\epsilon_n\le\epsilon_0(r_-)$ for a sufficiently small $\epsilon_0(r_-)>0$. Then adjacent sines are comparable and $r_{n-1}/r_n=1+O_{r_-}(s_n\epsilon_n)$.
Let $\Psi_n=B_n\Psi_{n-1}$ be a nonzero solution, with $Z_n$, $\alpha_n$ and $\mathcal N_n$ as above. The constants below may depend on $r_-$.
Put $\kappa_n=(\e^{-\mathrm i\theta_{n-1}}-\e^{-\mathrm i\theta_n})/(2s_n)$, so that $|\kappa_n|\le\frac12\epsilon_n$ and
$|\kappa_{n+1}-\kappa_n|\le C(|\Delta^2\theta_n|/s_n+\epsilon_n^2+\epsilon_{n+1}^2)$, where $\Delta^2\theta_n=\theta_{n+1}-2\theta_n+\theta_{n-1}$.
\begin{enumerate}
\item[(i)] \emph{One step.} With $\rho_n=\epsilon_n^2+|r_n-r_{n-1}|/s_n$,
\begin{align}
 \alpha_n-\alpha_{n-1}&=-\theta_n+\tfrac12(\theta_n-\theta_{n-1})+\operatorname{Re}(\kappa_n\e^{2\mathrm i\alpha_{n-1}})+O(\rho_n),\label{eq:onedrift}\\
 \log\frac{\mathcal N_n}{\mathcal N_{n-1}}&=2\operatorname{Im}(\kappa_n\e^{2\mathrm i\alpha_{n-1}})+O(\rho_n).\label{eq:onedriftN}
\end{align}
\item[(ii)] \emph{Oscillatory sums.} For complex $p_n$ ($m<n\le N$),
\[
 \Bigl|\sum_{n=m+1}^Np_n\e^{2\mathrm i\alpha_{n-1}}\Bigr|\le C\Bigl[\frac{|p_{m+1}|}{s_{m+1}}+\frac{|p_N|}{s_N}+\sum_{n=m+1}^{N-1}\frac{|p_{n+1}-p_n|}{s_n}+\sum_{n=m+1}^N\frac{|p_n|\,(\epsilon_n+\epsilon_{n+1})}{s_n}\Bigr]
\]
(with $\epsilon_{N+1}:=0$); the same bound holds for $\sum p_n\e^{2\mathrm i\alpha_n}$ with $p_n\e^{-2\mathrm i\theta_n}$ in place of $p_n$ and the extra term $\sum|p_n|\epsilon_n$.
\item[(iii)] \emph{Phase and amplitude drift.} With $\mathfrak e=\epsilon_{m+1}/s_{m+1}+\epsilon_N/s_N+\sum_{n=m+1}^N(\epsilon_n^2+|r_n-r_{n-1}|)/s_n+\sum_{n=m+1}^{N-1}|\Delta^2\theta_n|/s_n^2$,
\begin{equation}
 \Bigl|\alpha_N-\alpha_m+\sum_{n=m+1}^N\theta_n-\tfrac12(\theta_N-\theta_m)\Bigr|\le C\mathfrak e,\qquad\Bigl|\log\frac{\mathcal N_N}{\mathcal N_m}\Bigr|\le C\mathfrak e.                              \label{eq:adiabatic}
\end{equation}
If $s_n\ge s_0>0$ throughout, then $\mathfrak e\le C(s_0)[e_{m+1}+e_N+\sum(e_n^2+|r_n-r_{n-1}|)+\sum d_n]$ with $e_n=|\theta_n-\theta_{n-1}|+|r_n-r_{n-1}|$ and $d_n=|\Delta^2\theta_n|$. The Sturm-phase proof uses this form with $s_0=\sin\eta$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{(i)} Since $S_n^{-1}B_nS_n$ is the rotation by $-\theta_n$, $Z_n=\operatorname{Rot}(-\theta_n)(1+E_n)Z_{n-1}$ with
$E_n=S_n^{-1}S_{n-1}-1=\bigl(\begin{smallmatrix}\varrho-1&0\\(\cos\theta_{n-1}-\varrho\cos\theta_n)/s_n&s_{n-1}/s_n-1\end{smallmatrix}\bigr)$, $\varrho=r_{n-1}/r_n$,
so $|E_n|\le C(r_-)\epsilon_n$ and $\det(1+E_n)=r_{n-1}s_{n-1}/(r_ns_n)$. For a unit vector $u=(\cos\alpha,\sin\alpha)$ and $|E|$ sufficiently small,
the angle of $(1+E)u$ exceeds $\alpha$ by $\langle u^\perp,Eu\rangle+O(|E|^2)$, and $\log|(1+E)u|^2=2\langle u,Eu\rangle+O(|E|^2)$, where
\[
 \langle u^\perp,Eu\rangle=\tfrac12(E_{21}-E_{12})+\operatorname{Re}\bigl(\tfrac12[(E_{21}+E_{12})-\mathrm i(E_{22}-E_{11})]\e^{2\mathrm i\alpha}\bigr),\quad
 2\langle u,Eu\rangle-\operatorname{tr}E=\operatorname{Re}\bigl([E_{11}-E_{22}-\mathrm i(E_{12}+E_{21})]\e^{2\mathrm i\alpha}\bigr).
\]
Put $\varrho=1$: the brackets are $\kappa_n$ and $-2\mathrm i\kappa_n$, and $\frac12E_{21}=\frac12(\cos\theta_{n-1}-\cos\theta_n)/s_n=\frac12(\theta_n-\theta_{n-1})(1+O(\epsilon_n))$; the entries of $E_n$
that come from $\varrho\ne1$ are $O(|r_n-r_{n-1}|/s_n)$. As $\mathcal N_n/\mathcal N_{n-1}=|(1+E_n)u|^2/\det(1+E_n)$ and $\log\det(1+E)=\operatorname{tr}E+O(|E|^2)$, this is \eqref{eq:onedrift}, \eqref{eq:onedriftN}.
For the bounds on $\kappa$: $\kappa_n=-A_n/(2s_n)$ with $A_n=\e^{-\mathrm i\theta_n}-\e^{-\mathrm i\theta_{n-1}}$, $|A_n|\le|\theta_n-\theta_{n-1}|\le\epsilon_ns_n$ and
$|A_{n+1}-A_n|\le|\Delta^2\theta_n|+|\theta_{n+1}-\theta_n|^2+|\theta_n-\theta_{n-1}|^2$, while $|s_{n+1}-s_n|\le\epsilon_{n+1}s_{n+1}$.

\emph{(ii)} By (i), $\alpha_n-\alpha_{n-1}=-\theta_n+O(\epsilon_n)$, so $\e^{2\mathrm i\alpha_n}-\e^{2\mathrm i\alpha_{n-1}}=\e^{2\mathrm i\alpha_{n-1}}(\e^{-2\mathrm i\theta_n}-1)+O(\epsilon_n)$, and $|\e^{-2\mathrm i\theta_n}-1|=2s_n$. With
$\gamma_n=p_n/(\e^{-2\mathrm i\theta_n}-1)$, $p_n\e^{2\mathrm i\alpha_{n-1}}=\gamma_n(\e^{2\mathrm i\alpha_n}-\e^{2\mathrm i\alpha_{n-1}})+O(|p_n|\epsilon_n/s_n)$, summation by parts bounds the sum by
$|\gamma_{m+1}|+|\gamma_N|+\sum|\gamma_{n+1}-\gamma_n|+C\sum|p_n|\epsilon_n/s_n$, and
$|\gamma_{n+1}-\gamma_n|\le\frac{|p_{n+1}-p_n|}{2s_{n+1}}+|p_n|\frac{|\e^{-2\mathrm i\theta_{n+1}}-\e^{-2\mathrm i\theta_n}|}{4s_ns_{n+1}}\le C\frac{|p_{n+1}-p_n|}{s_n}+C\frac{|p_n|\epsilon_{n+1}}{s_n}$.
For $\e^{2\mathrm i\alpha_n}$ use $\e^{2\mathrm i\alpha_n}=\e^{-2\mathrm i\theta_n}\e^{2\mathrm i\alpha_{n-1}}+O(\epsilon_n)$.

\emph{(iii)} Sum \eqref{eq:onedrift} and \eqref{eq:onedriftN}; the term $\frac12(\theta_n-\theta_{n-1})$ telescopes, the errors $\rho_n$ sum to at most $\sum(\epsilon_n^2+|r_n-r_{n-1}|/s_n)$, and the oscillatory sums are
(ii) with $p_n=\kappa_n$ or $-2\mathrm i\kappa_n$, by the bounds on $\kappa$ ($|\kappa_n|\epsilon_{n}/s_n\le\epsilon_n^2/s_n$ and $s_{n+1}\asymp s_n$).
\end{proof}
The phase advances by $-\theta_n$ plus a telescoping drift and an oscillating term. Summation by parts controls the oscillating term using $|\e^{-2\mathrm i\theta_n}-1|^{-1}=(2s_n)^{-1}$. Keeping this factor local gives the bounds near a turning point, where $s_n$ decreases towards zero.

\begin{lemma}[Reversal]\label{lem:reversal}
Let $1\le J'<J$, $|t_{J'}|<2$, $\tilde J=J-J'$, and let tildes denote the objects of \eqref{eq:phaseB} for the reversed chain $\tilde a_j=a_{J-1-j}$, $\tilde b_j=b_{J-j}$, with solutions $\tilde w_j=w_{J-j}$. Then $\tilde\theta_{\tilde J}=\theta_{J'}$, $\tilde r_{\tilde J}=r_{J'}^{-1}$ and
$Z^w_{J'}=r_{J'}^{-1}\operatorname{diag}(1,-1)\tilde Z^{\tilde w}_{\tilde J}$; so $-\tilde\alpha$ lifts the angle of $Z^f_{J'}$ if $\tilde\alpha$ lifts that of $\tilde Z^{\tilde f}_{\tilde J}$.
\end{lemma}
\begin{proof}
$\tilde b_{\tilde J}=b_{J'}$, $\tilde a_{\tilde J}=a_{J'-1}$, $\tilde a_{\tilde J-1}=a_{J'}$ give the first two claims, and $\tilde\Psi^{\tilde w}_{\tilde J}=X\Psi^w_{J'-1}$ with $X=\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$, so $\Psi^w_{J'}=B_{J'}X\tilde S_{\tilde J}\tilde Z^{\tilde w}_{\tilde J}$. With $c,s=\cos\theta_{J'},\sin\theta_{J'}$ and $r=r_{J'}$,
$B_{J'}X\tilde S_{\tilde J}=\bigl(\begin{smallmatrix}2c&-r^{-1}\\r&0\end{smallmatrix}\bigr)\bigl(\begin{smallmatrix}r^{-1}&0\\c&s\end{smallmatrix}\bigr)
=\bigl(\begin{smallmatrix}c/r&-s/r\\1&0\end{smallmatrix}\bigr)=r^{-1}S_{J'}\operatorname{diag}(1,-1)$. Multiply by $S_{J'}^{-1}$.
\end{proof}

\subsubsection{Proof of Proposition~\ref{prop:phasecore}}\label{app:phasecore}
Fix $|x|,|x'|\le M$. Let $\alpha_j(x)$ lift the angle of $Z_j(x)$, continuously in $x$ and following \eqref{eq:onedrift} in $j$, and let $v$ be the
Meixner--Pollaczek solution with $v_0=u_0$.

\emph{Eigenvalue condition and monotonicity.} $x\in\operatorname{spec}\hat A$ iff $u_{J+1}(x)=0$ iff $u\propto f$ iff $Z^u_{J'}\parallel Z^f_{J'}$, that is iff $\Theta:=\alpha_{J'}-\beta\in\pi\mathbb Z$.
By \eqref{eq:wronskian} at $j=J'$ and the angle rule after it for $S_{J'}^{-1}$ ($\det S_{J'}<0$, $|\det S_{J'}|\asymp1$, $\|\partial_xS_{J'}^{\pm1}\|\le C/J'$),
\begin{equation}
 \partial_x\alpha_{J'}=\frac{\sum_{i\le J'}u_i^2}{|\det S_{J'}||Z^u_{J'}|^2}+O(L^{-1}),\qquad
 \partial_x\beta=-\frac{\sum_{i>J'}f_i^2}{|\det S_{J'}||Z^f_{J'}|^2}+O(L^{-1})\le\frac CL.                  \label{eq:betaslope}
\end{equation}
Under (R), $S_j^{-1}S_{j-1}$ and its inverse both have norm at most $1+Ce_j$, while the intervening rotations preserve the norm. Since $\sum_je_j\le C$, the flux amplitudes $|\Psi^u_j|$ for $n_*\le j\le J'$ are comparable to $|Z^u_{J'}|$. Therefore
$\sum_{i\le J'}u_i^2\ge\frac12\sum_{n_*\le j<J'}|\Psi^u_j|^2/a_j\ge c|\det S_{J'}||Z^u_{J'}|^2\log L$. Hence
$\Theta'\ge c\log L-C/L>0$: $\Theta$ is continuous and strictly increasing, its integer-$\pi$ levels are the eigenvalues, each crossed once, and
$\#\{r:x_r>x\}=c_\Theta-\lfloor\Theta(x)/\pi\rfloor$ off the spectrum.

To compare the phase with $G$, assume from now on that $\varepsilon_\Theta\le c_0$.

\emph{Corner phase.} Put $n=n_*$. By (C) and \eqref{eq:polycompare}, the exact flux vector differs from the model one by a relative $O(\varepsilon_C)$, and their matrices $S_n$ differ by $O(\varepsilon_C)$. To apply \eqref{eq:Darboux} at both $n$ and $n+1$, multiply the model flux vector by $\sqrt{\pi\sin\varphi\,w_\varphi(x)}$. The resulting vector is
\begin{equation}
 \sqrt{\pi\sin\varphi\,w_\varphi(x)}\,\Psi^v_n
 =\begin{pmatrix}\cos(\Phi_n+\theta_n^{v})\\ r_n^{v}\cos\Phi_n\end{pmatrix}
   +O\bigl((1+x^2)/n\bigr),
\end{equation}
where the superscript $v$ refers to the model coefficients. Here $\Phi_{n+1}-\Phi_n=\theta_n^{v}+O((1+x^2)/n^2)$ by \eqref{eq:angletaylor}.
The leading vector is $S_n^{v}(\cos\Phi_n,-\sin\Phi_n)^{\mathsf T}$ and has norm bounded below by ellipticity. For $\varepsilon_\Theta\le c_0$, the angle of the exact vector in the elliptic frame is therefore $-\Phi_n+O(\varepsilon_C+(1+M^2)/n)$ modulo $2\pi$. Choose the phase lift so the error is small at one $x$. It stays small on the whole interval by continuity, giving
\[
 \alpha_{n_*}(x)-\alpha_{n_*}(x')=(x-x')\log(2n_*\sin\varphi)-\arg\Gamma(\tfrac12+ix)+\arg\Gamma(\tfrac12+ix')+O\Bigl(\varepsilon_C+\frac{1+M^2}{n_*}\Bigr).
\]

\emph{Regular side.} By (R) and \eqref{eq:adiabatic},
$\alpha_{J'}=\alpha_{n_*}-\sum_{n_*<j\le J'}\theta_j+\frac12(\theta_{J'}-\theta_{n_*})+O(\varepsilon_R)$. From
$\theta_j=\arccos[(x-b_j)/(2\sqrt{a_ja_{j-1}})]$, $a_j\asymp j+1$ and $\theta_j\in[\eta,\pi-\eta]$ one has $|\partial_x\theta_j|\le C/j$ and
$|\partial_x^2\theta_j|\le C/j^2$. So the boundary terms change by $O(M/n_*)$, Taylor's theorem costs $\sum_{j>n_*}CM^2/j^2\le CM^2/n_*$,
and the slope in (R) gives, with the corner display ($n_*$ cancels),
\begin{equation}
 \alpha_{J'}(x)-\alpha_{J'}(x')=g(x)-g(x')+O\Bigl(\frac{1+M^2}{n_*}+\varepsilon_C+\varepsilon_R+M\varepsilon_S\Bigr),\qquad g(x)=x\log(2\Lambda\sin\varphi)-\arg\Gamma(\tfrac12+ix).     \label{eq:firstcorner}
\end{equation}
This uses only (C), (R) and $u_{-1}=0$, $u_0=1$, so it holds for the reversed chain in (C2).

\emph{Far end.} For (D$'$), $\beta(x)-\beta(x')=-\lambda_*(x-x')+O(\varepsilon_F)$ is the hypothesis. For (D), $Z^f_{J'}=D^{-1}\sqrt{a_J}(0,1)^{\mathsf T}$ and $\|\partial_xD^{-1}\|\le\|D^{-1}\|^2\|\partial_xD\|\le C/L$, so $|\beta(x)-\beta(x')|\le CM/L$.
For (C2), $\tilde f_j=f_{J-j}$ has the corner data $\tilde f_{-1}=0$, $\tilde f_0=1$, so \eqref{eq:firstcorner} gives $\tilde\alpha(x)-\tilde\alpha(x')=G_2(x)-G_2(x')+O(\varepsilon_F)$, $G_2(x)=x\log(2\Lambda'\sin\varphi')-\arg\Gamma(\frac12+ix)$, for a lift $\tilde\alpha$ of the angle of $\tilde Z^{\tilde f}_{\tilde J}$, and $\beta=-\tilde\alpha$ by Lemma~\ref{lem:reversal}.
Subtracting the far-end phase from the cut phase gives \eqref{eq:phasecore}. For a turning end the term $\lambda_*x$ adds to $g(x)$, and for two corners $G=g+G_2$. This proves (i).
\emph{Spacing.} For consecutive levels, $\pi=\Theta(x_{r+1})-\Theta(x_r)=G'(\zeta)(x_{r+1}-x_r)+O(L^{-b})$ with $\zeta\in(x_r,x_{r+1})$. As $c\le F_i\le C$, $M\le L^{1/2}$ and $\operatorname{Re}\psi(\frac12+ix)\le\log(2+|x|)+C$, $G'$ lies between
$\frac\varkappa4\log L$ and $2\varkappa\log L$ on $[-M,M]$ for large $L$; this gives the bounds on the spacing and, from $\Theta(M)-\Theta(-M)\le CM\log L$, the count. As $|G''|\le C$, $G'(\zeta)=G'(x_r)+O(1/\log L)$, which gives (ii), and $\log(2+|x_r|)=O(\log\log L)$ gives the last statement.

\subsubsection{Coefficient differences of a corner block}\label{app:coeffdiff}
The regular-side hypotheses (R) of Proposition~\ref{prop:phasecore} are checked through the differences of the transfer data. Let a block have, in
its corner coordinate $n\le J'\le CL$, coefficients $a^L_n=(n+1)A(n/L,L^{-1})$ and $b^L_n=(2n+1)B(n/L,L^{-1})+D(n/L,L^{-1})$, where $A,B,D$ are smooth in
$s=n/L$ with derivatives up to order two bounded uniformly in $h=L^{-1}$, $A\ge c>0$ and $D=O(L^{-1})$ together with its derivatives. Write $\Delta$ for the
forward difference in $n$. Then, with $t_n$ and $r_n$ of \eqref{eq:phaseB}, for $n\ge C(1+|x|)$,
\begin{align}
 |\Delta t_n|&\le C[(1+|x|)n^{-2}+L^{-1}],\qquad
 |\Delta r_n|\le C(n^{-2}+L^{-2}),\notag\\
 |\Delta^2t_n|&\le C[(1+|x|)n^{-3}+|x|L^{-1}n^{-2}+L^{-2}],                  \label{eq:coeffdiff}
\end{align}
so that $d_n\le C(|\Delta^2t_n|+|\Delta t_n|^2+|\Delta t_{n+1}|^2)$ on the elliptic segment. Indeed $t_n$ and $r_n$ are sums of products of powers
of $n$, $n+1$ and smooth functions of $n/L$: differentiation of the $n^{-1}$ factors gains $n^{-1}$, and differentiation of the smooth $n/L$ factors
gains $L^{-1}$ (with $L^{-1}\le Cn^{-1}$ on the block).
The smoothness of $A,B,D$ enters only through the relative first differences $O(L^{-1})$ and second differences $O(L^{-2})$ of the coefficient
factors; and $\Delta r_n$, $\Delta^2t_n$ are linear in the second differences, with coefficients bounded on the elliptic segment, up to products of first differences already bounded as above. So the same
computation applies to discrete coefficients with these bounds, and an additional term $\varsigma'_n$ in the relative second differences adds
$O(\varsigma'_n)$ to $|\Delta r_n|$ and $|\Delta^2t_n|$; this is the form used in Lemma~\ref{lem:ttdecouple} under (V), where only $\sum_n\varsigma'_n$ enters.

\subsection{The simple-turn Airy input and trace tails}\label{app:airy}
We compare Hilbert--Schmidt factors of the lattice projector and the Airy
kernel. Eigenvectors with energies close to $\mu_F$ give the columns of
the lattice factor. The other eigenvectors are controlled by a spatial
decay estimate after summing over their energies.

Reversing the energy sign and conjugating by $\operatorname{diag}((-1)^n)$
preserves positive hoppings and exchanges occupied and empty states at
the midgap. We can therefore work at an upper band edge, where
$\sigma=-1$, $P_\sigma=1-P$ and $J$ has no alternating sign.
In a parity sector we retain every other level of the full symmetric
chain. Its gaps near $\mu_F$ are twice the full-chain gaps to leading
order. Restricting the corresponding parity eigenvectors to a half
chain multiplies their normalized squared amplitudes near the turn by
two, up to relative $O(L^{-1})$ from a possible central site. The column
normalization below uses the gaps and amplitudes of the same sector. Let
$E_1<E_2<\dots$ be the levels above $\mu_F$, $E_0$ the highest one below, $\varphi_r$ the normalized eigenvectors, and
$\zeta_r=(E_r-\mu_F)/E_A$, so that $\zeta_0=-\zeta_1$. The cells $I_r=[\zeta_{r-1/2},\zeta_{r+1/2})$, $\zeta_{r\pm1/2}=\frac12(\zeta_r+\zeta_{r\pm1})$,
tile $[0,\zeta_{\max})$ from $\zeta_{1/2}=0$, have widths $\delta\zeta_r=(E_{r+1}-E_{r-1})/2E_A$, and $\Id_{I_r}/\sqrt{\delta\zeta_r}$ are orthonormal in
$L^2(0,\infty)$. Fix $M_L=A_0(\log L)^{2/3}$ with $A_0$ large and $X_0=(\frac34\log L)^{2/3}$, write $r\le r_L$ for $\zeta_r\le M_L$,
$s_n=(n-n_*)/\ell_{\rm e}$ and $\delta s=1/\ell_{\rm e}$.

\subsubsection{Hypotheses of the simple-turn theorem}
On a corridor $|t-t_*|\le\delta$, $\delta\le\delta_0/2$, the coefficients are $a_n=A(n/L)$, $b_n=B(n/L)$ by (L). We use GBVA~\cite[Theorem 3.8]{GBVA}
with $\epsilon=h=1/L$ and comparison and exact coefficients equal, $a(t,\epsilon)=a_1(t,\epsilon)=A(t-h)$ (the link to the left of the site $t$) and
$b(t,\epsilon)=b_1(t,\epsilon)=B(t)$; the coefficient mismatch is zero. On the corridor $a\ge c>0$, the $t$ derivatives through order four are
bounded, and $E$ ranges in $|E-\mu_F|\le\delta_1$. The theorem concerns one family continuous in $\epsilon\in[0,\epsilon_0]$ together with four $t$-derivatives; we apply it along subsequences. Given any sequence $(L_k,E_k)$ with $L_k\to\infty$ and $|E_k-\mu_F(L_k)|\le\delta_1$, precompactness gives a subsequence along which the shifted profiles $(A_{L_k}(\cdot+t_*(L_k)),B_{L_k}(\cdot+t_*(L_k)))$ converge in $C^4$ on a common corridor $[-\delta,\delta]$ and $E_k\to E_\infty$, $\mu_F(L_k)\to\mu_\infty$. Interpolating the coefficients and energy linearly in $\epsilon$ between consecutive $1/L_k$ gives such a single family with $E^{(\epsilon)}$ absorbed into $B^{(\epsilon)}-E^{(\epsilon)}$, whose members at $\epsilon=1/L_k$ are our shifted chains at $E_k$:
for $\epsilon=(1-s)/L_{k+1}+s/L_k$, $s\in[0,1]$, put $A^{(\epsilon)}=(1-s)A_{L_{k+1}}+sA_{L_k}$ and $B^{(\epsilon)},E^{(\epsilon)}$ likewise, and $A_\infty=\lim A_{L_k}$, $B_\infty=\lim B_{L_k}$, $E_\infty=\lim E_k$.
Then $(A^{(\epsilon)},B^{(\epsilon)}-E^{(\epsilon)})$ and their four $t$-derivatives are continuous in $(t,\epsilon)$, at $\epsilon=0$ by the $C^4$ convergence, and
$\|(A^{(\epsilon)},B^{(\epsilon)}-E^{(\epsilon)})-(A_\infty,B_\infty-E_\infty)\|_{C^4}\to0$ as $\epsilon\to0$. The conditions checked below (a lower bound on $a$, a simple turn with $|B_\sigma'|\ge c$ strictly inside
the corridor, positivity of $\eta^2/(t-t_*)$ and $\sinh^2\eta/(t-t_*)$, and $\eta^2$ strictly increasing) are open in $C^4$, hold at $\epsilon=0$ with margins that depend only on
the class, and $\eta^2$ and these quotients are $C^3$ functions of the coefficients; so for $\epsilon\le\epsilon_0$ they hold for every member of the interpolated family (with the shift $t\mapsto t-h$ of the link, $h=\epsilon$, absorbed in the same continuity). Hence every constant below is bounded along a subsequence of every sequence $(L_k,E_k)$, so uniform in $L\ge L_0$ and $|E-\mu_F|\le\delta_1$. Write
\begin{equation}
 \cosh\eta(t)=\frac{E-b(t,\epsilon)}{2a(t+\epsilon/2,\epsilon)},\qquad 2a(t+\epsilon/2,\epsilon)=2\bar A(t)\bigl(1+O(h^2)\bigr).
\end{equation}
Write $t_*(E)$ for the zero of $\eta^2$. Its defining edge differs from
$B_\sigma$ by $O(h^2)$. The turn is simple and stays strictly inside the
corridor because the slope is bounded below in (O).
By $\operatorname{arcosh}(1+z)^2=2z+O(z^2)$, $\eta^2$, $\eta^2/(t-t_*(E))$ and $\sinh^2\eta/(t-t_*(E))$ are $C^3$ across it (a quotient loses one of the
four derivatives), the last two positive, and shrinking the corridor makes $\eta^2$ strictly increasing. These facts verify GBVA's uniform
hypotheses (ia)--(iiia), including the derivative order through three corrected by Geronimo~\cite[remark before Theorem 2.5; Theorem 2.6]{Geronimo2009}.
In the form of~\cite[Theorem 2.6, eq.~(2.25)]{Geronimo2009} the theorem supplies exact solutions $f_1=g[\Ai(x)+r_1]$, $f_2=g[\mathrm{Bi}(x)+r_2]$,
$|r_i|\le Ch\,\mathrm M(x)$, $\mathrm M=(\Ai^2+\mathrm{Bi}^2)^{1/2}$, with the Langer variable $x=L^{2/3}\zeta_E(t)$,
$\frac23\zeta_E^{3/2}=\int_{t_*(E)}^t\eta$ on the forbidden side (with $\arccos$ on the allowed side), and $g=(4|\zeta_E|/|\bar D_E|)^{1/4}$,
$\bar D_E=4a(t+\frac\epsilon2,\epsilon)^2-(E-B)^2=-4a(t+\frac\epsilon2,\epsilon)^2\sinh^2\eta$, which vanishes exactly at $t_*(E)$, so that $g$ is $C^2$ across the turn ($\sinh^2\eta/(t-t_*(E))$ is $C^3$ and positive). Since $\mathrm M$ is $\mathrm{Bi}$-sized on the forbidden side, $f_1$ is determined only up to $O(h)f_2$ there, and the
recessive combination for a finite-chain eigenvector is selected by
decay towards the outer Dirichlet node.

\subsubsection{The Airy form of one column}
Let $E=E_r$ with $\zeta_r\ge0$ and $|E-\mu_F|\le\delta_1$. On the forbidden side of $t_*(E)$, out to the end of the chain, the rows satisfy the margin of
Lemma~\ref{lem:margin} with $\sigma=-1$: $E-b_n-a_n-a_{n-1}\ge c\,(n/L-t_*(E))-Ch$ on the layer, since $a_n+a_{n-1}=2\bar A(n/L)+O(L^{-2})$ and
$|B_\sigma'|\ge c$, and $\ge c_0/2$ on the far zone by (O) at $\mu_F\le E$; the links are positive and the column vanishes beyond the last node. By
Lemma~\ref{lem:margin}(a), read from the end, $|\varphi_r|$ is nondecreasing towards the turn up to distance $Ch$ from it, and
Lemma~\ref{lem:recessive} applies.

\begin{lemma}[Recessive Airy form from monotone growth]\label{lem:recessive}
On a corridor where GBVA's Theorem~3.8 gives the Airy basis $f_1\approx g\Ai$, $f_2\approx g\mathrm{Bi}$ with errors $O(h)\,g\mathrm M$, $\mathrm M=(\Ai^2+\mathrm{Bi}^2)^{1/2}$,
let $\psi=\kappa f_1+\mu f_2$ be a nonzero exact solution with $|\psi|$ nonincreasing away from the turn on the forbidden side over Airy arguments in $[X_0,X_0+3]$,
$X_0=(\frac34\log\frac1h)^{2/3}$. Then for small $h$, $\kappa\ne0$, $|\mu|\le Ch|\kappa|$, and $\psi=\kappa g[\Ai+r']$ with $|r'|\le Ch\,\mathrm M$ on the allowed side of the corridor and on the
forbidden side up to the Airy argument $X_0+3$.
\end{lemma}
\begin{proof}
Compare two forbidden nodes with Airy arguments in $[X_0,X_0+\frac12]$ and $[X_0+2,X_0+3]$ (the node spacing is $O(h^{1/3})$ in the Airy variable; $\mathrm{Bi}$
grows by a factor $\ge3$ between them and $\mathrm M\le\sqrt2\,\mathrm{Bi}$ there): the value at the outer node is at most the inner one, so
$|\mu|\le C|\kappa|(\Ai(X_0)/\mathrm{Bi}(X_0)+h)\le Ch|\kappa|$, and $\kappa\ne0$ as $\psi\ne0$. Insert this in $\psi=\kappa f_1+\mu f_2$.
\end{proof}
\noindent Hence $\varphi_r=\kappa_rg[\Ai(x)+r']$. On the allowed overlap $J=\{n:\delta/2\le t_*(E)-n/L\le\delta\}$ two expansions hold. The amplitude
estimate of part (a) of the proof of Lemma~\ref{lem:turnmass}, whose errors are $O(h)$ at distance $\ge\delta/2$ from the turn (and whose $\bar D_E$ agrees with the $\bar D_E$ above up to $O(h^2)$), gives
$\varphi_r(n)^2=\mathcal N\bar D_E(n/L)^{-1/2}(1+\cos2\alpha_n)(1+O(h))$ there, with $\mathcal N$ the amplitude of $\varphi_r$, constant on the
orbit bulk up to $1+O(L^{-1}+\mathcal V)$ (proof of Lemma~\ref{lem:ttwkb}(a)). And $\Ai(-y)^2=(\pi\sqrt y)^{-1}[\sin^2(\frac23y^{3/2}+\frac\pi4)+O(y^{-3/2})]$
gives $g^2\Ai(x)^2=\frac2\pi h^{1/3}\bar D_E^{-1/2}[\sin^2(\cdots)+O(h)]$. Summed over $J$ the oscillatory parts are $O(1)$ by Abel summation (the phase
increments stay away from $2\pi\mathbb Z$), while $\sum_J\bar D_E^{-1/2}\asymp L$; so $\kappa_r^2=\pi L^{1/3}\mathcal N(1+O(h))$. Parts (a) and (b) of the
proof of Lemma~\ref{lem:ttwkb} give $1=\norm{\varphi_r}^2=\mathcal N[\mathcal T(E)+O(1)](1+O(L^{-1}+\mathcal V))$, and
Lemma~\ref{lem:ttwkb}(i) gives $E_{r+1}-E_r=\pi\mathcal T(E_r)^{-1}(1+O(L^{-1}+\mathcal V))$. The backward gap obeys the same formula with $E_{r-1}$. Since $E_r-E_{r-1}=O(L^{-1})$ and $\mathcal T(E)/L$ is Lipschitz in $E$, averaging the two gaps gives $\delta\zeta_r=\pi/(\mathcal T(E_r)E_A)\cdot(1+O(L^{-1}+\mathcal V))\asymp L^{-1/3}$, including the first cell.
Near the turn, $t_*(E_r)=t_*-\ell_{\rm e}\zeta_r/L+O(E_A^2\zeta_r^2)$ and $\zeta_E(t)=(|B_\sigma'|/A)^{1/3}(t-t_*(E))(1+O(|t-t_*(E)|+|E-\mu_F|))$ at $t_*$, so
\[
 x_n=s_n+\zeta_r+O\bigl(L^{-2/3}(1+|s_n|+\zeta_r)^2\bigr),\qquad g(n/L)^2=(A^2|B_\sigma'|)^{-1/3}\bigl(1+O(L^{-2/3}(1+|s_n|+\zeta_r))\bigr),
\]
with $A$, $B_\sigma'$ at $t_*$, and $L^{1/3}(A^2|B_\sigma'|)^{-1/3}\ell_{\rm e}E_A=1$ by \eqref{eq:edgescales}. Hence, after a sign choice for each column,
for $r\le r_L$, $s_n\ge u_L$ and $s_n+\zeta_r\le X_0+3$,
\begin{equation}
 \frac{\varphi_r(n)}{\sqrt{\delta s\,\delta\zeta_r}}
 =\Ai(s_n+\zeta_r)
 +O\Bigl(\bigl[\mathcal V+L^{-2/3}(1+|s_n|+\zeta_r)^2\bigr]
                 \mathcal E(s_n+\zeta_r)+h\,\mathrm M(x_n)\Bigr),       \label{eq:airyfactor}
\end{equation}
where $\mathcal E(x)=(1+|x|)^{1/4}\e^{-\frac23x_+^{3/2}}$ bounds $|\Ai|$ and $|\Ai'|$ on $x\ge u_0$ (any fixed $u_0$; here $x\ge u_L$). On
$s_n+\zeta_r\le X_0$, where it is used, $h\,\mathrm M\le Ch\,\mathrm{Bi}(X_0)\le CL^{-1/2}$. For $s_n+\zeta_r\ge X_0$ we use decay instead: there the
margin is at least $cX_0E_A$, so Lemma~\ref{lem:margin}(a), read from the end, makes $|\varphi_r|$ decay geometrically with ratio $1+cX_0L^{-2/3}$ per
site, from its value $O(\Ai(X_0)+h\,\mathrm M(X_0))=O(L^{-1/2})$ at $X_0$:
\begin{equation}
 \frac{|\varphi_r(n)|}{\sqrt{\delta s\,\delta\zeta_r}}\le CL^{-1/2}\e^{-cL^{-1/3}X_0(s_n+\zeta_r-X_0)}\qquad(s_n+\zeta_r\ge X_0).                \label{eq:airytail}
\end{equation}

\subsubsection{A projector-level Agmon estimate}
Let $|\mu'-\mu_F|\le\delta_2$, with $\delta_2\le c\min(\delta_0,c_0)$ so small that the zero below stays in the layer and the far-zone margin of (O) persists at $\mu'$, let $t_*(\mu')$ be the zero of $\mu'-B_\sigma$ near $t_*$, and $d_n=n/L-t_*(\mu')$. For an eigenvector $\psi$ with
energy $E\ge\mu'$ the margin $m_n=E-b_n-a_n-a_{n-1}$ satisfies $m_n\ge c\min(d_n,\delta_0)-C/L$ where $d_n\ge0$ (layer and far zone as above), and
$|m_n|\le C$ everywhere. Put $w_n=\e^{\phi_n}\psi_n$ with $\phi$ constant up to the first site where $c\min(d_n,\delta_0)\ge2C/L$ and
$\phi_{n}-\phi_{n-1}=c_1\min(d_n,\delta_0)^{1/2}$ beyond it. With $a_0=a_N=0$, the eigenvalue equation, $2w_nw_{n+1}\le w_n^2+w_{n+1}^2$ and $a_n>0$ give, with no
boundary terms,
\[
 \sum_n\bigl[m_n-a_n(\cosh(\phi_{n+1}-\phi_n)-1)-a_{n-1}(\cosh(\phi_n-\phi_{n-1})-1)\bigr]w_n^2\le0 .
\]
For $c_1$ small the bracket is at least $\frac c4\min(d_n,\delta_0)$ where $\phi$ grows. The contribution from the constant-weight part bounds $\sum_n\min(d_n,\delta_0)w_n^2$ over the weighted region by $O(1)$. For $L d_n\ge\ell_{\rm e}S$, $S\ge C_0$, the factor $\min(d_n,\delta_0)$ is at least $cL^{-2/3}$. Summing the weight increments through the layer gives $\phi_n\ge c Ld_n^{3/2}-C$ there. In the far zone the increments stay bounded below, and $N\le C_0L$ gives the same bound with a smaller $c$. Since $\ell_{\rm e}^3/L\ge c$, this implies $\phi_n\ge cS^{3/2}-C$. Removing the weight and summing over at most $N$ eigenvectors yields
\begin{equation}
 \Tr\bigl[\Id_{\{n\ge Lt_*(\mu')+\ell_{\rm e}S\}}\Id_{\{Y\ge\mu'\}}\bigr]
 \le L^C\e^{-cS^{3/2}},\qquad S\ge C_0.               \label{eq:Agmon}
\end{equation}

\subsubsection{The factorization and its rate}
Take $\mu'=\frac12(E_{r_L}+E_{r_L+1})$. Its turn lies $\ell_{\rm e}M_L(1+o(1))$ sites inside $t_*$, so every site beyond the cut is at least
$\frac12M_L$ Airy units beyond it, and \eqref{eq:Agmon} gives $T_L=J(1-W)\Id_{\{Y\ge\mu'\}}(1-W)J^*$ the bound $\Tr T_L\le L^{C-cA_0^{3/2}}\le L^{-2}$.
The rest of $K_{L,u_L}$ is $\mathcal A_L\mathcal A_L^*$, where $\mathcal A_L:L^2(0,\infty)\to L^2(u_L,\infty)$ has kernel
$(J\varphi_r)(s)/\sqrt{\delta\zeta_r}$ on $I_r$, $r\le r_L$, and zero for $\zeta\ge\zeta_{r_L+1/2}$. Compare it with $\mathcal A_{u_L}$. On the cells
with $s+\zeta\le X_0$ (area $O(X_0^2)$, since $s\ge u_L$), \eqref{eq:airyfactor} and the cell sizes $|s-s_n|\le\frac12\delta s$, $|\zeta-\zeta_r|\le\delta\zeta_r\le CL^{-1/3}$
bound the kernel difference by $C(\mathcal V+L^{-1/3})\mathcal E(s+\zeta)+CL^{-1/2}$. On $s+\zeta\ge X_0$, $\zeta\le\zeta_{r_L+1/2}\le2M_L$,
\eqref{eq:airytail} and $\Ai(x)^2\le CL^{-1}\e^{-(x-X_0)}$ bound the squared kernels by an integral $\le CL^{-1}\cdot L^{1/3}M_L/X_0\le CL^{-2/3}$; and
$\int_{\zeta\ge\zeta_{r_L+1/2}}\int\Ai(s+\zeta)^2\le\e^{-cM_L^{3/2}}$. So
\[
 \norm{\mathcal A_L-\mathcal A_{u_L}}_2\le C\bigl(L^{-1/3}+\mathcal V\bigr),
\]
and the norms of the factors are bounded, which is what Theorem~\ref{thm:edge} uses.

\subsubsection{Uniform decay of the spectrum of \texorpdfstring{$K_{\rm d}$}{the defect operator}}
\begin{proposition}\label{prop:Kdecay}
In the setting of Theorem~\ref{thm:edge}, for every $U$ there are $C,c>0$ such that $\lambda_{m+1}(K_{\rm d})\le C\e^{-cm}$ for all $m\ge0$, all large $L$ and $|u_L|\le U$.
\end{proposition}
\begin{proof}
Reduce to $\sigma=-1$ as above. Beyond the cut every eigenvector is $\varphi_r(n)=\varphi_r(N)\psi_n(E_r)$, where $\psi(E)$, $\psi_{N+1}=0$, $\psi_N=1$, is a polynomial in $E$.
Let $Z\in[\max(1,4U),c_6L^{2/3}]$, $n_1=n_*+\lceil K_1\ell_{\rm e}Z\rceil$ and $\Omega_Z=\{|E-\mu_F|\le1.3ZE_A\}$, which contains the Bernstein ellipse with parameter $\e$ of
$I_Z=[\mu_F,\mu_F+ZE_A]$. (a) \emph{Riccati.} For $K_1$ large and $c_6$ small the margin above gives $\operatorname{Re}m_k(E)\ge2.7ZE_A$ for $k>n_1$, $E\in\Omega_Z$.
With $r_n=\psi_{n+1}/\psi_n$, $r_N=0$ and $r_{n-1}=a_{n-1}/(E-b_n-a_nr_n)$, $|E-b_n-a_nr_n|\ge a_n(1-|r_n|)+a_{n-1}+\operatorname{Re}m_n$ by induction, so
$|r_{n-1}|\le a_{n-1}/(a_{n-1}+2.7ZE_A)<1$: $\psi_n(E)\ne0$ for $n\ge n_1$, $\tilde\psi=\psi/\psi_{n_1}$ is analytic on $\Omega_Z$, and $\sum_{n>n_1}|\tilde\psi_n|^2\le C/(ZE_A)\le CL^{2/3}$.
(b) \emph{Growth.} $D_n=a_n(\tilde\psi_{n+1}-\tilde\psi_n)$ satisfies $D_n-D_{n-1}=m_n\tilde\psi_n$, and $|m_k|\le\bar M:=CZE_A$ for $n_0<k\le n_1+1$. With $a_k\ge c_0$ and
$\varsigma=(c_0\bar M)^{1/2}$, $W_n=|\tilde\psi_{n+1}|+|D_n|/\varsigma$ obeys $W_{n-1}\le(1+C(\bar M/c_0)^{1/2})W_n$; over $n_1-n_0\le C\ell_{\rm e}Z$ sites this costs
$\e^{CZ^{3/2}}$, as $E_A\ell_{\rm e}^2=A$, and $W_{n_1}\le CL^{1/3}$. So $M_Z:=\sup_{\Omega_Z}\norm{\tilde\psi}_{\ell^2(n>n_0)}\le L^C\e^{CZ^{3/2}}$.
(c) \emph{Rank.} $K_{\rm d}=BB^{\mathsf T}+T_Z$, where $B$ has the columns $\varphi_r|_{n>n_0}=\varphi_r(n_1)\tilde\psi(E_r)$, $E_r\in I_Z$, and $T_Z=(1-W)\Id_{\{Y>\mu_F+ZE_A\}}(1-W)$.
Chebyshev interpolation of degree $k$ of the $\ell^2$-valued $\tilde\psi$ on $I_Z$ has range of rank $\le k+1$ and error $\le3M_Z\e^{-k}$ \cite[Thm.~8.2]{Trefethen}, and
$\sum_r\varphi_r(n_1)^2\le1$, so $s_{k+2}(B)\le3M_Z\e^{-k}$. The turn of $\mu_F+ZE_A$ lies $\ge c\ell_{\rm e}Z$ sites inside the cut, so $\Tr T_Z\le L^C\e^{-cZ^{3/2}}$ by
\eqref{eq:Agmon}, and by Weyl's inequality $\lambda_{k+2}(K_{\rm d})\le9M_Z^2\e^{-2k}+L^C\e^{-cZ^{3/2}}$.
(d) For $m\ge C\log L$ take $k=m-1$ and $Z=\min((\theta m)^{2/3},c_6L^{2/3})$ with $\theta$ small: both terms are $\le C\e^{-cm}$ (for $Z=c_6L^{2/3}$ the second is
$\le\e^{-cL}$, and $\lambda_{m+1}=0$ for $m\ge N$). For $m<C\log L$ the factorization above and Weyl's inequality give $\lambda_{m+1}(K_{\rm d})\le s_{m+1}(\mathcal A_L)^2+\Tr T_L\le 2s_{m+1}(\mathcal A_{u_L})^2+C\delta_L^2\le C\e^{-cm}+C\delta_L^2$ by
Lemma~\ref{lem:airydecay}, and $\delta_L^2\le CL^{-2\min(1/3,\kappa_V)}\le C\e^{-cm}$ there.
\end{proof}

\subsection{The arc identity}\label{app:arc}
\begin{lemma}[Arc identity]\label{lem:arcidentity}\classP
Let $\varphi\in(0,\pi)$, let $p_n(x)=P_n^{(1/2)}(x;\varphi)$ be defined by the generating function \eqref{eq:MPgen}, and let
$G(x,t)=\sum_{n\ge0}p_n(x)t^n$ be its right side, $|t|<1$ (principal branches). Then (a) $p_n$ are real polynomials, $xp_n=a_np_{n+1}+b_np_n+a_{n-1}p_{n-1}$ with
\eqref{eq:MP}, orthonormal in $L^2(w_\varphi\,dx)$, with polynomials dense in $L^2((1+x^2)w_\varphi\,dx)$; so
$J$ is essentially self-adjoint and unitarily equivalent to multiplication by $x$.
(b) For every real $x$ and $n\ge0$, $\sum_{m\ge0}P_{\rm arc}(n,m)p_m(x)$ converges absolutely and equals
$p_n(x)/(1+\e^{2\pi x})$. (c) $P_{\rm arc}=(1+\e^{2\pi J})^{-1}=f(-2J)$.
\end{lemma}
\begin{proof}
(a) and (c) are Castrigiano's theorem~\cite[Section 3.2, (3.7)--(3.8), Theorem (15)]{Castrigiano} for the arc $[\varphi,2\pi-\varphi]$ ($\alpha=0$, $\beta=\varphi$): the recurrence
and orthonormality of $p_n$ are \eqref{eq:MP} and the classical orthogonality of the Meixner--Pollaczek polynomials with $\lambda=\frac12$~\cite[\S18.19]{DLMF}. Part (b)
is the form of (c) at a fixed real $x$, which is what is needed at moving finite eigenvalues. It follows from the generating function: with $F(t)=t^{-n-1}G(x,t)$,
$\sum_mP_{\rm arc}(n,m)p_m(x)=\frac1{2\pi i}\int_{\Gamma_-}F\,dt$ over the arc of the unit circle through $-1$, and $G$ is analytic off the two rays
$\{r\e^{\pm i\varphi}:r\ge1\}$, across which its boundary values differ by the factor $-\e^{-2\pi x}$; Cauchy's theorem in the two sectors outside the circle
gives $\int_{\Gamma_-}F=\e^{-2\pi x}\int_{\Gamma_+}F$, and $\int_{\Gamma_+}F+\int_{\Gamma_-}F=2\pi\mathrm i\,p_n(x)$.
The first step is an Abel limit $r\uparrow1$ in $\sum_mP_{\rm arc}(n,m)p_m(x)r^m$, dominated by $|G(x,r\e^{\mathrm i\theta})|\le C_x|\theta-\varphi|^{-1/2}|\theta+\varphi|^{-1/2}$ for $\frac12\le r\le1$; with the bound $C_x|\theta\mp\varphi|^{-3/2}$ on $\partial_\theta G$ near $\pm\varphi$ and one integration by parts, $p_m(x)=O_x(m^{-1/2})$, hence the absolute convergence; the jump factor is the same on both rays, since on $\{r\e^{\pm\mathrm i\varphi}\}$ the argument of $1-\e^{\mp\mathrm i\varphi}t$ changes by $\mp2\pi$ from the sector $|\arg t|<\varphi$ to the other, and $\e^{(-\frac12\mp\mathrm ix)(\mp2\pi\mathrm i)}=-\e^{-2\pi x}$. The estimates are written out in the companion~\cite{companion}.
\end{proof}

\section*{Use of AI}
All results, documents and scripts were generated by AI agents (Claude Opus and Sonnet 5.5, OpenAI's GPT 6.1 sol and Gemini 4)
with human supervision and many cross-checks, including exact symbolic and high-precision numerical regression checks of the stated formulas.
I thank DeepMind and Anthropic for access to their scientist programs.

\section*{Acknowledgements}
I acknowledge support by UKRI grants ST/T000473/1 and ST/B001164/1.

\end{document}